\documentclass[a4paper,reqno,11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools,enumitem,microtype,tikz-cd,booktabs,tabularx,placeins}
\usepackage[a4paper,margin=30mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\usetikzlibrary{arrows.meta,positioning}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  {\z@}{1.5ex plus .5ex minus .2ex}{.7ex plus .2ex}{\normalfont\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2pc}{5pc}{}}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{setting}[theorem]{Setting}
\newtheorem{example}[theorem]{Example}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{formalization}{Formalization}
\newtheorem*{aiuse}{Use of AI}

\DeclareMathOperator{\modu}{\mathsf{mod}}
\DeclareMathOperator{\ind}{\mathsf{ind}}
\DeclareMathOperator{\proj}{\mathsf{proj}}
\DeclareMathOperator{\add}{\mathsf{add}}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}

\DeclareMathOperator{\HH}{HH}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\ann}{ann}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\charac}{char}
\DeclareMathOperator{\Span}{span}
\newcommand{\op}{\mathrm{op}}
\newcommand{\JJ}{\mathcal J}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\ray}{\operatorname{ray}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\newcommand{\sixlifttree}{%
\begin{tikzcd}[ampersand replacement=\&,row sep=large,column sep=large]
v_1\arrow[r,"\gamma"]\&v_2\arrow[r,"\alpha"]\&v_3\\
v_4\arrow[r,"\alpha"]\&v_5\arrow[u,"\lambda"]\&v_6\arrow[l,"\beta"']
\end{tikzcd}}

\title{Multiplicative bases and deformations of representation-finite algebras}
\author[H.\ Enomoto]{Haruhisa Enomoto}
\address{Parakeet Inc., Japan}
\email{haruhisa.enomoto.math@gmail.com}
\date{October 16, 2026}

\begin{document}

\begin{abstract}
Bautista, Gabriel, Roiter, and Salmer\'on proved that every
finite-dimensional representation-finite algebra over an algebraically
closed field admits a multiplicative basis, in which products of basis
elements are zero or basis elements. Outside characteristic two, they also
proved that such an algebra is standard: its category of indecomposable
modules is presented by its Auslander--Reiten quiver and mesh relations. We
give another proof of both theorems. For a basic algebra, grading morphisms
between indecomposable modules by powers of the categorical radical and
restricting to projectives yields its standard form, a standard algebra with
the same Auslander--Reiten quiver. After constructing a multiplicative basis
of the standard form, we recover the original algebra by filtered
deformation. Positive-degree Hochschild cohomology embeds into cokernels
measuring errors in mesh relations. In characteristic two, lifting
derivations modulo four produces cocycles supported on zero basis products;
the resulting polynomial family contains the original algebra with
coefficients zero or one.
\end{abstract}

\maketitle
\tableofcontents
\clearpage

\section{Introduction}
\label{sec:introduction}

A finite-dimensional algebra is \emph{representation-finite} if it has only
finitely many isomorphism classes of indecomposable finite-dimensional
modules. Although this condition is module-theoretic, it imposes strong
combinatorial restrictions on the multiplication of the algebra itself: over
an algebraically closed field, every representation-finite algebra admits a
\emph{multiplicative basis}, a basis in which the product of any two elements
is either zero or another basis element (Theorem~A below). Consequently, the
entire algebra multiplication is encoded by a finite combinatorial table
with structure constants zero or one.

A companion structural theorem governs the category of indecomposable
modules. A basic representation-finite algebra is called \emph{standard} if
one can choose representatives of the irreducible morphisms so that every
morphism between indecomposable modules is a linear combination of paths in
these representatives, and all relations among such paths follow from the
quadratic mesh relations induced by almost split sequences. Outside
characteristic two, every basic representation-finite algebra over an
algebraically closed field is standard (Theorem~B below). This structure
theory was established in the landmark work of Bautista, Gabriel, Roiter,
and Salmer\'on \cite{BGRS}, abbreviated BGRS below, building on the
construction by Bretscher and Gabriel \cite{BretscherGabriel} of the
\emph{standard form} of a given algebra: a standard algebra having the same
Auslander--Reiten quiver.

Because of the complexity of the original combinatorial case analysis, finding
a more transparent proof has remained a longstanding problem. Bongartz
described the BGRS paper as ``beautiful but hard to read''
\cite[Section~1]{BongartzSurvey} and surveyed subsequent simplifications and
extensions; more recently, Ringel remarked that ``any publication which
provides help, provides improvement would be strongly appreciated''
\cite[Section~3]{RingelVossieck}.

In this paper we give an alternative proof of both classical theorems by
constructing the standard form directly from the radical filtration of the
category of indecomposable modules and studying how its multiplication
deforms to recover the original algebra.

\subsection{The classical results revisited}
\label{subsec:intro-results}

We begin with the existence theorem for multiplicative bases compatible with
primitive idempotents and powers of the Jacobson radical.

\begin{definition}
\label{def:normed-multiplicative-basis}
A basis $\B$ of a finite-dimensional algebra $A$ is \emph{multiplicative} if
$bc\in\B\cup\{0\}$ for all $b,c\in\B$. It is \emph{normed} if it contains
a complete set of primitive orthogonal idempotents and
$\B\cap(\rad A)^n$ is a basis of $(\rad A)^n$ for every $n\geq1$.
\end{definition}

The existence assertion, including the normed condition, is due to BGRS
\cite[Sections~1.2 and~1.12]{BGRS}.

\begin{theoremA}[= Theorem~\ref{thm:final-basis}]
Every finite-dimensional representation-finite algebra over an algebraically
closed field has a normed multiplicative basis.
\end{theoremA}

Using matrix units to account for the multiplicities of indecomposable
projective summands, Lemma~\ref{lem:nonbasic-basis} reduces Theorem~A
immediately to basic algebras. We therefore focus on basic algebras in what
follows.

Let $A$ be a basic finite-dimensional representation-finite algebra over an
algebraically closed field $k$, let $\ind(\modu A)$ be a skeletal category
of indecomposable finite-dimensional right $A$-modules, and let $\Gamma_A$
be its Auslander--Reiten quiver. Writing compositions of morphisms in path
order from left to right, the components of an almost split sequence
\[
 0\longrightarrow\tau X\xrightarrow{(a_i)_i}
 \bigoplus_iY_i\xrightarrow{(b_i)_i}X\longrightarrow0
\]
satisfy $\sum_i a_i b_i=0$. Let $\JJ$ denote the categorical Jacobson radical
of $\ind(\modu A)$. Choosing a basis of each space $\JJ(X,Y)/\JJ^2(X,Y)$ of
irreducible morphisms—which is at most one-dimensional when $A$ is
representation-finite (Lemma~\ref{lem:square-free})—and expressing the
components $a_i$ and $b_i$ modulo $\JJ^2$ in these bases yields a quadratic
mesh relation at each nonprojective vertex $X$. The \emph{mesh category}
$k(\Gamma_A)$ has the vertices of $\Gamma_A$ as objects and paths in
$\Gamma_A$ modulo these quadratic mesh relations as morphisms. Up to
isomorphism fixing the objects, $k(\Gamma_A)$ is independent of the chosen
bases, and its mesh coefficients can all be rescaled to one
(Lemma~\ref{lem:unit-mesh-coefficients}).

\begin{definition}
\label{def:standardness}
A basic finite-dimensional representation-finite algebra $A$ over an
algebraically closed field $k$ is \emph{standard} if there is a $k$-linear equivalence
\[
 k(\Gamma_A)\simeq\ind(\modu A)
\]
sending each vertex of $\Gamma_A$ to the corresponding indecomposable module.
\end{definition}

\begin{theoremB}[= Corollary~\ref{cor:away-from-two-basis}]
Every basic finite-dimensional representation-finite algebra over an
algebraically closed field of characteristic different from two is standard.
\end{theoremB}

In characteristic two, standardness can fail
\cite[Section~3.7]{BongartzSurvey}, even though Theorem~A remains valid.
Example~\ref{ex:nonstandard-pair} exhibits this distinction in dimension
ten: starting with a standard algebra, we replace a zero basis product
by a nonzero basis element and obtain a nonisomorphic, nonstandard algebra
whose basis is still multiplicative.

To treat all characteristics uniformly, we construct in
Section~\ref{sec:graded-category} a basic representation-finite algebra
$A_0$ whose category of indecomposable modules is equivalent to
$k(\Gamma_A)$: this is the \emph{standard form} of $A$, introduced
classically by Bretscher and Gabriel \cite{BretscherGabriel}. Specifically,
write $P_x=e_xA$ for the indecomposable projective modules associated to
a complete set of primitive orthogonal idempotents $e_x$. Transporting the
categorical radical filtration to $A$ along the left-multiplication
isomorphisms $A(x,y)=e_xAe_y\cong\Hom_A(P_y,P_x)$, we set
$F^nA(x,y)=\JJ^n(P_y,P_x)$; thus $F^nA(x,y)$ consists of sums of composites
of $n$ radical maps from $P_y$ to $P_x$ through arbitrary indecomposable
intermediate modules. In particular, $(\rad A)^n\subseteq F^nA$, and the
inclusion can be strict. We define $A_0=\gr_F A$ as the associated graded
algebra of this filtration. Choosing a filtered vector-space splitting
identifies the underlying vector spaces of $A$ and $A_0$, so that their
multiplications agree in leading degree and differ only by terms of strictly
higher degree; moreover, $A$ is standard if and only if $A\cong A_0$
(Corollary~\ref{cor:graded-standard-form}).

\subsection{The idea of the proof}
\label{subsec:intro-method}

To construct a multiplicative basis of $A_0$, we group the nonzero elements
of each corner $e_xA_0e_y$ into \emph{rays}: two elements belong to the
same ray if they differ by multiplication by units in the local endomorphism
rings $e_xA_0e_x$ and $e_yA_0e_y$. In the graded algebra $A_0$, each nonzero
ray contains the nonzero vectors of a unique homogeneous line, so choosing
one nonzero homogeneous representative per ray gives a basis of $A_0$ in
which every product of two basis elements is either zero or a nonzero scalar
multiple of a basis element. In Section~\ref{sec:scalar-normalization} we
normalize these scalars to one by lifting the ray category to the universal
cover of its walk complex, following the covering methods of Bongartz and
Gabriel \cite{BongartzGabriel} and Bretscher and Gabriel
\cite{BretscherGabriel}.

We next compare the original algebra $A$ with its standard form $A_0$.
Because $A$ is a filtered deformation of $A_0$, any obstruction to an
isomorphism $A\cong A_0$ is governed degree by degree by the positive-degree
Hochschild cohomology $\HH^2(A_0)_{>0}$. On the categorical side, choosing
filtered lifts of the irreducible morphisms in $\ind(\modu A)$ produces
higher-degree error terms in the quadratic mesh relations, and adjusting the
lifts modifies these errors by a linear coboundary operator on the periodic
$\tau$-orbits. Outside characteristic two, this mesh coboundary operator is
surjective in positive degrees, so the irreducible morphisms can be corrected
inductively until the mesh relations hold on the nose; this identifies $A$
with $A_0$ and proves Theorem~B.

In characteristic two, the mesh cokernels need not vanish, and $A$ need not
be isomorphic to $A_0$. Instead, we show that $\HH^2(A_0)_{>0}$ embeds into
the mesh cokernels (Proposition~\ref{prop:hochschild-mesh-restriction}) and
that the entire space of positive-degree cohomology classes is spanned by
two-cocycles supported exclusively on pairs of basis elements whose product
in $A_0$ is zero. We construct these cocycles in the spirit of the classical
zero-product modifications of \cite[Sections~9.2 and~9.5--9.7]{BGRS} by an
integral Bockstein mechanism: we lift a positive-degree derivation of $A_0$
from characteristic two to a cochain over $\Z/4\Z$, evaluate its failure to
satisfy the Leibniz rule, and divide that failure by two. When the lifted
cochain itself satisfies the Leibniz rule on every nonzero product of basis
elements, this failure vanishes on all nonzero products, so the resulting
two-cocycle is supported exclusively on zero products.
Example~\ref{ex:bockstein-pair} illustrates this construction on our
ten-dimensional example.

Constructing such lifts in general requires the local factorization geometry
of projective rays developed in
Sections~\ref{sec:local-ray-geometry}--\ref{sec:integral-partial-lifts} and
Appendix~\ref{app:local-rays}. For each primitive residual weight $\chi$,
the derivation vanishes on identity and unshiftable rays and sends each
shiftable nonidentity ray $r\colon x\to y$ to a multiple of its
$\chi$-successor $r^+$, which equals one or both of the endpoint products
$\widehat q_xr$ and $r\widehat q_y$, where $\widehat q=\sum_x\widehat q_x$ is
the sum of the local generators of weight $\chi$. Passing to the centralizer
$C_\chi=\operatorname{Cent}_{A_0}(\widehat q)$ and its quotient $B_\chi$ by
the annihilator of $\widehat q$ reduces the two-sided part of the
nonzero-product Leibniz equations to an additive weight equation on the
smaller algebra $B_\chi$, while the exclusion of four-point crowns in the
faithful projective and injective support posets forces the edge labels of
the bipartite graph of one-sided arrow variables to be constant on each
connected component, allowing the solution to be extended to all rays.
Proceeding by simultaneous induction on $\dim_k A$ (set up in
Subsection~\ref{subsec:table-induction}), we assume for strictly smaller
algebras both Theorem~A and the freeness of the abelian group of additive
ray weights. Once these cocycles supported on zero products span
$\HH^2(A_0)_{>0}$, successive filtered changes of basis place $A$ inside the
polynomial deformation family they parameterize
(Theorem~\ref{thm:finite-family-normalization}), and a final diagonal
rescaling reduces the nonzero parameters to one, establishing Theorem~A and
closing the induction on the ray weight group
(Theorem~\ref{thm:final-standardness}).

\subsection{Relation to earlier proofs}
\label{subsec:intro-comparison}

Bretscher and Gabriel \cite[Section~3.1]{BretscherGabriel} construct the
standard form from the projective vertices in the mesh category. We recover
this description by proving that the category obtained from the radical
grading is equivalent to the category of indecomposable modules over the
opposite endomorphism algebra of its projective objects
(Propositions~\ref{prop:graded-realization}
and~\ref{prop:projective-evaluation}). For the multiplicative basis of $A_0$,
we combine the mesh covering of Bongartz and Gabriel
\cite[Section~4]{BongartzGabriel} with the extension of bases from
\cite[Section~2.6]{BretscherGabriel}. These three
ingredients—the standard form, the mesh covering, and the extension of
bases—are classical; Part~\ref{part:graded-form} assembles them through the
radical grading and projective evaluation, while the filtered deformation and
integral lifting arguments in Parts~\ref{part:mesh-deformations}
and~\ref{part:characteristic-two} provide the new route to the basis theorem.

In characteristic two, BGRS \cite[Sections~9.2--9.7]{BGRS} obtain the
nonstandard algebras by replacing specified zero products in the standard
multiplication table with nonzero basis elements. In our framework these
modifications arise as Hochschild two-cocycles supported on zero products,
and the modulo-four Bockstein construction together with the inductive
lifting argument shows that their cohomology classes span $\HH^2(A_0)_{>0}$.
Riedtmann \cite[Sections~3.3--3.9]{Riedtmann1984} likewise uses successive
degree-by-degree corrections of irreducible morphisms and identifies a
coefficient-parity obstruction in characteristic two.
Table~\ref{tab:method-comparison} summarizes how each step compares with the
classical proofs.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.19\textwidth}
 >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X@{}}
\toprule
Task & Classical constructions & Present organization \\
\midrule
Construct the standard form &
Take the endomorphism algebra of the projective vertices of the mesh
category \cite{BretscherGabriel}; alternatively, build an algebra from the
multiplication table of basis elements up to scalars \cite{BGRS}. &
Restrict the radical grading of $\ind(\modu A)$ to projective objects,
then normalize the basis products on a covering category. \\
\addlinespace
Prove standardness ($\charac k\ne2$) &
Compare distinct paths representing the same morphism \cite{BGRS}, or correct the mesh
relations on stable components step by step \cite{Riedtmann1984}. &
Eliminate higher-degree error terms in the mesh relations degree by degree
by modifying the chosen irreducible morphisms. \\
\addlinespace
Treat characteristic two &
Replace specified zero products by nonzero basis elements in explicit normal
forms \cite{BGRS}. &
Construct cocycles supported on zero products by induction on dimension,
then recover $A$ in the resulting polynomial family. \\
\addlinespace
Exclude configurations incompatible with finite representation type &
Exhibit representation-infinite subcategories and compare paths with the
same value locally
\cite{BGRS}; see also the shorter proofs comparing such paths in
\cite{BongartzMild}. &
Bound the mesh errors on periodic components and exclude factorizations
that would produce representation-infinite algebras. \\
\bottomrule
\end{tabularx}
\caption{Comparison between the classical proofs and the present approach.}
\label{tab:method-comparison}
\end{table}

The calculations in Appendices~\ref{app:periodic-mesh}
and~\ref{app:residual-mesh} analyze the components of the Auslander--Reiten
quiver on which the translation is periodic, determining which higher-degree
errors in the mesh relations can be removed by adjusting the chosen
irreducible morphisms. This linear problem reduces to spaces of paths modulo
cyclic rotation and recovers special cases of Schedler's computations of the
integral zeroth Hochschild homology of preprojective algebras
\cite[Theorem~13.1.1]{Schedler}, together with twisted variants in which
rotation is followed by an automorphism of the underlying tree.

\phantomsection\label{subsec:reading-routes}
\phantomsection\label{subsec:intro-organization}
\noindent\textbf{Organization.}
Part~\ref{part:graded-form} constructs the standard form and proves
standardness outside characteristic two. Part~\ref{part:mesh-deformations}
reduces the remaining case to constructing suitable Hochschild cocycles;
Part~\ref{part:characteristic-two} constructs them and recovers the algebra.
The table below
indicates the sections required for each main result.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.26\textwidth}
 >{\raggedright\arraybackslash}X@{}}
\toprule
Reading goal & Route and conclusion \\
\midrule
Construct the standard form &
Sections~\ref{sec:graded-category}--\ref{sec:scalar-normalization},
culminating in Corollary~\ref{cor:graded-standard-form}. \\
\addlinespace
Prove Theorems~A and~B outside characteristic two &
Continue through Section~\ref{sec:mesh-deformations} to
Corollary~\ref{cor:away-from-two-basis} (with Lemma~\ref{lem:nonbasic-basis}
covering nonbasic algebras). Appendix~\ref{app:periodic-mesh} proves
Propositions~\ref{prop:periodic-tree-model}
and~\ref{prop:mesh-correction-spaces}, whose statements suffice for the main
text. \\
\addlinespace
Prove Theorem~A in characteristic two &
After Sections~\ref{sec:graded-category}--\ref{sec:scalar-normalization},
read Subsections~\ref{subsec:mesh-derivative}
and~\ref{subsec:brick-hypothesis} together with
Sections~\ref{sec:positive-deformations}--\ref{sec:binary-families}, ending
at Theorem~\ref{thm:final-basis}. Appendices~\ref{app:periodic-mesh}--\ref{app:local-rays}
supply the proofs of the periodic calculations and local restrictions used
on this route.
\\
\bottomrule
\end{tabularx}
\end{center}

\medskip
\noindent\textbf{Conventions and notation.}
Throughout the paper, $k$ denotes an algebraically closed field unless
explicitly stated otherwise. All algebras and modules are finite-dimensional,
and modules are right modules. We assume familiarity with standard
Auslander--Reiten theory, Morita equivalence \cite{ARS}, and basic
homological algebra. We write $D_k=\Hom_k(-,k)$ for standard vector-space
duality and $\tau X$ for the starting term of the almost split sequence
ending at a nonprojective indecomposable module $X$.

For a basic algebra $A$ with a chosen complete set of primitive orthogonal
idempotents $\{e_x\}$, we set $A(x,y)=e_xAe_y$ and $P_x=e_xA$. Products of
paths and morphisms are written in path order from left to right, whereas
$\circ$ always denotes ordinary function composition: thus for morphisms
$f:X\to Y$ and $g:Y\to Z$, their path-order product is $fg=g\circ f$. An
arrow $a:x\to y$ of the quiver of $A$ lies in $A(x,y)=e_xAe_y$. Under the
canonical identification $A(x,y)\cong\Hom_A(P_y,P_x)$, write
$\operatorname{lm}_a:P_y\to P_x$ for left multiplication by $a\in A(x,y)$.
For $b\in A(y,z)$ we then have
$\operatorname{lm}_{ab}=\operatorname{lm}_a\circ\operatorname{lm}_b:P_z\to P_x$.
Because endomorphism algebras use the path-order product, we have
$A\cong\End_A(A)^{\op}$.

For a $k$-linear category $\mathcal E$, we write $\add\mathcal E$ for
its formal completion under finite direct sums and splitting of idempotents. Any $k$-linear category $C$ with
finitely many objects and finite-dimensional morphism spaces is identified
with its category algebra $\bigoplus_{i,j} C(i,j)$, where $C(i,j)$ denotes
morphisms from $i$ to $j$. The product of
$f\in C(i,j)$ and $g\in C(j,l)$ is $fg=g\circ f$; the product is zero when the morphisms are not
composable. Thus $C(i,j)$ is the $(i,j)$-corner of the
category algebra. In particular, the category algebra of the
indecomposable projective $A$-modules is $A^{\op}$. We write $\JJ$ for the categorical Jacobson radical of a
category of indecomposable modules and $\rad A$ for the Jacobson radical of
an algebra $A$.

\begin{formalization}
A Lean~4 formalization of Theorems~A and~B, built on Mathlib, is available at
\url{https://github.com/haruhisa-enomoto/multiplicative-bases-deformations}.
It proves every result it uses, including the Auslander--Reiten theory and
the results cited in our proofs. It follows the strategy of this paper, with
shorter arguments at some steps.
\end{formalization}

\begin{aiuse}
The proof was developed by GPT-6-Astra under the author's direction.
The manuscript was written with GPT-6-Astra, followed by Claude Opus~5.5
and Gemini~4 Argon. GPT-6-Astra and Claude Opus~5.5 were used for
formalization. The author directed the research and revisions and is
responsible for the mathematical content and the final manuscript.
\end{aiuse}

\clearpage
\part{The standard form and the proof outside characteristic two}
\label{part:graded-form}

In this part we construct the standard form $A_0$ of a basic
representation-finite algebra $A$ in arbitrary characteristic, equip $A_0$
with a normed multiplicative basis, and prove Theorems~A and~B when
$\charac k\ne2$.

\section{Reduction to basic algebras and graded reconstruction}
\label{sec:graded-category}

We begin by reducing the existence of a normed multiplicative basis to the
case of basic algebras. We then pass from the category of indecomposable
modules to its radical grading and reconstruct the standard form $A_0$ from
the graded projective objects. Both constructions, together with the
normalization of $A_0$ in the next two sections, apply in arbitrary
characteristic.

\subsection{Multiplicative bases and matrix units}
\label{subsec:nonbasic-basis}

The following lemma allows us to assume throughout the construction that
$A$ is basic.

\begin{lemma}
\label{lem:nonbasic-basis}
Let $A$ be a finite-dimensional algebra over an arbitrary field, and let
$B^{\mathrm{bas}}$ be its basic algebra. If $B^{\mathrm{bas}}$ has a normed multiplicative basis, then
so does $A$.
\end{lemma}
\begin{proof}
Let $\{e_i\}$ be the primitive orthogonal idempotents in the given normed
multiplicative basis of $B^{\mathrm{bas}}$. Each basis element $b$ belongs to
a unique corner $e_iB^{\mathrm{bas}}e_j$, since its decomposition
$b=\sum_{i,j}e_i b e_j$ expresses it as a sum of basis elements in distinct
corners. By Morita equivalence, we may identify $A$ with a block matrix
algebra whose $(i,j)$-block is
$\operatorname{Mat}_{n_i\times n_j}(e_iB^{\mathrm{bas}}e_j)$ for suitable
positive integers $n_i$. Taking the matrices with a single nonzero entry
drawn from the given basis of $B^{\mathrm{bas}}$, we obtain a basis of $A$
that is multiplicative by the matrix-unit multiplication rule, and whose
diagonal copies of the $e_i$ form a complete set of primitive orthogonal
idempotents. Because the $(i,j)$-block of $(\rad A)^n$ is
$\operatorname{Mat}_{n_i\times n_j}(e_i(\rad B^{\mathrm{bas}})^n e_j)$, this
basis is adapted to every radical power and is therefore normed.
\end{proof}

\subsection{Radical layers and mesh relations}

We filter the morphisms in $\ind(\modu A)$ by powers of the categorical
radical, that is, by sums of composites of nonisomorphisms between
indecomposable modules. Because intermediate modules in such a composite need
not be projective, the induced filtration satisfies
$(\rad A)^n(x,y)\subseteq\JJ^n(P_y,P_x)=F^nA(x,y)$, and this inclusion
can be strict; Example~\ref{ex:dual-number-filtration} computes the difference
for the dual numbers below.

Let $A$ be a basic representation-finite algebra over $k$, and let $\JJ$
denote the categorical Jacobson radical of $\ind(\modu A)$. Since $A$ is
representation-finite, the direct sum of a representative set of
indecomposable modules is a finite-dimensional additive generator; its
endomorphism algebra is finite-dimensional, and $\JJ$ consists of the matrix
entries of its Jacobson radical, so $\JJ$ is nilpotent. We define the
\emph{radical grading} of $\ind(\modu A)$ to be the graded category $\C$
with the same objects as $\ind(\modu A)$ and morphism spaces
\[
 \C(X,Y)=\bigoplus_{n\geq0}\JJ^n(X,Y)/\JJ^{n+1}(X,Y),
\]
writing $\C_n(X,Y)=\JJ^n(X,Y)/\JJ^{n+1}(X,Y)$ for the homogeneous component of
degree $n$. For a morphism $f\in \JJ^n(X,Y)\setminus \JJ^{n+1}(X,Y)$, its
\emph{initial form} is its residue class in $\C_n(X,Y)$. Composition in $\C$
is induced by composition in $\ind(\modu A)$. Since the endomorphism ring of
each indecomposable module is local with residue field $k$, we have
$\C_0(X,X)=k\cdot 1_X$ and $\C_0(X,Y)=0$ for $X\ne Y$.

\begin{example}
\label{ex:dual-number-filtration}
Let $A=k[t]/(t^2)$ be the algebra of dual numbers. Up to isomorphism, its
indecomposable modules are $P=A$ and $S=A/(t)$, connected by the canonical
projection $\pi:P\twoheadrightarrow S$ and the inclusion $\iota:S\hookrightarrow P$
sending $1+(t)$ to $t$. In path order, the multiplication-by-$t$
endomorphism of $P$ factors as
\[
 P\xrightarrow{\pi}S\xrightarrow{\iota}P,
 \qquad \pi\iota=t,\qquad \iota\pi=0.
\]
Consequently, $\JJ$ is spanned by $\pi$, $\iota$, and $t$, while $\JJ^2$ is
spanned by $t$ and $\JJ^3=0$. On the projective endomorphism ring $A=\End_A(P)^{\op}$,
the categorical radical filtration is therefore
\[
 A\supset \JJ(P,P)=kt=\JJ^2(P,P)\supset \JJ^3(P,P)=0,
\]
whereas $(\rad A)^2=0$. The associated graded algebra of this filtered endomorphism ring is again
isomorphic to $k[t]/(t^2)$, but its radical generator $t$ sits in
categorical degree two, reflecting its factorization through the
nonprojective simple module $S$.
\end{example}

Let us recall how the Auslander--Reiten quiver $\Gamma_A$ and its mesh
relations arise in this setting. The vertices of $\Gamma_A$ are the objects
of $\ind(\modu A)$, and the arrows $X\to Y$ index a chosen basis of the
space $\Irr(X,Y)=\JJ(X,Y)/\JJ^2(X,Y)$ of irreducible morphisms. For each
nonprojective indecomposable module $Y$, choose an almost split sequence
\[
 0\longrightarrow\tau Y\longrightarrow E_Y
   \longrightarrow Y\longrightarrow0.
\]
If $X$ occurs with multiplicity $m_X$ in $E_Y$, the two maps of the
sequence have $m_X$ components $\tau Y\to X$ and $X\to Y$, respectively.
Modulo $\JJ^2$, these form bases of $\Irr(\tau Y,X)$ and $\Irr(X,Y)$. The next
well-known lemma ensures that each multiplicity is at most one, so that these
components differ from the chosen arrows only by nonzero scalars.

\begin{lemma}
\label{lem:square-free}
Let $A$ be a basic representation-finite algebra over an algebraically
closed field. Its Auslander--Reiten quiver $\Gamma_A$ has no loops and at
most one arrow between each ordered pair of vertices.
\end{lemma}
\begin{proof}
Factoring an irreducible morphism between indecomposable modules through its
image shows that it is either a proper monomorphism or a proper epimorphism;
its source and target therefore have different dimensions, which excludes
loops. If there were two arrows $X\to Y$ with $\dim X>\dim Y$, then $Y$ would
be nonprojective and the middle term of the almost split sequence ending at
$Y$ would contain $X^{\oplus2}$ as a direct summand. Consequently,
\[
 \dim\tau Y\geq2\dim X-\dim Y>\dim X,
\]
and there would again be two arrows $\tau Y\to X$. Iterating this step
produces indecomposable modules of unbounded dimension, contradicting finite
representation type; the case $\dim X<\dim Y$ is dual.
\end{proof}

Thanks to Lemma~\ref{lem:square-free}, we can formulate the mesh category of
$\Gamma_A$ using scalar coefficients rather than matrices.

\begin{definition}
\label{def:translation-quiver}
A \emph{translation quiver} is a quiver $Q$ equipped with a bijection $\tau$
from a subset of vertices, called \emph{nonprojective}, onto a subset of
vertices, called \emph{noninjective}, together with a bijection $\sigma$
from the set of arrows ending at nonprojective vertices onto the set of
arrows starting at noninjective vertices, such that $\sigma a:\tau x\to y$
for every arrow $a:y\to x$ with $x$ nonprojective. We call $\sigma a$ the
\emph{mate} of $a$. Vertices outside the domain (respectively, image) of
$\tau$ are called \emph{projective} (respectively, \emph{injective}). When
both $x$ and $y$ are nonprojective, we write
$\tau a=\sigma^2a:\tau y\to\tau x$. The translation quiver $Q$ is
\emph{stable} if every vertex is both nonprojective and noninjective.
\end{definition}

\begin{definition}
\label{def:scalar-mesh-category}
Let $Q$ be a translation quiver with at most one arrow between each ordered
pair of vertices. Given a family $c=(c_{x,a})$ of nonzero scalars
$c_{x,a}\in k^*$ indexed by nonprojective vertices $x$ and arrows $a:y\to x$
ending at $x$, the associated \emph{scalar mesh category} is the path-length
graded quotient category
\[
 C(Q,c)=kQ/\langle r_x:x\text{ nonprojective}\rangle,
 \qquad r_x=\sum_{a:y\to x}c_{x,a}(\sigma a)a,
\]
where $kQ$ denotes the $k$-linear path category of $Q$.
\end{definition}

Multiplying a mesh relation $r_x$ by a nonzero scalar leaves the relation
ideal unchanged, while rescaling the arrows of $Q$ rescales the coefficients
$c_{x,a}$ and induces a graded isomorphism between the corresponding scalar
mesh categories.

The translation on $\Gamma_A$ is the Auslander--Reiten translate, and
the mate $\sigma a:\tau Y\to X$ of $a:X\to Y$ corresponds to the
same summand $X$ in the almost split sequence ending at $Y$.
For $Q=\Gamma_A$, choose a basis element in each one-dimensional space
$\Irr(X,Y)$ to serve as the unique arrow $a:X\to Y$. For each nonprojective
indecomposable module $Y$, the components of the first and second maps of
the chosen almost split sequence ending at $Y$ take the form
$u_a(\sigma a)$ and $v_a a$ modulo $\JJ^2$, with $u_a,v_a\in k^*$. Since the
composite of the two maps in the almost split sequence is zero, passing to
degree two in $\C$ yields the mesh relation
\begin{equation}
 r_Y=\sum_{a:X\to Y}c_{Y,a}(\sigma a)a,
 \qquad c_{Y,a}=u_av_a.
 \label{eq:scalar-mesh}
\end{equation}
We write $k(\Gamma_A)$ for the scalar mesh category $C(\Gamma_A,c)$ defined
by these coefficients.

Up to isomorphism fixing the objects, $k(\Gamma_A)$ is independent of both
the chosen arrow representatives and the chosen almost split sequences.
Indeed, any isomorphism between two almost split sequences ending at $Y$
induces nonzero scalars $\xi,\eta\in k^*$ on the end terms $\tau Y$ and
$Y$ modulo the radicals of their endomorphism rings. Because the indecomposable summands of the middle term are pairwise
nonisomorphic by Lemma~\ref{lem:square-free}, the automorphism of the middle
term acts by scalars $\lambda_a\in k^*$ on those summands modulo radical
maps. Composing these radical maps with either map of the almost split
sequence gives elements of $\JJ^2$.
The coefficients therefore transform according to
\[
 u'_a=\lambda_a u_a\xi^{-1},\qquad
 v'_a=\eta v_a\lambda_a^{-1},\qquad
 c'_{Y,a}=\eta\xi^{-1}c_{Y,a},
\]
which simply rescales the entire relation $r_Y$ by $\eta\xi^{-1}$. Moreover,
Lemma~\ref{lem:unit-mesh-coefficients} will show that the arrows can always
be rescaled so that $c_{Y,a}=1$ for all $Y$ and $a$.

For a $k$-linear category $C$ and a subset $\Sigma$ of its objects, the
\emph{object quotient} $C/[\Sigma]$ is obtained by quotienting by the ideal of
morphisms factoring through finite direct sums of objects in $\Sigma$ and
then removing those objects. In Sections~\ref{sec:scalar-normalization}
and~\ref{sec:mesh-deformations} we will restrict a scalar mesh category $C(Q,c)$ to a subset $S$ of vertices
that is closed under $\tau$ and $\tau^{-1}$ wherever defined (such as the
set of $\tau$-periodic vertices). Let $Q_S$ be the full translation
subquiver on $S$. Quotienting $C(Q,c)$ by the ideal generated by the
identity morphisms $1_x$ for $x\notin S$ and restricting to the objects in
$S$ gives a canonical isomorphism
\begin{equation}
 C(Q,c)/[Q_0\setminus S]
       \cong C(Q_S,c|_S).
 \label{eq:mesh-object-quotient}
\end{equation}
Indeed, the ideal of $kQ$ generated by the $1_x$ with $x\notin S$ is
spanned by precisely those paths that pass through a vertex outside $S$. Under this
quotient, a mesh relation $r_x$ with $x\notin S$ maps to zero, while a mesh
relation $r_x$ with $x\in S$ retains precisely the terms $(\sigma a)a$ whose
middle vertex lies in $S$, which is the mesh relation of $Q_S$ at $x$. In
particular, if $C(Q,c)$ is finite-dimensional, then so is $C(Q_S,c|_S)$.

\subsection{Exactness on radical layers}

We next show that the initial forms of the maps in an almost split
sequence induce exact sequences of graded Hom spaces in $\C$.
This exactness is the key to identifying
$\C$ with the mesh category $k(\Gamma_A)$ in
Proposition~\ref{prop:graded-realization}(3) and to reconstructing the module
category $\modu A_0$ in Proposition~\ref{prop:projective-evaluation}. Our
argument adapts Iyama's complementary-monomorphism technique for
$\tau$-categories \cite[Sections~3.3, 3.6 and~4.2]{IyamaI} directly to module
categories. The following criterion shows that a radical monomorphism
whose $\JJ^2$-perturbations remain monic raises radical degree by exactly
one under composition, providing injectivity at the left end of each graded
mesh sequence.

\begin{lemma}
\label{lem:strict-radical-layers}
Let $A$ be an Artin algebra, let $\JJ$ be the categorical radical of its
category of finite-length modules, and let $a:U\to Y$ be a radical
monomorphism. Suppose that $a+h$ is a monomorphism for every
$h\in \JJ^2(U,Y)$. Then for every finite-length module $W$, every
morphism $z:W\to U$, and every $n\geq1$,
\[
             a\circ z\in \JJ^n(W,Y)\quad\Longleftrightarrow\quad
             z\in \JJ^{n-1}(W,U).
\]
Furthermore, any finite direct sum of left almost split monomorphisms
satisfies the hypothesis that all such $\JJ^2$-perturbations remain
monomorphisms.
\end{lemma}
\begin{proof}
We first establish the perturbation property for almost split kernels, then
split off $a$ from a direct sum of right almost split maps and construct a
complementary monomorphism with the same property, and finally induct on the
radical degree.

\noindent\textbf{Step 1: Almost split kernels and the perturbation property.}
For any finite direct sum $Y$ of indecomposable modules, let $p:E_Y\to Y$ be
the direct sum of the minimal right almost split morphisms into its
indecomposable summands (using the radical inclusion $\rad P\hookrightarrow P$
at projective summands). By the lifting property of right almost split maps,
every radical morphism into $Y$ factors through $p$. For $n\geq0$, writing a
morphism in $\JJ^{n+1}(W,Y)$ as a sum of composites of $n+1$ radical morphisms
and factoring the last radical morphism through $p$ shows that
\begin{equation}
 p\circ \JJ^n(W,E_Y)=\JJ^{n+1}(W,Y)\qquad(n\geq0).
 \label{eq:right-radical-surjection}
\end{equation}
At each nonprojective indecomposable summand of $Y$, the kernel of $p$ is
the left almost split morphism of the corresponding almost split sequence,
while at each projective summand the inclusion $\rad P\hookrightarrow P$ has
zero kernel. Consequently, the kernel inclusion $i:T\to E_Y$ of $p$ is a
finite direct sum of left almost split monomorphisms.

More generally, let $i=\bigoplus_j i_j:T\to E$ be any finite direct sum of
left almost split monomorphisms $i_j:T_j\to E_j$. Any morphism in
$\JJ^2(T,Z)$ is a sum of composites $v\circ u$ with $u$ and $v$ radical. Since
the restriction of $u$ to each $T_j$ is radical, it factors through $i_j$ as
$u_j\circ i_j$, and $v\circ u_j$ remains radical. Thus
\[
 \JJ^2(T,Z)=\{q\circ i:q\in \JJ(E,Z)\}.
\]
Taking $Z=E$, any $h\in \JJ^2(T,E)$ has the form $h=q\circ i$ with
$q\in \JJ(E,E)$. Since $1+q$ is an automorphism of $E$, the perturbation
$i+h=(1+q)\circ i$ is again a monomorphism.

\noindent\textbf{Step 2: Splitting off the given monomorphism.}
Returning to the given monomorphism $a:U\to Y$, Step~1 shows that
$a$ factors through $p:E_Y\to Y$ as $a=p\circ u$ for some $u:U\to E_Y$. If
some component of $u$ between indecomposable summands is invertible, we may
place it in the upper left block and write
$u=\left(\begin{smallmatrix}u_{11}&u_{12}\\ u_{21}&u_{22}\end{smallmatrix}\right)$
with $u_{11}$ invertible. The elementary row and column operations
\[
 \begin{pmatrix}u_{11}^{-1}&0\\-u_{21}u_{11}^{-1}&1\end{pmatrix}
 \begin{pmatrix}u_{11}&u_{12}\\u_{21}&u_{22}\end{pmatrix}
 \begin{pmatrix}1&-u_{11}^{-1}u_{12}\\0&1\end{pmatrix}
 =\begin{pmatrix}1&0\\0&u_{22}-u_{21}u_{11}^{-1}u_{12}\end{pmatrix}
\]
put that block in diagonal form, and repeating this elimination on the remaining
summands yields direct-sum decompositions $U=U''\oplus U'$ and
$E_Y=U''\oplus E'$ in which $u=1_{U''}\oplus u'$ and every component of $u'$
between indecomposable summands is noninvertible. After transporting $a$,
$p$, and $i$ along these coordinate automorphisms, we still have $a=p\circ u$
with $i$ the kernel inclusion of $p$, while the radical powers and the
$\JJ^2$-perturbation hypothesis are preserved. Since $u'\in\JJ(U',E')$ and
$p$ is radical, the restriction $a|_{U'}=p|_{E'}\circ u'$ lies in
$\JJ^2(U',Y)$. Setting $h=-a|_{U'}\circ\operatorname{pr}_{U'}\in \JJ^2(U,Y)$,
we find that $a+h$ vanishes on $U'$; since $a+h$ is a monomorphism by
hypothesis, $U'=0$ and $u$ is a split monomorphism. Choosing a complement
$V$ to $u(U)$ in $E_Y$, we identify $E_Y$ with $V\oplus U$ so that $u$ is the
inclusion of the second summand and write
\[
 E_Y=V\oplus U,\qquad p=(f,a),\qquad i=\binom b c,
\]
preserving both \eqref{eq:right-radical-surjection} and the kernel
factorization property of $i$.

\noindent\textbf{Step 3: The complementary monomorphism.}
We claim that the first component $b:T\to V$ of $i$ is also a radical
monomorphism satisfying the $\JJ^2$-perturbation hypothesis. First, $b$ and $c$
are radical because $i$ is radical. If $x\in\ker b$, then $i(x)=(0,c(x))$
and $0=p(i(x))=a(c(x))$; since $a$ is injective, $c(x)=0$ and hence
$i(x)=0$, so $x=0$. Next, given any $h\in \JJ^2(T,V)$, Step~1 lets us write
$h=q\circ i$ for a radical map $q=(q_V,q_U):V\oplus U\to V$. The upper
triangular matrix
\[
 L=\begin{pmatrix}1+q_V&q_U\\0&1\end{pmatrix}
\]
is an automorphism of $V\oplus U$, and the kernel inclusion of
$p\circ L^{-1}$ is $L\circ i=\binom{b+h}{c}$. On the other hand, the
restriction of $p\circ L^{-1}$ to $U$ is
$a-f\circ(1+q_V)^{-1}\circ q_U$, which differs from $a$ by a morphism in
$\JJ^2(U,Y)$ and is therefore a monomorphism by hypothesis. As just shown for
$p$ and $b$, the injectivity of the restriction of $p\circ L^{-1}$ to $U$
implies that the first component $b+h$ of its kernel inclusion is a
monomorphism.

\noindent\textbf{Step 4: Induction on the radical degree.}
We now prove by induction on $n\geq1$, simultaneously for all radical
monomorphisms $a$ satisfying the perturbation hypothesis, that
$a\circ z\in \JJ^n(W,Y)$ if and only if $z\in \JJ^{n-1}(W,U)$. Since $a$ is
radical, the ``if'' direction is immediate, as is the base case $n=1$. For
the induction step, suppose $a\circ z\in \JJ^{n+1}(W,Y)$ with $n\geq1$. By
\eqref{eq:right-radical-surjection}, there exist $v\in \JJ^n(W,V)$ and
$u\in \JJ^n(W,U)$ such that $a\circ z=p\circ\binom{v}{u}=f\circ v+a\circ u$.
Thus $\binom{v}{u-z}$ lies in the kernel of $p$, so
$\binom{v}{u-z}=\binom{b}{c}\circ s$ for some $s:W\to T$. In particular,
$b\circ s=v\in \JJ^n(W,V)$. Applying the induction hypothesis to the
complementary monomorphism $b$ yields $s\in \JJ^{n-1}(W,T)$. Since $c$ is
radical, it follows that $u-z=c\circ s\in \JJ^n(W,U)$, and hence
$z\in \JJ^n(W,U)$, completing the induction.
\end{proof}

Applying Lemma~\ref{lem:strict-radical-layers} and its dual to the maps in
each almost split sequence gives the following graded Hom-exactness
and mesh presentation. These are the finite-dimensional split forms of
Iyama's \cite[Theorems~5.2 and~9.2]{IyamaI} graded $\tau$-category and
mesh-species theorems: nilpotence of
the categorical radical makes completion unnecessary, and the
one-dimensional arrow spaces give scalar mesh relations. We give the
radical-layer argument in the present notation.

For a nonprojective object $Y$, let $\tau Y\xrightarrow{\bar\imath}E_Y
\xrightarrow{\bar p}Y$ denote the initial forms of the maps in its almost
split sequence. We call $\bar p$ the \emph{right mesh map} at $Y$.

\begin{proposition}[{\cite[Theorems~5.2 and~9.2]{IyamaI}}]
\label{prop:graded-realization}
Let $\C=\gr_\JJ\ind(\modu A)$. Then the following statements hold:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item Let $0\to\tau Y\to E_Y\to Y\to0$ be an almost split sequence in
$\modu A$, and let $\tau Y\xrightarrow{\bar\imath}E_Y\xrightarrow{\bar p}Y$
be the sequence of initial forms of its morphisms in $\add\C$. For every object $W$ of $\C$, the
induced sequences
\[
 0\to\C(W,\tau Y)\to\C(W,E_Y)\to\C(W,Y),\qquad
 0\to\C(Y,W)\to\C(E_Y,W)\to\C(\tau Y,W)
\]
are exact as sequences of vector spaces. Both maps have degree one;
taking homogeneous components gives sequences with the corresponding
degree shifts. In particular, $\bar\imath$ is a monomorphism and $\bar p$ is an
epimorphism in $\add\C$.
\item For each indecomposable projective module $P$, the initial forms of
the components of the inclusion $\rad P\hookrightarrow P$ define a
monomorphism in $\add\C$. Dually, for each indecomposable injective module
$I$, the initial forms of the components of $I\twoheadrightarrow I/\soc I$
define an epimorphism in $\add\C$.
\item The chosen arrow representatives in $\C_1$ induce an isomorphism of
graded categories $k(\Gamma_A)\xrightarrow{\sim}\C$, where $k(\Gamma_A)$ has
the scalar mesh relations \eqref{eq:scalar-mesh}.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $i:\tau Y\to E_Y$ and $p:E_Y\to Y$ be the maps in the almost split
sequence ending at $Y$. By Lemma~\ref{lem:strict-radical-layers}, $i$ induces
an injection $\C_{n-1}(W,\tau Y)\hookrightarrow\C_n(W,E_Y)$ for every
$n\geq1$. Moreover, if $w\in \JJ^n(W,E_Y)$ ($n\geq1$) satisfies
$p\circ w\in \JJ^{n+2}(W,Y)$, then \eqref{eq:right-radical-surjection} yields
some $w'\in \JJ^{n+1}(W,E_Y)$ with $p\circ w'=p\circ w$. Since
$p\circ(w-w')=0$, we have $w-w'=i\circ z$ for some $z:W\to\tau Y$, and
$i\circ z\in \JJ^n(W,E_Y)$ implies $z\in \JJ^{n-1}(W,\tau Y)$ by
Lemma~\ref{lem:strict-radical-layers}. In degree $n=0$, any
$w\in\Hom_A(W,E_Y)$ with $p\circ w\in \JJ^2(W,Y)$ differs by an element of
$\JJ(W,E_Y)$ from a morphism in $\ker\Hom_A(W,p)$, which factors through the radical
map $i$ and therefore also lies in $\JJ(W,E_Y)$; thus $\bar p$ is injective on
$\C_0(W,E_Y)$. Since $p\circ i=0$, this proves exactness of the first
sequence in (1).

For an indecomposable projective module $P$, let $p:\rad P\hookrightarrow P$
be the inclusion. If $z\in \JJ^n(W,\rad P)$ ($n\geq0$) satisfies
$p\circ z\in \JJ^{n+2}(W,P)$, then \eqref{eq:right-radical-surjection} gives
$z'\in \JJ^{n+1}(W,\rad P)$ with $p\circ z'=p\circ z$, and injectivity of $p$
implies $z=z'\in \JJ^{n+1}(W,\rad P)$. Thus the initial form of $p$ is a
monomorphism in $\add\C$. Applying the dual arguments in the opposite module
category establishes exactness of the second sequence in (1) and the
statement for injective modules in (2).

Finally, sending each arrow of $\Gamma_A$ to its chosen class in $\C_1$
defines a graded functor $k\Gamma_A\to\C$. By \eqref{eq:scalar-mesh}, the
degree-two initial form of the relation $p\circ i=0$ is precisely the mesh
relation $r_Y$, so this functor descends to $k(\Gamma_A)\to\C$. It is full
because each radical power $\JJ^n$ is generated by products of $n$ morphisms
in $\JJ$. To see that it is faithful, we show by induction on $n\geq0$ that any
homogeneous combination $F$ of paths of length $n$ from $W$ to $Y$ whose
image vanishes in $\C_n(W,Y)$ belongs to the mesh ideal; the cases $n=0,1$
hold by definition of $\Gamma_A$. For $n\geq2$, we group $F$ in path order
by its final arrow
as $F=\sum_a F_a a$, where $a:X_a\to Y$. If $Y$ is nonprojective, the
components of $\bar p:E_Y\to Y$ are $v_a a$, so the tuple
$(F_a v_a^{-1})_a$ maps to zero under $\bar p:\C_{n-1}(W,E_Y)\to\C_n(W,Y)$.
By the exactness proved in (1), there is a path combination $H$ of length
$n-2$ from $W$ to $\tau Y$ whose image under $\bar\imath$ equals the image of
$(F_a v_a^{-1})_a$ in $\C_{n-1}(W,E_Y)$. Since the $a$-component of
$\bar\imath$ is $u_a(\sigma a)$ and $u_a v_a=c_{Y,a}$, each difference
$F_a - H c_{Y,a}(\sigma a)$ has length $n-1$ and maps to zero in $\C$. By
the induction hypothesis, each such difference lies in the mesh ideal, and
hence so does
\[
 F = H r_Y + \sum_a \bigl(F_a - H c_{Y,a}(\sigma a)\bigr)a.
\]
If $Y$ is projective, then $\bar p$ is a monomorphism by (2), so each $F_a$
maps to zero in $\C_{n-1}(W,X_a)$ and lies in the mesh ideal by induction.
\end{proof}

The cokernels of the right mesh maps are the simple functors on $\C$.
Together with Proposition~\ref{prop:graded-realization}(1), this gives
their minimal projective resolutions. We use these resolutions to check
the hypotheses of Lemma~\ref{lem:projective-evaluation-criterion} in the
proof of Proposition~\ref{prop:projective-evaluation}.

\begin{lemma}
\label{lem:mesh-simple-tops}
For every nonprojective object $X$ of $\C$, the image of the right mesh map
$\bar p:\C(-,E_X)\to\C(-,X)$ is the radical $\bigoplus_{n\geq1}\C_n(-,X)$ of
the representable functor $\C(-,X)$, and its cokernel is the simple functor
$\C_0(-,X)$. The same conclusion holds at each projective object $P$ for the
map $\C(-,\rad P)\to\C(-,P)$ of Proposition~\ref{prop:graded-realization}(2).
\end{lemma}
\begin{proof}
Let $p:E_X\to X$ be the minimal right almost split map in $\modu A$ (or the
inclusion $\rad X\hookrightarrow X$ when $X$ is projective). By
\eqref{eq:right-radical-surjection}, $p\circ \JJ^n(W,E_X)=\JJ^{n+1}(W,X)$ for
every $n\geq0$ and every object $W$. Passing to the associated graded spaces
shows that the image of $\bar p$ on $\C(W,E_X)$ is precisely the
positive-degree ideal $\bigoplus_{n\geq1}\C_n(W,X)$. Since this ideal is
nilpotent and the degree-zero quotient has $\C_0(X,X)=k$ and $\C_0(W,X)=0$
for $W\ne X$, the positive-degree part is the radical of $\C(-,X)$ and its
cokernel is the simple functor $\C_0(-,X)$.
\end{proof}

\subsection{Evaluation on projective objects}

Following Bretscher and Gabriel \cite[Section~3.1]{BretscherGabriel}, we now
define the standard form $A_0$ as the opposite endomorphism algebra of the
projective objects in $\C$, and we show using the graded exactness properties
above that evaluating objects of $\add\C$ on the projectives gives an
equivalence $\add\C\simeq\modu A_0$.

\begin{construction}
\label{con:projective-algebra}
Let $\D$ be the full subcategory of $\C$ on the objects $P_x=e_x A$
corresponding to the indecomposable projective $A$-modules. We define the
graded algebra $A_0=\bigoplus_{x,y}A_0(x,y)$ by
\[
 A_0(x,y)=\D(P_y,P_x)
       =\bigoplus_{n\geq0}\JJ^n(P_y,P_x)/\JJ^{n+1}(P_y,P_x).
\]
For $b\in A_0(x,y)$, denote the corresponding morphism in $\D(P_y,P_x)$
by $\operatorname{lm}_b$. Define multiplication by
\[
 \operatorname{lm}_{bc}=\operatorname{lm}_b\circ\operatorname{lm}_c
 \qquad(b\in A_0(x,y),\ c\in A_0(y,z)).
\]
Thus $A_0=\End_{\C}(\bigoplus_x P_x)^{\op}$ under our path-order convention
for endomorphism algebras. Under $A(x,y)\cong\Hom_A(P_y,P_x)$,
the filtration $F^nA(x,y)=\JJ^n(P_y,P_x)$ has associated graded algebra
$\gr_F A=A_0$, with the multiplication just defined.
The \emph{projective evaluation
functor} sends each object $X\in\add\C$ to the right $A_0$-module
$\bigoplus_x\C(P_x,X)$, on which $b\in A_0(x,y)$ acts on $m\in\C(P_x,X)$ by
$mb=m\circ\operatorname{lm}_b\in\C(P_y,X)$.
\end{construction}

To prove that projective evaluation is an equivalence of categories, we use a
standard homological realization criterion from the Auslander correspondence
(compare \cite[Theorem~3.3]{IyamaRealization}).

\begin{lemma}
\label{lem:projective-evaluation-criterion}
Let $\Lambda$ be a finite-dimensional algebra over a field, let $e\in\Lambda$
be an idempotent, and set $\Lambda_e=e\Lambda e$. Suppose that
\[
 \Hom_\Lambda(T,\Lambda)=\Ext^1_\Lambda(T,\Lambda)=0
 \qquad\text{for every simple $\Lambda$-module $T$ with }Te=0.
\]
Then the functor $P\mapsto Pe$ is fully faithful on $\proj\Lambda$. If, in
addition, $\operatorname{gl.dim}\Lambda\leq2$ and every finite-dimensional
injective $\Lambda_e$-module is isomorphic to $Qe$ for some
$Q\in\proj\Lambda$, then $P\mapsto Pe$ is an equivalence of categories
$\proj\Lambda\xrightarrow{\sim}\modu\Lambda_e$, and in particular
$\Lambda_e$ is representation-finite.
\end{lemma}
\begin{proof}
Induction on composition length extends the assumed vanishings to every
finite-dimensional module $T$ with $Te=0$. For $M\in\modu\Lambda$,
the kernel and cokernel of
$(Me)\otimes_{\Lambda_e}e\Lambda\to M$ are annihilated by $e$. Hence, for
$Q\in\proj\Lambda$, these vanishings and tensor--Hom adjunction give
\[
 \Hom_\Lambda(M,Q)\xrightarrow{\sim}
 \Hom_\Lambda((Me)\otimes_{\Lambda_e}e\Lambda,Q)
 \xrightarrow{\sim}\Hom_{\Lambda_e}(Me,Qe)
\]
by restriction to $Me$. In particular, $P\mapsto Pe$ is fully faithful
on $\proj\Lambda$.

Under the additional hypotheses, take an injective copresentation
$0\to X\to I^0\to I^1$ over $\Lambda_e$ and lift $I^0\to I^1$ to
$f:Q^0\to Q^1$ in $\proj\Lambda$. The second syzygy $\ker f$ is
projective because $\operatorname{gl.dim}\Lambda\leq2$, and exactness of
$(-)e$ gives $X\cong(\ker f)e$. This proves essential surjectivity.
Representation-finiteness follows from the finite number of
indecomposable projective $\Lambda$-modules.
\end{proof}

We now verify the hypotheses of Lemma~\ref{lem:projective-evaluation-criterion}
for $\add\C$ and $A_0$.

\begin{proposition}
\label{prop:projective-evaluation}
Let $A$ be a basic representation-finite $k$-algebra. Let $\C$ and $A_0$
be the graded category and algebra of
Construction~\ref{con:projective-algebra}.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item The projective evaluation functor induces an equivalence of categories
$\add\C\xrightarrow{\sim}\modu A_0$.
\item The algebra $A_0$ is basic and representation-finite.
\item If $X_0\in\modu A_0$ denotes the evaluation of an object $X\in\C$, then
\[
                         \dim_k X_0e_x=\dim_k Xe_x
\]
for every primitive idempotent $e_x$.
\end{enumerate}
\end{proposition}
\begin{proof}
Because the radical filtration on $\Hom_A(X,Y)$ is finite, passing to the
associated graded vector space preserves total dimension:
\begin{equation}
 \dim_k\C(X,Y)=\sum_{n\geq0}\dim_k \JJ^n(X,Y)/\JJ^{n+1}(X,Y)
             =\dim_k\Hom_A(X,Y).
 \label{eq:graded-hom-dimensions}
\end{equation}
In particular, $\dim_k X_0 e_x=\dim_k\C(P_x,X)=\dim_k\Hom_A(P_x,X)=\dim_k Xe_x$,
which proves (3).

For (1) and (2), set $G=\bigoplus_{X\in\operatorname{ob}\C}X$ and
$\Lambda=\End_{\add\C}(G)^{\op}$. The Yoneda embedding identifies $\add\C$
with $\proj\Lambda$ via $R_X=\C(G,X)$, sending the simple tops to
$L_X=\C_0(G,X)$. Letting $e\in\Lambda$ be the idempotent projecting onto the
direct sum of the projective objects $P_x$, we have $e\Lambda e=A_0$ and
$\operatorname{ev}(M)=Me$, so we may apply
Lemma~\ref{lem:projective-evaluation-criterion}.

For each nonprojective object $X$, Proposition~\ref{prop:graded-realization}(1)
and Lemma~\ref{lem:mesh-simple-tops} yield the projective resolution
\[
 0\longrightarrow R_{\tau X}\longrightarrow
 \bigoplus_{Y\to X}R_Y\longrightarrow R_X\longrightarrow L_X
 \longrightarrow0,
\]
while for $P_x$ they yield $0\to R_{\rad P_x}\to R_{P_x}\to L_{P_x}\to0$;
thus $\operatorname{gl.dim}\Lambda\leq2$. Applying $\Hom_\Lambda(-,\Lambda)$
to the resolution of $L_X$ for nonprojective $X$ produces the sequence
$0\to\C(X,G)\to\C(E_X,G)\to\C(\tau X,G)$, which is exact by
Proposition~\ref{prop:graded-realization}(1). Consequently,
$\Hom_\Lambda(L_X,\Lambda)=\Ext^1_\Lambda(L_X,\Lambda)=0$ for every simple
module $L_X$ annihilated by $e$, and
Lemma~\ref{lem:projective-evaluation-criterion} shows that $\operatorname{ev}$
is fully faithful on $\proj\Lambda$.

Let $S_x=P_x/\rad P_x$ and $I_x=D_k(Ae_x)$ denote the simple and
indecomposable injective $A$-modules at vertex $x$. By
\eqref{eq:graded-hom-dimensions}, $S_x^0=\operatorname{ev}(R_{S_x})$
is the simple $A_0$-module at $x$. Set $N_x=\operatorname{ev}(R_{I_x})$.
Full faithfulness gives
\[
 \dim_k\Hom_{A_0}(S_y^0,N_x)=\dim_k\C(S_y,I_x)=\dim_k\Hom_A(S_y,I_x)=\delta_{xy},
\]
which shows that $\soc N_x\cong S_x^0$. On the other hand,
\eqref{eq:graded-hom-dimensions} gives
\[
 \begin{aligned}
 \dim_k N_xe_y&=\dim_k\C(P_y,I_x)=\dim_k I_xe_y=\dim_k e_yAe_x\\
 &=\dim_k\C(P_x,P_y)=\dim_k e_yA_0e_x=\dim_k D_k(A_0 e_x)e_y.
 \end{aligned}
\]
Since $N_x$ has simple socle $S_x^0$, it embeds into the injective hull
$D_k(A_0 e_x)$, and equality of dimensions implies $N_x\cong D_k(A_0 e_x)$.
Thus every indecomposable injective $A_0$-module lies in the image of
$\operatorname{ev}$. Lemma~\ref{lem:projective-evaluation-criterion} now
implies that $\add\C\xrightarrow{\sim}\modu A_0$ is an equivalence. Since
the objects $P_x$ are pairwise nonisomorphic in $\C$, the algebra $A_0$ is
basic as well as representation-finite.
\end{proof}

The equivalence also preserves the almost split sequences. We will use
this identification for the graded extension bounds in
Lemma~\ref{lem:positive-ext-vanishing}.

\begin{corollary}
\label{cor:same-ar-quiver}
The Auslander--Reiten quivers of $A_0$ and $A$ are isomorphic as translation
quivers: $\Gamma_{A_0}\cong\Gamma_A$.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:projective-evaluation}(1), we may compute
$\Gamma_{A_0}$ directly inside $\add\C$. Since $\C$ is generated in degree
one, the radical of $\add\C$ is its positive-degree ideal and the radical
square is the ideal of degree at least two; hence the arrows of $\Gamma_A$
form bases of the spaces of irreducible morphisms in $\add\C$. By
Lemma~\ref{lem:mesh-simple-tops}, each right mesh map $\bar p:E_X\to X$ is
right almost split in $\add\C$. Because the indecomposable summands of $E_X$
are pairwise nonisomorphic by Lemma~\ref{lem:square-free}, every endomorphism
$\varphi$ of $E_X$ is diagonal modulo the radical. If
$\bar p\circ\varphi=\bar p$, linear independence of the arrow components
modulo the radical square implies that all diagonal entries of $\varphi$
are $1$. Thus every such endomorphism is an
automorphism, which means that $\bar p$ is right minimal. The mesh sequences
in $\add\C$ are therefore the almost split sequences of $\modu A_0$, so the
translation of $\Gamma_{A_0}$ agrees with that of $\Gamma_A$.
\end{proof}

\section{Rays of the algebra and of its standard form}
\label{sec:projective-rays}

We will construct a multiplicative basis by choosing one representative
of each nonzero ray of $A_0$. To compare the original algebra $A$ with its
standard form $A_0$, we study
the orbits of elements of $A(x,y)$ under the left and right actions of the
unit groups of the local endomorphism rings $R_x=e_xAe_x$ and $R_y=e_yAe_y$.
These orbits are the \emph{rays} of $A$ (Definition~\ref{def:rays}). In this
section we show that the nonzero rays of $A$ correspond bijectively via
initial forms to the nonzero homogeneous components $A_0(x,y)_d$, each of
which is one-dimensional. We then define composition of rays and prove
its associativity for the rays of $A_0$.

\subsection{Endpoint subbimodules}

For each primitive idempotent $e_x$ of $A$, set $R_x=e_xAe_x$. The classical
subbimodule structure of $A(x,y)$ over $R_x$ and $R_y$ follows from the
finiteness of the ideal lattice of a representation-finite algebra (see Jans
\cite[Corollary~1.3 and Theorem~2.1]{Jans} and Bongartz
\cite[Section~2.3]{BongartzSurvey}).

\begin{lemma}
\label{lem:endpoint-chains}
Let $A$ be a basic representation-finite algebra over $k$.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item The algebra $A$ has only finitely many two-sided ideals, and every
idempotent corner $eAe$ is representation-finite (these two properties hold
without assuming $A$ basic).
\item For each primitive idempotent $e_x$, there is an isomorphism
$R_x\cong k[t]/(t^{N_x})$ for some $N_x\geq1$.
\item For each pair of vertices $x,y$, the $R_x$--$R_y$-subbimodules of
$A(x,y)$ form a finite chain with one-dimensional successive quotients. In
particular, for every nonzero element $f\in A(x,y)$, either
$R_xfR_y=R_xf$ or $R_xfR_y=fR_y$.
\end{enumerate}
\end{lemma}
\begin{proof}
Each two-sided ideal $I$ of $A$ is the annihilator of the cyclic right module
$A/I$. Because $A$ has only finitely many isomorphism classes of modules of
dimension at most $\dim_k A$, it has only finitely many two-sided ideals.
For any idempotent $e\in A$ and $C=eAe$, the induction functor
$V\mapsto V\otimes_C eA$ is fully faithful because the unit of its
adjunction with the restriction functor $(-)e$ is the canonical isomorphism
\[
 V\xrightarrow{\sim}(V\otimes_C eA)e\cong V\otimes_C eAe.
\]
Since induction preserves finite dimension, indecomposability, and
isomorphism classes, $C$ is also representation-finite. This proves (1).

For a primitive idempotent $e=e_x$, every ideal $I$ of the local algebra
$C=eAe$ equals $e(AIA)e$, so $C$ has only finitely many ideals. Every linear
subspace of $\rad C/(\rad C)^2$ is the image of an ideal containing
$(\rad C)^2$; since $k$ is infinite, a space of dimension at least two would
contain infinitely many lines and thus produce infinitely many ideals of $C$.
Hence $\dim_k\rad C/(\rad C)^2\leq1$. By Nakayama's lemma, any lift
$t\in\rad C$ of a spanning element of $\rad C/(\rad C)^2$ generates all
powers of $\rad C$. Since $\rad C$ is nilpotent, $t$ generates $C$ as a
$k$-algebra, giving $C\cong k[t]/(t^N)$ for some $N\geq1$, which proves (2).

Similarly, any $R_x$--$R_y$-subbimodule $N\subseteq A(x,y)$ satisfies
$e_x(ANA)e_y=N$, so $A(x,y)$ has only finitely many
$R_x$--$R_y$-subbimodules. We may view $A(x,y)$ as a module over the
commutative local algebra $T=R_x\otimes_k R_y^{\op}$, which has residue
field $k$. If $A(x,y)$ contained two incomparable $T$-submodules, their sum
modulo their intersection would contain a direct sum of two nonzero
submodules and hence a two-dimensional semisimple submodule $k^{\oplus 2}$
in its socle; pulling back the infinitely many lines in $k^{\oplus 2}$ would
yield infinitely many $T$-submodules of $A(x,y)$, a contradiction. Thus the
$R_x$--$R_y$-subbimodules of $A(x,y)$ form a chain, and its successive
quotients are simple $T$-modules, hence one-dimensional.

Finally, for any nonzero $f\in A(x,y)$, the cyclic $T$-submodule
$Tf=R_xfR_y$ is isomorphic to $T/\ann_T(f)$. Because the ideals of the
quotient ring $T/\ann_T(f)$ also form a chain, its radical modulo its
radical square has dimension at most one and is therefore spanned by the
image of the radical generator of either $R_x$ or $R_y$. By Nakayama's
lemma, the corresponding endpoint algebra surjects onto $T/\ann_T(f)$, which
means that $R_xfR_y=R_xf$ or $R_xfR_y=fR_y$.
\end{proof}

\begin{definition}[{\cite[Section~1]{BGRS}}]
\label{def:rays}
For a nonzero element $f\in A(x,y)$, the \emph{ray} of $f$ is the orbit
\[
 [f]=\{ufv:u\in R_x^*,\ v\in R_y^*\}.
\]
We set $U(f)=R_xfR_y$ and
\[
 \rad U(f)=(\rad R_x)fR_y+R_xf(\rad R_y).
\]
In each corner $A(x,y)$ we also include a zero ray $0$. Since $U(f)$ depends
only on the ray $r=[f]$, we often write $U_r=U(f)$.
\end{definition}

By Lemma~\ref{lem:endpoint-chains}(3), the $R_x$--$R_y$-subbimodule $U(f)$ is
uniserial with unique maximal proper subbimodule $\rad U(f)$, and $U(f)$ is cyclic
over either $R_x$ or $R_y$. By Nakayama's lemma, the generators of $U(f)$ over
that endpoint algebra are precisely the elements of $U(f)\setminus \rad U(f)$, and
any two such generators differ by a unit of that endpoint algebra. Thus
\begin{equation}
                        [f]=U(f)\setminus \rad U(f).
\label{eq:ray-layer}
\end{equation}

Choosing one representative per ray already gives a normed basis; in
Section~\ref{sec:scalar-normalization} we will choose these representatives
in $A_0$ so that the basis is also multiplicative.

\begin{corollary}
\label{cor:ray-transversal}
Let $A$ be a basic representation-finite algebra over $k$. Choose one
representative from each nonzero ray of $A$, taking $e_x$ as the
representative of $[e_x]$. Then these representatives form a basis of $A$
whose intersection with every two-sided ideal $I$ of $A$ is a basis of $I$.
\end{corollary}
\begin{proof}
For consecutive subbimodules $U_i\supsetneq U_{i+1}$ in the complete
chain of a corner $A(x,y)$, any $f\in U_i\setminus U_{i+1}$ generates
$U_i$ and has $\rad U(f)=U_{i+1}$. By~\eqref{eq:ray-layer}, this difference
is exactly one ray. Thus the chosen representatives project to bases of the
one-dimensional successive quotients $U(f)/\rad U(f)$ of the finite chain of
$R_x$--$R_y$-subbimodules. They therefore form a basis of $A(x,y)$ adapted
to every subbimodule in the chain. Since $I\cap A(x,y)=e_xIe_y$ is an
$R_x$--$R_y$-subbimodule, it belongs to this chain and is spanned by the
representatives it contains.
\end{proof}

To define multiplication of rays independently of the choice of
representatives, one must quotient out contributions coming from the radical
of the middle vertex.

\begin{definition}
\label{def:ray-product}
For composable nonzero elements $f\in A(x,y)$ and $h\in A(y,z)$, define the
subbimodule
\[
                  M(f,h)=R_x f(\rad R_y)hR_z.
\]
The \emph{ray product} of $[f]$ and $[h]$ is defined by
\begin{equation}
 [f][h]=
 \begin{cases}
 [fh],&\text{if }fh\notin M(f,h),\\
 0,&\text{if }fh\in M(f,h),
 \end{cases}
 \label{eq:ray-product}
\end{equation}
and any product involving a zero ray is defined to be zero.
\end{definition}

As the following example illustrates, a product $fh$ of specific
representatives can be nonzero in $A$ even when its ray product $[f][h]$ is
zero because $fh\in M(f,h)$.

\begin{example}
\label{ex:zero-ray-span}
Let $B$ be the bound quiver algebra given by
\[
\begin{tikzcd}
b\arrow[r,"\alpha"]&c\arrow[r,"\beta"]\arrow[loop above,"q"]&a
\end{tikzcd}
\qquad q^2=0,\quad\alpha\beta=0.
\]
This is a representation-finite string algebra with basis
\[
 e_b,e_c,e_a,\quad\alpha,q,\beta,\quad\alpha q,q\beta,
       \quad u=\alpha q\beta.
\]
Each basis vector represents a distinct ray. Here
$U_{\alpha}=\Span_k\{\alpha,\alpha q\}$ and
$U_{\beta}=\Span_k\{\beta,q\beta\}$, while $M(\alpha,\beta)=ku$. Notice that
$\alpha$ and $\alpha(1+q)$ represent the same ray $[\alpha]$, yet
$\alpha\beta=0$ whereas $\alpha(1+q)\beta=u\ne0$. Because both products lie
in $M(\alpha,\beta)=ku$, Definition~\ref{def:ray-product} assigns
$[\alpha][\beta]=0$.
\end{example}

\begin{lemma}
\label{lem:ray-product-independent}
The ray product \eqref{eq:ray-product} is independent of the choice of
representatives. In particular, if $[f][h]\ne0$, then $f'h'\ne0$ for all
$f'\in[f]$ and $h'\in[h]$.
\end{lemma}
\begin{proof}
Every unit of $R_y$ has the form $\lambda(1+n)$ with $\lambda\in k^*$ and
$n\in\rad R_y$. Changing the representatives $f$ and $h$ within their rays
therefore replaces $fh$, up to action by outer units in $R_x^*\times R_z^*$,
by $fh+fnh$ with $fnh\in M(f,h)$, while the subbimodule $M(f,h)$ itself is
unchanged. If $fh\in M(f,h)$, then $fh+fnh\in M(f,h)$ as well. If
$fh\notin M(f,h)$, then $U(fh)\not\subseteq M(f,h)$; since the subbimodules
of $A(x,z)$ form a chain and $\rad U(fh)$ is the unique maximal proper
subbimodule of $U(fh)$, it follows that $M(f,h)\subseteq \rad U(fh)$. Hence
$fh+fnh\in U(fh)\setminus \rad U(fh)=[fh]$, so the perturbed product is nonzero
and defines the same ray $[fh]$.
\end{proof}

We call the set of rays of $A$ equipped with the operation
\eqref{eq:ray-product} the \emph{ray table} $\ray A$. At this stage we do
not yet claim that $\ray A$ is associative for an arbitrary $A$; we first
establish associativity for the graded standard form $A_0$, and later
transfer it to $A$ in Proposition~\ref{prop:dimension-induction}(2).

\subsection{Homogeneous rays of the standard form}

Consider the categorical radical filtration $F^n A(x,y)=\JJ^n(P_y,P_x)$ used
in Construction~\ref{con:projective-algebra} to define $A_0=\gr_F A$. Since
each subspace $F^n A(x,y)$ is an $R_x$--$R_y$-subbimodule, multiplication by
units in $R_x^*\times R_y^*$ preserves the filtration. Every nonzero ray $r$
of $A$ therefore has a well-defined categorical degree $\deg_\JJ(r)$, the
unique integer $d$ such that $r\subset F^d A\setminus F^{d+1}A$ (compare
\cite[Section~1.1]{BretscherGabriel}).

\begin{lemma}
\label{lem:ray-degree}
Let $A$ be a basic representation-finite algebra over $k$. Each homogeneous
component $A_0(x,y)_d$ has dimension at most one, and passing to initial
forms induces a bijection between the nonzero rays of $A$ in $A(x,y)$ and
the nonzero homogeneous spaces $A_0(x,y)_d$. Moreover, if two rays $r,r'$ in
$A(x,y)$ satisfy $U_{r'}\subsetneq U_r$, then $\deg_\JJ(r')>\deg_\JJ(r)$.
\end{lemma}
\begin{proof}
Let $A(x,y)=U_0\supsetneq U_1\supsetneq\cdots\supsetneq U_l=0$ be the
complete chain of $R_x$--$R_y$-subbimodules of $A(x,y)$. Its successive
quotients $U_i/U_{i+1}$ are one-dimensional, and
$U_{i+1}=(\rad R_x)U_i+U_i(\rad R_y)$. Since every $F^d A(x,y)$ is an
$R_x$--$R_y$-subbimodule, it must equal one of the $U_i$. Because
$\rad R_x\subseteq \JJ(P_x,P_x)$ and $\rad R_y\subseteq \JJ(P_y,P_y)$, we have
\[
 F^d A(x,y)=U_i\quad\Longrightarrow\quad
 U_{i+1}\subseteq F^{d+1}A(x,y)\subseteq U_i.
\]
As $d$ increases from $0$, the filtration starts at $U_0=A(x,y)$, ends at
$0$, and at each step either remains at $U_i$ or drops by a single step to
$U_{i+1}$. Consequently, each one-dimensional quotient $U_i/U_{i+1}$ appears
as $A_0(x,y)_d=F^d A(x,y)/F^{d+1}A(x,y)$ for a unique degree $d$. Since the
nonzero rays of $A(x,y)$ are precisely the layers $U_i\setminus U_{i+1}$,
all claims follow.
\end{proof}

We now examine the rays of the representation-finite graded algebra $A_0$
itself; in the following proposition, the endpoint rings are those of the
standard form, $R_x^0=A_0(x,x)$.

\begin{proposition}
\label{prop:projective-ray-product}
Let $\mathcal P=\ray A_0$ be the ray table of $A_0$. Then:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item each nonzero ray of $A_0$ contains the nonzero vectors of a unique
homogeneous line $A_0(x,y)_d$, giving a bijection between the nonzero rays in
$\mathcal P(x,y)$ and the nonzero homogeneous lines $A_0(x,y)_d$;
\item for any two nonzero rays of $A_0$, the product of their homogeneous
lines in $A_0$ is nonzero if and only if their ray product in $\mathcal P$ is
nonzero, in which case the product line represents that ray product;
\item Ray composition in $\mathcal P$, with its identity rays and zero morphisms, is associative.
\end{enumerate}
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:projective-evaluation}(2), $A_0$ is basic and
representation-finite, so Lemma~\ref{lem:endpoint-chains} applies to $A_0$.
For each $a\in k^*$, the grading automorphism of $A_0$ that scales degree
$d$ by $a^d$ preserves every endpoint subbimodule of $A_0(x,y)$, because the
subbimodules of $A_0(x,y)$ form a chain with at most one member of each
dimension. Since $k$ is infinite, invariance under these scaling
automorphisms implies that every endpoint subbimodule is homogeneous. In
particular, its one-dimensional successive quotients are the nonzero
homogeneous lines $A_0(x,y)_d$, and because the radical of each endpoint
algebra of $A_0$ lies in positive degrees, each nonzero ray $U_i\setminus U_{i+1}$
contains the nonzero vectors of a unique homogeneous line $A_0(x,y)_d$. This proves (1).

For homogeneous elements $f\in A_0(x,y)_p$ and $g\in A_0(y,z)_q$, the
product $fg$ is homogeneous of degree $p+q$, whereas every element of
$M(f,g)=R_x^0 f(\rad R_y^0)g R_z^0$ is supported in degrees strictly greater than
$p+q$. Thus $fg\in M(f,g)$ if and only if $fg=0$, which proves (2).
Finally, (3) follows immediately from (2) and the associativity of
multiplication in $A_0$.
\end{proof}

The homogeneous lines of $A_0$ determine its products up to scalar
coefficients. To obtain a multiplicative basis, we must identify $A_0$
with the algebra defined by composition in $\mathcal P=\ray A_0$.

\begin{definition}
\label{def:ray-linearization}
\begin{enumerate}[label={\upshape(\arabic*)}]
\item When the ray table $\ray A$ of a basic algebra $A$ is associative,
we call it the \emph{ray category} of $A$, with the vertices of $A$ as
objects and the product of Definition~\ref{def:ray-product} as composition.
\item The \emph{linearization} $k[\mathcal R]$ of a finite category
$\mathcal R$ with zero morphisms has the nonzero morphisms as a basis.
Its multiplication extends composition, with zero or noncomposable
products giving zero in the algebra.
\end{enumerate}
\end{definition}

When $\ray A$ is associative, we write $k[\ray A]$ for its linearization. For
$\mathcal P=\ray A_0$, choose a nonzero homogeneous representative $b_r\in A_0$ for
each nonzero ray $r\in \mathcal P$, taking $b_{1_x}=e_x$ for the identity rays. By
Proposition~\ref{prop:projective-ray-product}, there exist nonzero structure
constants $\kappa(r,s)\in k^*$ such that
\begin{equation}
 b_rb_s=\begin{cases}\kappa(r,s)b_{rs},&\text{if }rs\ne0,\\0,&\text{if }rs=0,\end{cases}
 \label{eq:projective-scalars}
\end{equation}
and associativity of $A_0$ is equivalent to the multiplicative two-cocycle
identity
\[
 \kappa(r,s)\kappa(rs,t)=\kappa(s,t)\kappa(r,st)
 \qquad(rst\ne0)
\]
for all composable triples.

\section{Scalar normalization on a universal cover}
\label{sec:scalar-normalization}

Starting from the homogeneous ray representatives $b_r\in A_0$ and their
structure constants $\kappa(r,s)\in k^*$ in \eqref{eq:projective-scalars}, we
wish to find nonzero scalars $a_r\in k^*$ such that the rescaled elements
$a_r b_r$ multiply with structure constants equal to $1$, that is,
\[
                   a_ra_s\kappa(r,s)=a_{rs}\qquad\text{whenever }rs\ne0.
\]
Because distinct pairs of rays can have the same nonzero product, these
equations are coupled across all corners of $A_0$. Following Bongartz and
Gabriel \cite[Section~4]{BongartzGabriel} and Bretscher and Gabriel
\cite[Sections~2.6 and~3.1--3.2]{BretscherGabriel}, we solve them by
constructing a two-dimensional cell complex $K$ from the Auslander--Reiten
quiver $\Gamma_A$ and its meshes, and lifting the mesh category $\C$ to the
universal cover $\widetilde K$. On $\widetilde K$, the category of lifted
projectives has no directed cycles and has morphism spaces of dimension at
most one, allowing us to construct a multiplicative basis one vertex at a
time. Using the free generators of the deck group $G=\pi_1(K)$, we then
rescale the basis and its deck translates so that the resulting basis is
$G$-invariant and descends to $A_0$.

\subsection{A cell complex of meshes and its periodic components}
\label{subsec:mesh-walk-cover}

Since a basic algebra is a direct product of connected blocks, we may work
with one connected block at a time and assume throughout this section that
$A$ is connected; then $\Gamma_A$ is connected by
\cite[Theorem~VII.2.1]{ARS}. Write $\Gamma=\Gamma_A$, and identify $\C$ with
$\ind(\modu A_0)$ via Proposition~\ref{prop:projective-evaluation}. To form
the cell complex $K$ of \cite[Section~4.1]{BongartzGabriel}, start with the
underlying undirected graph of $\Gamma$, adjoin a translation edge
$t_X:\tau X\to X$ for every nonprojective vertex $X$, and for every arrow
$a:Y\to X$ with $X$ nonprojective, attach a two-dimensional triangle cell
whose boundary is the closed walk $(\sigma a)a t_X^{-1}$ from $\tau X$
through $Y$ and $X$ back to $\tau X$. Here a \emph{walk} in $K$ means a path
of edges traversed in either orientation; each triangle cell identifies the
two-edge walk $(\sigma a)a$ up to homotopy with the translation edge $t_X$
(rather than equating the individual summands of the mesh relation in the
linear category).

Let $\Gamma_{\mathrm{per}}$ denote the full subquiver of $\Gamma$ on the
vertices that are periodic under $\tau$, and call its connected components
the \emph{periodic components} of $\Gamma$. Because $\tau$ and $\tau^{-1}$
are everywhere defined on $\Gamma_{\mathrm{per}}$ and the mate bijection
$\sigma$ restricts to arrows between periodic vertices, $\Gamma_{\mathrm{per}}$
is a stable translation quiver. By \eqref{eq:mesh-object-quotient}, its
scalar mesh category is the object quotient of $\C$ obtained by quotienting out all
nonperiodic objects, and in particular is finite-dimensional. Riedtmann's
structure theorem \cite[Sections~1.5--1.6 and~2.1]{Riedtmann1980} describes
such stable components as quotients of repetition quivers $\Z\Delta$, where
for an oriented tree $\Delta$ the quiver $\Z\Delta$ has vertices
$(x,j)\in\Delta_0\times\Z$, arrows $(x,j)\to(y,j)$ and $(y,j)\to(x,j+1)$ for
each arrow $x\to y$ of $\Delta$, and translation $\tau(x,j)=(x,j-1)$. We
prove the following self-contained form in Appendix~\ref{app:periodic-trees}.

\begin{proposition}
\label{prop:periodic-tree-model}
Let $Q$ be a finite stable translation quiver with at most one arrow between
each ordered pair of vertices. Fix a coefficient system $c$ and suppose that
the scalar mesh category $C(Q,c)$ of Definition~\ref{def:scalar-mesh-category}
is finite-dimensional.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item Every connected component of $Q$ containing at least one arrow is
isomorphic to $\Z\Delta/\Theta$, where $\Delta$ is a finite simply-laced
Dynkin tree and $\Theta$ is an infinite cyclic group of automorphisms of
$\Z\Delta$ acting freely on vertices and commuting with $\tau$.
\item If $\Delta$ has type $D_n$, $E_6$, $E_7$, $E_8$, or $A_{2n+1}$, root
$\Delta$ at its unique branch vertex (for types $D$ and $E$) or at its middle
vertex (for type $A_{2n+1}$), and orient all edges of $\Delta$ away from the
root. Then $\Theta$ is generated by $\tau^s\rho$ for some integer $s\geq1$,
where $\rho$ is the automorphism $(v,j)\mapsto(\rho v,j)$ of $\Z\Delta$
induced by a root-fixing automorphism $\rho$ of $\Delta$. If $\Delta=A_{2n}$,
then $\Theta$ is generated by $\eta^r$ for some integer $r\geq1$, where
$\eta$ is an automorphism of $\Z\Delta$ satisfying $\eta^2=\tau^{-1}$ that
interchanges the two halves of $\Delta$.
\end{enumerate}
\end{proposition}

Geometrically, the mesh triangles lying over each edge of $\Delta$ form an
infinite strip in $\Z\Delta$, so the subcomplex of $K$ on a periodic
component is the mapping torus of the tree $\Delta$ under the monodromy
automorphism generating $\Theta$. Using this description, we can deformation-retract
each periodic component onto a circle and $K$ itself onto a finite graph.

\begin{lemma}[{\cite[Theorem~4.2]{BongartzGabriel}}]
\label{lem:mesh-walk-free}
Let $K$ be the mesh cell complex of the connected Auslander--Reiten quiver
$\Gamma_A$ defined in Subsection~\ref{subsec:mesh-walk-cover}. Then $K$ is
homotopy equivalent to a finite graph, and consequently its fundamental
group $G=\pi_1(K)$ is free.
\end{lemma}
\begin{proof}
The partial mate bijection $\sigma$ partitions the arrows of $\Gamma_A$ into
finite chains and finite cycles. Since $\sigma^2=\tau$, an arrow lies in a
cycle of $\sigma$ if and only if both of its endpoints are $\tau$-periodic;
thus the cyclic $\sigma$-orbits are precisely the arrows of
$\Gamma_{\mathrm{per}}$. At the end of any finite $\sigma$-chain of length at
least two, the terminal arrow belongs to only one mesh triangle of $K$. We
may therefore collapse that free arrow together with its unique triangle, and
repeat the collapse inductively along each finite $\sigma$-chain until only a
single quiver edge per chain and the translation edges $t_X$ remain outside
the periodic subcomplexes.

Next, consider a periodic component $\Z\Delta/\Theta$, modeled as in
Proposition~\ref{prop:periodic-tree-model}. When $\Delta$ has a central root
vertex fixed by $\rho$, we inductively prune the outermost leaves of $\Delta$
in complete $\rho$-orbits. Specifically, for a leaf $v$ of $\Delta$ with
parent $u$, the arrows between their $\tau$-orbits in $\Z\Delta$ are
\[
 a_j:u_j\longrightarrow v_j,\qquad
 b_j:v_j\longrightarrow u_{j+1},
\]
and the incident mesh triangles have boundaries
$a_jb_jt_{u_{j+1}}^{-1}$ and $b_ja_{j+1}t_{v_{j+1}}^{-1}$. Because $v$ is a
leaf, the translation edge $t_{v_{j+1}}$ belongs only to the second triangle;
collapsing $t_{v_{j+1}}$ across that triangle leaves the edge $b_j$ incident
only to the first triangle, and collapsing $b_j$ across the first triangle
leaves only the edges $a_j:u_j\to v_j$, which then contract onto the parent
vertices $u_j$. Performing these elementary collapses simultaneously across
a $\rho$-orbit of leaves is compatible with the $\Theta$-action, and
repeating the pruning down to the root contracts the periodic component onto
the circle formed by the translation edges over the root.

When $\Delta=A_{2n}$, its center is the middle edge rather than a vertex.
Pruning all other edges as above reduces the component to the triangulated
strip over the central edge, whose two boundary lines correspond to the two
endpoints of that edge. In coordinates $(u,v)\in\mathbb R\times[-1,1]$, the
map $\eta$ exchanges the boundary lines and advances by one triangle via
$\eta(u,v)=(u+1,-v)$, so that $\tau(u,v)=(u-2,v)$. The deformation
$H_\lambda(u,v)=(u,(1-\lambda)v)$ ($0\leq\lambda\leq1$) contracts each
transverse interval onto its midpoint, commutes with $\eta$, and therefore
descends to a deformation retraction of the quotient by $\langle\eta^r\rangle$
onto the circle $\mathbb R/r\mathbb Z$.
Likewise, any periodic component consisting of a single
$\tau$-orbit with no arrows is already a circle of translation edges $t_X$.

Finally, after contracting all periodic subcomplexes to circles and
collapsing all nonperiodic triangles as in the first paragraph, only
one-dimensional cells remain, so $K$ deformation-retracts onto a finite
graph, whose fundamental group is free.
\end{proof}

As an immediate topological consequence of Lemma~\ref{lem:mesh-walk-free}, we
can normalize all scalar coefficients in the mesh relations of $k(\Gamma_A)$
to $1$.

\begin{lemma}
\label{lem:unit-mesh-coefficients}
In every characteristic, any system of nonzero mesh coefficients $c_{X,a}$ on
$\Gamma_A$ can be normalized to $1$ by rescaling the arrows and the mesh
relations.
\end{lemma}
\begin{proof}
Working on one connected component of $\Gamma_A$ at a time, view the family
of nonzero scalars $c_{X,a}\in k^*$ as a multiplicative cellular $2$-cochain
on $K$ assigning $c_{X,a}$ to the triangle cell with boundary
$(\sigma a)a t_X^{-1}$. A multiplicative $1$-cochain $\phi$ on $K$ assigns a
nonzero scalar $\phi(e)\in k^*$ to each edge $e$ of $K$, and its coboundary
on the triangle $(X,a)$ is
\[
 (d\phi)(X,a)=\phi(\sigma a)\phi(a)\phi(t_X)^{-1}.
\]
Rescaling each arrow $a$ of $\Gamma_A$ by $\phi(a)$ and dividing each mesh
relation $r_X$ by $\phi(t_X)$ multiplies the coefficient $c_{X,a}$ by
$(d\phi)(X,a)$ without changing the mesh ideal. Since $K$ has no $3$-cells
and is homotopy equivalent to a graph by Lemma~\ref{lem:mesh-walk-free}, we
have $H^2(K;k^*)=1$, so there exists a $1$-cochain $\phi$ with
$d\phi=c^{-1}$. This rescaling normalizes all mesh coefficients to $1$ and
induces an object-fixing isomorphism on $k(\Gamma_A)$.
\end{proof}

\subsection{The universal cover and the lifted mesh category}
\label{subsec:universal-cover}

The covering construction works for arbitrary nonzero mesh coefficients.
By Proposition~\ref{prop:graded-realization}(3), we identify $\C$ with the
scalar mesh category $k(\Gamma_A)$ equipped with the coefficients
\eqref{eq:scalar-mesh}. Let $\widetilde K$ be the universal cover of $K$,
whose vertices are homotopy classes of walks in $K$ starting at a fixed
basepoint, and on which the fundamental group $G=\pi_1(K)$ acts freely by
deck transformations $\widetilde Y\mapsto g\widetilde Y$. Lifting the arrows
and translation edges of $\Gamma$ to $\widetilde K$ produces a translation
quiver $\widetilde\Gamma$. Because each two-arrow path $(\sigma a)a$ in a
mesh at $X$ is homotopic in $K$ to the translation edge $t_X$, all terms of
a mesh relation $r_X$ lift to paths in $\widetilde\Gamma$ sharing the same
source $\tau\widetilde X$ and target $\widetilde X$. Imposing the lifted
relations $r_{\widetilde X}$ with the same scalar coefficients $c_{X,a}$
defines the lifted scalar mesh category $\widetilde\C$.

Any \emph{contextual mesh relation}—that is, a relation of the form
$u r_Y v$ with $u$ and $v$ composable paths in $\Gamma$—lifts uniquely to
$\widetilde\Gamma$ once a lift of its starting vertex is chosen, and all of
its terms share the same lifted endpoints. Consequently, both the path space
and the mesh relation ideal decompose as direct sums over lifted endpoints,
so pushing paths down to $\Gamma$ induces a canonical linear isomorphism for
any chosen lifts $\widetilde X$ of $X$ and $\widetilde Y$ of $Y$:
\begin{equation}
 \bigoplus_{g\in G}\widetilde\C(\widetilde X,g\widetilde Y)
                 \xrightarrow{\sim}\C(X,Y).
 \label{eq:walk-hom-sum}
\end{equation}
In particular, the uniform bound on the length of nonzero paths in the
finite-dimensional category $\C$ also holds in $\widetilde\C$. Note also
that the lifted quiver $\widetilde\Gamma$ is connected: in a module category
every almost split sequence has a nonzero middle term, so every translation
edge $t_X$ in a walk on $\widetilde K$ can be replaced by a two-arrow path
$(\sigma a)a$ in $\widetilde\Gamma$.

Assigning length $1$ to each quiver arrow and length $2$ to each translation
edge $t_X$ preserves length across every triangle cell of $K$. Because closed
walks in the simply connected cover $\widetilde K$ are null-homotopic, this
edge length integrates on $\widetilde K$ to an integer-valued \emph{height
function} $h$ on the vertices of $\widetilde\Gamma$ that increases by $1$ along
every arrow. In particular, $\widetilde\Gamma$ is directed, every object of
$\widetilde\C$ has trivial endomorphism ring $k$, and for fixed vertices $u,v$ only finitely many vertices lie on directed
paths from $u$ to $v$: each such path has the fixed length $h(v)-h(u)$,
and the lifted quiver is locally finite.

\subsection{Finite subcategories and evaluation of lifted objects}
\label{subsec:lifted-projectives}

We restrict the mesh cover to lifted projective vertices, where we will
construct the multiplicative basis. We first show that its finite full
subcategories retain finite representation type and have morphism spaces
of dimension at most one.

Let $\mathcal L$ denote the opposite of the full subcategory of
$\widetilde\C$ on the lifted projective vertices. For an object
$\widetilde x$ of $\mathcal L$, denote its corresponding vertex in
$\widetilde\C$ by $P_{\widetilde x}$. Taking the opposite
reverses morphism directions so that they match those of
$A_0(x,y)=\C(P_y,P_x)$: choosing one reference lift $\widetilde x$ for each
projective vertex $P_x$, we use deck equivariance to write
$\widetilde\C(P_{g\widetilde y},P_{\widetilde x})
=\widetilde\C(P_{\widetilde y},P_{g^{-1}\widetilde x})$.
Thus \eqref{eq:walk-hom-sum} gives a $G$-grading on the corner
$A_0(x,y)=e_xA_0e_y$,
\[
 A_0(x,y)=\bigoplus_{g\in G}A_0(x,y)^{[g]},\qquad
 A_0(x,y)^{[g]}=\mathcal L(\widetilde x,g\widetilde y)=\widetilde\C(P_{g\widetilde y},P_{\widetilde x}),
\]
which we refer to as the \emph{deck grading} to distinguish it from the
categorical integer grading of Section~\ref{sec:graded-category}. Since each
homogeneous component $A_0(x,y)_d$ of the categorical grading is at most
one-dimensional by Lemma~\ref{lem:ray-degree} and is the direct sum of its
intersections with the deck-homogeneous components (path lifting in
\eqref{eq:walk-hom-sum} preserves path length), each nonzero homogeneous line $A_0(x,y)_d$ is concentrated in
a single deck degree $g\in G$ and therefore lifts uniquely to a nonzero
morphism space $\mathcal L(\widetilde x,g\widetilde y)$ once the source lift
$\widetilde x$ is fixed.

More generally, both $\mathcal L$ and the finite categories constructed from
integer weights in Section~\ref{sec:local-ray-geometry} are instances of the
following standard covering construction for group-graded algebras.

\begin{definition}
\label{def:graded-covering-category}
Let $B$ be an algebra graded by a group $\mathcal G$, with a complete set of
primitive orthogonal idempotents $\{e_x\}$ homogeneous of identity degree.
The \emph{graded covering category} of $B$ has objects $(x,g)$ with
$g\in\mathcal G$, morphism spaces
\[
 \Hom\bigl((x,g),(y,h)\bigr)=B(x,y)_{g^{-1}h},
\]
and composition induced by the multiplication of $B$ (for an additively
written group $\mathcal G$, the degree $g^{-1}h$ is written $h-g$).
\end{definition}

Because the deck group $G$ acts freely on $\widetilde K$ and the chosen
lifts $\widetilde x$ form a transversal for the $G$-orbits of lifted
projectives, sending $g\widetilde x$ to $(x,g)$ identifies $\mathcal L$ with
the graded covering category of $A_0$ for its deck grading:
\[
 \mathcal L(g\widetilde x,h\widetilde y)
 =\mathcal L(\widetilde x,g^{-1}h\widetilde y)
 =A_0(x,y)^{[g^{-1}h]}.
\]

To transfer finite representation type from $A_0$ to finite full
subcategories of $\mathcal L$ (and later to subquotients in
Sections~\ref{sec:local-ray-geometry} and~\ref{sec:integral-partial-lifts}),
we use the standard induction--restriction argument for split bimodule
retractions (compare the cleaving-functor method in
\cite[Sections~3.2 and~3.8]{BGRS}).

\begin{lemma}
\label{lem:split-representation-transfer}
Let $C\subseteq B$ be a unital subalgebra of a finite-dimensional algebra $B$
over any field, let $q:C\twoheadrightarrow D$ be a quotient algebra, and
suppose that $q$ extends to a $C$-bimodule homomorphism $\pi:B\to D$. If $B$
is representation-finite, then so is $D$.
\end{lemma}
\begin{proof}
View any right $D$-module $M$ as a right $C$-module via $q$. The canonical
$C$-module homomorphism $M\to(M\otimes_C B)|_C$ sending $m$ to $m\otimes 1$
admits the $C$-linear retraction $m\otimes b\mapsto m\pi(b)$. Thus $M$ is a
direct summand of the restriction to $C$ of the $B$-module $M\otimes_C B$.
Since $B$ has only finitely many indecomposable modules up to isomorphism,
only finitely many indecomposable $C$-modules can arise as direct summands of
their restrictions, and since inflation along $q:C\twoheadrightarrow D$ is
fully faithful, $D$ is representation-finite.
\end{proof}

\begin{lemma}
\label{lem:homogeneous-projection}
Let $B$ be a representation-finite algebra graded by a group $\mathcal G$,
with primitive idempotents in the identity degree. Then every finite full
subcategory of the graded covering category of $B$ is representation-finite.
\end{lemma}
\begin{proof}
Let $H$ be the full subcategory on finitely many objects $(x_1,g_1),\ldots,(x_m,g_m)$,
so that $H(i,j)=B(x_i,x_j)_{g_i^{-1}g_j}$, and embed $H$ into the ungraded
category $B'$ on the same object indices with morphism spaces
$B'(i,j)=B(x_i,x_j)$. Because $B'$ is Morita equivalent to the idempotent
corner of $B$ supported on the distinct vertices among $x_1,\ldots,x_m$, it
is representation-finite by Lemma~\ref{lem:endpoint-chains}(1). Moreover, the
linear projection $\pi:B'\to H$ that projects each corner $B(x_i,x_j)$ onto
its homogeneous component of degree $g_i^{-1}g_j$ is an $H$-bimodule
retraction: for $p\in H(i,j)$, $b\in B'(j,l)$, and $q\in H(l,r)$, the product
with the homogeneous component of $b$ of degree $g_j^{-1}g_l$ is the unique
component of $pbq$ of degree $(g_i^{-1}g_j)(g_j^{-1}g_l)(g_l^{-1}g_r)=g_i^{-1}g_r$,
so $\pi(pbq)=p\pi(b)q$. Applying Lemma~\ref{lem:split-representation-transfer}
with $C=D=H$ shows that $H$ is representation-finite.
\end{proof}

\begin{lemma}
\label{lem:lifted-projective-evaluation}
The category $\mathcal L$ is connected and thin (meaning that
$\dim_k\mathcal L(u,v)\leq1$ for all objects $u,v$). We take an
$\mathcal L$-module to mean a covariant $k$-linear functor from $\mathcal L$
to vector spaces. For each object $\widetilde X\in\widetilde\C$, define the
$\mathcal L$-module
$V_{\widetilde X}$ by
\[
 V_{\widetilde X}(\widetilde x)=\widetilde\C(P_{\widetilde x},\widetilde X).
\]
Then each $V_{\widetilde X}$ is a finite-dimensional indecomposable
$\mathcal L$-module, and the evaluation functor
$\widetilde X\mapsto V_{\widetilde X}$ on $\widetilde\C$ is fully faithful.
\end{lemma}
\begin{proof}
Because the negative of height strictly increases along nonidentity morphisms
of $\mathcal L$, every object of $\mathcal L$ has endomorphism ring $k$, and
in any two-object full subcategory $\{u,v\}$ of $\mathcal L$ with
$\mathcal L(u,v)\ne0$ we have $\mathcal L(v,u)=0$. Every linear subspace of
$\mathcal L(u,v)$ is then a two-sided ideal of the two-object subcategory.
Since this subcategory is representation-finite by
Lemma~\ref{lem:homogeneous-projection}, it has only finitely many ideals by
Lemma~\ref{lem:endpoint-chains}(1), so $\dim_k\mathcal L(u,v)\leq1$ and
$\mathcal L$ is thin.

For any $\widetilde X\in\widetilde\C$, the uniform bound on nonzero path
lengths in $\widetilde\C$ implies that $V_{\widetilde X}$ is supported on
finitely many objects of $\mathcal L$. If $X\in\C$ denotes the projection of
$\widetilde X$, the covering isomorphism \eqref{eq:walk-hom-sum} gives, for
each reference projective lift $\widetilde x$,
\[
 \C(P_x,X)=\bigoplus_{g\in G}\widetilde\C(P_{g\widetilde x},\widetilde X)
 =\bigoplus_{g\in G}V_{\widetilde X}(g\widetilde x).
\]
Summing over $x$ identifies the evaluated $A_0$-module $\operatorname{ev}(X)$
of Proposition~\ref{prop:projective-evaluation} with the direct sum of the
spaces $V_{\widetilde X}(\widetilde z)$ over all objects
$\widetilde z\in\mathcal L$.

Any homomorphism
$\varphi:V_{\widetilde X}\to V_{\widetilde Y}$ of $\mathcal L$-modules
acts componentwise on these spaces and commutes with the action of each
deck-homogeneous element of $A_0$, so it defines an $A_0$-module
homomorphism $\operatorname{ev}(X)\to\operatorname{ev}(Y)$ preserving each
individual summand indexed by $\widetilde z$. By
Proposition~\ref{prop:projective-evaluation}(1), this $A_0$-module map has
the form $\operatorname{ev}(f)$ for a unique $f\in\C(X,Y)$. Using
\eqref{eq:walk-hom-sum}, decompose $f=\sum_{g\in G}\bar f_g$, where
$\bar f_g\in\C(X,Y)$ is the projection of $f_g\in\widetilde\C(\widetilde X,g\widetilde Y)$.
Because composition with $f_g$ maps $V_{\widetilde X}(\widetilde z)$ into
$\widetilde\C(P_{\widetilde z},g\widetilde Y)=V_{\widetilde Y}(g^{-1}\widetilde z)$
and $G$ acts freely, the component $\operatorname{ev}(\bar f_g)$ for $g\ne1$
maps the summand at $\widetilde z$ into the distinct summand at
$g^{-1}\widetilde z$. Since $\varphi=\operatorname{ev}(f)$ preserves each
summand $\widetilde z$, we must have $\operatorname{ev}(\bar f_g)=0$ for all
$g\ne1$; faithfulness of $\operatorname{ev}$ and \eqref{eq:walk-hom-sum}
then give $f_g=0$ for $g\ne1$, so $f=\bar f_1$ and $\varphi$ is induced by
$f_1\in\widetilde\C(\widetilde X,\widetilde Y)$. This proves fullness, and
the same decomposition shows faithfulness. In particular,
$\End_{\mathcal L}(V_{\widetilde X})\cong\widetilde\C(\widetilde X,\widetilde X)=k$,
so each $V_{\widetilde X}$ is indecomposable.

Finally, since each $V_{\widetilde X}$ is indecomposable, its support lies in
a single connected component of $\mathcal L$. For every arrow
$\widetilde X\to\widetilde Y$ of $\widetilde\Gamma$, the induced nonzero
homomorphism $V_{\widetilde X}\to V_{\widetilde Y}$ ensures that the supports
of $V_{\widetilde X}$ and $V_{\widetilde Y}$ lie in the same connected
component of $\mathcal L$. Because $\widetilde\Gamma$ is connected and every
object $\widetilde x\in\mathcal L$ belongs to the support of
$V_{P_{\widetilde x}}$, it follows that $\mathcal L$ is connected.
\end{proof}

\subsection{Extending a basis by one object}

We will construct a multiplicative basis of $\mathcal L$ inductively along an
exhaustion by finite full subcategories, adding one source or sink at a time.
When we adjoin a source $s$ to a finite directed thin category, the objects
$y$ receiving a nonzero morphism from $s$ form a finite poset, and
normalizing the new products amounts to trivializing a multiplicative
$1$-cocycle on the incidence category of that poset (compare Bretscher and
Gabriel \cite[Section~2.6]{BretscherGabriel}). Recall that the
\emph{incidence category} of a finite poset $R$ has the elements of $R$ as
objects and a single basis morphism $x\to y$ whenever $x\leq y$, with the
composite of any two composable morphisms equal to the basis morphism between
their endpoints; an \emph{additive weight} on $R$ with values in an abelian
group $M$ is a function $w(x,y)\in M$ on comparable pairs $x\leq y$
satisfying $w(x,y)+w(y,z)=w(x,z)$ for $x\leq y\leq z$.

\begin{lemma}
\label{lem:poset-weights}
If the incidence algebra of a finite poset $R$ is representation-finite, then
every additive weight $w$ on $R$ with values in an abelian group $M$ has the
form $w(x,y)=\zeta_y-\zeta_x$ for some family of object values
$\zeta_x\in M$ (written multiplicatively as $w(x,y)=\zeta_y/\zeta_x$ when
$M=k^*$).
\end{lemma}
\begin{proof}
We proceed by induction on $|R|$. Choose a minimal element $s\in R$ and set
$U=\{y\in R:s<y\}\subseteq R\setminus\{s\}$. We claim that distinct
connected components of the subposet $U$ lie in distinct connected components
of $R\setminus\{s\}$. Suppose to the contrary that two connected components
$U_1,U_2$ of $U$ lie in the same connected component $C$ of
$R\setminus\{s\}$. For each scalar $\lambda\in k^*$, define a representation
of $R$ of dimension vector $(1,\ldots,1)$ by placing $k$ at every vertex, the
identity map $1_k$ on every comparable pair inside $R\setminus\{s\}$ and from $s$ to
$U\setminus U_1$, and multiplication by $\lambda$ on every comparable pair from $s$
to $U_1$. Any isomorphism between two such representations must act by a
constant scalar on the connected component $C$ and therefore cannot change
the ratio of the maps from $s$ into $U_1$ and $U_2$. Varying $\lambda\in k^*$
thus yields infinitely many pairwise nonisomorphic representations of the
fixed dimension $|R|$. Since a representation-finite algebra has only finitely
many modules of any fixed dimension up to isomorphism by the Krull--Schmidt
theorem, this contradicts the representation-finiteness of $R$.

Because the incidence algebra of $R\setminus\{s\}$ is an idempotent corner of
that of $R$, it is representation-finite by Lemma~\ref{lem:endpoint-chains}(1).
By the induction hypothesis, after subtracting a coboundary $\zeta_y-\zeta_x$
on $R\setminus\{s\}$, we may assume that $w(x,y)=0$ for all $x\leq y$ in
$R\setminus\{s\}$. For any $y\leq z$ in $U$, the additivity condition
$w(s,y)+w(y,z)=w(s,z)$ then gives $w(s,y)=w(s,z)$, so $w(s,-)$ is constant on
each connected component of $U$. Since distinct connected components of $U$
lie in distinct connected components of $R\setminus\{s\}$, we may add a
constant to $\zeta$ on each connected component of $R\setminus\{s\}$ to make
$w(s,y)=\zeta_y-\zeta_s$ for all $y\in U$ without altering the zero weights
on $R\setminus\{s\}$.
\end{proof}

To apply Lemma~\ref{lem:poset-weights} when adjoining a source $s$, we
consider the functor $y\mapsto T(s,y)$ on a finite directed thin category $T$,
whose values have dimension at most one. Quotienting $T$ by the annihilator of
this functor and discarding objects with zero value produces a poset incidence
category, an observation we will reuse in
Sections~\ref{sec:weights-and-parameters} and~\ref{sec:local-ray-geometry}.

\begin{lemma}
\label{lem:thin-module-incidence}
Let $T$ be a finite directed category, and let $M$ be a covariant or
contravariant $k$-linear functor from $T$ to vector spaces satisfying
$\dim_k M(y)\leq1$ for every object $y$. Let $R$ be the category obtained
from $T$ by passing to the quotient by the annihilator ideal $\ann_T(M)$ and
discarding the objects $y$ with $M(y)=0$. Then $R$ is isomorphic to the
incidence category of a finite poset, and if $T$ is representation-finite,
then so is $R$.
\end{lemma}
\begin{proof}
Fix a nonzero basis vector in each one-dimensional space $M(y)$ for $y\in R$.
Because $R$ acts faithfully on $M$, every morphism space $R(y,z)$ acts
faithfully on the one-dimensional spaces $M(y)$ and $M(z)$ and therefore has
dimension at most one, spanned when nonzero by the unique morphism sending
the chosen basis vector to the chosen basis vector. Since $T$ is directed,
the relation $R(y,z)\ne0$ defines a partial order on the objects of $R$, and
these normalized morphisms identify $R$ with the incidence category of that
poset. Finally, if $T$ is representation-finite, then the full subcategory of
$T$ on the objects of $R$ is an idempotent corner of $T$ and hence
representation-finite by Lemma~\ref{lem:endpoint-chains}(1); since $R$ is a
quotient of that corner, $R$ is representation-finite as well.
\end{proof}

For a thin category $T$, let $\operatorname{Scal}(T)$ denote the abelian
group of \emph{scalar weights} on $T$, that is, assignments $d(r)\in k^*$ to
its nonzero morphism spaces satisfying $d(1_x)=1$ and $d(rr')=d(r)d(r')$
whenever $rr'\ne0$. Scalar weights rescale a multiplicative basis while
preserving its multiplication table; extending the basis and the group of
scalar weights simultaneously allows us to make the completed basis on
$\mathcal L$ invariant under the deck group.

\begin{lemma}
\label{lem:source-basis-extension}
Let $T$ be a finite directed thin representation-finite category, let $s$ be
a source of $T$, and set $T'=T\setminus\{s\}$ and $M=\rad T(s,-)$. Let $R$ be
the representation-finite poset incidence category obtained from $T'$ and $M$
as in Lemma~\ref{lem:thin-module-incidence}.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item Every multiplicative basis of $T'$ that is a union of bases of the
individual morphism spaces $T'(y,z)$ extends to a multiplicative basis of
$T$ with the same property.
\item Restriction to $T'$ is a split surjection of abelian groups
\[
 \operatorname{Scal}(T)\longrightarrow \operatorname{Scal}(T')
\]
whose kernel is isomorphic to $(k^*)^{\pi_0(R)}$.
\end{enumerate}
Both assertions hold dually when $s$ is a sink of $T$.
\end{lemma}
\begin{proof}
Fix a multiplicative basis $\{b_{yz}\}$ of $T'$ as in (1), with
$b_{yz}\in T'(y,z)$; in particular, $b_{yy}=1_y$ because $T'(y,y)=k1_y$ and
$1_y$ is its unique nonzero idempotent. Choose an arbitrary
nonzero vector $f_y\in T(s,y)$ for each object $y$ of $R$. Whenever a basis
element $b_{yz}\in T'(y,z)$ acts nontrivially on $M$, so that
$T(s,y)b_{yz}=T(s,z)\ne0$, we have $f_y b_{yz}=\mu_{yz}f_z$ for a nonzero
scalar $\mu_{yz}\in k^*$. Associativity of composition in $T$ implies that
$\mu_{yz}\mu_{zw}=\mu_{yw}$ for all comparable triples $y\leq z\leq w$ in
$R$. By Lemma~\ref{lem:poset-weights}, there exist scalars $\zeta_y\in k^*$
such that $\mu_{yz}=\zeta_z/\zeta_y$. Replacing each $f_y$ by $\zeta_y f_y$
gives $(\zeta_y f_y)b_{yz}=\zeta_z f_z$. Adjoining these vectors and $1_s$
to the given basis of $T'$ gives a multiplicative basis of $T$, still lying
in individual morphism spaces. This proves (1).

For (2), an element $d\in\operatorname{Scal}(T')$ extends to $d\in\operatorname{Scal}(T)$
if and only if its values on the morphism lines $k f_y=T(s,y)$, for
$y\in R$, satisfy
$d(f_y)d(b_{yz})=d(f_z)$ whenever $y\leq z$ in $R$. Choosing a base object
$y_D$ in each connected component $D$ of $R$ and a spanning tree of walks in
$D$ from $y_D$ to every $y\in D$, Lemma~\ref{lem:poset-weights} shows that we
obtain a well-defined homomorphic section
$\operatorname{Scal}(T')\to\operatorname{Scal}(T)$ by setting $d(f_{y_D})=1$ and
propagating $d(f_y)$ along the walks in $D$ via products and inverses of the
values $d(b_{yz})$. Any two extensions of the same weight on $T'$ differ by a
constant scalar on each connected component $D\in\pi_0(R)$, so the kernel of
the restriction map is $(k^*)^{\pi_0(R)}$.
\end{proof}

We now apply Lemma~\ref{lem:source-basis-extension} along an exhaustion of
$\mathcal L$. Recall that a full subcategory of $\mathcal L$ is \emph{convex}
if it contains every object lying on a chain of nonzero morphisms between any
two of its objects. Besides giving a multiplicative basis, the exhaustion
proves divisibility of $\operatorname{Scal}(\mathcal L)$. In
Lemma~\ref{lem:scalar-object-values}, we use divisibility to express every
scalar weight as ratios of scalars attached to objects.

\begin{lemma}
\label{lem:cover-exhaustion}
There exists a finite or countably infinite increasing sequence
$(\mathcal L_m)$ of finite convex full subcategories whose union is
$\mathcal L$, starting with a single object, such that each successive
$\mathcal L_{m+1}$ is obtained from $\mathcal L_m$ by adjoining a single
source or sink. Every finite full
subcategory of $\mathcal L$ is directed, thin, and representation-finite.
Consequently, $\mathcal L$ admits a multiplicative basis, and the group
$\operatorname{Scal}(\mathcal L)$ of scalar weights on
$\mathcal L$ is an abelian divisible group.
\end{lemma}
\begin{proof}
Because $\mathcal L$ is connected and locally finite, it has countably many
objects, and because the integer height strictly decreases along every
nonidentity morphism of $\mathcal L$, there are only finitely many directed
paths between any two objects. The convex hull in $\mathcal L$ of any finite
set of objects is therefore finite. Enumerating the objects of $\mathcal L$
and taking the convex hulls of initial segments yields a finite or countably
infinite cofinal sequence of finite convex subcategories, starting with a
single object. Whenever $C\subsetneq C'$ is a proper inclusion
of finite convex subcategories, reachability along nonzero morphisms defines
a partial order on $C'$, with $x\leq y$ when there is a directed
path of nonzero morphisms from $x$ to $y$. If $C'\setminus C$ contains an element lying below
some element of $C$, any maximal such element of $C'\setminus C$ is a source
in the union of $C$ with that element, and adjoining it preserves convexity;
otherwise, any minimal element of $C'\setminus C$ retains convexity and
adjoins a sink. Refining the cofinal sequence in this way produces the
desired exhaustion $(\mathcal L_m)$ by adjoining one object at a time.

Every finite full subcategory of $\mathcal L$ is directed by height, thin by
Lemma~\ref{lem:lifted-projective-evaluation}, and representation-finite by
Lemma~\ref{lem:homogeneous-projection}. Applying
Lemma~\ref{lem:source-basis-extension}(1) at each step $\mathcal L_m\subset\mathcal L_{m+1}$
therefore builds a compatible sequence of multiplicative bases, each a
union of bases of individual morphism spaces, starting with the identity
basis at a single object. Their union is a multiplicative basis of
$\mathcal L$ with the same property. Likewise, by
Lemma~\ref{lem:source-basis-extension}(2), the inverse system of weight groups
$\operatorname{Scal}(\mathcal L_m)$ consists of split surjections whose
kernels are products of copies of the divisible group $k^*$ (since $k$ is
algebraically closed). Hence the inverse limit
$\operatorname{Scal}(\mathcal L)=\varprojlim\operatorname{Scal}(\mathcal L_m)$
is isomorphic to a direct product of copies of $k^*$ and is therefore a
divisible abelian group.
\end{proof}

\subsection{Scalar automorphisms and descent}
\label{subsec:scalar-descent}

To make the multiplicative basis of $\mathcal L$ invariant under the action
of the free deck group $G=\pi_1(K)$, we first show that every scalar weight on $\mathcal L$ is a coboundary of object values.

An \emph{edge weight} on $K$ with values in an abelian
group assigns opposite values to the two orientations of each edge, and it
is \emph{closed} if the sum of its values around the boundary of every
triangle cell is zero. Thus a closed edge weight is an additive cellular
$1$-cocycle. In multiplicative notation, reversing an edge inverts its weight
and the product around each triangle is $1$.

\begin{lemma}
\label{lem:scalar-object-values}
Every scalar weight $d\in\operatorname{Scal}(\mathcal L)$ is a
ratio of object values: there exist nonzero scalars $\zeta_x\in k^*$ for
$x\in\operatorname{ob}\mathcal L$ such that $d(r)=\zeta_y/\zeta_x$ for every
nonzero morphism line $r\in\mathcal L(x,y)$.
\end{lemma}
\begin{proof}
Each weight $d\in\operatorname{Scal}(\mathcal L)$ acts on $\mathcal L$ by an
object-fixing automorphism $\alpha_d$ that scales each nonzero morphism line
$r$ by $d(r)$. Precomposing $\mathcal L$-module actions with $\alpha_d^{-1}$
defines an action of the group $\operatorname{Scal}(\mathcal L)$ on the set
of isomorphism classes of finite-dimensional indecomposable
$\mathcal L$-modules. For any fixed finite subset
$S\subset\operatorname{ob}\mathcal L$, the full subcategory of $\mathcal L$
on $S$ is representation-finite by Lemma~\ref{lem:cover-exhaustion}, so there
are only finitely many isomorphism classes of indecomposable
$\mathcal L$-modules supported in $S$. Because $\operatorname{Scal}(\mathcal L)$
is a divisible abelian group by Lemma~\ref{lem:cover-exhaustion}, it has no
nontrivial finite quotient groups and must therefore act trivially on this
finite set of isomorphism classes. In particular, for every object
$\widetilde X\in\widetilde\C$, the evaluated module $V_{\widetilde X}$ of
Lemma~\ref{lem:lifted-projective-evaluation} satisfies
$V_{\widetilde X}\cong \mathsf F_d(V_{\widetilde X})$, where $\mathsf F_d$ denotes pullback along
$\alpha_d^{-1}$.

Choose an $\mathcal L$-module isomorphism
$\theta_{\widetilde X}:V_{\widetilde X}\xrightarrow{\sim}\mathsf F_d(V_{\widetilde X})$
for each $\widetilde X\in\widetilde\C$, taking
$\theta_{P_{\widetilde x}}(v)=\alpha_d^{-1}(v)$ on the representable modules
$V_{P_{\widetilde x}}=\mathcal L(\widetilde x,-)$. By the full faithfulness
of $\widetilde X\mapsto V_{\widetilde X}$
(Lemma~\ref{lem:lifted-projective-evaluation}), transporting morphisms via
$f\mapsto\theta_{\widetilde Y}^{-1}\circ \mathsf F_d(f)\circ\theta_{\widetilde X}$
defines an object-fixing automorphism $\Phi$ of $\widetilde\C$ whose
restriction to the opposite subcategory $\mathcal L$ of lifted projectives is
precisely $\alpha_d$: for $r\in\mathcal L(\widetilde x,\widetilde y)$, the
induced map on representable modules is left multiplication by $r$, and
conjugating by $\theta$ sends $v$ to $\alpha_d(r\alpha_d^{-1}(v))=\alpha_d(r)v$.

Because the endpoints of each arrow $a:\widetilde U\to\widetilde V$ of
$\widetilde\Gamma$ differ in height by $1$, the space
$\widetilde\C(\widetilde U,\widetilde V)$ is one-dimensional and spanned by
$a$, so $\Phi(a)=w(a)a$ for some $w(a)\in k^*$. The arrow rescaling $a\mapsto w(a)a$ lifts $\Phi$ to an automorphism
of the path category $k\widetilde\Gamma$ preserving the mesh ideal.
In degree two from $\tau\widetilde X$ to $\widetilde X$, that ideal
is spanned by $r_{\widetilde X}$, so the lifted automorphism sends
$r_{\widetilde X}$ to $\nu_{\widetilde X}r_{\widetilde X}$ for a nonzero
scalar $\nu_{\widetilde X}\in k^*$, giving
\[
 w(\sigma a)w(a)=\nu_{\widetilde X}
\]
for every arrow $a$ ending at $\widetilde X$. Assigning $\nu_{\widetilde X}$
to each translation edge $t_{\widetilde X}$ makes $w$ a closed multiplicative
edge weight on the simply connected complex $\widetilde K$. Integrating $w$
along walks from a basepoint produces vertex scalars
$\zeta_{\widetilde X}\in k^*$ such that
$w(a)=\zeta_{\widetilde V}/\zeta_{\widetilde U}$ for every arrow
$a:\widetilde U\to\widetilde V$, and hence $\Phi$ acts on every morphism in
$\widetilde\C(\widetilde X,\widetilde Y)$ by multiplication by
$\zeta_{\widetilde Y}/\zeta_{\widetilde X}$. Since
$\mathcal L(\widetilde x,\widetilde y)=\widetilde\C(P_{\widetilde y},P_{\widetilde x})$
and $\Phi$ acts on $\mathcal L(\widetilde x,\widetilde y)$ by $d(\widetilde x,\widetilde y)$,
we obtain $d(\widetilde x,\widetilde y)=\zeta_{P_{\widetilde x}}/\zeta_{P_{\widetilde y}}$,
which has the required form on setting $\zeta_{\widetilde x}=\zeta_{P_{\widetilde x}}^{-1}$.
\end{proof}

We can now descend the multiplicative basis from $\mathcal L$ to $A_0$
(compare Bretscher and Gabriel \cite[Sections~3.1--3.2]{BretscherGabriel}).

\begin{proposition}
\label{prop:scalar-normalization}
Let $A_0$ be the standard form of $A$ constructed in
Construction~\ref{con:projective-algebra}, and let $\mathcal P=\ray A_0$. Then there
is a graded algebra isomorphism $A_0\cong k[\mathcal P]$ preserving the primitive
idempotents and the homogeneous lines. In particular, $A_0$ admits a
normed multiplicative basis.
\end{proposition}
\begin{proof}
Let $\{b_{xy}\}$ be the multiplicative basis of $\mathcal L$ provided by
Lemma~\ref{lem:cover-exhaustion}, where $b_{xy}\in\mathcal L(x,y)$ when
$\mathcal L(x,y)\ne0$. For each generator $g$ of the free deck group $G$, the
deck action on the basis defines a scalar weight $d_g\in\operatorname{Scal}(\mathcal L)$
by
\[
 g(b_{xy})=d_g(x,y)b_{gx,gy}.
\]
By Lemma~\ref{lem:scalar-object-values}, for each free generator $g$ there
exist scalars $a_g(x)\in k^*$ such that $d_g(x,y)=a_g(y)/a_g(x)$. Because
$G$ is a free group acting freely on $\operatorname{ob}\mathcal L$, each
$G$-orbit of objects is a Cayley tree for the free generators of $G$, so we
can solve the equations $f(gx)=a_g(x)f(x)$ simultaneously for all free
generators $g$ and all objects $x\in\operatorname{ob}\mathcal L$. Rescaling
the basis of $\mathcal L$ to
\[
 b'_{xy}=\frac{f(y)}{f(x)}b_{xy}
\]
preserves multiplicativity and makes the basis $G$-invariant:
$g(b'_{xy})=b'_{gx,gy}$.

As shown in Subsection~\ref{subsec:lifted-projectives}, each nonzero
homogeneous line of $A_0$ lies in a single deck degree and therefore
lifts uniquely to a nonzero morphism space $\mathcal L(x,y)$ once a lift $x$
of its source is chosen; by $G$-invariance, the image of $b'_{xy}$ in $A_0$
is independent of the choice of lift $x$. Since nonzero products of
homogeneous lines in $A_0$ lift to nonzero compositions in $\mathcal L$,
the descended vectors form a homogeneous multiplicative basis of $A_0$
realizing the isomorphism $A_0\cong k[\mathcal P]$. Writing each descended
representative as $a_rb_r$ gives
$a_ra_s\kappa(r,s)=a_{rs}$ whenever $rs\ne0$, as required at the start of
the section. Corollary~\ref{cor:ray-transversal}
shows that this basis is normed.
\end{proof}

\begin{corollary}
\label{cor:graded-standard-form}
For $\mathcal P=\ray A_0$, the linearization $k[\mathcal P]\cong A_0$ is representation-finite
and satisfies $\add k(\Gamma_A)\simeq\modu k[\mathcal P]$. Moreover, $A$ is standard in
the sense of Definition~\ref{def:standardness} if and only if $A\cong A_0$.
\end{corollary}
\begin{proof}
The first statement combines Propositions~\ref{prop:graded-realization}(3),
\ref{prop:projective-evaluation}, and~\ref{prop:scalar-normalization}. If $A$
is standard, then the object-preserving equivalence
$k(\Gamma_A)\simeq\ind(\modu A)$ restricts on the projective vertices to an
isomorphism $A_0\cong A$. Conversely, any algebra isomorphism $A\cong A_0$
induces an equivalence $F:\ind(\modu A)\xrightarrow{\sim}\ind(\modu A_0)\simeq\C$,
possibly permuting the vertices of $\Gamma_A$. Since $\C\cong k(\Gamma_A)$ is
generated in degree one with homogeneous relations, its associated graded
category $\gr_\JJ\C$ is canonically isomorphic to $\C$ itself, and the induced
graded equivalence $\gr_\JJ F:\C\xrightarrow{\sim}\C$ effects the same vertex
permutation as $F$. Composing $F$ with $(\gr_\JJ F)^{-1}$ therefore produces an
equivalence $\ind(\modu A)\xrightarrow{\sim}\C\cong k(\Gamma_A)$ fixing every
vertex.
\end{proof}

\section{Standardness outside characteristic two}
\label{sec:mesh-deformations}

We now complete the proof of Theorems~A and~B when $\charac k\ne2$. By
Corollary~\ref{cor:graded-standard-form}, it suffices to prove that
$A\cong A_0$, or equivalently that $\ind(\modu A)\cong\C$. In the graded
category $\C=\gr_\JJ\ind(\modu A)$, the chosen arrow representatives satisfy
the quadratic mesh relations \eqref{eq:scalar-mesh} exactly, whereas any
lifts of those arrows to $\ind(\modu A)$ satisfy the mesh relations modulo
$\JJ^3$. If the linear derivative map sending degree-$m$ perturbations of the
arrows to their degree-$(m+1)$ mesh errors is surjective for every $m\geq2$,
we can inductively adjust the chosen irreducible morphisms degree by degree
until the mesh relations hold on the nose in $\ind(\modu A)$.

In Subsection~\ref{subsec:mesh-derivative} we show that, in any
characteristic, the cokernel of this linearized mesh derivative localizes to
the $\tau$-periodic components of $\Gamma_A$. In
Appendix~\ref{app:periodic-mesh} we prove that the localized cokernel
vanishes whenever $\charac k\ne2$, provided the mesh category satisfies a
natural necessary condition for finite representation type that we call the
\emph{brick hypothesis}: every nonempty object quotient contains an object
with endomorphism ring $k$. Subsection~\ref{subsec:brick-hypothesis} verifies
that $\C$ satisfies this hypothesis (which rules out the small-period
components of types $E_6$, $E_7$, and $E_8$ that would otherwise have nonzero
cokernels in characteristics $3$ and $5$), and
Subsection~\ref{subsec:successive-correction} carries out the successive
arrow corrections.

\subsection{The derivative and periodic vertices}
\label{subsec:mesh-derivative}

Throughout this subsection, let $Q$ be an arbitrary finite translation quiver
with at most one arrow between each ordered pair of vertices, and let
$C=C(Q,c)$ be the scalar mesh category of
Definition~\ref{def:scalar-mesh-category} for a fixed system of nonzero
coefficients $c=(c_{x,a})$ (we reserve the calligraphic letter $\C$ for the
graded module category $\gr_\JJ\ind(\modu A)$).

For each integer $m\geq2$, define the homogeneous spaces of degree-$m$ arrow
perturbations and degree-$(m+1)$ mesh errors by
\[
 U_m(C)=\bigoplus_{a:u\to v}C_m(u,v),\qquad
 V_{m+1}(C)=\bigoplus_{x\text{ nonprojective}}C_{m+1}(\tau x,x),
\]
where $C_m$ denotes the homogeneous component of path length $m$. Substituting
$a\mapsto a+f_a$ with $f_a\in C_m(u,v)$ into the quadratic mesh relations
$r_x=\sum_{a:y\to x}c_{x,a}(\sigma a)a$ and taking the linear term in $f$
yields the \emph{mesh derivative}
\begin{equation}
 \begin{split}
 D_m:U_m(C)&\longrightarrow V_{m+1}(C),\\
 (D_mf)_x&=\sum_{a:y\to x}c_{x,a}
             \bigl(f_{\sigma a}a+(\sigma a)f_a\bigr).
 \end{split}
 \label{eq:mesh-derivative}
\end{equation}
Thus $\operatorname{coker}D_m(C)$ measures the degree-$(m+1)$ mesh errors
that cannot be canceled by a degree-$m$ modification of the arrows.

Let $T\subseteq Q_0$ be the set of $\tau$-periodic vertices of $Q$, so that
the full subquiver $Q_T$ is a stable translation quiver, and let
$C_T=C(Q_T,c|_T)$ be its scalar mesh category, which by
\eqref{eq:mesh-object-quotient} is the object quotient of $C$ obtained by
quotienting by the ideal generated by the identity morphisms outside $T$. The following localization proposition is
used both in Appendix~\ref{app:periodic-mesh} (for $\charac k\ne2$) and in
Section~\ref{sec:positive-deformations} (for $\charac k=2$).

\begin{proposition}
\label{prop:periodic-localization}
Let $C=C(Q,c)$ be a scalar mesh category on a finite translation quiver $Q$
with at most one arrow between each ordered pair of vertices, and let $C_T$
be its object quotient on the set $T$ of $\tau$-periodic vertices. For every
$m\geq2$, the quotient functor $C\twoheadrightarrow C_T$ induces an
isomorphism
\[
 \operatorname{coker}D_m(C)\xrightarrow{\sim}
 \operatorname{coker}D_m(C_T).
\]
\end{proposition}
\begin{proof}
Before imposing the mesh relations of $C$, let $\widetilde U_m$ and
$\widetilde V_{m+1}$ be the free vector spaces spanned by literal paths in
$Q$, with basis $(b,p)$ for $\widetilde U_m$ (where $b:u\to v$ is an arrow
and $p:u\to v$ is a path of length $m$) and basis $(x,w)$ for
$\widetilde V_{m+1}$ (where $x$ is a nonprojective vertex and
$w:\tau x\to x$ is a path of length $m+1$). We call a path from
$\tau x$ to $x$ a \emph{row path}. Formula~\eqref{eq:mesh-derivative}
defines a lifted linear map $\widetilde D_m:\widetilde U_m\to\widetilde V_{m+1}$.

In the matrix of $\widetilde D_m$ with respect to these path bases, each
column $(b,p)$ has at most two nonzero entries: if $v$ is nonprojective, the
occurrence of $b$ as the second arrow in $r_v$ contributes
$c_{v,b}(\sigma b)p$ to the row $(v,(\sigma b)p)$; if $u$ is noninjective,
writing $b=\sigma b'$ for $b':v\to\tau^{-1}u$, the occurrence of $b$ as the
first arrow in $r_{\tau^{-1}u}$ contributes $c_{\tau^{-1}u,b'}pb'$ to the row
$(\tau^{-1}u,pb')$.

Conversely, each row $(x,w)$ with $w:\tau x\to x$ of
length $m+1$ is incident to exactly two columns (counted with multiplicity),
corresponding to the first and last arrows of $w$. Writing
$w=(\sigma\alpha)p$ gives the incidence with column $(\alpha,p)$.
Writing $w=p\beta$ with last arrow $\beta:y\to x$ gives the incidence
with column $(\sigma\beta,p)$, which links $(x,p\beta)$ to
$(y,(\sigma^2\beta)p)$ when $y$ is nonprojective and has no second
entry when $y$ is projective.

Viewing the rows $(x,w)$ as vertices and the two-entry columns as edges (with
one-entry columns as half-edges at exposed endpoints), the connected
components of this incidence graph are finite chains and finite cycles. Every
chain component ends at a one-entry column, so Gaussian elimination from that
exposed end places the entire chain component in $\im\widetilde D_m$. Along a
two-entry column, moving from $(x,pa)$ to $(y,(\sigma^2 a)p)$ rotates the
last arrow $a$ of $w$ to the front and applies $\tau=\sigma^2$; iterating this
rotation $d=m+1$ times gives
\[
 \operatorname{rot}^d(x,w)=(\tau x,\tau w).
\]
Consequently, a row $(x,w)$ lies on a cycle component if and only if every
vertex visited by $w$ admits arbitrarily many positive and negative powers of
$\tau$, which in the finite quiver $Q$ means precisely that the path $w$ lies
entirely inside $Q_T$. Moreover, because a vertex is in $T$ if and only if
its $\tau$-translate is in $T$, no column of $\widetilde D_m$ links a path
contained in $Q_T$ to a path passing outside $T$. The free row space
$\widetilde V_{m+1}$ therefore decomposes as a direct sum of the subspace of
paths contained in $Q_T$ and the subspace of paths passing outside $T$; the
latter is a sum of chain components and lies in $\im\widetilde D_m$, so
projection onto paths in $Q_T$ induces an isomorphism
$\operatorname{coker}\widetilde D_m(Q)\xrightarrow{\sim}\operatorname{coker}\widetilde D_m(Q_T)$.

Finally, let $R_V\subseteq\widetilde V_{m+1}$ be the subspace spanned by the
contextual mesh relations in $\widetilde V_{m+1}$, so that
\[
 \operatorname{coker}D_m(C)=\widetilde V_{m+1}/\bigl(R_V+\im\widetilde D_m\bigr).
\]
The projection onto paths contained in $Q_T$ sends each path visiting a
vertex outside $T$ to zero. By~\eqref{eq:mesh-object-quotient}, the image of $R_V$ under this projection is exactly the subspace of contextual mesh relations for $C_T$:
in each mesh relation it retains precisely the terms contained in $Q_T$.
Taking the quotient of the preceding isomorphism by these relation
subspaces gives
$\operatorname{coker}D_m(C)\xrightarrow{\sim}\operatorname{coker}D_m(C_T)$.
\end{proof}

\subsection{The brick hypothesis and finite representation type}
\label{subsec:brick-hypothesis}

We say that a $k$-linear category $C$ satisfies the \emph{brick hypothesis}
if every nonempty object quotient of $C$ contains a \emph{brick}, that is, an
object whose endomorphism ring is $k$. Although the periodic
quotient $\C_T$ of $\C=\gr_\JJ\ind(\modu A)$ need not itself be the category of
indecomposable modules of an algebra, both $\C$ and $\C_T$ inherit the brick
hypothesis from $\modu A_0$.

\begin{lemma}
\label{lem:deletion-brick}
Let $\mathcal D$ be a full additive subcategory of a finite-length
$k$-linear abelian category, closed under images and direct summands, with
finite-dimensional Hom spaces and Krull--Schmidt decomposition. For any subset
$\Sigma\subseteq\operatorname{ob}(\ind\mathcal D)$, every nonempty object
quotient $(\ind\mathcal D)/[\Sigma]$ contains an object whose endomorphism
ring is a division algebra (and hence is equal to $k$ when $k$ is
algebraically closed).
\end{lemma}
\begin{proof}
Choose an object $X\in\operatorname{ob}(\ind\mathcal D)\setminus\Sigma$ of
minimal composition length. Every radical endomorphism $f\in\rad\End(X)$ has
a proper image $\im f$ of strictly smaller composition length. By hypothesis,
$\im f$ belongs to $\mathcal D$, and each of its indecomposable summands has
length smaller than that of $X$ and therefore belongs to $\Sigma$. Thus every
radical endomorphism of $X$ vanishes in $(\ind\mathcal D)/[\Sigma]$. On the
other hand, $1_X$ cannot factor through a finite direct sum of objects in
$\Sigma$ by the Krull--Schmidt property, so the endomorphism ring of $X$ in
$(\ind\mathcal D)/[\Sigma]$ is the residue division ring of the local ring
$\End(X)$.
\end{proof}

By Proposition~\ref{prop:projective-evaluation}(1), $\add\C\simeq\modu A_0$
is a finite-length abelian category, so Lemma~\ref{lem:deletion-brick} shows
that $\C$ satisfies the brick hypothesis. Since every object quotient of
$\C_T$ is also an object quotient of $\C$, the periodic mesh category $\C_T$
satisfies the brick hypothesis as well. Using Proposition~\ref{prop:periodic-tree-model}
and Proposition~\ref{prop:periodic-localization}, we prove
Proposition~\ref{prop:mesh-correction-spaces} in Appendix~\ref{app:mesh-calculations}.

\begin{proposition}
\label{prop:mesh-correction-spaces}
Let $C=C(Q,c)$ be a finite-dimensional scalar mesh category on a finite
translation quiver $Q$ with at most one arrow between each ordered pair of
vertices. If $\charac k\ne2$ and $C$ satisfies the brick hypothesis, then the
mesh derivative $D_m(C)$ is surjective for every $m\geq2$.
\end{proposition}

\subsection{Successive correction of irreducible representatives}
\label{subsec:successive-correction}

When $D_m$ is surjective for all $m\geq2$, a standard degree-by-degree
perturbation argument (compare Riedtmann \cite[Section~3.3]{Riedtmann1984})
shows that any filtered category whose associated graded category is $C$ is
already isomorphic to $C$.

\begin{proposition}
\label{prop:filtered-normal-form}
Let $C=kQ/(r_1,\ldots,r_t)$ be a finite-dimensional path-length graded
algebra over an arbitrary field $k$, where $Q$ is a finite quiver and each
relation $r_i$ is homogeneous of degree $2$. For each $q\geq3$, let
$D_{q-1}$ denote the linear map sending a tuple $(f_a)_a$ of homogeneous
elements $f_a\in C_{q-1}$ parallel to the arrows $a$ of $Q$ to the tuple in
$C_q$ obtained by substituting $a\mapsto a+f_a$ into $(r_1,\ldots,r_t)$ and
retaining the linear terms in $f$. If $D_{q-1}$ is surjective for every
$q\geq3$, then any finite-dimensional filtered algebra or category $E$
equipped with a graded isomorphism $\gr E\cong C$ is isomorphic to $C$ via a
filtered isomorphism inducing the given identification on $\gr E$.
\end{proposition}
\begin{proof}
Write $F^\bullet E$ for the filtration of $E$, and choose initial lifts in
$E$ of the vertex idempotents and the arrows of $Q$. Because $\gr E\cong C$,
the quadratic relations $r_1,\ldots,r_t$ evaluated on these lifted arrows
initially lie in $F^3E$. Suppose inductively that for some $q\geq3$ the
relation values lie in $F^qE$, and consider the tuple of their residue
classes modulo $F^{q+1}E$ inside $C_q$. Since $D_{q-1}$ is surjective, we can
choose homogeneous elements $f_a\in C_{q-1}$ parallel to the arrows $a$ whose
image under $D_{q-1}$ equals this residue tuple. Lifting each $f_a$ to an
element of $F^{q-1}E$ and subtracting it from the current lift of $a$ cancels
the degree-$q$ error term, while the terms quadratic in the corrections have
filtration degree at least $2(q-1)>q$, so the new relation values lie in
$F^{q+1}E$. Because the filtration $F^\bullet E$ is finite, this inductive
refinement terminates in arrow lifts that satisfy $r_1,\ldots,r_t$ exactly in
$E$. The resulting homomorphism $C\to E$ induces the given isomorphism on
associated graded spaces and is therefore a filtered isomorphism.
\end{proof}

\begin{corollary}
\label{cor:away-from-two-basis}
Let $A$ be a basic finite-dimensional representation-finite algebra over an
algebraically closed field $k$ with $\charac k\ne2$.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item There is an isomorphism $A\cong k[\ray A]$, and $A$ is standard.
\item The algebra $A$ admits a normed multiplicative basis consisting of one
representative from each nonzero ray of $A$, with the primitive idempotents
representing the identity rays.
\end{enumerate}
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:graded-realization}(3) and
Lemma~\ref{lem:deletion-brick}, the graded category $\C=\gr_\JJ\ind(\modu A)$
is a finite-dimensional scalar mesh category $k(\Gamma_A)$ satisfying the
brick hypothesis. Substituting $a\mapsto a+g_a$ in
$r_x=\sum_{a:y\to x}c_{x,a}(\sigma a)a$, with
$g_a\in\C_{q-1}(y,x)$, gives the degree-$q$ error
$\sum_{a:y\to x}c_{x,a}\bigl(g_{\sigma a}a+(\sigma a)g_a\bigr)$.
Thus the linearized substitution map in
Proposition~\ref{prop:filtered-normal-form} is precisely $D_{q-1}(\C)$
of~\eqref{eq:mesh-derivative}. By Proposition~\ref{prop:mesh-correction-spaces}, this mesh
derivative $D_{q-1}(\C)$ is surjective for every $q\geq3$. Applying
Proposition~\ref{prop:filtered-normal-form} to $E=\ind(\modu A)$ with its
radical filtration $F^n E=\JJ^n$ yields a filtered category isomorphism
$\ind(\modu A)\cong\C\cong k(\Gamma_A)$ fixing the objects, which proves that
$A$ is standard. Restricting this isomorphism to the projective vertices and
taking opposite algebras gives an algebra isomorphism $A\cong A_0$. Because
any algebra isomorphism preserves the endpoint unit groups and the bimodules
$M(f,h)$ of Definition~\ref{def:ray-product}, it induces an isomorphism of
ray tables $\ray A\cong\ray A_0$; in particular, $\ray A$ is associative, and
Proposition~\ref{prop:scalar-normalization} yields
$A\cong A_0\cong k[\ray A_0]\cong k[\ray A]$. Transporting the normed
multiplicative ray basis of $A_0$ across $A_0\cong A$ then establishes (2).
\end{proof}

Combining Corollary~\ref{cor:away-from-two-basis} with
Lemma~\ref{lem:nonbasic-basis} proves Theorem~A outside characteristic
two. Corollary~\ref{cor:away-from-two-basis} is also Theorem~B,
completing Part~\ref{part:graded-form}.

\clearpage
\part{Deformations in characteristic two}
\label{part:mesh-deformations}

In this part we assume $\charac k=2$. Viewing $A$ as a filtered
deformation of its standard form $A_0$ whose corrections strictly increase degree, we show that first-order
deformation classes of $A_0$ embed into the mesh cokernels on the
$\tau$-periodic components of $\Gamma_A$, and we reduce Theorem~A to the
construction of homogeneous Hochschild two-cocycles supported on zero
products (Proposition~\ref{prop:family-criterion}).

\section{Mesh cokernels and deformation of module categories}
\label{sec:positive-deformations}

We retain the graded category $\C=\gr_\JJ\ind(\modu A)$ and its standard
form $A_0$. We describe the mesh cokernels in characteristic two and
illustrate positive filtered deformations by a nonstandard algebra. We then prove
the extension bounds needed to lift graded $A_0$-modules and morphisms to
first-order deformations of $A_0$. These lifts will relate the Hochschild cohomology
classes represented by degree-raising two-cocycles to the mesh cokernels in Section~\ref{sec:weights-and-parameters}.

\subsection{Mesh cokernels in characteristic two}

By Proposition~\ref{prop:periodic-localization}, the cokernel of the mesh
derivative $D_m(\C)$ splits as the direct sum of the cokernels on the
periodic components of $\Gamma_A$. In
Appendix~\ref{app:characteristic-two-calculations} we evaluate these
cokernels on the tree models of Proposition~\ref{prop:periodic-tree-model}:
every type-$A$ periodic component has zero cokernel, while each remaining
periodic component has at most a one-dimensional cokernel concentrated in a
single degree. For a scalar mesh category $C=C(Q,c)$, we call a periodic
component of $Q$ containing at least one arrow \emph{residual} if
$\bigoplus_{m\geq2}\operatorname{coker}D_m(C)$ has a nonzero class supported
on that component, and we let $I$ index the residual components.

\begin{proposition}
\label{prop:residual-correction-spaces}
Let $C=C(Q,c)$ be a finite-dimensional scalar mesh category on a finite
translation quiver $Q$ with at most one arrow between each ordered pair of
vertices. Assume that $\charac k=2$ and that $C$ satisfies the brick
hypothesis of Subsection~\ref{subsec:brick-hypothesis}.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item The $i$th residual component ($i\in I$) is isomorphic to
$\Z\Delta/\langle\tau^{s_i}\rho\rangle$, where $\Delta$ is a Dynkin tree of
type $D$ or $E$ and $s_i\geq1$, as in
Proposition~\ref{prop:periodic-tree-model}(2).
\item For each $i\in I$, there exist a vertex $v_i$ of the $i$th residual
component and a path $p_i:\tau v_i\to v_i$ of length $d_i=2s_i+2$ such that,
viewing $p_i$ as an element of $V_{d_i}(C)$ supported in the summand $C_{d_i}(\tau v_i,v_i)$
and writing $[p_i]$ for its class in $\operatorname{coker}D_{d_i-1}(C)$, we
have
\[
 \bigoplus_{m\geq2}\operatorname{coker}D_m(C)
                      =\bigoplus_{i\in I}k[p_i].
\]
In particular, $d_i=2s_i+2$ is the unique path degree in which the $i$th
residual component has a nonzero cokernel class.
\end{enumerate}
\end{proposition}

By Lemma~\ref{lem:deletion-brick}, Proposition~\ref{prop:residual-correction-spaces}
applies directly to $C=\C$. In Section~\ref{sec:weights-and-parameters} we
will show that the mesh errors arising from positive filtered deformations of
$A_0$ embed into $\bigoplus_{i\in I}k[p_i]$ via the comparison map of
Proposition~\ref{prop:hochschild-mesh-restriction}.

\subsection{Positive deformations and a nonstandard example}

The preceding cokernels measure errors in mesh relations. To compare
these errors with changes in the algebra itself, we now study filtered
algebras whose leading multiplication is that of $A_0$. We first give an
example in which changing a zero product preserves a multiplicative basis;
we will then lift modules to such deformations to obtain the comparison
with mesh cokernels in Proposition~\ref{prop:hochschild-mesh-restriction}.

\begin{definition}
\label{def:positive-deformation}
A \emph{positive filtered deformation} of a finite-dimensional nonnegatively
graded algebra $\Lambda=\bigoplus_{d\geq0}\Lambda_d$ is an algebra $B$
equipped with a finite decreasing multiplicative filtration $F^\bullet B$
and a specified graded algebra isomorphism $\gr_F B\cong\Lambda$.
\end{definition}

In particular, the categorical radical filtration
$F^n A(x,y)=\JJ^n(P_y,P_x)$ of Section~\ref{sec:projective-rays} makes the
original algebra $A$ a positive filtered deformation of its standard form
$A_0$.

The following classical pair shows why a multiplicative basis can persist
in a nontrivial deformation.

\begin{example}[Riedtmann's example; {\cite[Sections~2.1, 2.3 and~7.6]{BongartzSurvey}}]
\label{ex:nonstandard-pair}
Let $\charac k=2$, and let $Q$ be the quiver with arrows
$a:1\to2$, $b:2\to1$, and a loop $q$ at $2$. Consider the family of algebras
\[
 B_t=kQ/(ba-q^2,\ ab-taqb,\ q^4)\qquad(t\in k),
\]
in which $B_0$ and $B_1$ form the classical representation-finite standard
and nonstandard pair. For every $t\in k$, the defining relations imply
$aq^2=taq^3$ and $q^2b=tq^3b$; since $q^4=0$, multiplying once more by $q$
gives $aq^3=q^3b=0$ and hence $aq^2=q^2b=0$. Thus $B_t$ is spanned by the ten
elements
\[
 e_1,e_2,\ q,q^2,q^3,\ a,aq,\ b,qb,\ w=aqb,
\]
whose nonzero products, apart from multiplication by the primitive
idempotents and powers of $q$, are
\[
 a q=aq,\quad q b=qb,\quad ba=q^2,\quad
 b(aq)=(qb)a=q^3,\quad a(qb)=(aq)b=w,\quad ab=tw.
\]
Direct inspection shows that this multiplication table is associative on the
ten formal basis vectors and satisfies the defining relations of $B_t$;
acting with this formal algebra on the sum of the two idempotents $e_1,e_2$
confirms that the ten elements are linearly independent in $B_t$. Assigning
degree one to $a,b,q$ makes $B_t$ a positive filtered deformation of $B_0$,
and at both $t=0$ and $t=1$ the shared basis is normed and multiplicative.

Although the product $ab=tw$ depends on $t$, its value lies in
$a(\rad B_t(2,2))b=kw$, so the ray product of $a$ and $b$ remains zero for
every $t\in k$ by Definition~\ref{def:ray-product}. The ray category of $B_t$
is therefore independent of $t$, and its linearization is $B_0$.

To see directly that $B_1\not\cong B_0$, observe that any isomorphism would
preserve the two primitive idempotents up to conjugation because the diagonal
corners have dimensions two and four. The images in $B_1$ of the generators
of $B_0$ would then have the form
\[
 a'=u a+v aq,\qquad b'=s b+zqb,\qquad
 q'=c q+d q^2+h q^3,\qquad usc\ne0.
\]
Since $(q')^2=c^2q^2$ in characteristic two, the relation $b'a'=(q')^2$
requires $su=c^2$ and $sv+zu=0$, which implies
\[
 a'b'=(us+uz+vs)w=usw\ne0,
\]
contradicting $ab=0$ in $B_0$. Thus modifying the zero product $ab$ changes
the isomorphism class of the algebra while preserving its ray category. The
linear coefficient of $t$ in the multiplication of $B_t$ is the Hochschild
two-cocycle sending $(a,b)$ to $w$ and all other basis pairs to zero;
Proposition~\ref{prop:hochschild-mesh-restriction} will pair each such
cohomology class with a mesh cokernel class.
\end{example}

\subsection{Degrees of extensions between normalized modules}
\label{subsec:ext-degrees}

To relate deformations of $A_0$ to the mesh cokernel classes $[p_i]$, we
lift its graded indecomposable modules and their morphisms to first-order
deformations. The obstruction to lifting a module action lies in
$\Ext^2$; once the actions are lifted, the obstruction to lifting a
morphism lies in $\Ext^1$. Lemma~\ref{lem:square-zero-selected-lifts}
gives the relative bar-complex calculation proving these assertions,
following the deformation theory of Gerstenhaber and Lowen
\cite{Gerstenhaber,Lowen}. We first establish the required degree bounds.

For graded right
$\Lambda$-modules $M$ and $N$, a homomorphism or extension has
\emph{internal degree} $t\in\Z$ if it is represented on a graded projective
resolution of $M$ by a cochain that shifts degrees by $+t$. Using the shift
convention $(N\langle a\rangle)_q=N_{q-a}$ (so that a degree-zero map
$M\langle a\rangle\to N\langle b\rangle$ has underlying internal degree
$a-b$), we have
\[
 \Ext^n_\Lambda(M,N)_t
   =\Ext^n_{\mathrm{gr}\text{-}\Lambda}(M,N\langle-t\rangle),
\]
where $\Ext_{\mathrm{gr}\text{-}\Lambda}$ is computed in the category of
graded right $\Lambda$-modules with degree-zero morphisms.

For $\Lambda=A_0$, enumerate the objects of $\C$ as $X_1,\ldots,X_h$, and
let $M_1,\ldots,M_h$ be the corresponding graded indecomposable right
$A_0$-modules obtained by projective evaluation, graded by
$(M_i)_d e_x=\C_d(P_x,X_i)$. We refer to $M_1,\ldots,M_h$ as the
\emph{degree-normalized} indecomposable $A_0$-modules; note that the
indecomposable projective $A_0$-modules $e_x A_0$ carry their natural
gradings under this normalization. Full faithfulness of projective
evaluation (Proposition~\ref{prop:projective-evaluation}(1)) immediately
gives
\begin{equation}
 \Hom_{A_0}(M_i,M_j)_r=0\quad(r<0),\qquad
 \Hom_{A_0}(M_i,M_j)_0=
 \begin{cases}k\cdot\id_{M_i},&\text{if }i=j,\\0,&\text{if }i\ne j.\end{cases}
 \label{eq:normalized-hom-degrees}
\end{equation}

The bound below includes internal degree zero. This case is used to lift
the modules over $\Z/4$ in Proposition~\ref{prop:fixed-integral-companion};
positive degrees suffice for filtered deformations over $k$.

\begin{lemma}
\label{lem:positive-ext-vanishing}
Let $A_0$ be the standard form of Construction~\ref{con:projective-algebra},
and let $M_1,\ldots,M_h$ be the degree-normalized indecomposable
$A_0$-modules defined above.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item Every finite-dimensional graded right $A_0$-module is isomorphic to a
direct sum of degree shifts of the modules $M_i$.
\item For all $i,j$ and all $n\geq1$,
\[
                 \Ext^n_{A_0}(M_i,M_j)_t=0\qquad\text{for all }t>-2n.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Let $X$ be a finite-dimensional graded right $A_0$-module that is
indecomposable as a graded module. Decomposing $X$ as an ungraded
$A_0$-module into copies of the indecomposable modules $M_i$, let
$p_a:X\to M_{i_a}$ and $j_a:M_{i_a}\to X$ be the projection and inclusion
maps of the summands, so that $1_X=\sum_a p_a j_a$ in path order. Passing to
the homogeneous component of degree zero gives
\[
                   1_X=\sum_{a,r}(p_a)_r(j_a)_{-r}
\]
in the local ring $\End_{\mathrm{gr}\text{-}A_0}(X)$. Some single term
$(p_a)_r(j_a)_{-r}$ is therefore invertible, exhibiting $X$ as a graded
direct summand of $M_{i_a}\langle-r\rangle$. Since $M_{i_a}$ is already
indecomposable as an ungraded module, $X\cong M_{i_a}\langle-r\rangle$,
proving (1).

We prove (2) first for $n=1$. The vanishing is trivial if $M_i$ is
projective. If $X_i$ is nonprojective, Proposition~\ref{prop:graded-realization}(1)
and Lemma~\ref{lem:mesh-simple-tops} provide an exact sequence of
representable functors
\[
 0\longrightarrow\C(-,\tau X_i)\longrightarrow
 \bigoplus_{Y\to X_i}\C(-,Y)\longrightarrow\C(-,X_i)
\]
whose cokernel is the simple functor $\C_0(-,X_i)$. Restricting these
functors to the projective objects $P_x$ annihilates the simple cokernel
(since $X_i$ is nonprojective) and yields a short exact sequence of graded
$A_0$-modules with degree-one maps. By Corollary~\ref{cor:same-ar-quiver},
this is the almost split sequence ending at $M_i$. Inserting degree shifts
so that its maps become homogeneous of degree zero gives
\[
 0\longrightarrow M_{\tau i}\langle2\rangle\longrightarrow
 \bigoplus_{Y\to X_i}M_Y\langle1\rangle\longrightarrow M_i
 \longrightarrow0.
\]
Now suppose for a contradiction that
$0\to M_j\langle-t\rangle\to E\xrightarrow{v}M_i\to0$ is a nonsplit graded
extension with $t>-2$. It remains nonsplit as an ungraded sequence (since any
ungraded section would have a degree-zero component that is a graded
section). By the lifting property of the right almost split map, $v$ factors
through $\bigoplus_{Y\to X_i}M_Y\langle1\rangle\to M_i$, and taking the
degree-zero component produces a graded factorization. The induced graded
map on kernels $M_j\langle-t\rangle\to M_{\tau i}\langle2\rangle$ has
underlying internal degree $-t-2<0$ and therefore vanishes by
\eqref{eq:normalized-hom-degrees}. Consequently, the factorization descends
to a section of the almost split sequence ending at $M_i$, a contradiction.
Thus $\Ext^1_{A_0}(M_i,M_j)_t=0$ for all $t>-2$.

For $n\geq2$, observe that in a minimal graded projective presentation of a
nonprojective module $M_i$, every projective summand $P\langle a\rangle$ of
the projective cover has $a\geq1$ because its nonzero map to $M_i$ lies in
positive degree; similarly, every indecomposable summand $Z\langle b\rangle$
of the first syzygy $\Omega^1 M_i$ maps into $P\langle a\rangle$ via a
radical morphism of positive degree, so $b-a\geq1$ and hence $b\geq2$. By
induction on $r$, every indecomposable summand of the $r$th syzygy
$\Omega^r M_i$ has the form $Z\langle b\rangle$ with $b\geq 2r$. Dimension
shifting then gives
\[
 \Ext^n_{A_0}(M_i,M_j)_t
 =\Ext^1_{A_0}(\Omega^{n-1}M_i,M_j)_t=0
 \qquad\text{for all }t>-2n,
\]
because each indecomposable summand $Z\langle b\rangle$ of
$\Omega^{n-1}M_i$ has $b\geq 2(n-1)$ and thus contributes
$\Ext^1_{A_0}(Z,M_j)_{t+b}=0$ since $t+b>-2$.
\end{proof}

\subsection{Lifting actions and morphisms}

Before lifting modules to a positive filtered deformation $B$, we choose a
semisimple subalgebra of $B$ lifting $B/F^1B$ and split its filtration
as bimodules over that subalgebra.

For an algebra $\Lambda$ over a commutative ring $R$ and a unital subalgebra
$S\subseteq\Lambda$, the space of \emph{normalized $S$-relative Hochschild
$n$-cochains} ($n\geq1$) is
\begin{equation}
 C^n_S(\Lambda,\Lambda)
   =\Hom_{S\text{-}S}\bigl((\Lambda/S)^{\otimes_S n},\Lambda\bigr),
 \label{eq:normalized-relative-cochains}
\end{equation}
with $C^0_S(\Lambda,\Lambda)=\{a\in\Lambda:as=sa\text{ for all }s\in S\}$
in degree zero and the standard Hochschild differential (in particular,
$(df)(a,b)=af(b)-f(ab)+f(a)b$ for a $1$-cochain $f$). Viewed as an
$R$-multilinear map on $\Lambda^n$, a normalized $S$-relative $n$-cochain is
$S$-bilinear in the outer variables, $S$-balanced across each adjacent pair
of inputs, and vanishes whenever any input belongs to $S$. We will use these
cochains over fields and over $\Z/4$.
For a graded algebra, an $n$-cochain has internal degree $q$ if it sends
inputs of degrees $d_1,\ldots,d_n$ to degree $d_1+\cdots+d_n+q$.
The differential preserves internal degree; we write
$\HH^2(\Lambda)_{>0}=\bigoplus_{q>0}\HH^2(\Lambda)_q$ for its positive part.

\begin{lemma}
\label{lem:split-positive-deformation}
Let $k$ be a field, let $\Lambda=\bigoplus_{d\geq0}\Lambda_d$ be a
finite-dimensional nonnegatively graded $k$-algebra whose degree-zero part
$S=\Lambda_0$ is split semisimple, and let $B$ be a positive filtered
deformation of $\Lambda$. Then $S$ lifts to a unital subalgebra of $B$, and
the filtration $F^\bullet B$ splits as a filtration of $S$-bimodules. Under
the resulting filtered $S$-bimodule identification $B\cong\Lambda$ (inducing
the given identification $\gr_F B=\Lambda$), the multiplication of $B$ takes
the form $\mu_0+\sum_{q>0}\mu_q$, where $\mu_0$ is the multiplication of
$\Lambda$ and each $\mu_q\in C^2_S(\Lambda,\Lambda)$ is a normalized
$S$-relative $2$-cochain raising internal degree by $q$.
\end{lemma}
\begin{proof}
Since $\mathfrak n=F^1B$ is a nilpotent ideal with $B/\mathfrak n=S$, we can
lift the diagonal matrix units of $S$ to orthogonal idempotents $p_i\in B$
within each simple block. Lifting the matrix units $E_{i1}$ and
$E_{1i}$ of a given block to elements $u_i\in p_iBp_1$ and $v_i\in p_1Bp_i$
and replacing $v_i$ by $(v_i u_i)^{-1}v_i$, we obtain $v_i u_i=p_1$; then
$p_i-u_i v_i$ is a nilpotent idempotent in $p_iBp_i$ and therefore vanishes,
so the products $u_i v_j$ form a complete system of matrix units defining a
unital subalgebra $S\subseteq B$.

Because $S\otimes_k S^{\op}$ is semisimple, the filtration $F^\bullet B$
splits as a filtration of $S$-bimodules with this lifted copy of $S$ in degree
zero. Under the resulting filtered $S$-bimodule identification $B\cong\Lambda$,
the degree-zero component of the multiplication of $B$ is $\mu_0$, and each
higher-degree component $\mu_q$ is $S$-bilinear and vanishes whenever either
input belongs to $S$, so $\mu_q\in C^2_S(\Lambda,\Lambda)_q$.
\end{proof}

We now lift modules and morphisms over $R[\varepsilon]/(\varepsilon^2)$.
These first-order lifts are used in Sections~\ref{sec:weights-and-parameters}
and~\ref{sec:integral-deformations}. For modules $M,N$ that are free over
$R$, the normalized relative bar complex has cochains
\[
 C^n_S(M,N)=\Hom_S(M\otimes_S(\Lambda/S)^{\otimes_S n},N).
\]
Here $\Hom_S$ means right $S$-linear maps. When $S=R^n$ and the vertex
components of $M$ and $\Lambda/S$ are free over $R$, the bar resolution
has projective terms and computes $\Ext^n_\Lambda(M,N)$.

\begin{lemma}
\label{lem:square-zero-selected-lifts}
Let $R$ be a field or $\Z/4$, let $\Lambda$ be a nonnegatively graded
$R$-algebra whose underlying $R$-module is finitely generated and free,
with $\Lambda_0=S=R^n$, and let
$M_1,\ldots,M_h$ be finitely generated graded right $\Lambda$-modules that
are free over $R$. Suppose that each graded module $\Hom_\Lambda(M_i,M_j)$ is
free over $R$ and concentrated in nonnegative degrees, and that
\[
 \Ext^2_\Lambda(M_i,M_i)_t=0,\qquad
 \Ext^1_\Lambda(M_i,M_j)_t=0\qquad\text{for all }i,j\text{ and all }t>0.
\]
Let $\mu\in C^2_S(\Lambda,\Lambda)$ be a normalized $S$-relative Hochschild
$2$-cocycle of internal degree $q>0$, and form the graded first-order
deformation
$\Lambda_\mu=(\Lambda\otimes_R R[\varepsilon]/(\varepsilon^2),m+\varepsilon\mu)$
where $m$ denotes the multiplication of $\Lambda$ and
$\deg\varepsilon=-q$. Then:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item Each $M_i$ lifts to a graded right $\Lambda_\mu$-module $M_i^\mu$ free
over $R[\varepsilon]/(\varepsilon^2)$ (taking $M_i^\mu=e_x\Lambda_\mu$ when
$M_i=e_x\Lambda$), uniquely up to a degree-zero $\Lambda_\mu$-module
isomorphism reducing to the identity modulo $\varepsilon$.
\item Every homogeneous $\Lambda$-linear map $f:M_i\to M_j$ lifts to a
homogeneous $\Lambda_\mu$-linear map $M_i^\mu\to M_j^\mu$ of the same degree,
and for any homogeneous $R$-basis of $\Hom_\Lambda(M_i,M_j)$, any chosen
homogeneous lifts form an $R[\varepsilon]/(\varepsilon^2)$-basis of
$\Hom_{\Lambda_\mu}(M_i^\mu,M_j^\mu)$.
\item If $\Lambda$ and the $M_i$ carry a compatible grading by an abelian
group $L$ and $\mu$ is homogeneous of $L$-degree $\chi$, then assigning
$\varepsilon$ the $L$-degree $-\chi$ allows all module and morphism lifts to
be chosen homogeneous for the $L$-grading as well.
\end{enumerate}
\end{lemma}
\begin{proof}
Because the vertex components of $\Lambda$ and $M_i$ are direct summands of
finitely generated free $R$-modules, they are projective over $R$, so the
normalized $S$-relative bar resolution of $M_i$ consists of graded projective
$\Lambda$-modules and computes $\Ext^\bullet_\Lambda(M_i,M_j)$ over $R$ (including
when $R=\Z/4$). Writing a candidate lifted action on
$M_i\otimes_R R[\varepsilon]/(\varepsilon^2)$ as
$m\cdot a=ma+\varepsilon\nu_i(m,a)$ with $\nu_i\in C^1_S(M_i,M_i)_q$, the
associativity condition modulo $\varepsilon^2$ is
\[
 \nu_i(ma,b)-\nu_i(m,ab)+\nu_i(m,a)b=m\mu(a,b).
\]
Since $d\mu=0$, the right-hand side is a relative bar $2$-cocycle of internal
degree $q>0$, so the vanishing of $\Ext^2_\Lambda(M_i,M_i)_q$ guarantees the
existence of $\nu_i$. The difference of any two solutions is a relative bar
$1$-cocycle of degree $q$, which by $\Ext^1_\Lambda(M_i,M_i)_q=0$ is the
coboundary of a degree-$q$ endomorphism $h$ of $M_i$, so the two lifts are
identified by the automorphism $1+\varepsilon h$. This proves (1).

Similarly, a homogeneous map $f:M_i\to M_j$ of degree $r\geq0$ lifts to a
$\Lambda_\mu$-linear map $f+\varepsilon g$ if and only if
\[
 g(ma)-g(m)a=\nu_j(f(m),a)-f(\nu_i(m,a)).
\]
The right-hand side is a relative bar $1$-cocycle of internal degree
$r+q>0$, so the vanishing of $\Ext^1_\Lambda(M_i,M_j)_{r+q}$ provides the correction $g$.
Let $F_1,\ldots,F_s$ be homogeneous lifts of a homogeneous $R$-basis
$f_1,\ldots,f_s$ of $\Hom_\Lambda(M_i,M_j)$. Given any lifted morphism
$\Phi\in\Hom_{\Lambda_\mu}(M_i^\mu,M_j^\mu)$, its reduction modulo
$\varepsilon$ is a $\Lambda$-linear map $\sum_l a_lf_l$, so the difference
$\Phi-\sum_l a_lF_l$ has the form $\varepsilon H$ for an $R$-linear map
$H:M_i\to M_j$ that is $\Lambda$-linear because $\varepsilon^2=0$. Expanding
$H=\sum_l b_lf_l$ and using $\varepsilon F_l=\varepsilon f_l$ gives
$\Phi=\sum_l(a_l+\varepsilon b_l)F_l$, so $F_1,\ldots,F_s$ span
$\Hom_{\Lambda_\mu}(M_i^\mu,M_j^\mu)$. Moreover, if
$\sum_l(a_l+\varepsilon b_l)F_l=0$, reducing modulo $\varepsilon$ yields
$a_l=0$ for all $l$, and comparing the $\varepsilon$-coefficients of the
remaining equality $\varepsilon\sum_l b_lf_l=0$ between free
$R[\varepsilon]/(\varepsilon^2)$-modules yields $b_l=0$ for all $l$. This
proves (2), and projecting any bar-complex solution onto its homogeneous
component of the required $L$-degree gives (3).
\end{proof}

\section{Residual characters and the criterion for recovering the algebra}
\label{sec:weights-and-parameters}

We continue under the assumption $\charac k=2$, with $A_0=k[\mathcal P]$ ($\mathcal P=\ray A_0$)
and $\C=\gr_\JJ\ind(\modu A)\simeq\ind(\modu A_0)$. In this section we compute
the universal group of additive weights on the ray category $\mathcal P$, extend
these weights to the arrows of $\C$ so that every mesh relation is
homogeneous, and use the first-order module
lifting of Section~\ref{sec:positive-deformations} to embed the
positive-degree Hochschild cohomology $\HH^2(A_0)_{>0}$ into the mesh
cokernel $\bigoplus_{m\geq2}\operatorname{coker}D_m(\C)$. The
weight lattice $L=W(\mathcal P)$ separates the cohomology classes attached to
distinct residual components even when they share the same categorical
degree.

By Lemma~\ref{lem:unit-mesh-coefficients}, we assume from now on that
all mesh coefficients of $\C$ equal one. The same quiver and
unit-coefficient relations define an $\F_2$-linear category
$\mathcal C^{(2)}$ with $k\otimes_{\F_2}\mathcal C^{(2)}\cong\C$;
we use it in Section~\ref{sec:integral-deformations}.

\subsection{The weight group of a ray category}

We now establish an integral counterpart of the scalar weight trivialization
of Lemma~\ref{lem:scalar-object-values}. This result holds in arbitrary
characteristic (compare the fundamental-group and coefficient analysis in
Bretscher and Gabriel \cite[Sections~2.11--2.12]{BretscherGabriel}) and will
also be used in Part~\ref{part:characteristic-two} to lift modulo-two
weights on smaller weighted multiplication tables.

\begin{definition}
\label{def:scalar-weight-group}
For any finite category $\mathcal R$ with zero morphisms, its \emph{weight group} is the abelian
group
\[
 W(\mathcal R)=\Z\langle[r]:r\ne0,1\rangle/
       \langle[rs]-[r]-[s]:rs\ne0\rangle,
\]
where the classes of identity morphisms are set to zero. Thus homomorphisms
$W(\mathcal R)\to M$ into an abelian group $M$ correspond bijectively to additive
weights on the nonzero morphisms of $\mathcal R$ (and, for $M=k^*$ written
multiplicatively, $\Hom(W(\mathcal R),k^*)$ is the group of scalar
weights $a(rs)=a(r)a(s)$ for $rs\ne0$).
\end{definition}

\begin{proposition}
\label{prop:integral-ray-weights}
Let $A_0=k[\mathcal P]$ ($\mathcal P=\ray A_0$) for a connected basic representation-finite
algebra $A$ with $n$ primitive idempotents, let $G=\pi_1(K)$ be the free deck
group of Subsection~\ref{subsec:universal-cover}, and let $\mathcal L$ be the
category of lifted projectives. Let
$I_{\mathcal L}\subset\Z^{(\operatorname{ob}\mathcal L)}$ denote the subgroup
of formal integer combinations of objects of $\mathcal L$ whose coefficients
sum to zero. Write $\mathbf e_x$ for the formal basis vector at $x$.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item Sending the nonzero morphism line $\mathcal L(x,y)$ to the difference
$\mathbf e_y-\mathbf e_x\in I_{\mathcal L}$ induces an isomorphism
$W(\mathcal P)\cong(I_{\mathcal L})_G$ with the group of $G$-coinvariants of
$I_{\mathcal L}$. Under this identification, the coinvariant class
$\theta_g=[\mathbf e_{gx}-\mathbf e_x]$ is independent of $x\in\operatorname{ob}\mathcal L$,
and the map $g\mapsto\theta_g$ embeds the abelianization $G_{\mathrm{ab}}$
as a direct summand of $W(\mathcal P)$ with free complement $\Z^{n-1}$:
\[
                       W(\mathcal P)\cong\Z^{n-1}\oplus G_{\mathrm{ab}}.
\]
In particular, since $G=\pi_1(K)$ is finitely generated, $W(\mathcal P)$ is a free
abelian group of finite rank.
\item Every additive weight on $\mathcal L$ with values in an abelian group
is a difference of object values.
\end{enumerate}
\end{proposition}
\begin{proof}
For a thin category $T$, finite or infinite, use the presentation of
Definition~\ref{def:scalar-weight-group} on its nonzero morphism lines to
define $W(T)$. First let $T$ be finite, directed and representation-finite.
If $s$ is a source of $T$ and
$T'=T\setminus\{s\}$, let $R$ be the representation-finite poset incidence
category obtained from $T'$ and $\rad T(s,-)$ as in
Lemma~\ref{lem:source-basis-extension}. Because the tautological weight
$r\mapsto[r]\in W(T')$ is additive on $R$, Lemma~\ref{lem:poset-weights}
provides elements $u_y\in W(T')$ for $y\in R$, normalized to $u_{y_D}=0$ at a
chosen base object $y_D$ in each connected component $D\in\pi_0(R)$, such
that $[b_{yz}]=u_z-u_y$ for every nonzero product $f_yb_{yz}=f_z$, where
$f_y$ denotes the nonzero morphism line $T(s,y)$. Since
the relations in $W(T)$ involving the new generators $[f_y]$ are precisely
$[f_y]+[b_{yz}]=[f_z]$, substituting $[f_y]=\mathbf u_D+u_y$, with one new generator
$\mathbf u_D$ for each component $D$, gives a direct-sum
decomposition
\[
 W(T)\cong W(T')\oplus\Z^{\pi_0(R)},
\]
and the dual decomposition holds when adjoining a sink. Passing to the direct
limit along the finite or countably infinite exhaustion $(\mathcal L_m)$
of Lemma~\ref{lem:cover-exhaustion} shows that $W(\mathcal L)$ is a free
abelian group.

Now consider the $G$-equivariant homomorphism
$\partial:W(\mathcal L)\to I_{\mathcal L}$ sending $[r:x\to y]$ to
$\mathbf e_y-\mathbf e_x$. Because $\mathcal L$ is connected, $\partial$ is surjective. We
claim that $\partial$ is also injective. Since $W(\mathcal L)$ is free
abelian and $k^*$ is infinite (so for any nonzero integer $m$ there exists
$a\in k^*$ with $a^m\ne1$), any nonzero element
$z\in\ker\partial$ would be detected by some group homomorphism
$\varphi:W(\mathcal L)\to k^*$; however, by
Lemma~\ref{lem:scalar-object-values}, every scalar weight
$\varphi\in\Hom(W(\mathcal L),k^*)=\operatorname{Scal}(\mathcal L)$ has the
form $\varphi([r:x\to y])=\zeta_y/\zeta_x$ and therefore factors through
$\partial$, forcing $\varphi(z)=1$. Thus $\partial:W(\mathcal L)\xrightarrow{\sim}I_{\mathcal L}$
is a $G$-equivariant isomorphism, which immediately implies (2).

Because the nonzero rays of $\mathcal P$ and their nonzero products are the $G$-orbits
of the nonzero morphism lines of $\mathcal L$ and their nonzero products,
$W(\mathcal P)$ is the group of $G$-coinvariants $W(\mathcal L)_G\cong(I_{\mathcal L})_G$.
Fix reference lifts $x_0,x_1,\ldots,x_{n-1}\in\operatorname{ob}\mathcal L$ of
the $n$ projective vertices of $A_0$. In $(I_{\mathcal L})_G$, the relation
$\mathbf e_{gy}-\mathbf e_x=(\mathbf e_{gy}-\mathbf e_{gx})+(\mathbf e_{gx}-\mathbf e_x)\equiv(\mathbf e_y-\mathbf e_x)+(\mathbf e_{gx}-\mathbf e_x)$ shows
that $\theta_g=[\mathbf e_{gx}-\mathbf e_x]$ is independent of $x$ and satisfies
$\theta_{gh}=\theta_g+\theta_h$. Thus $(I_{\mathcal L})_G$ is generated by
the classes $z_v=[\mathbf e_{x_v}-\mathbf e_{x_0}]$ ($1\leq v\leq n-1$) and $\theta_g$
($g\in G$), and the homomorphism $(I_{\mathcal L})_G\to\Z^{n-1}\oplus G_{\mathrm{ab}}$
induced by sending the object $gx_v$ to $(\mathbf e_v,[g])$, where $\mathbf e_1,\ldots,\mathbf e_{n-1}$
are the standard basis vectors of $\Z^{n-1}$ and $\mathbf e_0=0$, provides
the inverse isomorphism, proving (1).
\end{proof}

\subsection{Integer weights on rays and meshes}

We use integer weights on $\mathcal P$ and on $\C$ to refine the categorical grading
and separate first-order deformations attached to different periodic
components.

\begin{definition}
\label{def:integer-weights}
Let $A_0=k[\mathcal P]$ ($\mathcal P=\ray A_0$) and $\C=\gr_\JJ\ind(\modu A)$.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item An \emph{integer ray weight} is a function $h:\mathcal P\setminus\{0\}\to\Z$
that vanishes on identity rays and satisfies $h(rs)=h(r)+h(s)$ whenever
$rs\ne0$. We write $H_{\Z}=\Hom_{\Z}(W(\mathcal P),\Z)$ for the group of integer ray
weights, set $L=W(\mathcal P)$ (called the \emph{weight lattice} of $A_0$), and write
$\ell(r)=[r]\in L$ for the weight class of a nonzero ray $r\in \mathcal P$.
\item An \emph{integer mesh weight} on $\C$ is a pair $(w,\nu)$ assigning an
integer $w(a)\in\Z$ to each arrow $a$ of $\Gamma_A$ and an integer
$\nu_v\in\Z$ to each nonprojective vertex $v$ of $\Gamma_A$ such that
\[
                   w(\sigma a)+w(a)=\nu_v\qquad\text{for every arrow }a:u\to v.
\]
We write $H^{\mathrm{mesh}}_{\Z}$ for the abelian group of integer mesh
weights on $\C$.
\end{enumerate}
\end{definition}
An integer mesh weight is precisely a closed integer edge weight on $K$:
assign $w(a)$ to each arrow edge and $\nu_v$ to the translation edge $t_v$.
The closedness condition around its mesh triangles is the equality in
Definition~\ref{def:integer-weights}(2).

Note that the categorical degree function $\deg_\JJ$ of Lemma~\ref{lem:ray-degree}
is an element of $H_{\Z}$. Because $L=W(\mathcal P)$ is free abelian of finite rank by
Proposition~\ref{prop:integral-ray-weights}(1), biduality identifies $L$
with $\Hom_{\Z}(H_{\Z},\Z)$ via $\chi(h)=h(\chi)$ for $\chi\in L$ and
$h\in H_{\Z}$. We call elements of $L$ \emph{characters} with respect
to this identification. The algebra $A_0=k[\mathcal P]$ is naturally $L$-graded by placing each
ray $r\in \mathcal P$ in degree $\ell(r)\in L$; a Hochschild $2$-cochain sending a
pair of rays $(r,s)$ to a multiple of $u$ shifts $L$-degree by
$\ell(u)-\ell(r)-\ell(s)\in L$. Thus the $L$-grading refines the categorical
degree $\deg_\JJ$: evaluating a character on $\deg_\JJ\in H_\Z$ recovers its
categorical radical length, whereas evaluating on any $h\in H_\Z$ yields the
corresponding integer ray weight. For a cochain, \emph{internal degree}
refers to the shift in categorical degree and \emph{$L$-weight} to the shift
in $L$-degree. As the next lemma shows, integer mesh weights extend these
gradings compatibly to all of $\C$.

\begin{lemma}
\label{lem:integer-weight-lifting}
For $A_0=k[\mathcal P]$ and $\C=\gr_\JJ\ind(\modu A)$, assigning to each path in $\C$ the
sum of the weights of its arrows under a mesh weight $w\in H^{\mathrm{mesh}}_{\Z}$
induces a well-defined grading on $\C$ and restricts on the projective
corners to an integer ray weight in $H_{\Z}$. This restriction fits into a
short exact sequence of abelian groups
\[
 0\longrightarrow
 \{(\zeta_X)\in\Z^{\operatorname{ob}\C}:\zeta_P=0
                         \text{ for all projective }P\}
 \longrightarrow H^{\mathrm{mesh}}_{\Z}\longrightarrow H_{\Z}
 \longrightarrow0,
\]
where the left-hand map sends a tuple $(\zeta_X)$ to the coboundary mesh
weight $w(a)=\zeta_{\operatorname{target}(a)}-\zeta_{\operatorname{source}(a)}$
and $\nu_v=\zeta_v-\zeta_{\tau v}$.
\end{lemma}
\begin{proof}
For any $w\in H^{\mathrm{mesh}}_{\Z}$, every term $(\sigma a)a$ of the mesh
relation at a nonprojective vertex $v$ has total weight $\nu_v$, so the mesh
ideal of $\C$ is homogeneous with respect to path weight. Because each
nonzero homogeneous component $A_0(x,y)_d=\C_d(P_y,P_x)$ is one-dimensional
by Lemma~\ref{lem:ray-degree}, all paths representing a given ray $r\in \mathcal P$
have the same $w$-weight, and Proposition~\ref{prop:projective-ray-product}(2)
shows that this weight is additive on nonzero ray products. Thus restriction
defines a homomorphism $H^{\mathrm{mesh}}_{\Z}\to H_{\Z}$.

To see that restriction is surjective, pull any $h\in H_{\Z}$ back to an
additive weight on the category $\mathcal L$ of lifted projectives. By
Proposition~\ref{prop:integral-ray-weights}(2), there exist integers $b_x$
for $x\in\operatorname{ob}\mathcal L$ such that $h(r)=b_y-b_x$ for every
nonzero morphism $r\in\mathcal L(x,y)$, and by $G$-invariance the difference
$\gamma(g)=b_x-b_{gx}$ is independent of $x\in\operatorname{ob}\mathcal L$
and homomorphic in $g\in G$. On the lifted projective vertices of
$\widetilde\C$, set $\zeta_{P_x}=-b_x$ (the sign change reflecting that
$\mathcal L$ is the opposite category), and extend $\zeta$ to all vertices of
$\widetilde\C$ by choosing arbitrary integers on one representative of each
$G$-orbit of nonprojective vertices and setting
$\zeta_{g\widetilde X}=\zeta_{\widetilde X}+\gamma(g)$. Then the differences
of $\zeta$ along lifted arrows and translation edges are $G$-invariant and
therefore descend to an integer mesh weight on $\C$ whose restriction to $\mathcal P$
is $\zeta_{P_x}-\zeta_{P_y}=b_y-b_x=h(r)$.

Finally, if $w\in H^{\mathrm{mesh}}_{\Z}$ restricts to zero on $\mathcal P$, pull $w$
back to a closed integer edge weight on the simply connected complex
$\widetilde K$ to write $w$ as the difference of vertex integers
$\zeta_{\widetilde X}$. Because $w$ vanishes on all morphisms between lifted
projectives and $\mathcal L$ is connected, $\zeta$ is constant on all lifted
projective vertices; subtracting this constant makes $\zeta_{P_x}=0$ for all
$x$. Since $\zeta_{g\widetilde X}-\zeta_{\widetilde X}$ is independent of
$\widetilde X$ and vanishes on lifted projectives, $\zeta$ is $G$-invariant
and descends to a vertex assignment $(\zeta_X)$ on $\C$ vanishing at the
projective vertices. Because every connected component of $\Gamma_A$ contains
at least one projective vertex, this coboundary map is injective.
\end{proof}

For each residual component $i\in I$ and its representative path
$p_i:\tau v_i\to v_i$ of length $d_i=2s_i+2$ from
Proposition~\ref{prop:residual-correction-spaces}(2), define the linear
functional $\chi_i$ on $H^{\mathrm{mesh}}_{\Z}$ by
\begin{equation}
 \chi_i(w)=w(p_i)-\nu_{v_i}.
 \label{eq:parameter-character}
\end{equation}
Because $p_i$ and every term of the mesh relation at $v_i$ share the same
endpoints $\tau v_i$ and $v_i$, any vertex coboundary $(\zeta_X)$ shifts
$w(p_i)$ and $\nu_{v_i}$ by the same amount $\zeta_{v_i}-\zeta_{\tau v_i}$.
By Lemma~\ref{lem:integer-weight-lifting}, $\chi_i(w)$ therefore depends only
on the restricted ray weight in $H_{\Z}$ and defines an element
$\chi_i\in\Hom_{\Z}(H_{\Z},\Z)=L$, which we call the \emph{residual
character} of the $i$th residual component.

More generally, each mesh weight $w\in H^{\mathrm{mesh}}_{\Z}$ grades
$V_{m+1}(\C)$ by assigning weight $w(p)-\nu_v$ to a path $p:\tau v\to v$ in
the summand $\C_{m+1}(\tau v,v)$, and grades $U_m(\C)$ by assigning weight $w(p)-w(a)$ to a path $p$
parallel to an arrow $a$. The mesh derivative $D_m$ of
\eqref{eq:mesh-derivative} preserves this grading, so
$\operatorname{coker}D_m(\C)$ becomes an $L$-graded space in which the line
$k[p_i]$ is homogeneous of $L$-degree $\chi_i$ (and of positive internal
degree $\chi_i(\deg_\JJ)=d_i-2=2s_i>0$).

To construct weights that distinguish the residual components, we first
extend closed edge weights from the periodic subcomplexes of $K$.

\begin{lemma}
\label{lem:periodic-weight-extension}
Every closed edge weight on the union of the periodic subcomplexes of $K$
extends to a closed edge weight on $K$.
\end{lemma}
\begin{proof}
As in the first paragraph of the proof of Lemma~\ref{lem:mesh-walk-free}, we
may collapse all triangles outside the periodic subcomplexes one by one along
finite $\sigma$-chains. Assign weight zero to all nonperiodic edges that
remain after these collapses, and then restore the collapsed triangles in
reverse order: since each restored triangle has a unique free edge that was
removed at that step, its weight is uniquely determined by requiring the
boundary sum around the triangle to vanish. This extends the given periodic
weight to a closed edge weight on all of $K$.
\end{proof}

The residual characters are integrally independent: more precisely, they
extend to a basis of the weight lattice.

\begin{proposition}
\label{prop:primitive-parameter-characters}
Assume $\charac k=2$. In the weight lattice $L=W(\mathcal P)$ of
Definition~\ref{def:integer-weights}, the residual characters
$\{\chi_i\}_{i\in I}$ defined by \eqref{eq:parameter-character} extend to a
$\Z$-basis of $L$.
\end{proposition}
\begin{proof}
For each $i\in I$, identify the $i$th residual component with
$\Z\Delta/\langle\tau^{s_i}\rho\rangle$ as in
Proposition~\ref{prop:residual-correction-spaces}(1), with $\Delta$ oriented
away from the root fixed by $\rho$. On the vertices $(x,j)$ of $\Z\Delta$,
set
\[
                   F_i(x,j)=\left\lfloor j/s_i\right\rfloor,
\]
and assign to every arrow and translation edge of $\Z\Delta$ the difference
of $F_i$ between its target and source. Because the deck generator
$(x,j)\mapsto(\rho x,j-s_i)$ subtracts $1$ from $F_i$ at every vertex, these
edge differences are invariant under $\langle\tau^{s_i}\rho\rangle$ and
descend to a closed integer edge weight on the $i$th residual component.
Assigning weight zero to all other periodic components of $\Gamma_A$ and
extending to a closed edge weight on the entire mesh complex $K$ via
Lemma~\ref{lem:periodic-weight-extension} produces an integer mesh weight
$w_i\in H^{\mathrm{mesh}}_{\Z}$ on $\C$; let $h_i\in H_{\Z}=\Hom_{\Z}(L,\Z)$
be its restriction to $\mathcal P$.

Lift the path $p_i:\tau v_i\to v_i$ of length $2s_i+2$ to $\Z\Delta$ starting
at a vertex $(x,r)$ over $\tau v_i$. Its endpoint has the form
$(\rho^m x,r+1-ms_i)$ for some $m\in\Z$ and lies at the same distance from
the root of $\Delta$ as $x$. Since outward arrows in $\Z\Delta$ preserve the
second coordinate while inward arrows increase it by $1$, the path $p_i$ of
length $2s_i+2$ traverses an equal number $s_i+1$ of outward and inward
arrows and therefore ends at second coordinate $r+s_i+1$. Subtracting the
weight of the translation edge $t_{v_i}$ from $(x,r)$ to $(x,r+1)$ gives
\[
 h_i(\chi_i)=\chi_i(w_i)
 =\left\lfloor\frac{r+s_i+1}{s_i}\right\rfloor
       -\left\lfloor\frac{r+1}{s_i}\right\rfloor=1,
\]
whereas $h_i(\chi_j)=\chi_j(w_i)=0$ for $j\ne i$ because $w_i$ vanishes on
the $j$th periodic component. Consequently, the homomorphism
$(h_i)_{i\in I}:L\to\Z^I$ is a split surjection with section sending the
$i$th standard basis vector to $\chi_i$, so
$L=\bigoplus_{i\in I}\Z\chi_i\oplus\ker(h_i)_{i\in I}$. Since $\ker(h_i)_{i\in I}$
is a subgroup of the finitely generated free abelian group $L$, it is free
abelian, and any $\Z$-basis of it completes $\{\chi_i\}_{i\in I}$ to a
$\Z$-basis of $L$.
\end{proof}

\subsection{Hochschild cohomology and first-order mesh deformations}
\label{subsec:hochschild-restriction}

We now relate the Hochschild cohomology of $A_0$ to the mesh derivative
cokernel by lifting the degree-normalized indecomposable $A_0$-modules to
first-order deformations of $A_0$ over $k[\varepsilon]/(\varepsilon^2)$.
The comparison with the projective corner is a graded application of
the Cartan--Eilenberg spectral sequences recalled by Buchweitz and Liu
\cite[Proposition~3.9]{BuchweitzLiu}; the required vanishing in
nonnegative internal degrees is Lemma~\ref{lem:positive-ext-vanishing}.
The module lifts below express the degree-two comparison as a map to
mesh errors and retain the $L$-grading.

Because the degree-zero vertex subalgebra $S=\prod_x ke_x$ is separable over
$k$, the inclusion of the normalized $S$-relative cochain complex
$C^\bullet_S(A_0,A_0)$ of \eqref{eq:normalized-relative-cochains} into the
ordinary Hochschild cochain complex is a quasi-isomorphism
\cite[Theorem~1.2]{GerstenhaberSchack}. Both the internal categorical degree
and the $L$-grading on $A_0=k[\mathcal P]$ induce gradings on $\HH^2(A_0)$; we write
$\HH^2(A_0)_q$ for the component of internal degree $q$,
$\HH^2(A_0)_{>0}=\bigoplus_{q>0}\HH^2(A_0)_q$, and $\HH^2(A_0)_\chi$ for the
component of $L$-weight $\chi\in L$. Under this comparison, a Hochschild
two-cocycle of internal degree $q$ corresponds to arrow corrections of path
degree $m=q+1$ and mesh relation errors of path degree $d=q+2$, as summarized
below together with the specialization to the $i$th residual component:
\[
\begin{array}{c|c|c}
\text{Hochschild internal degree}&\text{arrow correction degree}&
\text{mesh error path degree}\\\hline
q&m=q+1&d=q+2\\
2s_i&m=d_i-1=2s_i+1&d_i=2s_i+2
\end{array}
\]

\begin{proposition}
\label{prop:hochschild-mesh-restriction}
Let $A_0$ be the standard form of Construction~\ref{con:projective-algebra}
and $\C=\gr_\JJ\ind(\modu A)$. For every internal degree $q>0$, lifting
degree-normalized modules to first-order deformations induces an $L$-graded
injection
\[
 \Psi:\HH^2(A_0)_q\hookrightarrow\operatorname{coker}D_{q+1}(\C).
\]
In particular, when $\charac k=2$, there is a subset $I_0\subseteq I$ of the
residual components of Proposition~\ref{prop:residual-correction-spaces}
such that
\[
 \HH^2(A_0)_{>0}=\bigoplus_{i\in I_0}\HH^2(A_0)_{\chi_i},
 \qquad \dim_k\HH^2(A_0)_{\chi_i}=1\quad(i\in I_0).
\]
\end{proposition}
\begin{proof}
Write $m_0$ for the multiplication of $A_0$. Represent a cohomology class in $\HH^2(A_0)_q$ by a normalized $S$-relative
$2$-cocycle $\mu\in C^2_S(A_0,A_0)_q$, and form the first-order deformation
$A_{0,\mu}=(A_0\otimes_k k[\varepsilon]/(\varepsilon^2),m_0+\varepsilon\mu)$
with $\deg\varepsilon=-q$. By Lemma~\ref{lem:positive-ext-vanishing}(2) and
Lemma~\ref{lem:square-zero-selected-lifts}, the degree-normalized
indecomposable $A_0$-modules $M_1,\ldots,M_h$ lift to graded
$A_{0,\mu}$-modules $M_i^\mu$ (with $M_i^\mu=e_x A_{0,\mu}$ at the projective
vertices), and each arrow $a$ of $\Gamma_A$ lifts to a degree-one morphism
$\tilde a$ in the Hom category $\C_\mu$ of the lifted modules. Because the
mesh relation $r_v=\sum_{a:u\to v}(\sigma a)a$ vanishes in $\C$, its evaluation
on the lifted arrows $\tilde a$ in $\C_\mu$ vanishes modulo $\varepsilon$; by
the freeness of the lifted Hom spaces over $k[\varepsilon]/(\varepsilon^2)$
(Lemma~\ref{lem:square-zero-selected-lifts}(2)), this mesh error has the form
$\varepsilon z_v$ for a unique element $z_v\in\C_{q+2}(\tau v,v)$ (since
$\deg\varepsilon=-q$ and $\deg r_v=2$). Modifying the arrow lifts by
$\tilde a\mapsto\tilde a+\varepsilon f_a$ with $f_a\in\C_{q+1}$ changes the
tuple $z=(z_v)_v$ by $D_{q+1}(f)$.

By Lemma~\ref{lem:square-zero-selected-lifts}(1), any other graded lifts of
the modules $M_i$ are isomorphic to $M_i^\mu$ via degree-zero isomorphisms
reducing to the identity modulo $\varepsilon$. Transporting the lifted arrows
along these isomorphisms conjugates each mesh error $\varepsilon z_v$ by
endpoint automorphisms congruent to the identity modulo $\varepsilon$, which
leaves the coefficient $z_v$ unchanged, while any further adjustment of the
lifted arrows changes $z$ by an element of $\im D_{q+1}$. Moreover, if
$\mu'=\mu+dh$, then
\[
  1+\varepsilon h:A_{0,\mu'}\xrightarrow{\sim}A_{0,\mu}
\]
is an algebra isomorphism because $(dh)(a,b)=a h(b)-h(ab)+h(a)b$, and pulling
the lifted modules and arrows back along $1+\varepsilon h$ yields lifts for
$\mu'$ with the same reduced mesh errors $z_v$. The assignment
$[\mu]\mapsto\Psi([\mu])=[z]$ is therefore well-defined.

Because the first-order module-action and arrow-lifting equations in
Lemma~\ref{lem:square-zero-selected-lifts} are linear in $\mu$ and in the
first-order corrections, and any product of two $\varepsilon$-corrections
vanishes modulo $\varepsilon^2$, the map $\Psi$ is $k$-linear. To see that
$\Psi$ is injective, suppose $\Psi([\mu])=0$. Then we can adjust the arrow
lifts $\tilde a$ by $\varepsilon f_a$ so that every mesh relation $r_v(\tilde a)$
vanishes identically in $\C_\mu$. The assignment $a\mapsto\tilde a$ then
defines a graded $k[\varepsilon]/(\varepsilon^2)$-linear functor
$\C\otimes_k k[\varepsilon]/(\varepsilon^2)\to\C_\mu$ that reduces to the
identity modulo $\varepsilon$. By Lemma~\ref{lem:square-zero-selected-lifts}(2),
the morphism spaces of $\C_\mu$ are free over $k[\varepsilon]/(\varepsilon^2)$
with bases lifting those of $\C$, so by Nakayama's lemma over the local ring
$k[\varepsilon]/(\varepsilon^2)$ this functor is an isomorphism on every Hom
space. Restricting to the projective vertices $e_x A_{0,\mu}$ yields a
graded algebra isomorphism $A_0\otimes_k k[\varepsilon]/(\varepsilon^2)\xrightarrow{\sim}A_{0,\mu}$
reducing to the identity modulo $\varepsilon$, which means that $[\mu]=0$ in
$\HH^2(A_0)_q$.

Finally, choosing an $L$-homogeneous cocycle $\mu$ of weight $\chi\in L$ and
lifting a $\Z$-basis of $H_\Z$ to mesh weights on $\C$ via
Lemma~\ref{lem:integer-weight-lifting}, Lemma~\ref{lem:square-zero-selected-lifts}(3)
shows that when $\varepsilon$ is assigned $L$-weight $-\chi$, the lifted
modules and arrows can be chosen $L$-homogeneous, so the resulting mesh
error $z_v$ has weight $\chi$ after subtracting the mesh weight $\nu_v$. Thus $\Psi$ preserves
$L$-weights. Changing the chosen mesh-weight lifts adds differences of weights attached to objects by Lemma~\ref{lem:integer-weight-lifting}; these cancel between
a path $p:\tau v\to v$ and the mesh weight $\nu_v$, so the cokernel weights are unchanged.
Since the characters $\chi_i$ are distinct by
Proposition~\ref{prop:primitive-parameter-characters}, injectivity of $\Psi$
and Proposition~\ref{prop:residual-correction-spaces}(2) give the stated
decomposition of $\HH^2(A_0)_{>0}$ in characteristic two.
\end{proof}

Here $I$ indexes all nonzero mesh cokernel lines $[p_i]$, whereas
$I_0\subseteq I$ indexes those lines that lie in the image of $\Psi$; our
construction of the deformation family requires only the components in $I_0$.
In the classification of BGRS \cite[Sections~9.2--9.7]{BGRS}, nonstandard
deformations arise from type-$D$ configurations, and in the selfinjective
case Riedtmann \cite[Theorem, p.~232]{RiedtmannDn} places the nonstandard
alternatives in tree class $D_{3m}$ in characteristic two.

\subsection{Finite normalization of a polynomial family}
\label{subsec:characteristic-two-construction}

We conclude Part~\ref{part:mesh-deformations} with a general deformation-theoretic
criterion for realizing a positive filtered deformation as a specialized
fibre of an associative polynomial family (compare Gerstenhaber
\cite{Gerstenhaber}). For an algebra family over $k[t_1,\ldots,t_n]$, we call
its specialization at a parameter vector $\lambda\in k^n$ a \emph{scalar
fibre}, and we call it a \emph{binary fibre} when every coordinate of
$\lambda$ belongs to $\{0,1\}$.

\begin{theorem}
\label{thm:finite-family-normalization}
Let $\Lambda=\bigoplus_{d=0}^N\Lambda_d$ be a finite-dimensional nonnegatively
graded algebra over a field $k$ whose degree-zero part $S=\Lambda_0$ is a
finite product of copies of $k$. Let $\mu_1,\ldots,\mu_n\in C^2_S(\Lambda,\Lambda)$
be normalized $S$-relative Hochschild $2$-cocycles of positive internal
degrees $q_1,\ldots,q_n>0$. Assume that their cohomology classes span
$\HH^2(\Lambda)_{>0}$ and that the deformed product
\[
                         m_t=m+\sum_{i=1}^n t_i\mu_i
\]
is associative over the polynomial ring $k[t_1,\ldots,t_n]$, where $m$ is
the multiplication of $\Lambda$. Then every positive filtered deformation of
$\Lambda$ is isomorphic to a scalar fibre $(\Lambda,m_\lambda)$ via a
filtered isomorphism that induces the identity on $\gr\Lambda=\Lambda$ and
fixes the lifted vertex idempotents.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:split-positive-deformation}, we may realize the given
deformation on the underlying graded vector space of $\Lambda$ as an
$S$-relative associative multiplication $\star$ such that $\star-m$ has
positive internal degree. Starting with $\lambda=0$, suppose inductively that
for some $q\geq1$ we have chosen the coordinates $\lambda_i$ of degrees
$q_i<q$ (with $\lambda_i=0$ for $q_i\geq q$) so that $\star$ and $m_\lambda$
agree in internal degrees strictly below $q$. Subtracting the associativity
identities for $\star$ and $m_\lambda$ in internal degree $q$ shows that the
degree-$q$ homogeneous component $\varphi_q$ of $\star-m_\lambda$ is a
normalized $S$-relative Hochschild $2$-cocycle, since any product involving a
term of $\star-m_\lambda$ and a positive-degree term has internal degree
strictly greater than $q$. Because the classes $[\mu_i]$ span
$\HH^2(\Lambda)_{>0}$, there exist scalars $c_i\in k$ (for $q_i=q$) and a
normalized $S$-relative $1$-cochain $f_q$ of internal degree $q$ such that
\[
 \varphi_q=\sum_{q_i=q}c_i\mu_i+df_q.
\]
Setting $\lambda_i=c_i$ for $q_i=q$ modifies $m_\lambda$ by adding
$\sum_{q_i=q}c_i\mu_i$ in degree $q$, while transporting $\star$ along
the filtered $S$-bimodule automorphism $1-f_q$ subtracts $df_q$ in degree $q$
and leaves all terms of degree below $q$ unchanged. The resulting products
$\star$ and $m_\lambda$ therefore agree through internal degree $q$. Since
$C^2_S(\Lambda,\Lambda)_q=0$ for $q>N$, this induction terminates after
finitely many steps in a filtered isomorphism fixing $S$ and inducing the
identity on $\gr\Lambda=\Lambda$.
\end{proof}

Related degree-by-degree cancellations of higher-degree terms by Hochschild
coboundaries appear in filtered deformation arguments for preprojective
dg-algebras (see Etg\"u and Lekili \cite[Lemma~11 and Theorem~13]{EtguLekili},
Lekili and Ueda \cite[Sections~3 and~5]{LekiliUeda}, and Kaplan
\cite{Kaplan}), where dg-algebras are compared up to quasi-isomorphism under
characteristic restrictions. In our setting the finite grading yields an
honest algebra isomorphism; to apply
Theorem~\ref{thm:finite-family-normalization} in characteristic two, Part~\ref{part:characteristic-two}
constructs the required cocycles and associative family from zero ray
products.

A compatible grading can be used to rescale the nonzero parameters to one.

\begin{corollary}
\label{cor:binary-normalization}
In the setting of Theorem~\ref{thm:finite-family-normalization}, suppose
that $\Lambda$ also carries a compatible grading by a finite-rank free
abelian group $L$ with $S$ in degree zero, and that each cocycle $\mu_i$ is
homogeneous of $L$-degree $\chi_i\in L$. If $\{\chi_1,\ldots,\chi_n\}$
extends to a $\Z$-basis of $L$, then every positive filtered deformation of
$\Lambda$ is isomorphic to a binary fibre $(\Lambda,m_\lambda)$ with
$\lambda\in\{0,1\}^n$. More generally, any two parameter vectors in $k^n$
having the same zero coordinates define isomorphic fibres.
\end{corollary}
\begin{proof}
Every group homomorphism $a:L\to k^*$ defines a grading automorphism of
$(\Lambda,m)$ that multiplies elements of $L$-weight $\ell$ by $a(\ell)$.
Transporting the deformed product $m_\lambda$ along this automorphism
rescales the $i$th parameter according to
\begin{equation}
                       \lambda'_i=\lambda_i a(\chi_i).
 \label{eq:diagonal-algebra-rescaling}
\end{equation}
Because $\{\chi_1,\ldots,\chi_n\}$ extends to a $\Z$-basis of the free
abelian group $L$, we can prescribe $a(\chi_i)\in k^*$ arbitrarily for
$i=1,\ldots,n$; in particular, setting $a(\chi_i)=\lambda_i^{-1}$ whenever
$\lambda_i\ne0$ and $a(\chi_i)=1$ when $\lambda_i=0$ transforms $m_\lambda$
into a binary fibre. For two vectors $\lambda,\lambda^{\prime}$ with
the same zero coordinates, choose $a(\chi_i)=\lambda_i^{\prime}/\lambda_i$
on the nonzero coordinates and $a(\chi_i)=1$ elsewhere. Equation~\eqref{eq:diagonal-algebra-rescaling}
then gives the asserted isomorphism.
\end{proof}

Specializing Theorem~\ref{thm:finite-family-normalization} and
Corollary~\ref{cor:binary-normalization} to $A_0=k[\mathcal P]$ yields our reduction
criterion for Theorem~A in characteristic two.

\begin{proposition}
\label{prop:family-criterion}
Let $A$ be a basic representation-finite algebra over an algebraically closed
field $k$ of characteristic two, let $A_0=k[\mathcal P]$ ($\mathcal P=\ray A_0$), and let
$I_0\subseteq I$ index the nonzero spaces $\HH^2(A_0)_{\chi_i}$ in
Proposition~\ref{prop:hochschild-mesh-restriction}. Suppose that we have
constructed normalized $S$-relative $2$-cochains
$\mu_i\in C^2_S(A_0,A_0)$ ($i\in I_0$) satisfying:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item each $\mu_i$ is homogeneous of $L$-weight $\chi_i$, and its cohomology
class in $\HH^2(A_0)_{\chi_i}$ is nonzero;
\item the deformed product $m_t=m+\sum_{i\in I_0}t_i\mu_i$ is associative
over $k[t_i:i\in I_0]$;
\item in every binary fibre $(A_0,m_\lambda)$ ($\lambda\in\{0,1\}^{I_0}$),
the basis of nonzero rays $\mathcal P\setminus\{0\}$ is a normed multiplicative basis,
and in every scalar fibre $(\lambda\in k^{I_0})$ the map sending each
$r\in \mathcal P\setminus\{0\}$ to its ray in $(A_0,m_\lambda)$ identifies the ray
category of $(A_0,m_\lambda)$ with $\mathcal P$.
\end{enumerate}
Then $A$ is isomorphic to a binary fibre $(A_0,m_\lambda)$ via a filtered
isomorphism that transports $\mathcal P\setminus\{0\}$ to a normed multiplicative ray
basis of $A$ and identifies $\ray A$ with $\mathcal P$ via initial forms.
\end{proposition}
\begin{proof}
As noted after Definition~\ref{def:positive-deformation}, $A$ is a positive
filtered deformation of $A_0$. By Proposition~\ref{prop:hochschild-mesh-restriction},
the cohomology classes $[\mu_i]$ ($i\in I_0$) in (1) form a basis of
$\HH^2(A_0)_{>0}$. Theorem~\ref{thm:finite-family-normalization} therefore
provides a filtered isomorphism between $A$ and a scalar fibre
$(A_0,m_{\lambda'})$ inducing the identity on $\gr A=A_0$, and
Proposition~\ref{prop:primitive-parameter-characters} together with
Corollary~\ref{cor:binary-normalization} rescales $(A_0,m_{\lambda'})$ via a
diagonal grading automorphism on the ray basis $\mathcal P\setminus\{0\}$ to a binary
fibre $(A_0,m_\lambda)$. Because this diagonal rescaling preserves each
homogeneous line in $A_0=\gr A$, the composite filtered isomorphism
$(A_0,m_\lambda)\xrightarrow{\sim}A$ sends the normed multiplicative basis
$\mathcal P\setminus\{0\}$ of (3) to a normed multiplicative basis of $A$ consisting
of one representative from each nonzero ray, and identifies $\ray A$ with
$\ray(A_0,m_\lambda)=\mathcal P$ via the initial-form bijection of
Lemma~\ref{lem:ray-degree}.
\end{proof}

\clearpage
\part{Construction of multiplicative bases in characteristic two}
\label{part:characteristic-two}

In this final part we construct the cocycles required by
Proposition~\ref{prop:family-criterion}, form the polynomial family, and
complete the induction on $\dim_k A$ described in
Subsection~\ref{subsec:table-induction}.

\section{Ray geometry for the dimension induction}
\label{sec:local-ray-geometry}

The construction of zero-supported cocycles requires lifts of derivations
that satisfy the Leibniz rule on nonzero ray products. We first state
the two assertions to be proved by induction. The rest of this section
establishes the local factorization restrictions used in the lifting step:
endpoint actions determine which zero products can acquire socle-valued
corrections, and factorizations of generating rays determine the equations
for the remaining coefficients.

\subsection{Derivation lifts and the induction assertions}
\label{subsec:table-induction}

Since the ray basis $\mathcal P$ of $A_0$ has structure constants zero
or one, it defines algebras $A^{(2)}=\F_2[\mathcal P]$ and
$A^{(4)}=(\Z/4)[\mathcal P]$. The normalized relative Hochschild cochains of $A^{(2)}$ are
finite-dimensional in each cochain degree, and tensoring them with $k$
gives those of $A_0$. Since $-\otimes_{\F_2}k$ is exact, cohomology
commutes with this base change, separately in each internal degree and
$L$-weight. We may therefore construct the required cocycles over $\F_2$. The following proposition expresses their classes
as Bocksteins of derivations; its proof in
Section~\ref{sec:integral-deformations} does not use the dimension induction.

\begin{proposition}
\label{prop:integral-bockstein}
The Bockstein connecting homomorphism associated to the short exact coefficient sequence $0\to\F_2\xrightarrow{2}\mathcal O\to\F_2\to0$, where $\mathcal O=\Z/4$, is surjective in every positive internal degree $q>0$:
\[
  \beta\colon\HH^1(A^{(2)})_q\twoheadrightarrow\HH^2(A^{(2)})_q.
\]
Explicitly, for any derivation $\bar\delta$ of $A^{(2)}$ and any normalized $\mathcal O$-linear one-cochain $\delta$ of $A^{(4)}$ lifting $\bar\delta$, the class $\beta([\bar\delta])$ is represented by $(d\delta)/2$, where division by~$2$ denotes the inverse of the additive isomorphism $\F_2\xrightarrow{\sim}2\mathcal O$. The same statement holds within each weight component $\chi\in L$ with $\chi(\deg_\JJ)>0$.
\end{proposition}

For $(d\delta)/2$ to vanish on all nonzero basis products, the lift
$\delta$ must satisfy
\begin{equation}
 \delta(rs)=\delta(r)s+r\delta(s)\qquad(rs\ne0).
 \label{eq:nonzero-leibniz}
\end{equation}

The following calculation illustrates why the choice of lift matters.

\begin{example}
\label{ex:bockstein-pair}
Consider the multiplication table of $B_0$ from Example~\ref{ex:nonstandard-pair}
over $\mathcal O=\Z/4$, and define a normalized one-cochain $\delta$ by
\[
 \delta(a)=aq,\qquad \delta(b)=qb,\qquad
 \delta(q)=q^2,\qquad \delta(q^2)=2q^3,
\]
and $\delta=0$ on the remaining basis elements. The only pairs $(r,s)$ of
radical basis elements for which $\delta(r)s+r\delta(s)$ is nonzero are
$(a,b)$, $(b,a)$, and $(q,q)$, where $\delta(r)s+r\delta(s)$ takes the values
$2w$, $2q^3$, and $2q^3$, respectively. Because $ab=0$ while $ba=q^2$, we
obtain
\[
 (d\delta)(a,b)=2w,\qquad
 (d\delta)(b,a)=(d\delta)(q,q)=0,
\]
and $d\delta$ vanishes on all other basis pairs. Thus the reduction
$\bar\delta$ modulo $2$ is a derivation in characteristic two, and dividing
$d\delta$ by $2$ recovers the cocycle that deforms $ab=0$ to $ab=tw$. Had we
instead lifted $\bar\delta$ by setting $\delta(q^2)=0$, its coboundary would
take the value $2q^3$ on the nonzero products $(b,a)$ and $(q,q)$; the
coefficient $2$ on $q^2$ is therefore essential to concentrate the cocycle on
zero products.
\end{example}

We pair the desired conclusion about $A$ with an assertion about additive
weights on multiplication tables. Lifting these weights to integers and
reducing their values modulo four will supply coefficients satisfying~\eqref{eq:nonzero-leibniz}.

\begin{definition}
\label{def:weighted-table}
A \emph{weighted multiplication table} $T$ consists of a finite set of objects, identity elements $1_x$, and finitely many nonzero morphism elements, equipped with an associative partial composition under which the product of two composable elements is either an element of $T$ or zero. It also has an additive weight $\ell\colon T\setminus\{0\}\to M$ valued in an abelian group $M$ and a homomorphism $\partial\colon M\to\Z$ such that $\ell(1_x)=0$ and $\partial(\ell(r))>0$ for every nonidentity
nonzero element $r$. We include a zero morphism for each ordered pair of
objects and omit these zero morphisms from the basis of $k[T]$.
Its linearization $k[T]$ is defined as in
Definition~\ref{def:ray-linearization}(2), and its weight group is
$W(T)$ from Definition~\ref{def:scalar-weight-group}.
\end{definition}

The table in this definition can be recovered from the rays of its
linearization. We establish this before stating the induction assertions.

\begin{lemma}
\label{lem:table-rays}
Let $T$ be a weighted multiplication table such that $k[T]$ is
representation-finite. Then $k[T]$ is basic, and $r\mapsto[r]$ identifies
$T$ with $\ray(k[T])$ as multiplication tables.
\end{lemma}
\begin{proof}
Because the nonidentity elements of $T$ have positive degree, they span a
nilpotent ideal in $B=k[T]$ with quotient $\prod_x k\cdot1_x$, so $B$ is
basic. By Lemma~\ref{lem:endpoint-chains}, each local ring $R_x=B(x,x)$ is a
truncated polynomial ring and each corner bimodule $B(x,y)$ is cyclic over
$R_x$ or $R_y$. Since the nonidentity elements of $T$ in $R_x$ span $\rad R_x$,
we may choose for each $R_x\ne k$ an element $q_x\in T$ whose image generates
$\rad R_x/(\rad R_x)^2$; its nonzero powers (including $q_x^0=1_x$) then form
a basis of $R_x$. Likewise, for each nonzero corner $B(x,y)$, choosing
$f\in T$ with nonzero image in the one-dimensional top of $B(x,y)$ generates
$B(x,y)$ over a cyclic endpoint by Nakayama's lemma. The nonzero products
$q_x^if$ (or $fq_y^i$) lie in $T$, span $B(x,y)$, and have strictly
increasing degree, so they are linearly independent and exhaust the elements
of $T$ in $B(x,y)$ with pairwise distinct degrees and weights. By
Lemma~\ref{lem:endpoint-chains}, the endpoint subbimodules of $B(x,y)$ are the
successive spans of these powers, so each nonzero ray of $B$ contains a
unique element of $T$.

Moreover, whenever two elements $r,s\in T$ have a nonzero product $rs\in T$, its degree $\partial(\ell(rs))=\partial(\ell(r))+\partial(\ell(s))$ is strictly smaller than the degree of any middle-radical insertion $rq_y^ms$ ($m\geq1$); hence $rs\notin M(r,s)$, which means that the ray product in $\ray B$ coincides with the product in $T$. If $rs=0$ in $T$, then $rs\in M(r,s)$, so its ray product is also zero. Thus $T\cong\ray B$.
\end{proof}

The first induction assertion concerns lifting additive weights. Both
propositions below are proved in Subsection~\ref{subsec:main-theorems}.

\begin{proposition}
\label{prop:table-weight-lifting}
Let $T$ be a weighted multiplication table whose linearization $k[T]$ is representation-finite over the algebraically closed field $k$. Every additive weight $T\to\Z/2$ lifts to an additive weight $T\to\Z$.
\end{proposition}

The second assertion concerns the algebra itself. Its conclusions will
be proved together with Proposition~\ref{prop:table-weight-lifting}.

\begin{proposition}
\label{prop:dimension-induction}
Let $A$ be a basic representation-finite algebra over $k$, in any characteristic, and let $A_0$ be the standard form of Construction~\ref{con:projective-algebra}. Then:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item $A$ admits a normed multiplicative basis consisting of one representative of each nonzero ray;
\item the initial-form bijection of Lemma~\ref{lem:ray-degree} identifies the ray multiplication in $\ray A$ with that in $\ray A_0$;
\item the weight group $W(\ray A)$ is free abelian.
\end{enumerate}
\end{proposition}

\noindent\textbf{Induction on dimension.}
Fix $k$. While Proposition~\ref{prop:integral-ray-weights} already establishes
freeness of the weight group for a standard form, the smaller algebra $k[T]$
that arises in the lifting problem is only known a priori to be
representation-finite, not yet identified with its standard form. We
therefore prove Proposition~\ref{prop:table-weight-lifting} and
Proposition~\ref{prop:dimension-induction} together by induction on
dimension. For each integer $n\geq1$, the induction consists of two
implications:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item Proposition~\ref{prop:table-weight-lifting} for representation-finite
tables with fewer than $n$ nonzero elements implies all three conclusions of
Proposition~\ref{prop:dimension-induction} for basic connected algebras $A$
with $\dim_k A=n$ (by Lemma~\ref{lem:recovery-with-lifting} in characteristic
two, and by Corollary~\ref{cor:away-from-two-basis} and
Proposition~\ref{prop:integral-ray-weights} outside characteristic two).
\item Proposition~\ref{prop:dimension-induction} for algebras of dimension at
most $n$ implies Proposition~\ref{prop:table-weight-lifting} for any table
$T$ with $n$ nonzero elements: when $T$ is connected, applying
Proposition~\ref{prop:dimension-induction}(3) to $A=k[T]$ and using
Lemma~\ref{lem:table-rays} shows that $W(T)\cong W(\ray A)$ is free abelian,
so every homomorphism $W(T)\to\Z/2$ lifts to $\Z$, while a disconnected table
reduces immediately to its connected components.
\end{enumerate}

To establish the characteristic-two implication in (1), we solve
\eqref{eq:nonzero-leibniz} separately for each residual character $\chi_i$.
In Section~\ref{sec:integral-partial-lifts} we identify a core subsystem of
the integer linear equations for a derivation lift with the additive-weight
relations of a smaller representation-finite multiplication table, which has
an integer solution by the induction hypothesis; the local factorization
restrictions proved below then allow us to extend that solution to all rays
of $A_0$. Section~\ref{sec:integral-deformations} combines the resulting
modulo-four lift with the Bockstein construction, and
Section~\ref{sec:binary-families} assembles the polynomial deformation family
and completes the induction.

\subsection{Rays, endpoint actions and stem products}

We begin the local analysis needed for the lifting step by comparing ray
products with products of the endpoint subbimodules generated by their
factors. These restrictions are independent of the weight $\chi$;
Subsection~\ref{sec:primitive-ray-equations} fixes $\chi$ and introduces
the endpoint types used to organize its coefficient equations.

\begin{setting}
\label{set:projective-companion}
Throughout Part~\ref{part:characteristic-two} and Appendix~\ref{app:local-rays}, we let $A_0=k[\mathcal P]$ denote the standard form of Construction~\ref{con:projective-algebra}, identified with $k[\mathcal P]$ via Proposition~\ref{prop:scalar-normalization} and equipped with its normed homogeneous ray basis. For each vertex $x$, we write $R_x=A_0(x,x)=k[q_x]/(q_x^{N_x})$ when $R_x\ne k$, where $q_x$ is the chosen homogeneous generator of $\rad R_x$, and we set $q_x=0$ and $N_x=1$ when $R_x=k$.
\end{setting}

The zero products that can acquire deformation terms are detected by
multiplying the endpoint subbimodules generated by their factors.

\begin{definition}[{\cite[Section~9.1]{BGRS}}]
\label{def:stem-product}
For a ray $r\colon x\to y$, let $U_r=R_xrR_y\subseteq A_0(x,y)$ denote the endpoint subbimodule it generates. For composable rays $r\colon x\to y$ and $s\colon y\to z$, their \emph{stem product} $r\circledast s$ is the unique ray $t\colon x\to z$ satisfying $U_t=U_rU_s$ when $U_rU_s\ne0$, and $r\circledast s=0$ when $U_rU_s=0$. Uniqueness is guaranteed by the linear ordering of endpoint subbimodules in Lemma~\ref{lem:endpoint-chains}.
\end{definition}

Under the bijection between rays and the endpoint subbimodules they generate, the stem product $\circledast$ is composition in Kupisch's stem algebra \cite[Part~I, (1.13)--(1.14) and Theorem~1.2]{Kupisch}; see also \cite[Section~2.3]{BongartzSurvey} for the categorical formulation. Because $U_rU_s=R_xrR_ysR_z$, the stem product captures the entire subspace spanned by products of representatives with arbitrary insertions from the intermediate local ring $R_y$. We will use it to determine which pairs of rays with $rs=0$ can support a nonzero deformation term.

We now record the endpoint and factorization conditions used to determine
when $rs=0$ but $r\circledast s\ne0$. Ordinary arrows refer to the quiver
of $A_0$; arrows of $\Gamma_A$ instead represent irreducible morphisms
between all indecomposable $A$-modules.

\begin{definition}
\label{def:generating-rays}
Let $A_0=k[\mathcal P]$ satisfy Setting~\ref{set:projective-companion}.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item A ray $r\colon x\to y$ is \emph{generating} if it generates the full corner bimodule $A_0(x,y)$ as an $(R_x,R_y)$-bimodule; otherwise $r$ is \emph{proper}.
\item Given a generating ray $f\colon x\to y$, we say that the corner bimodule $A_0(x,y)$ (or simply $f$) is \emph{cyclic at $x$} if $A_0(x,y)=R_xf$, and \emph{cyclic at $y$} if $A_0(x,y)=fR_y$. When $A_0(x,y)$ is cyclic at $x$, its rays are the elements $q_x^jf$, and we call the exponent $j$ the \emph{endpoint layer} of $q_x^jf$; the endpoint layer at $y$ is defined symmetrically when $A_0(x,y)$ is cyclic at $y$.
\item An \emph{ordinary arrow} is a nonidentity ray that cannot be factored as a product of two nonidentity rays, and an \emph{ordinary path} is a composable sequence of ordinary arrows. Within a corner or quotient category, these terms refer to factorizations inside that corner or quotient.
\item Let $x\ne y$, and let $f\colon x\to y$ and $h\colon y\to x$ be rays such that $fh=q_x^b\ne0$ for some integer $b\geq1$. We call $fh$ a \emph{return} at $x$ through $y$.
\end{enumerate}
The \emph{endpoint socle} of a corner bimodule $A_0(x,y)$ is the subspace of vectors annihilated by both $\rad R_x$ on the left and $\rad R_y$ on the right. By Lemma~\ref{lem:endpoint-chains}, every nonzero corner bimodule $A_0(x,y)$ has a one-dimensional endpoint socle.
\end{definition}

\subsection{Homogeneous subcategories and a dimension criterion}
\label{subsec:homogeneous-local-categories}

We realize ray factorizations as morphisms in finite subcategories of a
graded covering of $A_0$. These categories are representation-finite, so
their projective and injective modules cannot have the configurations
excluded by the dimension estimate below. The grading separates rays
between the same vertices into different morphism spaces.

\begin{definition}
\label{def:homogeneous-category}
Equip $A_0$ with its weight grading by $L$ (Definition~\ref{def:integer-weights}).
A \emph{homogeneous category} is the full subcategory $H$ of its graded
covering category (Definition~\ref{def:graded-covering-category}) on a
finite set of distinct objects $(x_i,w_i)$, where $w_i\in L$. Thus
\[
 H(i,j)=A_0(x_i,x_j)_{w_j-w_i}.
\]
We also use this term for the same construction with the categorical
$\Z$-grading $\deg_\JJ$ in place of $L$.
\end{definition}

By Lemma~\ref{lem:ray-degree}, each nonzero $H(i,j)$ is one-dimensional.
Every nonidentity morphism has positive categorical degree
$\deg_\JJ(w_j-w_i)$, so $H$ is directed. Moreover, every such $H$ is
representation-finite by Lemma~\ref{lem:homogeneous-projection}.

We will repeatedly cancel common factors in equal nonzero ray products.

\begin{lemma}
\label{lem:ray-cancellation}
For rays $u,r,s$ with $r$ and $s$ in the same corner,
$ur=us\ne0$ implies $r=s$, and $ru=su\ne0$ implies $r=s$.
\end{lemma}
\begin{proof}
Additivity of weights gives $\ell(u)+\ell(r)=\ell(u)+\ell(s)$ in the first
case, hence $\ell(r)=\ell(s)$. Rays of the same corner and weight coincide
by Lemma~\ref{lem:ray-degree}, since their categorical degrees coincide.
The right-hand version is identical.
\end{proof}

We obtain representation-infinite configurations from the faithful support of a thin projective or injective $H$-module,
defined below. Taking the quotient by the annihilator of the module in the next definition is essential, because a morphism that is nonzero in $H$ may still act as zero on the chosen module.

\begin{definition}
\label{def:faithful-support}
Let $H$ be a homogeneous category (with respect to either the weight lattice $L$ or the categorical grading $\deg_\JJ$). Fix an object $X\in H$, set $V=H(X,-)$, and let $\ann V$ be the ideal of morphisms in $H$ that act as zero on $V$. The \emph{faithful projective support} at $X$ is the poset consisting of the objects $Y\in H$ with $V(Y)\ne0$, ordered by $Y\leq Z$ whenever $(H/\ann V)(Y,Z)\ne0$. Equivalently, if we label the points of this poset by the nonzero rays $r$ starting at $X$, then $r\leq s$ if and only if $rv=s$ for some ray $v$ in $H$.

The \emph{faithful injective support} at $X$ is defined dually via the thin module $D_k H(-,X)$; in terms of nonzero rays ending at $X$, its order is given by $r\leq s$ if and only if $vr=s$ for some ray $v$ in $H$.
\end{definition}

When restricted to the objects on which $V$ is nonzero, the quotient $H/\ann V$ is isomorphic to the incidence category of the faithful projective support at $X$ by Lemma~\ref{lem:thin-module-incidence} (positivity of the grading rules out nonidentity isomorphisms). By the same lemma, this incidence category is representation-finite, and hence so is the incidence category of every full subposet (which is an idempotent corner of $H/\ann V$). The dual statements hold for the faithful injective support.

The following dimension estimate rules out the small quivers and posets that arise in our local arguments.

\begin{lemma}
\label{lem:dimension-infinity}
Let $B=kQ/(\rho_1,\ldots,\rho_t)$ be a finite-dimensional bound quiver algebra, where each relation $\rho_i$ is a linear combination of radical paths sharing a common source and target. For a nonzero dimension vector $d=(d_v)$, set
\[
  D=\sum_v d_v^2,\quad N=\sum_{a:v\to w} d_v d_w,\quad
  F=\sum_{i=1}^t d_{\mathrm{source}(\rho_i)}d_{\mathrm{target}(\rho_i)}.
\]
If $N-F\geq D$, then $B$ is representation-infinite.
\end{lemma}
\begin{proof}
The affine variety of $B$-modules of dimension vector $d$ is cut out inside $\mathbb{A}^N$ by at most $F$ polynomial equations, and it is nonempty because it contains the zero representation. Every irreducible component of this variety therefore has dimension at least $N-F$. On the other hand, the algebraic group $\prod_v\operatorname{GL}_{d_v}(k)$ has dimension $D$, and the diagonally embedded subgroup $k^*$ acts trivially on every representation, so every isomorphism orbit has dimension at most $D-1$. Since $N-F>D-1$, the representation variety cannot be covered by finitely many orbits. By the Krull--Schmidt theorem, this contradicts finite representation type.
\end{proof}

A \emph{four-point crown} is the poset with two incomparable minimal
elements and two incomparable maximal elements, with every minimal
element below both maximal elements. Its Hasse diagram is a four-cycle.
For the relation-free quivers ($F=0$) used repeatedly below, the critical dimension vectors achieving $N=D$ are listed in the following table:
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Underlying graph & Dimension vector $d$ & $N=D$ \\\midrule
Four-point crown & $1$ at every vertex & $4$ \\
Four-leaf star ($\widetilde D_4$) & $2$ at center, $1$ at each leaf & $8$ \\
Tree $\widetilde D_5$ (two trivalent vertices) & $2$ at trivalent vertices, $1$ at leaves & $12$ \\
Tree $\widetilde E_7$ (arms $3,3,1$) & $4$ at center; $(3,2,1)$, $(3,2,1)$, $(2)$ on arms & $48$ \\
\bottomrule
\end{tabular}
\end{center}
Because $N$ and $D$ depend only on the underlying undirected graph when $F=0$, these counts apply to any orientation of the listed trees. In particular, neither a four-point crown nor a four-leaf star can appear as a full subposet of any faithful projective or injective support.

To rule out more general configurations with relations, we pull representations back along a split bimodule inclusion using the following observation.

\begin{lemma}
\label{lem:representation-transfer}
Let $F\colon \mathcal U\to B$ be a functor between finite categories, and let $B_F$ be the category having the same object set as $\mathcal U$ and morphism spaces $B_F(x,y)=B(Fx,Fy)$. Suppose that the induced functor $\mathcal U\to B_F$ is injective on morphism spaces and admits a retraction $\pi\colon B_F\to \mathcal U$ as a $\mathcal U$-bimodule morphism. If $B$ is representation-finite, then so is $\mathcal U$.
\end{lemma}
\begin{proof}
When several objects of $\mathcal U$ map to the same object of $B$, the category $B_F$ is a matrix enlargement of an idempotent corner of $B$, and is therefore representation-finite by Lemma~\ref{lem:endpoint-chains}(1). Applying Lemma~\ref{lem:split-representation-transfer} to the split inclusion $\mathcal U\hookrightarrow B_F$ with $C=D=\mathcal U$ then shows that $\mathcal U$ is representation-finite.
\end{proof}

To transfer finite representation type from a finite homogeneous category $H$ to the incidence algebra $\operatorname{Inc}_k(Q)$ of a finite poset $Q$, we use a general criterion for when a family of selected rays in $H$ admits an $\operatorname{Inc}_k(Q)$-bimodule retraction, even when $H$ contains additional morphisms outside $\operatorname{Inc}_k(Q)$ that do not form an ideal. Write $a\lessdot b$ when $a<b$ is a cover relation in $Q$ (so no element of $Q$ lies strictly between $a$ and $b$).

\begin{lemma}
\label{lem:configuration-retraction}
Let $H$ be a finite homogeneous category whose objects are indexed by a finite poset $Q$. Suppose that for each pair $a\leq b$ in $Q$ we have chosen a nonzero basis morphism $r_{ab}\in H(a,b)$ such that $r_{aa}=1_a$ and $r_{ab}r_{bc}=r_{ac}$ for all $a\leq b\leq c$. Assume that for every cover relation $a\lessdot b$ in $Q$ and every homogeneous basis morphism $h$ in $H$ with the appropriate endpoints,
\[
  \begin{split}
  r_{ab}h=r_{ac}\quad(a\leq c)&\quad\Longrightarrow\quad b\leq c,\\
  hr_{ab}=r_{cb}\quad(c\leq b)&\quad\Longrightarrow\quad c\leq a.
  \end{split}
\]
Then the linear projection $H\to \operatorname{Inc}_k(Q)$ sending each selected basis morphism $r_{ab}$ to the corresponding poset basis element of $\operatorname{Inc}_k(Q)$ and vanishing on all other basis morphisms of $H$ is an $\operatorname{Inc}_k(Q)$-bimodule retraction. In particular, if $H$ is representation-finite, then so is the incidence algebra $\operatorname{Inc}_k(Q)$.
\end{lemma}
\begin{proof}
The relations $r_{aa}=1_a$ and $r_{ab}r_{bc}=r_{ac}$ embed the incidence algebra $\operatorname{Inc}_k(Q)$ as a unital subalgebra of $H$. We first extend the two cover implications to arbitrary pairs $a\leq b$ in $Q$ by induction on the interval $[a,b]$. If $a<b$, choose a cover $a\lessdot a_1\leq b$. Any equality $r_{ab}h=r_{ac}$ with $a\leq c$ can be rewritten as $r_{aa_1}(r_{a_1b}h)=r_{ac}$. Since $r_{ac}\ne0$, the inner product $r_{a_1b}h$ is a nonzero basis morphism, so the cover assumption for $a\lessdot a_1$ gives $a_1\leq c$; because $H$ is thin, $r_{a_1b}h$ must equal $r_{a_1c}$, and the induction hypothesis on $[a_1,b]$ then yields $b\leq c$. The second implication extends in the same way by factoring out the last cover below $b$.

It follows that the composition in $H$ of a selected basis morphism $r_{ab}$ with an unselected basis morphism $h$ (on either side) can never equal a selected basis morphism $r_{ac}$ or $r_{cb}$: otherwise the extended implications would give $b\leq c$ (respectively, $c\leq a$), forcing $r_{ab}h=r_{ab}r_{bc}$ and hence $h=r_{bc}$ (respectively, $h=r_{ca}$) by thinness of $H$. Thus the linear projection $H\to \operatorname{Inc}_k(Q)$ onto the span of the selected morphisms $\{r_{ab}\}_{a\leq b}$ is an $\operatorname{Inc}_k(Q)$-bimodule homomorphism restricting to the identity on $\operatorname{Inc}_k(Q)$. The final assertion then follows from Lemma~\ref{lem:split-representation-transfer}.
\end{proof}

We will apply Lemma~\ref{lem:configuration-retraction} when $Q$ is the reachability poset of an oriented tree and the selected morphisms $r_{ab}$ are the evaluations of the unique oriented paths in the tree. Since the cover relations of $Q$ are precisely the arrows of the tree, it suffices to verify the two implications of Lemma~\ref{lem:configuration-retraction} at each tree arrow (and any candidate factor $h$ whose required weight has negative categorical degree $\deg_\JJ(h)<0$ is automatically absent).

\subsection{Restrictions on the actions of the endpoint rings}

With respect to our normed homogeneous ray basis, every nonzero endpoint action on a corner bimodule can be written as a power of the radical generator at an endpoint where the bimodule is cyclic. We first analyze what happens when the radical generator at the opposite endpoint acts as a second or higher power of the cyclic generator. Together with Lemma~\ref{lem:opposite-controls}, this bound ensures that any zero ray product $rs=0$ with nonzero stem product $r\circledast s\ne0$ lands in the one-dimensional endpoint socle (Corollary~\ref{cor:active-zero-pairs}).

\begin{lemma}
\label{lem:unequal-endpoint-action}
In Setting~\ref{set:projective-companion}, suppose that $A_0(x,y)=R_xf$ has dimension $l$, where $f\colon x\to y$ is a generating ray. If $fq_y=q_x^af\ne0$ for some integer $a\geq2$, then $l=a+1$, and $fq_y$ spans the endpoint socle of $A_0(x,y)$. The dual statement holds when $A_0(x,y)=fR_y$.
\end{lemma}
\begin{proof}
Since $q_x^af=fq_y\ne0$, we have $l\geq a+1$. Suppose for a contradiction that $l\geq a+2$, so that $q_x^{a+1}f\ne0$. Set $d=\deg_\JJ(q_x)$ and $e=\deg_\JJ(f)$; the relation $fq_y=q_x^af$ then gives $\deg_\JJ(q_y)=ad$. We first check that there is no homogeneous reverse ray $h\colon y\to x$ satisfying $fh=q_x^b$ with $1\leq b\leq a+1$. Indeed, if such an $h$ existed, then $f(hf)=(fh)f=q_x^bf\ne0$ because $b\leq a+1<l$; thus $hf$ would be a nonzero homogeneous element of $R_y$ of degree $bd$, which is possible only if $bd$ is a multiple of $\deg_\JJ(q_y)=ad$, so $b=a$. Even for $b=a$, however, the element $hq_xf\in R_y$ has degree $(a+1)d$, which is not divisible by $ad$; hence $hq_xf=0$, contradicting $f(hq_xf)=(fh)q_xf=q_x^{a+1}f\ne0$.

Now consider the faithful projective support at $(x,0)$ (with respect to the categorical grading $\deg_\JJ$) and restrict to the six points
\[
  X_i=(x,i\,d)\quad (i\in\{0,1,a,a+1\}),\qquad
  Y_j=(y,e+jd)\quad (j\in\{1,a\}),
\]
which correspond to the nonzero rays $q_x^i$ and $q_x^jf$. One point precedes another in this poset if and only if the second ray is a right multiple of the first. Thus the points $X_0<X_1<X_a<X_{a+1}$ form a chain, and $X_i<Y_j$ holds whenever $i\leq j$. No reverse inequality $Y_j\leq X_i$ can hold, because it would require a ray $h\colon y\to x$ with $q_x^jfh=q_x^i$, and hence $fh=q_x^{i-j}$ with $1\leq i-j\leq a$, which we have just ruled out. Moreover, no inequality $X_i<Y_j$ can hold for $i>j$, since the required morphism in $A_0(x,y)$ would have degree $e+(j-i)d<e$, whereas $e=\deg_\JJ(f)$ is the least nonzero degree in $A_0(x,y)=R_xf$. Finally, $Y_1$ and $Y_a$ are incomparable: a morphism $Y_1\to Y_a$ would have degree $(a-1)d$, which is not a multiple of $\deg_\JJ(q_y)=ad$, while a morphism $Y_a\to Y_1$ would have negative degree. Relabeling $X_0,X_1,X_a,X_{a+1}$ as $u_0,u_1,u_2,u_3$ and $Y_1,Y_a$ as $v_1,v_2$, we see that the induced full subposet has Hasse diagram
\[
\begin{tikzpicture}[x=1.3cm,y=.8cm,>=Latex,every node/.style={font=\small}]
\node (u0) at (0,0) {$u_0$}; \node (u1) at (1,1) {$u_1$};
\node (u2) at (1,2) {$u_2$}; \node (u3) at (2,3) {$u_3$};
\node (v2) at (0,3) {$v_2$}; \node (v1) at (2,2) {$v_1$};
\draw[->] (u0)--(u1); \draw[->] (u1)--(u2); \draw[->] (u2)--(u3);
\draw[->] (u2)--(v2); \draw[->] (u1)--(v1);
\end{tikzpicture}
\]
which is an orientation of the affine Dynkin tree $\widetilde D_5$. Assigning dimension~$2$ to the trivalent vertices $u_1,u_2$ and dimension~$1$ to the four leaves gives $N=D=12$ and $F=0$, contradicting finite representation type by Lemma~\ref{lem:dimension-infinity}.

We conclude that $l=a+1$. Consequently $q_x(fq_y)=q_x^{a+1}f=0$ and $(fq_y)q_y=q_x^{2a}f=0$ (since $2a\geq a+1=l$), so $fq_y$ is annihilated by both endpoint radicals and therefore spans the endpoint socle of $A_0(x,y)$.
\end{proof}

\begin{lemma}
\label{lem:opposite-controls}
In Setting~\ref{set:projective-companion}, let $f\colon x\to y$ and $g\colon y\to z$ be generating rays whose corner bimodules $A_0(x,y)$ and $A_0(y,z)$ are cyclic at $y$ but not at $x$ and $z$, respectively, and let $q=q_y$ generate $\rad R_y$.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item Either $fq^2=0$ or $q^2g=0$.
\item The product subspace $fR_yg\subseteq A_0(x,z)$ has dimension at most one and is annihilated by $\rad R_x$ on the left and by $\rad R_z$ on the right.
\item If $fq\ne0$, $qg\ne0$, and $q^2\ne0$, then
\begin{equation}
 fg=0.
 \label{eq:strong-star-vanishing}
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Because the local ring $R_y=A_0(y,y)$ is commutative and hence cyclic on both sides, the noncyclicity assumptions at $x$ and $z$ imply that $x\ne y$ and $z\ne y$ (though $x$ and $z$ may coincide). Moreover, a one-dimensional corner bimodule is automatically cyclic over both endpoint rings, so $\dim A_0(x,y)\geq2$ and $\dim A_0(y,z)\geq2$. Writing $A_0(x,y)=fR_y\cong k[q]/(q^n)$ with $n\geq2$, take any $t\in\rad R_x$ and write $tf=f\varphi(q)$ for a polynomial $\varphi(q)\in k[q]$. Nilpotence of $t$ implies $\varphi(0)=0$, and if the linear coefficient of $\varphi$ were nonzero, then the powers of $\varphi(q)$ would generate $k[q]/(q^n)$, making $A_0(x,y)=R_xf$ cyclic at $x$, contrary to assumption. Thus $(\rad R_x)f\subseteq fq^2R_y$. Furthermore, for any morphism $h\in A_0(y,x)$, the composition $fh$ lies in $\rad R_x$ because $x\ne y$; hence $f(hf)=(fh)f\in fq^2R_y$, and since $\ann_{R_y}(f)=(q^n)\subseteq(q^2)$, it follows that $hf\in(q^2)$. Applying the dual argument to $g$ yields the four inclusions
\begin{equation}
  \begin{gathered}
    (\rad R_x)f\subseteq fq^2R_y,\qquad
    g(\rad R_z)\subseteq R_yq^2g,\\
    A_0(y,x)f\subseteq(q^2),\qquad
    gA_0(z,y)\subseteq(q^2).
  \end{gathered}
  \label{eq:opposite-control-inclusions}
\end{equation}

We prove (3) first, then (1) and (2). For (3), suppose that
$fq,qg,q^2$ and $fg$ are all nonzero.
Let $\mathcal U$ be the path category of the four-leaf star quiver
\[
\begin{tikzcd}[row sep=small,column sep=small]
  & u\arrow[d,"q_1"] & \\
l\arrow[r,"f"] & y\arrow[r,"g"]\arrow[d,"q_2"] & r \\
  & d &
\end{tikzcd}
\]
in which the two paths $l\xrightarrow{f}y\xrightarrow{g}r$ and $u\xrightarrow{q_1}y\xrightarrow{q_2}d$ cross at $y$ with no relations. We map the five vertices $l,y,r,u,d$ of $\mathcal U$ to the objects of the $\Z$-graded homogeneous category $H$ of $A_0$ having underlying vertices $x,y,z,y,y$ and grading coordinates
\[
  -\deg_\JJ(f),\quad 0,\quad \deg_\JJ(g),\quad -\deg_\JJ(q),\quad \deg_\JJ(q),
\]
respectively, sending the arrows $f,g,q_1,q_2$ to the rays $f,g,q,q$. All four length-two paths in $\mathcal U$ then map to the nonzero rays $fg,fq,qg,q^2$ in $H$, so the functor $\mathcal U\to H$ identifies each nonzero morphism space of $\mathcal U$ with the corresponding one-dimensional morphism space of $H$.

Let $Q$ be the reachability poset of this star, and apply
Lemma~\ref{lem:configuration-retraction} with $r_{ij}$ the image in $H$ of
the unique path from $i$ to $j$ in $\mathcal U$. Because all paths in
$\mathcal U$ have length at most two, any factor in $H$ sharing the endpoints
of a tree path already coincides with its image by thinness, while any factor
reversing a tree arrow would have negative degree. Thus the first cover
implication of Lemma~\ref{lem:configuration-retraction} needs to be checked
only when the product lands on the other outgoing branch $\{r,d\}$, and the
second only when it starts on the other incoming branch $\{l,u\}$. These four
possibilities between the two branches are ruled out as follows:
\[
\begin{array}{c|c|l}
\text{branch comparison}&\text{required equality}&\text{exclusion}\\\hline
r\to d&gh=q&gA_0(z,y)\subseteq(q^2)\\
d\to r&qh=g&g\notin(\rad R_y)A_0(y,z)\\
u\to l&hf=q&A_0(y,x)f\subseteq(q^2)\\
l\to u&hq=f&f\notin A_0(x,y)(\rad R_y).
\end{array}
\]
Specifically, a morphism $h:z\to y$ in the first row would give
$q=gh\in(q^2)$ by~\eqref{eq:opposite-control-inclusions}, which is impossible
for the radical generator $q$, while $qh=g$ in the second row would place the
generator $g$ inside the radical of $A_0(y,z)=R_yg$; the third and fourth
rows are dual for $f$. The projection $H\to\mathcal U$ is therefore a
bimodule retraction, contradicting Lemma~\ref{lem:configuration-retraction}
because the four-leaf star $\mathcal U$ is representation-infinite by
Lemma~\ref{lem:dimension-infinity}.

\smallskip
For (1), suppose for a contradiction that $fq^2\ne0$ and $q^2g\ne0$.
Then $fq,qg,q^2$ are nonzero, so (3) gives $fg=0$. In this case, the last two inclusions in~\eqref{eq:opposite-control-inclusions} sharpen to
\[
  A_0(y,x)f\subseteq(q^3),\qquad gA_0(z,y)\subseteq(q^3),
\]
because if $hf$ had a nonzero $q^2$-term, multiplying on the right by $g$ would give $(hf)g=h(fg)=0$ while $q^2g\ne0$, and dually for $gh$. We now let $\mathcal U$ be the bound quiver category on seven vertices with diagram and single relation
\[
\begin{tikzcd}[row sep=large,column sep=large]
u' & u\arrow[l,"g_1"']\arrow[d,"q_1"] & \\
l\arrow[r,"f_1"] & y\arrow[r,"g_2"]\arrow[d,"q_2"] & r \\
l_d\arrow[r,"f_2"] & d &
\end{tikzcd}
\qquad f_1g_2=0.
\]
We map $l,y,r,u,d$ to the same graded objects as in the star construction above, and we send $l_d$ and $u'$ to $(x,\deg_\JJ(q)-\deg_\JJ(f))$ and $(z,\deg_\JJ(g)-\deg_\JJ(q))$, respectively, mapping $f_1,f_2$ to $f$, $g_1,g_2$ to $g$, and $q_1,q_2$ to $q$. The relation $f_1g_2=0$ holds in $H$ because $fg=0$, and the three remaining length-two paths map to the nonzero rays $q^2,fq,qg$. Defining the projection $\pi\colon H\to \mathcal U$ as before, we verify that no basis morphism of $H$ outside the image of $\mathcal U$ can compose with an arrow image to give a nonzero path image. The possible unwanted products and the reasons they vanish are summarized below:
\[
  \begin{array}{c|c|l}
  \text{target ray in }\mathcal U & \text{product in }H & \text{reason for exclusion} \\ \hline
  q\text{ or }q^2 & gh & gA_0(z,y)\subseteq(q^3) \\
  qg & gv\ (v\in\rad R_z) & \text{inclusion~\eqref{eq:opposite-control-inclusions} and }q^3g\notin k\cdot qg \\
  g & qh & g\text{ is a generating ray} \\
  q\text{ or }q^2 & hf & A_0(y,x)f\subseteq(q^3) \\
  fq & vf\ (v\in\rad R_x) & \text{inclusion~\eqref{eq:opposite-control-inclusions} and }fq^3\notin k\cdot fq \\
  f & hq & f\text{ is a generating ray}.
  \end{array}
\]
At $u$, the first three rows rule out factorizations between $g_1\colon u\to u'$ and the paths through $y$; at $y$, they rule out factorizations between the two outgoing branches $g_2$ and $q_2$. The last three rows provide the dual incoming exclusions at $y$ and $d$, while the remaining vertices have at most one incident branch in the relevant direction. Thus $\pi$ is a bimodule retraction. Assigning dimension~$3$ to $y$, dimension~$2$ to $u$ and $d$, and dimension~$1$ to the four outer vertices $u',l,r,l_d$ gives $N=22$, $D=21$, and $F=1$ from the single relation $f_1g_2=0$. Since $N-F=D$, Lemma~\ref{lem:dimension-infinity} and Lemma~\ref{lem:representation-transfer} again yield a contradiction, completing the proof of~(1).

\smallskip
For~(2), consider the action of $\rad R_x$ on the left or $\rad R_z$ on the right of $fR_yg$. By~\eqref{eq:opposite-control-inclusions}, any such product is a linear combination of terms $fq^mg$ with $m\geq2$. Since either $fq^2=0$ or $q^2g=0$ by~(1), every such term vanishes. Thus $fR_yg$ is annihilated by both $\rad R_x$ and $\rad R_z$, so it lies inside the one-dimensional endpoint socle of $A_0(x,z)$.
\end{proof}

\subsection{Stem products and generating paths}

We next show that the stem product of Definition~\ref{def:stem-product} is determined purely by the ray category $\mathcal P$ via an explicit local formula, and can be nonzero even when the ordinary ray product vanishes.

\begin{proposition}[{\cite[Section~9.1]{BGRS}}]
\label{prop:intrinsic-stem-product}
In Setting~\ref{set:projective-companion}, the stem product on $A_0=k[\mathcal P]$ is determined by the ray category $\mathcal P$: for any composable rays $r\colon x\to y$ and $s\colon y\to z$,
\[
  r\circledast s=\begin{cases}
  rq_y^ns, & \text{where }n\geq0\text{ is the least integer such that }rq_y^ns\ne0,\\
  0, & \text{if }rq_y^ns=0\text{ for all }n\geq0,
  \end{cases}
\]
with $q_y^0=1_y$ and $q_y=0$ when $R_y=k$. The operation $\circledast$ is associative and agrees with the ray product $rs$ whenever $rs\ne0$. Moreover, the same formula computes the product of endpoint subbimodules in any algebra having ray category $\mathcal P$ and satisfying parts (2) and (3) of Lemma~\ref{lem:endpoint-chains}.
\end{proposition}
\begin{proof}
Let $r\colon x\to y$ and $s\colon y\to z$ be composable rays in $\mathcal P$, choose representatives $f\in r$ and $h\in s$ in an algebra with ray category $\mathcal P$, and let $u$ generate $\rad R_y$ (with $u=0$ if $R_y=k$). For each $j\geq0$, set $V_j=R_xfu^jR_yhR_z$. We have $fu^j\ne0$ if and only if the ray product $rq_y^j$ is nonzero: indeed, if $fu^j\ne0$, then $fu^j$ generates the subbimodule $U(fu^j)$ and therefore lies outside its radical $\rad U(fu^j)\supseteq M(f,u^j)$, which means $rq_y^j\ne0$ by~\eqref{eq:ray-product}; conversely, if $fu^j=0$, then $fu^j\in M(f,u^j)$ and $rq_y^j=0$. When $rq_y^j\ne0$, its ray product with $s$ vanishes if and only if $fu^jh\in V_{j+1}$, or equivalently $V_j=V_{j+1}$. Consequently, if $n\geq0$ is the smallest integer for which $rq_y^ns\ne0$, then $U_rU_s=V_0=V_n$, and hence
\begin{equation}
  U_rU_s=U_{rq_y^ns}.
  \label{eq:intrinsic-stem-product}
\end{equation}
If no such $n$ exists, the chain of equalities $V_j=V_{j+1}$ and the nilpotence of $u$ force $U_rU_s=0$. Thus $r\circledast s$ is given by the stated formula in $\mathcal P$. Associativity of $\circledast$ follows immediately from the associativity of subbimodule multiplication, and when $rs\ne0$ the least index is $n=0$, giving $r\circledast s=rs$.
\end{proof}

Example~\ref{ex:zero-ray-span} illustrates the difference between the ordinary ray product and the stem product: there $[\alpha][\beta]=0$ in the ray category, whereas $U_\alpha U_\beta=ku$ is nonzero because inserting the middle radical generator $q$ yields $\alpha q\beta=u\ne0$, so that $[\alpha]\circledast [\beta]=[u]$.

\begin{corollary}
\label{cor:active-zero-pairs}
In Setting~\ref{set:projective-companion}, let $r\colon x\to y$ and $s\colon y\to z$ be composable rays such that $rs=0$ and $r\circledast s\ne0$. Then $r$ and $s$ are generating rays, $r\circledast s=rq_ys$, and $U_{r\circledast s}$ is the one-dimensional endpoint socle of $A_0(x,z)$.
\end{corollary}
\begin{proof}
If the corner bimodule $A_0(x,y)$ containing $r$ were cyclic at $x$, then $rq_y\in\rad A_0(x,y)$ would equal $q_x^ar$ for some $a\geq1$. For every $n\geq1$ we would then have $rq_y^ns=q_x^{an}(rs)=0$, giving $r\circledast s=0$ by Proposition~\ref{prop:intrinsic-stem-product}, a contradiction. By the dual argument for $s$, neither $A_0(x,y)$ nor $A_0(y,z)$ is cyclic at its outer endpoint, so both are cyclic only at $y$. Write $r=fq_y^i$ and $s=q_y^jg$ where $f$ and $g$ are the generating rays of $A_0(x,y)$ and $A_0(y,z)$. By Lemma~\ref{lem:opposite-controls}, $fq_y^mg=0$ for all $m\geq2$, and the entire subspace $fR_yg$ lies in the endpoint socle of $A_0(x,z)$. Since $rs=fq_y^{i+j}g=0$ while $rq_y^ns=fq_y^{i+j+n}g\ne0$ for some $n\geq1$, the only possibility is $i=j=0$ and $n=1$. Thus $r=f$ and $s=g$ are generating rays, $r\circledast s=rq_ys$, and $U_{r\circledast s}$ is the endpoint socle of $A_0(x,z)$.
\end{proof}

\begin{lemma}
\label{lem:generating-paths}
In Setting~\ref{set:projective-companion}, let $f\colon x\to z$ be a generating ray whose corner bimodule $A_0(x,z)$ has dimension at least two. Then $f$ admits no factorization of the form $f=aq_yb$ through a local radical generator $q_y$. In particular, every ordinary path representing $f$ is vertex-simple (visits no vertex twice), and every nonempty proper subsegment of such a path represents a generating ray.
\end{lemma}
\begin{proof}
Suppose for a contradiction that $f=aq_yb$ for some rays $a\colon x\to y$ and $b\colon y\to z$. If $a=1_x$, then $f=q_xb\in(\rad R_x)A_0(x,z)$ lies in the radical of $A_0(x,z)$, contradicting the assumption that $f$ generates $A_0(x,z)$; the case $b=1_z$ is ruled out similarly. If the corner bimodule $A_0(x,y)$ is cyclic at $x$, then $aq_y\in(\rad R_x)A_0(x,y)$, which again places $f=aq_yb$ inside $(\rad R_x)A_0(x,z)$, and symmetrically if $A_0(y,z)$ is cyclic at $z$. In the remaining case, both $A_0(x,y)$ and $A_0(y,z)$ are cyclic only at $y$. Writing $a=a'q_y^i$ and $b=q_y^jb'$ with $a',b'$ generating, we find $f\in a'R_yb'$. By Lemma~\ref{lem:opposite-controls}(2), $a'R_yb'$ is contained in the one-dimensional endpoint socle of $A_0(x,z)$, whereas the generating ray $f$ of a corner bimodule of dimension at least two cannot lie in its endpoint socle. This contradiction rules out any factorization $f=aq_yb$. Finally, any repeated vertex along an ordinary path representing $f$, or any proper (non-generating) subsegment of that path, would produce a factorization of $f$ through a local radical generator $q_y$.
\end{proof}

\subsection{Successor coefficients and primitive reverses}
\label{sec:primitive-ray-equations}

Whereas the preceding restrictions identify which zero products can acquire
socle-valued corrections, we now express the Leibniz condition
\eqref{eq:nonzero-leibniz} in coordinates for a one-cochain of fixed weight
$\chi$, obtaining the linear system that Section~\ref{sec:integral-partial-lifts}
will solve. For each ray $r$, its \emph{successor} $r^+$ specifies the unique
basis element in which a homogeneous one-cochain of weight $\chi$ can take a
nonzero value on $r$, and the \emph{endpoint type} of $r$ determines which
terms of the Leibniz equation on a nonzero product $rs$ survive. We also
analyze how local radical generators factor through return partners, which
couples the coefficients of outgoing and incoming rays.

\begin{definition}
\label{def:primitive-characters}
Evaluating characters in $L$ on the categorical degree $\deg_\JJ\in H_\Z$, we say that a character $\chi\in L$ is \emph{positive} if $\chi(\deg_\JJ)>0$, and \emph{primitive} if it cannot be written as $n\eta$ for an integer $n>1$ and a character $\eta\in L$.
\end{definition}

By Proposition~\ref{prop:primitive-parameter-characters} and the identity $\chi_i(\deg_\JJ)=2s_i$, every residual character $\chi_i$ is both positive and primitive.

\begin{setting}
\label{set:fixed-character}
For the remainder of this section and Section~\ref{sec:integral-partial-lifts}, we fix a positive primitive character $\chi\in L$. For each vertex $x$, we define
\[
  \widehat q_x=\begin{cases}
  q_x, & \text{if }q_x\ne0\text{ and }\ell(q_x)=\chi,\\
  0, & \text{otherwise}.
  \end{cases}
\]
Thus $q_x$ continues to denote the actual homogeneous generator of $\rad R_x$ from Setting~\ref{set:projective-companion}, whereas $\widehat q_x$ retains $q_x$ only when its weight equals the fixed character $\chi$.
\end{setting}

\begin{definition}
\label{def:successor-types}
Work with $A_0=k[\mathcal P]$ and a positive primitive character $\chi$ as in Settings~\ref{set:projective-companion} and~\ref{set:fixed-character}.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item A vertex $x$ is \emph{supporting} (for $\chi$) if $\widehat q_x\ne0$, that is, if $q_x\ne0$ and $\ell(q_x)=\chi$. More generally, $x$ has \emph{primitive local weight} if $q_x\ne0$ and $\ell(q_x)$ is primitive in $L$.
\item A nonidentity ray $r\colon x\to y$ is \emph{shiftable} if there is a ray $r^+\colon x\to y$ of weight $\ell(r)+\chi$, which we call the \emph{successor} of $r$.
\item The \emph{endpoint type} of a shiftable ray $r\colon x\to y$ is classified by which of the endpoint actions $\widehat q_xr$ and $r\widehat q_y$ are nonzero:
\[
\begin{array}{c|c|l}
\text{Name} & \text{Symbol} & \text{Defining condition} \\ \hline
\text{left-sided} & \mathsf L & \widehat q_xr=r^+\ne0,\ r\widehat q_y=0 \\
\text{right-sided} & \mathsf R & \widehat q_xr=0,\ r\widehat q_y=r^+\ne0 \\
\text{two-sided} & \mathsf B & \widehat q_xr=r\widehat q_y=r^+\ne0.
\end{array}
\]
We say that $r$ is \emph{one-sided} if its endpoint type is $\mathsf L$ or $\mathsf R$.
\end{enumerate}
\end{definition}

The three endpoint types exhaust all shiftable rays.

\begin{lemma}
\label{lem:successor-trichotomy}
In Settings~\ref{set:projective-companion} and~\ref{set:fixed-character},
every shiftable ray $r\colon x\to y$ satisfies
$r^+=\widehat q_xr$ or $r^+=r\widehat q_y$. Thus it has exactly one
of the types in Definition~\ref{def:successor-types}(3).
\end{lemma}
\begin{proof}
The corner bimodule $A_0(x,y)$ is cyclic over at least one of its endpoint rings $R_x$ or $R_y$, so its rays are successive powers of that endpoint's radical generator applied to the generating ray of $A_0(x,y)$. The weight difference $\ell(r^+)-\ell(r)=\chi$ must therefore be a positive integer multiple of the weight of that radical generator. Because $\chi$ is primitive, the multiple is necessarily~$1$, which means that $r^+$ is obtained from $r$ by a single multiplication by $\widehat q_x$ on the left or by $\widehat q_y$ on the right (and $r^+$ is unique because each weight space in $A_0(x,y)$ is at most one-dimensional).
\end{proof}

Notice the distinction between cyclicity in Definition~\ref{def:generating-rays}, which is a property of the entire corner bimodule $A_0(x,y)$ over $R_x$ or $R_y$, and the endpoint type $\mathsf L,\mathsf R,\mathsf B$, which records whether the action of weight $\chi$ on a specific shiftable ray $r$ remains nonzero on the left, on the right, or on both sides.

For example, if $A_0(x,y)$ is a three-dimensional corner bimodule generated on the left at a supporting vertex $x$, its rays are $f$, $\widehat q_xf$, and $\widehat q_x^2f$, which lie in endpoint layers $0$, $1$, and $2$, respectively. The rays $f$ and $\widehat q_xf$ are shiftable, with successors $\widehat q_xf$ and $\widehat q_x^2f$, whereas the socle ray $\widehat q_x^2f$ is unshiftable. If the right action of $\widehat q_y$ satisfies $f\widehat q_y=\widehat q_xf$, then both $f$ and $\widehat q_xf$ have type $\mathsf B$; if instead $f\widehat q_y=0$, then both have type $\mathsf L$.

Over a coefficient ring $R$, any normalized $R$-linear one-cochain $\delta$ of weight $\chi$ vanishes on the primitive idempotents $1_x$ and on all unshiftable rays, and is determined on shiftable nonidentity rays $r$ by coefficients $c_r\in R$ via $\delta(r)=c_r r^+$. On a nonzero product $rs=t$ of nonidentity rays, the Leibniz equation $\delta(rs)=\delta(r)s+r\delta(s)$ compares $c_t t^+$ with $c_r r^+s+c_s rs^+$. We refer to the products $r^+s$ and $rs^+$ as the \emph{successor substitutions} of $rs$; each substitution either equals $t^+$ or vanishes.

Before tabulating these equations, we note a basic consequence of primitive local weight that will be used throughout our analysis.

\begin{lemma}
\label{lem:primitive-action-generation}
In Setting~\ref{set:projective-companion}, let $f\colon x\to y$ be a generating ray, and suppose that $\ell(q_x)$ is primitive. If $q_xf\ne0$, then $A_0(x,y)=R_xf$. If in addition $A_0(x,y)$ is cyclic at $y$, then $\ell(q_y)=\ell(q_x)$ and $q_xf=fq_y\ne0$. The dual assertions hold when $\ell(q_y)$ is primitive and $fq_y\ne0$.
\end{lemma}
\begin{proof}
If $A_0(x,y)$ is cyclic at $y$, then $q_xf\ne0$ must take the form $q_xf=fq_y^a$ for some integer $a\geq1$. Comparing weights gives $\ell(q_x)=a\ell(q_y)$, and the primitivity of $\ell(q_x)$ implies $a=1$. Iterating the relation $q_xf=fq_y$ then shows that $R_xf=fR_y=A_0(x,y)$. If $A_0(x,y)$ is not cyclic at $y$, then Lemma~\ref{lem:endpoint-chains}(3) immediately implies that $A_0(x,y)=R_xf$. The second assertion follows by the same weight comparison, and the dual statements follow by passing to the opposite algebra.
\end{proof}

\begin{lemma}
\label{lem:successor-substitutions}
In Settings~\ref{set:projective-companion} and~\ref{set:fixed-character}, let $rs=t$ be a nonzero product of nonidentity rays. If $t$ is unshiftable, then both successor substitutions $r^+s$ and $rs^+$ vanish (whenever defined), so $\delta(rs)=\delta(r)s+r\delta(s)$ imposes no condition on the coefficients $c_r,c_s$. If $t$ is shiftable, the possible endpoint types of $(r,s)$ and the resulting Leibniz equations for $c_t$ are given by the following table (where the entry ``any'' allows either a shiftable or an unshiftable ray):
\begin{equation}
  \label{eq:product-type-table}
  \begin{array}{c|c|c}
  \text{Type of }t=rs & \text{Types of }(r,s) & \text{Leibniz equation} \\ \hline
  \mathsf L & (\mathsf L,\text{any}) & c_t=c_r \\
  \mathsf L & (\mathsf B,\mathsf L) & c_t=c_r+c_s \\
  \mathsf R & (\text{any},\mathsf R) & c_t=c_s \\
  \mathsf R & (\mathsf R,\mathsf B) & c_t=c_r+c_s \\
  \mathsf B & (\mathsf B,\mathsf B)\text{ or }(\mathsf L,\mathsf R) & c_t=c_r+c_s.
  \end{array}
\end{equation}
\end{lemma}
\begin{proof}
Let $rs=t\ne0$ with $r\colon x\to y$ and $s\colon y\to z$. If $t$ is unshiftable, then $A_0(x,z)$ has no ray of weight $\ell(t)+\chi$, so neither $r^+s$ nor $rs^+$ can be nonzero.

Assume now that $t$ is shiftable. Suppose first that $t$ has type $\mathsf L$, so that $t^+=\widehat q_xrs\ne0$ while $rs\widehat q_z=0$. Since $\widehat q_xrs\ne0$, we have $\widehat q_xr\ne0$, so $r$ is shiftable of type $\mathsf L$ or $\mathsf B$ and $r^+s=\widehat q_xrs=t^+$.
\begin{itemize}
\item If $r$ has type $\mathsf L$, then $r\widehat q_y=0$. If $s$ is shiftable, its successor $s^+$ equals either $\widehat q_ys$ or $s\widehat q_z$; in either case $rs^+$ equals $r\widehat q_ys=0$ or $rs\widehat q_z=0$. Thus only the first substitution $r^+s=t^+$ is nonzero, yielding $c_t=c_r$.
\item If $r$ has type $\mathsf B$, then $r\widehat q_y=\widehat q_xr$, so $r\widehat q_ys=\widehat q_xrs=t^+\ne0$. Hence $\widehat q_ys\ne0$, which means $s$ is shiftable with a nonzero left action, while $s\widehat q_z$ cannot equal $\widehat q_ys$ because $rs\widehat q_z=0\ne r\widehat q_ys$. Thus $s$ has type $\mathsf L$ and $rs^+=r\widehat q_ys=t^+$, giving $c_t=c_r+c_s$.
\end{itemize}
The two rows for $t$ of type $\mathsf R$ follow symmetrically by passing to the opposite algebra.

Finally, suppose that $t$ has type $\mathsf B$, so that $t^+=\widehat q_xrs=rs\widehat q_z\ne0$. Then $\widehat q_xr\ne0$ and $s\widehat q_z\ne0$, so $r\in\{\mathsf L,\mathsf B\}$ and $s\in\{\mathsf R,\mathsf B\}$. The mixed pairs $(\mathsf L,\mathsf B)$ and $(\mathsf B,\mathsf R)$ cannot occur: for $(\mathsf L,\mathsf B)$ we would have $t^+=rs\widehat q_z=r\widehat q_ys=0$, and for $(\mathsf B,\mathsf R)$ we would have $t^+=\widehat q_xrs=r\widehat q_ys=0$. In the remaining cases $(\mathsf L,\mathsf R)$ and $(\mathsf B,\mathsf B)$, both $r^+s=\widehat q_xrs$ and $rs^+=rs\widehat q_z$ equal $t^+$, which gives $c_t=c_r+c_s$.
\end{proof}

We now turn to factorizations of a primitive local generator $q_x$ through other vertices. For a factorization $q_x=fh$ through a vertex $y\ne x$, if $\ell(q_x)=\chi$ and $q_x^2\ne0$, Lemma~\ref{lem:successor-substitutions} yields a linear relation linking $c_f$, $c_h$, and $c_{q_x}$. We first describe the corner subcategories formed by the vertices through which such factorizations pass.

\begin{definition}
\label{def:primitive-return-corner}
Using the local radical generators $q_x$ of Setting~\ref{set:projective-companion} (independently of the fixed character $\chi$):
\begin{enumerate}[label={\upshape(\arabic*)}]
\item A \emph{primitive reverse} of a ray $f\colon x\to y$ is a ray $h\colon y\to x$ satisfying $fh=q_x\ne0$ and $hf=q_y\ne0$ (neither $f$ nor $h$ is required to be shiftable).
\item A \emph{return partner} of $x$ is a vertex $y\ne x$ for which there exists a generating ray $f\colon x\to y$ that admits a primitive reverse and satisfies $q_xf=fq_y\ne0$.
\item Writing $\mathcal V_x$ for the set consisting of $x$ together with all of its return partners, the \emph{primitive return corner} $\mathcal K_x$ is the full corner subcategory of $A_0$ on $\mathcal V_x$.
\end{enumerate}
\end{definition}

\begin{lemma}
\label{lem:primitive-cyclic-corners}
Work in Setting~\ref{set:projective-companion}, with primitive reverses and return corners as in Definition~\ref{def:primitive-return-corner}.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item Let $f\colon x\to y$ ($x\ne y$) be a generating ray whose corner bimodule $A_0(x,y)$ is cyclic at both endpoints with $q_xf=fq_y\ne0$, and suppose that $\ell(q_x)$ is primitive. If $fA_0(y,x)\ne0$, then the generating ray $h$ of $A_0(y,x)$ satisfies
\[
  fh=q_x,\qquad hf=q_y.
\]
\item Let $x$ be a vertex of primitive local weight. The generating rays $f\colon x\to y$ ($y\ne x$) that admit a primitive reverse and satisfy $q_xf=fq_y\ne0$ are linearly ordered by factorization, and the primitive return corner $\mathcal K_x$ is a basic cyclic Nakayama algebra.
\item As $x$ ranges over all vertices of primitive local weight with $N_x\geq3$, the vertex sets $\mathcal V_x$ are pairwise disjoint or equal, and every factorization $q_x=uv$ into nonidentity rays $u\colon x\to y$ and $v\colon y\to x$ has its intermediate vertex $y$ in $\mathcal K_x$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textit{(1)} Because $A_0(x,y)=fR_y$ is cyclic at $y$, multiplying the generating ray $h$ of $A_0(y,x)$ by powers of $q_y$ or $q_x$ simply multiplies $fh$ by powers of $q_x$. The assumption $fA_0(y,x)\ne0$ therefore ensures that $fh=q_x^a\ne0$ for some integer $a\geq1$. Since $h$ generates the corner, no nonzero return through $y$ has a smaller exponent. If $a\geq2$, then the faithful projective support at $x$ contains the four-point subposet with lower elements $q_x,f$ and upper elements $q_x^a,q_xf$. All four comparisons from $\{q_x,f\}$ to $\{q_x^a,q_xf\}$ hold because $q_xf=fq_y$ and $fh=q_x^a$. On the other hand, $q_x$ and $f$ are incomparable (since $f$ is generating and $a\geq2$ is minimal), and by left cancellation $q_x^a$ and $q_xf$ are likewise incomparable, while neither upper element can precede a lower element by degree. Thus $\{q_x,f,q_x^a,q_xf\}$ forms a four-point crown, contradicting Lemma~\ref{lem:dimension-infinity}. Hence $a=1$ and $fh=q_x$. Since $f(hf)=(fh)f=q_xf=fq_y\ne0$, we also have $hf=q_y$.

\textit{(2)} By Definition~\ref{def:primitive-return-corner} and Lemma~\ref{lem:primitive-action-generation}, the targets of the specified generating rays $f\colon x\to y$ are precisely the return partners of $x$, and each associated corner bimodule $A_0(x,y)$ is cyclic at both endpoints. Given two such rays $f_i\colon x\to y_i$ and $f_j\colon x\to y_j$, their primitive reverses show that both $f_i$ and $f_j$ precede both $q_xf_i$ and $q_xf_j$ in the faithful projective support at $x$. By left cancellation of $q_x$, $f_i$ and $f_j$ are comparable if and only if $q_xf_i$ and $q_xf_j$ are comparable; moreover, no upper element $q_xf_i$ can precede a lower element $f_j$ because a generating ray $f_j$ cannot factor through $q_x$ (Lemma~\ref{lem:generating-paths}). If $f_i$ and $f_j$ were incomparable, the four rays $\{f_i,f_j,q_xf_i,q_xf_j\}$ would therefore form a four-point crown. Consequently, these outgoing generating rays form a chain under factorization. Since their categorical degrees lie strictly between $0$ and $\deg_\JJ(q_x)$ and no two distinct rays from $x$ to the same partner have the same weight, the return partners of $x$ may be listed in strictly increasing factorization order as $y_1,\ldots,y_t$.

For $1\leq i<j\leq t$, let $h_{ij}\colon y_i\to y_j$ be the ray satisfying $f_ih_{ij}=f_j$, and let $h_i\colon y_i\to x$ be the primitive reverse of $f_i$. Since $f_i(h_{ij}h_j)=f_jh_j=q_x=f_ih_i\ne0$, left cancellation (Lemma~\ref{lem:ray-cancellation}) gives $h_{ij}h_j=h_i$, so setting $h_{ji}:=h_jf_i\colon y_j\to y_i$ yields
\[
 f_ih_{ij}=f_j,\qquad h_{ij}h_j=h_i,\qquad
 h_{ij}h_{ji}=h_if_i=q_{y_i},\qquad
 h_{ji}h_{ij}=h_jf_j=q_{y_j}.
\]
Each $h_{ij}$ is a generating ray of $A_0(y_i,y_j)$: if it were proper, cyclicity at one endpoint would express $h_{ij}$ as $q_{y_i}u$ or $u q_{y_j}$, and cancelling $q_{y_i}$ from $h_{ij}h_{ji}=q_{y_i}$ (or $q_{y_j}$ from $h_{ji}h_{ij}=q_{y_j}$) would factor $1_{y_i}$ or $1_{y_j}$ through a distinct vertex. The same argument shows that each $h_{ji}$ and each $h_i$ is a generating ray.

By associativity, $q_{y_i}h_{ij}=h_{ij}q_{y_j}$, and all local generators $q_{y_i}$ share the primitive weight of $q_x$. If $q_{y_i}h_{ij}=h_{ij}q_{y_j}\ne0$, Lemma~\ref{lem:primitive-action-generation} and its dual show that $A_0(y_i,y_j)$ is cyclic at both endpoints; if $q_{y_i}h_{ij}=h_{ij}q_{y_j}=0$, both endpoint radicals annihilate $h_{ij}$ and the corner is one-dimensional. In either case, the nonzero elements of
\[
 h_{ij},\ q_{y_i}h_{ij},\ q_{y_i}^2h_{ij},\ \ldots
\]
form a basis of $A_0(y_i,y_j)$, and the same description applies to $A_0(y_j,y_i)$ and to the corners between $x$ and each $y_i$.

When $t>0$, take the consecutive cycle arrows to be $f_1$, $h_{12},\ldots,h_{t-1,t}$, and $h_t$. By left cancellation in $f_ih_{ij}=f_j$, the composite of these arrows along the segment from $y_i$ to $y_j$ equals $h_{ij}$, the complementary segment from $y_j$ to $y_i$ equals $h_jf_i=h_{ji}$, the segments from and to $x$ equal $f_i$ and $h_i$, and one full turn based at any vertex $v\in\mathcal V_x$ equals $q_v$. The resulting algebra homomorphism from the path algebra of the oriented cycle
\[
 x\longrightarrow y_1\longrightarrow\cdots\longrightarrow y_t
 \longrightarrow x
\]
to $\mathcal K_x$ is surjective because the corner bases above consist precisely of the nonzero images of cycle paths. Since paths sharing the same endpoints differ by a number of full turns, their nonzero images have distinct categorical degrees and are linearly independent; thus the kernel is spanned by paths mapping to zero, and $\mathcal K_x$ is a basic cyclic Nakayama algebra (when $t=0$, the same holds for $\mathcal K_x=R_x=k[q_x]/(q_x^{N_x})$ on a single loop).

\textit{(3)} Let $x_0$ be any vertex of primitive local weight $\xi=\ell(q_{x_0})$, and let $x_1,x_2\in \mathcal V_{x_0}\setminus\{x_0\}$ be two distinct return partners of $x_0$, reached by generating rays $u\colon x_0\to x_1$ and $v\colon x_0\to x_2$ with primitive reverses $\bar u,\bar v$. By the chain property in~(2), we may assume after swapping $x_1$ and $x_2$ if necessary that $v=uw$ for a ray $w\colon x_1\to x_2$. Setting $h=\bar v u\colon x_2\to x_1$, we have
\[
  hw=\bar v uw=\bar v v=q_{x_2},\qquad u(w h)=(uw)\bar v u=v\bar v u=q_{x_0} u\ne0.
\]
Since $q_{x_0}$, $q_{x_1}$, and $q_{x_2}$ all have weight $\xi$, the nonzero ray $w h\in R_{x_1}$ has weight $\xi$ and therefore equals $q_{x_1}$. Neither $w$ nor $h$ can be a proper ray, since pulling out a local generator from $w h=q_{x_1}$ or $hw=q_{x_2}$ would factor $1_{x_1}$ or $1_{x_2}$ through a distinct vertex. By associativity,
\[
  q_{x_1}w=(w h)w=w(hw)=w q_{x_2},\qquad q_{x_2}h=(hw)h=h(w h)=hq_{x_1}.
\]
If either $N_{x_1}\geq3$ or $N_{x_2}\geq3$, then $q_{x_1}^2=w q_{x_2}h$ or $q_{x_2}^2=hq_{x_1}w$ is nonzero, so $q_{x_1}w=w q_{x_2}\ne0$ and $q_{x_2}h=hq_{x_1}\ne0$; hence $x_1$ and $x_2$ are mutual return partners whenever $\max(N_{x_1},N_{x_2})\geq3$. Likewise, if $N_{x_0}\geq3$, then $u\bar u q_{x_0}=q_{x_0}^2\ne0$ implies $q_{x_1}\bar u=\bar u q_{x_0}\ne0$, so $x_0\in \mathcal V_{x_1}$; if both $N_{x_0}\geq3$ and $N_{x_1}\geq3$, the argument above gives $\mathcal V_{x_1}\subseteq \mathcal V_{x_0}$, and interchanging $x_0$ and $x_1$ gives $\mathcal V_{x_0}\subseteq \mathcal V_{x_1}$.

Now suppose that $N_x\geq3$ and $N_{x'}\geq3$, and let $z\in \mathcal V_x\cap \mathcal V_{x'}$. Then $z$ has the same primitive local weight as $x$ and $x'$. If $N_z\geq3$, the equality just proved gives $\mathcal V_x=\mathcal V_z=\mathcal V_{x'}$. If instead $N_z=2$, then since $N_x\geq3$ and $N_{x'}\geq3$, the reverse rays from $z$ to $x$ and to $x'$ show as above that $x,x'\in \mathcal V_z$; applying the preceding paragraph to the partners $x,x'$ of $z$ shows that $x$ and $x'$ are mutual return partners, and hence $\mathcal V_x=\mathcal V_{x'}$. Thus the sets $\mathcal V_x$ ($N_x\geq3$) are pairwise disjoint or equal.

Finally, suppose that $q_x=uv$ is a factorization of $q_x$ into nonidentity rays $u\colon x\to y$ and $v\colon y\to x$ at a vertex $x$ of primitive local weight $\xi$ with $N_x\geq3$ (so $q_x^2\ne0$). Then $u(vu)=(uv)u=q_xu\ne0$ (since $q_x^2=q_xuv\ne0$), so $vu=q_y^j\ne0$ for some $j\geq1$. Comparing weights gives $\xi=j\ell(q_y)$, so primitivity of $\xi$ implies $j=1$ and $vu=q_y$. Because $q_x^2=uvuv\ne0$, we have $q_xu=uq_y\ne0$ and $vq_x=q_yv\ne0$, and both $u$ and $v$ are generating rays because $uv=q_x$ cannot contain an extra local radical factor. Thus $y\in \mathcal V_x$, so the factorization passes through $\mathcal K_x$.
\end{proof}

The next chain property is used in the proof of
Proposition~\ref{prop:proper-ray-products}(1) and~(4) in
Appendix~\ref{app:proper-products}: it compares generating rays that leave
a primitive return corner.

\begin{lemma}
\label{lem:external-hom-chain}
In Setting~\ref{set:projective-companion}, let $x$ be a vertex of primitive local weight with $N_x\geq3$. Then the generating rays $f\colon x\to y$ satisfying $q_xf\ne0$ and $y\notin \mathcal V_x$ are linearly ordered by factorization. The dual statement holds for incoming generating rays $g\colon y\to x$ with $gq_x\ne0$ and $y\notin \mathcal V_x$.
\end{lemma}
\begin{proof}
Suppose for a contradiction that $f\colon x\to y$ and $h\colon x\to z$ are two incomparable generating rays with $q_xf\ne0$, $q_xh\ne0$, and $y,z\notin \mathcal V_x$. In the faithful projective support at $x$, consider the five rays
\[
  1_x,\quad q_x,\quad q_x^2,\quad q_xf,\quad q_xh.
\]
Clearly $1_x<q_x$, and $q_x$ precedes each of $q_x^2$, $q_xf$, and $q_xh$. By left cancellation of $q_x$, the elements $q_xf$ and $q_xh$ are incomparable because $f$ and $h$ are incomparable. Neither $q_x^2\leq q_xf$ nor $q_xf\leq q_x^2$ can hold: the first inequality would cancel to $q_x\leq f$, contradicting Lemma~\ref{lem:generating-paths}, while the second would cancel to $fa=q_x$ for some ray $a\colon y\to x$, placing $y$ in $\mathcal K_x$ by Lemma~\ref{lem:primitive-cyclic-corners}(3). The same holds for $q_xh$, and degree considerations rule out any remaining comparisons. The five points therefore form a four-leaf star with center $q_x$ and leaves $1_x,q_x^2,q_xf,q_xh$, which is impossible by Lemma~\ref{lem:dimension-infinity}.
\end{proof}

\subsection{First and last arrows of generating rays}

To construct our integral coefficient lift in Section~\ref{sec:integral-partial-lifts}, we will define the coefficient $c_f$ of a generating one-sided ray $f$ in terms of the first (or last) ordinary arrow along a path representing $f$. For this prescription to be well defined, all ordinary paths representing $f$ must share the same initial (or terminal) arrow. Constraints on multiple paths representing the same ray play a central role in \cite{BGRS,BongartzMild}; we establish the exact uniqueness property we need in the next proposition.

\begin{proposition}
\label{prop:controlled-contours}
In Settings~\ref{set:projective-companion} and~\ref{set:fixed-character}, all ordinary paths representing a generating left-sided ray begin with the same ordinary arrow. Dually, all ordinary paths representing a generating right-sided ray end with the same ordinary arrow.
\end{proposition}

The proof of Proposition~\ref{prop:controlled-contours} is given in Appendix~\ref{app:controlled-contours}, where we show that two distinct initial arrows for a generating left-sided ray would allow one to construct a bimodule retraction onto the incidence category of a representation-infinite tree.

The Leibniz equations of Lemma~\ref{lem:successor-substitutions} also constrain products $rs$ of generating rays whose output $rs$ is a \emph{proper} shiftable ray. A key source of such proper products is a path that leaves the primitive return corner $\mathcal K_x$ and returns to $x$ with value $\widehat q_x^2$ at a vertex where $\widehat q_x^3\ne0$.

\begin{definition}
\label{def:nondeep-return}
In Settings~\ref{set:projective-companion} and~\ref{set:fixed-character}, a \emph{nondeep external return at $x$} is a pair of generating rays ${f_0}\colon x\to y$ of type $\mathsf L$ and $l\colon y\to x$ of type $\mathsf R$, with $y\notin \mathcal V_x$, such that
\[
  {f_0}l=\widehat q_x^2\quad\text{and}\quad\widehat q_x^3\ne0.
\]
\end{definition}

The adjective \emph{nondeep} reflects the condition $\widehat q_x^3\ne0$, which means that the return value ${f_0}l=\widehat q_x^2$ is shiftable (with successor $\widehat q_x^3$) rather than lying in the socle of $R_x$.

For instance, in the standard algebra $B_0$ of
Example~\ref{ex:nonstandard-pair}, assigning weights $0$, $2$, and $1$ to
$a$, $b$, and $q$ respects the relation $ba=q^2$ and defines an integer ray
weight taking $q$ to $1$, so $\ell(q)$ is primitive. For $\chi=\ell(q)$, the
generating rays $b:2\to1$ and $a:1\to2$ have types $\mathsf L$ and
$\mathsf R$, respectively, because $qb\ne0$ and $aq\ne0$ while $\widehat q_1=0$
(the radical of $B_0(1,1)$ is spanned by $w=aqb$, of weight $3\chi\ne\chi$).
Their product $ba=q^2$ has endpoint layer two and successor $q^3\ne0$, and
vertex $1$ is not a return partner of $2$ since $bB_0(1,2)=\operatorname{span}(q^2,q^3)$
does not contain $q$. Thus $(b,a)$ is a nondeep external return at vertex $2$,
illustrating Proposition~\ref{prop:proper-ray-products}(3)(a) below.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex,scale=.9,every node/.style={font=\small}]
\draw[rounded corners] (-.65,-.7) rectangle (5.15,1.65);
\node at (4.6,1.3) {$\mathcal K_x$};
\node (x) at (0,0) {$x$};
\node (v1) at (1.5,1) {$v_1$};
\node (dots) at (3,1) {$\cdots$};
\node (vt) at (4.5,0) {$v_t$};
\draw[->] (x)--(v1); \draw[->] (v1)--(dots);
\draw[->] (dots)--(vt); \draw[->] (vt) to[bend left=14] (x);
\node at (2.3,.3) {one cycle gives $\widehat q_x$};
\node (y) at (0,-2.1) {$y\notin \mathcal V_x$};
\draw[->] (x) to[bend right=28] node[left] {${f_0}\ (\mathsf L)$} (y);
\draw[->] (y) to[bend right=28] node[right] {$l\ (\mathsf R)$} (x);
\node[align=left] at (3,-1.8) {${f_0}l=\widehat q_x^2$,\quad $l{f_0}=0$\\$\widehat q_x^3\ne0$,\quad $\widehat q_x^4=0$};
\end{tikzpicture}
\caption{A primitive return corner $\mathcal K_x$ together with a nondeep external return $({f_0},l)$ through $y\notin \mathcal V_x$. The cycle arrows depict the cycle in Lemma~\ref{lem:primitive-cyclic-corners}(2), whereas ${f_0}$ and $l$ are generating rays that may be composite paths in the quiver of $A_0$. The relations $l{f_0}=0$ and $\widehat q_x^4=0$ (so $N_x=4$) are established in Lemma~\ref{lem:nondeep-two-object-return}.}
\label{fig:primitive-corner-return}
\end{figure}

The next proposition, proved in Appendix~\ref{app:proper-products}, catalogs all proper shiftable products of generating rays and describes how nondeep external returns interact with other rays at $x$.
These restrictions determine how the coefficient of a product depends
on the coefficients of its generating factors. We use them to extend a
solution of the Leibniz equations from two-sided rays to one-sided rays in
Theorem~\ref{thm:integral-partial-lifting}.

\begin{proposition}
\label{prop:proper-ray-products}
Work in Settings~\ref{set:projective-companion} and~\ref{set:fixed-character}, with endpoint layers as in Definition~\ref{def:generating-rays}, endpoint types as in Definition~\ref{def:successor-types}, and primitive return corners $\mathcal K_x$ as in Definition~\ref{def:primitive-return-corner}.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item If a generating ray $f\colon x\to y$ has type $\mathsf L$ (respectively, $\mathsf R$), then $\dim A_0(x,y)\leq3$, with equality implying $N_x=3$ (respectively, $N_y=3$). Moreover, whenever a nonzero product $rs$ and its first factor $r$ both have type $\mathsf L$, they have the same endpoint layer; the dual statement holds when $rs$ and $s$ both have type $\mathsf R$.
\item If $r\colon x\to y$ of type $\mathsf B$ and $s\colon y\to z$ of type $\mathsf L$ are generating rays whose product $rs$ is proper and shiftable, then $rs$ has endpoint layer~$1$, the source $x$ has local length $N_x=3$ ($\widehat q_x^2\ne0$ and $\widehat q_x^3=0$), and $r$ admits a primitive reverse (so $y\in \mathcal V_x$). The dual statement holds for generating rays of types $(\mathsf R,\mathsf B)$.
\item Let $r\colon x\to y$ of type $\mathsf L$ and $s\colon y\to z$ of type $\mathsf R$ be generating rays whose product $rs$ is proper and shiftable. Then $rs$ has endpoint layer~$2$:
\begin{enumerate}[label={\upshape(\alph*)}]
\item If $x=z$, so that $rs=\widehat q_x^2\in R_x$, then $(r,s)$ is a nondeep external return at $x$ (Definition~\ref{def:nondeep-return}).
\item If $x\ne z$, write $rs=\widehat q_x^2f=f\widehat q_z^2$ where $f\colon x\to z$ is the generating ray of $A_0(x,z)$. Then at least one of the factorizations
\[
  r=fa,\quad as=\widehat q_z^2\qquad\text{or}\qquad s=bf,\quad rb=\widehat q_x^2
\]
holds, where $(a,s)$ (respectively, $(r,b)$) is a nondeep external return at $z$ (respectively, at $x$) and $a$ (respectively, $b$) is a generating one-sided ray.
\end{enumerate}
\item If $x$ admits a nondeep external return, then there is no generating two-sided ray $f\colon x\to z$ with $z\notin \mathcal V_x$ and $\widehat q_xf\ne0$, and dually no generating two-sided ray $g\colon z\to x$ with $z\notin \mathcal V_x$ and $g\widehat q_x\ne0$.
\end{enumerate}
\end{proposition}

For convenience, the table below summarizes the local ray terminology introduced in this section and its role in the coefficient equations. Note that the endpoint-type symbols $\mathsf L,\mathsf R,\mathsf B$ label the three shiftable ray actions, independently of the weight lattice $L$ and of the auxiliary algebra $B_\chi$ constructed in the next section.
\begin{center}
\small
\begin{tabularx}{\textwidth}{@{}lX@{}}
\toprule
Data & Terms and their roles \\\midrule
Corner bimodule & Generating/proper rays, cyclicity and endpoint layers
(Definition~\ref{def:generating-rays}) describe its basis and endpoint actions. \\
Products & The stem product (Definition~\ref{def:stem-product}) records
multiplication of endpoint subbimodules, including when the ray product is zero. \\
Fixed weight $\chi$ & Supporting vertices, shiftable rays and successors
(Definition~\ref{def:successor-types}) specify where a cochain of weight
$\chi$ can be nonzero. \\
Leibniz equations & The endpoint types $\mathsf L,\mathsf R,\mathsf B$
determine which terms survive in~\eqref{eq:partial-leibniz-group}. \\
Returns & Primitive reverses and return partners describe products equal
to a local generator; nondeep external returns have value $\widehat q_x^2$
with $\widehat q_x^3\ne0$ (Definition~\ref{def:nondeep-return}). \\
Exclusions & Homogeneous categories and faithful supports realize
factorizations in representation-finite categories; four-point crowns
contradict Lemma~\ref{lem:dimension-infinity}. \\
\bottomrule
\end{tabularx}
\end{center}

\section{Integral lifting via centralizers and four-point crowns}
\label{sec:integral-partial-lifts}

The local restrictions established in Section~\ref{sec:local-ray-geometry} govern how endpoint layers and endpoint types behave under nonzero compositions of rays. Continuing in Settings~\ref{set:projective-companion} and~\ref{set:fixed-character} for a fixed positive primitive character $\chi\in L$, we now use those restrictions to lift modulo-two solutions of the nonzero-product Leibniz equations to the integers. The equations involving only two-sided rays turn out to be the additive-weight relations of a strictly smaller weighted multiplication table obtained from a centralizer quotient, to which our inductive hypothesis applies. Once the two-sided coefficients are lifted, the remaining equations for generating one-sided rays reduce to a linear system on a bipartite graph, and the absence of four-point crowns ensures that the right-hand sides are constant on each connected component.

\subsection{The coefficient equations and their two-sided part}

For each shiftable nonidentity ray $r$, let $c_r$ denote its scalar coefficient in a normalized one-cochain $\delta(r)=c_r r^+$ of weight $\chi$, and set $c_r=0$ when $r$ is an identity or an unshiftable ray. For any nonzero product $rs=t$ of nonidentity rays whose output $t$ is shiftable, the Leibniz identity $\delta(rs)=\delta(r)s+r\delta(s)$ takes the form
\begin{equation}
  c_t=\epsilon_L c_r+\epsilon_R c_s,
  \qquad
  \epsilon_L=\begin{cases}1, & \text{if }r^+s=t^+,\\ 0, & \text{otherwise},\end{cases}
  \quad
  \epsilon_R=\begin{cases}1, & \text{if }rs^+=t^+,\\ 0, & \text{otherwise}.
  \end{cases}
  \label{eq:partial-leibniz-group}
\end{equation}
By Lemma~\ref{lem:successor-substitutions}, if $t=rs\ne0$ is unshiftable, then $\epsilon_L=\epsilon_R=0$ and the Leibniz condition on $(r,s)$ holds trivially as $0=0$. No condition is imposed on pairs $(r,s)$ with $rs=0$.

In the terminology of Kostin and Novikov \cite[Section~2]{KostinNovikov},
\eqref{eq:partial-leibniz-group} is the normalized one-cocycle condition for a
\emph{natural system} on $\mathcal P\setminus\{0\}$: at each nonzero ray $r$,
the coefficient group is the component of $\Z[\mathcal P]$ with the same
endpoints as $r$ and weight $\ell(r)+\chi$ (which for a nonidentity ray $r$
is $\Z r^+$ when $r$ is shiftable and zero otherwise), on which a nonzero
factorization $r\mapsto arb$ acts by $u\mapsto aub$. Working at the cochain
level before quotienting by coboundaries, the next theorem establishes
integral lifting for this coefficient system.

\begin{theorem}
\label{thm:integral-partial-lifting}
Let $A_0=k[\mathcal P]$ and $\chi$ satisfy Settings~\ref{set:projective-companion} and~\ref{set:fixed-character}. Assume that Proposition~\ref{prop:table-weight-lifting} holds for every weighted multiplication table with representation-finite linearization and fewer than $\dim A_0$ nonzero elements. Then every modulo-two solution $(\bar c_r)$ of the nonzero-product Leibniz equations~\eqref{eq:partial-leibniz-group} lifts to an integer solution $(c_r)$, and in particular reduces to a solution over $\Z/4$.
\end{theorem}

The verification of the constructed coefficients is completed in
Subsection~\ref{subsec:verify-nonzero-equations}.

To construct the algebra governing the two-sided rays, set $\widehat q=\sum_x\widehat q_x\in A_0$ and define
\[
  C_\chi=\operatorname{Cent}_{A_0}(\widehat q),\qquad
  \mathfrak a_\chi=\{c\in C_\chi:\widehat q c=0\},\qquad
  B_\chi=C_\chi/\mathfrak a_\chi.
\]

\begin{lemma}
\label{lem:centralizer-ray-algebra}
The quotient algebra $B_\chi$ is basic and representation-finite. The images of the supporting vertex idempotents $1_x$ ($\widehat q_x\ne0$) and the two-sided rays of $A_0$ form a multiplicative basis of $B_\chi$, defining a weighted multiplication table $T_\chi$ with the weights and positive degree inherited from $\mathcal P$ so that $B_\chi=k[T_\chi]$. Moreover, if $B_\chi\ne0$, then $T_\chi$ has strictly fewer nonzero elements than $\mathcal P$.
\end{lemma}
\begin{proof}
For any ray $r\colon x\to y$, the commutator $\widehat q r-r\widehat q=\widehat q_xr-r\widehat q_y$ vanishes if and only if $r$ is an identity, an unshiftable ray, or a two-sided ray (for a one-sided ray, $\widehat q_xr-r\widehat q_y=\pm r^+\ne0$, and distinct rays in $A_0(x,y)$ have distinct weights). Thus $C_\chi$ has a basis consisting of all vertex idempotents $1_x$, all two-sided rays, and all unshiftable rays. Among these basis elements, multiplication by $\widehat q$ annihilates precisely the non-supporting idempotents ($\widehat q_x=0$) and the unshiftable rays, so they span the ideal $\mathfrak a_\chi$. Consequently, the supporting idempotents and the two-sided rays project to a basis of $B_\chi$.

Let $\pi\colon A_0\to B_\chi$ be the linear projection onto this basis that sends all one-sided rays, unshiftable rays, and non-supporting idempotents to zero. We claim that $\pi$ is a $C_\chi$-bimodule morphism extending the quotient map $C_\chi\to B_\chi$. Indeed, for any composable rays $r$ and $s$, if their product $rs$ is a retained nonidentity ray in $B_\chi$, then $rs$ has type $\mathsf B$; by the table~\eqref{eq:product-type-table} of Lemma~\ref{lem:successor-substitutions}, the pair $(r,s)$ must have types $(\mathsf B,\mathsf B)$ or $(\mathsf L,\mathsf R)$. If at least one factor belongs to $C_\chi$, the case $(\mathsf L,\mathsf R)$ cannot occur because $C_\chi$ contains no one-sided rays. Hence no discarded ray can multiply an element of $C_\chi$ to produce a retained ray in $B_\chi$. Conversely, if both factors are retained in $B_\chi$ but their product in $A_0$ is unshiftable (or zero), that product lies in $\mathfrak a_\chi$ and vanishes on both sides of the bimodule identity. Since identity factors manifestly respect $\pi$, it follows that $\pi$ is a $C_\chi$-bimodule retraction of the quotient $C_\chi\to B_\chi$ through $C_\chi\hookrightarrow A_0$. Applying Lemma~\ref{lem:split-representation-transfer} with $C=C_\chi$, $B=A_0$, $D=B_\chi$, and $q$ the quotient map shows that $B_\chi$ is representation-finite.

Because the retained basis elements of $B_\chi$ inherit associative multiplication, identities, additive weights and positive categorical degree from $\mathcal P$, they form a weighted multiplication table $T_\chi$ in the sense of Definition~\ref{def:weighted-table} with $B_\chi=k[T_\chi]$. Its positive-degree ideal is nilpotent with semisimple quotient $\prod_{\widehat q_x\ne0}k$, so $B_\chi$ is basic. Finally, if $B_\chi\ne0$, then $\widehat q\ne0$, and the highest nonzero power $\widehat q^d$ of the nilpotent element $\widehat q$ is unshiftable and hence lies in $\mathfrak a_\chi\setminus\{0\}$. Therefore
\[
  \dim B_\chi<\dim C_\chi\leq\dim A_0,
\]
so $T_\chi$ has strictly fewer nonzero elements than $\mathcal P$.
\end{proof}

Write $W_\chi=W(T_\chi)$ for the weight group of $T_\chi$. By definition, $W_\chi$ is the abelian group generated by symbols $[r]$ for two-sided rays $r$, subject to the relations $[rs]=[r]+[s]$ whenever $r$, $s$, and $rs$ are all two-sided. Comparing with the $(\mathsf B,\mathsf B)$ row of~\eqref{eq:product-type-table}, we see that these relations are precisely the equations in~\eqref{eq:partial-leibniz-group} in which both inputs and the output are two-sided. Any modulo-two solution of~\eqref{eq:partial-leibniz-group} therefore restricts on two-sided rays to a homomorphism $W_\chi\to\Z/2$, which lifts to a homomorphism $W_\chi\to\Z$ by Lemma~\ref{lem:centralizer-ray-algebra} and the inductive hypothesis of Theorem~\ref{thm:integral-partial-lifting}.

\subsection{Coefficients of generating one-sided rays}

We next determine how the coefficients of generating one-sided rays depend on the coefficients of two-sided rays and one-sided ordinary arrows. The following lemma constrains the two-sided prefixes and suffixes that can appear along an ordinary path representing a one-sided ray.

\begin{lemma}
\label{lem:two-sided-factor-paths}
In Settings~\ref{set:projective-companion} and~\ref{set:fixed-character}, let $b$ be a two-sided ray. If $s$ is a ray of type $\mathsf L$ such that $bs$ is nonzero and shiftable, then every ordinary path representing $b$ consists entirely of two-sided ordinary arrows. Dually, if $r$ has type $\mathsf R$ and $rb$ is nonzero and shiftable, then every ordinary path representing $b$ consists entirely of two-sided ordinary arrows.
\end{lemma}
\begin{proof}
Suppose for a contradiction that $b$ admits an ordinary path containing at least one arrow that is not two-sided, and read the path from left to right up to the first arrow $a$ that is not of type $\mathsf B$. Because $\widehat q b\ne0$, every prefix of the path has a nonzero left action by $\widehat q$. Along the two-sided arrows preceding $a$, this left action commutes across each arrow to reach the source of $a$; hence $\widehat q a\ne0$, which means that $a$ has type $\mathsf L$. Consequently, the prefix $u$ ending at $a$ also has type $\mathsf L$ ($\widehat q u\ne0$ and $u\widehat q=0$). Since $b$ itself is two-sided, the remaining suffix $v$ of the path must be a nonidentity ray, and the factorization $b=uv$ has output of type $\mathsf B$ and first factor $u$ of type $\mathsf L$. By the table~\eqref{eq:product-type-table}, the second factor $v$ must have type $\mathsf R$.

Now consider the product $bs=uvs$. Because $bs$ is shiftable and $b$ is two-sided, we have
\[
  \widehat q bs=b\widehat q s=u(v\widehat q s)\ne0,
\]
so in particular $vs\ne0$ and $v\widehat q s=v^+s=vs^+\ne0$. However, $v$ has type $\mathsf R$ and $s$ has type $\mathsf L$, so both outer actions on $vs$ vanish: $\widehat q(vs)=(\widehat q v)s=0$ and $(vs)\widehat q=v(s\widehat q)=0$. By Lemma~\ref{lem:successor-trichotomy},
a shiftable ray must have a nonzero endpoint action. Hence $vs$ is unshiftable: it has no successor of weight $\ell(vs)+\chi$, contradicting $v\widehat q s\ne0$. The statement for $rb$ follows by passing to the opposite algebra.
\end{proof}

Because every nonidentity ray of $A_0$ has positive categorical degree, repeatedly factoring any decomposable ray into two rays of smaller degree shows that every nonidentity ray can be represented by an ordinary path. We use formal coefficients first, setting $c_r=[r]\in W_\chi$ for
each two-sided ray $r$, and specialize them to integers after solving the
relations. We introduce formal symbols $X_a$ for each ordinary arrow $a$ of type $\mathsf L$ and $Y_b$ for each ordinary arrow $b$ of type $\mathsf R$, and work in the abelian group formed by the direct sum of $W_\chi$ with the free abelian group on these symbols.

\begin{lemma}
\label{lem:one-sided-path-coefficients}
Let $r$ be a generating ray of type $\mathsf L$, choose an ordinary path representing $r$, let $p$ be its maximal two-sided prefix, and let $a$ be the first arrow of the path that has type $\mathsf L$. Dually, for a generating ray $s$ of type $\mathsf R$, choose an ordinary path representing $s$, let $b$ be its last arrow of type $\mathsf R$, and let $p'$ be its maximal two-sided suffix. Then the formal expressions
\begin{equation}
  c_r=[p]+X_a,\qquad c_s=Y_b+[p']
  \label{eq:one-sided-path-coefficients}
\end{equation}
(where an empty prefix or suffix has class $0\in W_\chi$) do not depend on the choice of ordinary paths representing $r$ and $s$, and they satisfy every Leibniz equation in~\eqref{eq:partial-leibniz-group} whose output is a generating one-sided ray. In particular, the first $\mathsf L$-arrow $a$ along an ordinary path for $r$, and the last $\mathsf R$-arrow $b$ along an ordinary path for $s$, are independent of the chosen path.
\end{lemma}
\begin{proof}
We prove the statements for a generating left-sided ray $r$ by induction on its categorical degree $\deg_\JJ(r)$. Any ordinary path representing $r$ must contain at least one arrow that is not two-sided, since a shiftable product of two-sided rays is again two-sided. Because $\widehat q r\ne0$, every prefix of the path has a nonzero left action, and commuting $\widehat q$ across the initial two-sided arrows shows that the first non-two-sided arrow $a$ has $\widehat q a\ne0$ and hence is of type $\mathsf L$. Moreover, every prefix extending past $a$ also has type $\mathsf L$: if some longer proper prefix $u$ had type $\mathsf B$, then in the factorization $r=uv$ the suffix $v$ would have type $\mathsf L$ by~\eqref{eq:product-type-table}, and Lemma~\ref{lem:two-sided-factor-paths} applied to $uv=r$ would imply that every ordinary path for $u$ consists solely of two-sided arrows, contradicting the presence of $a$ in $u$.

By Proposition~\ref{prop:controlled-contours}, all ordinary paths representing $r$ begin with the same initial ordinary arrow $\alpha$. If $\alpha$ has type $\mathsf L$, then $p$ is empty, $a=\alpha$ is the first arrow of every path for $r$, and every path yields $c_r=X_\alpha$. If instead $\alpha$ has type $\mathsf B$, write $r=\alpha v$. The suffix rays $v$ obtained from any two ordinary paths for $r$ share the same endpoints and the same weight $\ell(r)-\ell(\alpha)$, so they are the same ray $v$. By Lemma~\ref{lem:generating-paths}, $v$ is a generating ray, and by~\eqref{eq:product-type-table} it has type $\mathsf L$. Since $\deg_\JJ(v)<\deg_\JJ(r)$, the induction hypothesis ensures that the first $\mathsf L$-arrow $a$ of $v$ and the sum $[p_v]+X_a$ are independent of the path chosen for $v$. Prepending $\alpha$ gives $[p]=[\alpha]+[p_v]$ in $W_\chi$, so $[p]+X_a$ is independent of the path for $r$. The statements for a generating right-sided ray $s$ follow by duality.

Finally, for any nonzero product $rs=t$ whose output $t$ is generating and one-sided (say of type $\mathsf L$), we concatenate an ordinary path for $r$ with an ordinary path for $s$ to obtain an ordinary path for $t$. If $r$ has type $\mathsf L$, then $r$ already contains the first $\mathsf L$-arrow $a$ of $t$ and shares the same two-sided prefix $p$, so $c_t=[p]+X_a=c_r$. If $r$ has type $\mathsf B$ and $s$ has type $\mathsf L$, then by Lemma~\ref{lem:two-sided-factor-paths} every arrow in the path of $r$ is two-sided, so the two-sided prefix of $t=rs$ is $rp$, which satisfies $[rp]=[r]+[p]$ in $W_\chi$; hence $c_t=[r]+[p]+X_a=c_r+c_s$. Both cases match~\eqref{eq:product-type-table}, and the right-sided case is dual.
\end{proof}

Consider now a nonzero product $rs=t$ in which $r$ has type $\mathsf L$, $s$ has type $\mathsf R$, and the output $t$ is a \emph{generating} two-sided ray. Concatenating ordinary paths for $r$ and $s$ yields an ordinary path for $t$. Writing $r=pa r'$ and $s=s'bp'$ where $p$ is the two-sided prefix of $r$, $a$ is its first $\mathsf L$-arrow, $b$ is the last $\mathsf R$-arrow of $s$, and $p'$ is its two-sided suffix, we have $t=pfp'$, where the middle subsegment $f=ar's'b$ is a generating ray by Lemma~\ref{lem:generating-paths} and is two-sided because the outer actions on $t$ commute across $p$ and $p'$. Since $[t]=[p]+[f]+[p']$ in $W_\chi$ while $c_r=[p]+X_a$ and $c_s=Y_b+[p']$, subtracting $[p]+[p']$ reduces the Leibniz equation $c_r+c_s=c_t$ to
\begin{equation}
  X_a+Y_b=[f],
  \label{eq:generating-crown-row}
\end{equation}
where $f$ is a generating two-sided ray represented by an ordinary path that begins with $a$ and ends with $b$.

\subsection{Four-point crowns and equal right-hand sides}
\label{subsec:crown-comparison}

Because the same variable $X_a$ or $Y_b$ can appear in several equations of the form~\eqref{eq:generating-crown-row}, we must check that these equations are mutually consistent over $\Z$. Excluding four-point crowns shows that any two equations sharing a variable have the exact same right-hand side $[f]$.

\begin{lemma}
\label{lem:crown-output-comparison}
Any two two-sided rays that admit ordinary paths beginning with the same $\mathsf L$-arrow $a$ are comparable under right factorization. Dually, any two two-sided rays that admit ordinary paths ending with the same $\mathsf R$-arrow $b$ are comparable under left factorization. Consequently, any two equations of the form~\eqref{eq:generating-crown-row} (with generating two-sided outputs) that share a variable $X_a$ or $Y_b$ have the same output ray $f$.
\end{lemma}
\begin{proof}
Let $f$ and $t$ be two-sided rays admitting ordinary paths that start with the same $\mathsf L$-arrow $a\colon x\to y$. Write $f=av$ and $t=aw$. Because $f$ is two-sided, we have $\widehat q_xf=f\widehat q_z=a(v\widehat q_z)\ne0$, so $a$ precedes $\widehat q_xf$ in the faithful projective support at $x$, and likewise $a$ precedes $\widehat q_xt$. Since $\widehat q_x$ obviously precedes both $\widehat q_xf$ and $\widehat q_xt$, all four upward comparisons between the lower pair $\{\widehat q_x,a\}$ and the upper pair $\{\widehat q_xf,\widehat q_xt\}$ hold in the faithful projective support at $x$.

Notice that $\widehat q_x$ and $a$ are incomparable: $\widehat q_x\leq a$ would factor the ordinary arrow $a$ through $\widehat q_x$, while $a\leq\widehat q_x$ would give $ah=\widehat q_x$ for some ray $h\colon y\to x$, implying $a(ha)=\widehat q_xa\ne0$ and hence $ha=\widehat q_y$ (by primitivity of $\chi$), which would make $a\widehat q_y=\widehat q_xa\ne0$ two-sided rather than left-sided. Nor can either upper element precede $a$ (which would again factor $a$ through $\widehat q_x$) or $\widehat q_x$ (by positive degree). Therefore, if $\widehat q_xf$ and $\widehat q_xt$ were incomparable, the four rays $\{\widehat q_x,a,\widehat q_xf,\widehat q_xt\}$ would form a four-point crown, contrary to
Lemma~\ref{lem:dimension-infinity}. Thus $\widehat q_xf$ and $\widehat q_xt$ are comparable, and left cancellation of $\widehat q_x$ (Lemma~\ref{lem:ray-cancellation}) shows that $f$ and $t$ are comparable under right factorization.

Suppose now that $f$ and $t$ are generating two-sided outputs of two
equations~\eqref{eq:generating-crown-row} sharing $X_a$. By right comparability,
we may assume after swapping $f$ and $t$ if necessary that $t=fh$ for some ray
$h$. If $h$ were a nonidentity ray, writing $f=av$ and $t=aw$ for the suffixes
after their common initial arrow $a$ would make $v$ and $w$ generating rays of
type $\mathsf R$ by Lemma~\ref{lem:generating-paths} and the $(\mathsf L,\mathsf R)$
row of~\eqref{eq:product-type-table}, with $vh=w$ by left cancellation of $a$.
Because $f$ and $t=fh$ are two-sided,~\eqref{eq:product-type-table} shows that
$h$ is also two-sided, and applying the dual of
Lemma~\ref{lem:two-sided-factor-paths} to the shiftable product $vh=w$ implies
that every ordinary path for $h$ consists of two-sided arrows. Concatenating
ordinary paths for $v$ and $h$ would then produce an ordinary path for $w$
ending in a two-sided arrow, whereas the equation~\eqref{eq:generating-crown-row}
for $t$ supplies an ordinary path for $w$ ending in a right-sided arrow,
contradicting the dual of Proposition~\ref{prop:controlled-contours}. Thus $h$
is an identity and $f=t$; a shared variable $Y_b$ is treated dually.
\end{proof}

We also need to incorporate the equations coming from nondeep external returns (Definition~\ref{def:nondeep-return}).

\begin{lemma}
\label{lem:nondeep-boundary-arrows}
Let ${f_0}l=\widehat q_x^2$ (with $\widehat q_x^3\ne0$) be a nondeep external return at $x$, where ${f_0}\colon x\to y$ and $l\colon y\to x$ are generating rays of types $\mathsf L$ and $\mathsf R$, respectively. Then every ordinary path representing ${f_0}$ begins with a single left-sided arrow $a$, and every ordinary path representing $l$ ends with a single right-sided arrow $b$ (so both the two-sided prefix of ${f_0}$ and the two-sided suffix of $l$ are empty).
\end{lemma}
\begin{proof}
The first arrow $u\colon x\to v$ of an ordinary path for ${f_0}$ satisfies $\widehat q_xu\ne0$ (since $\widehat q_x{f_0}\ne0$) and therefore has type $\mathsf L$ or $\mathsf B$. Suppose for a contradiction that $u$ has type $\mathsf B$, and write ${f_0}=uh$. Because ${f_0}$ and ${f_0}^+=\widehat q_x{f_0}$ are distinct rays in $A_0(x,y)$, we have $\dim A_0(x,y)\geq2$, so Lemma~\ref{lem:generating-paths} implies that $x\ne v$ and that both $u$ and $h$ are generating rays. Since $u$ is generating and two-sided with $\widehat q_xu\ne0$ and $\chi$ is primitive, Lemma~\ref{lem:primitive-action-generation} shows that $A_0(x,v)$ is cyclic at both endpoints. Furthermore, $u(hl)={f_0}l=\widehat q_x^2\ne0$, so $uA_0(v,x)\ne0$. Lemma~\ref{lem:primitive-cyclic-corners}(1) therefore provides a generating primitive reverse $g\colon v\to x$ satisfying $ug=\widehat q_x$ and $gu=\widehat q_v$.

Comparing $u(hl)=\widehat q_x^2=u(\widehat q_vg)\ne0$ shows that $hl$ and $\widehat q_vg$ have the same endpoints and weight, so $hl=\widehat q_vg$. Its successor $\widehat q_v^2g$ is nonzero because $u(\widehat q_v^2g)=\widehat q_x^3\ne0$. On the other hand, applying~\eqref{eq:product-type-table} to ${f_0}=uh$ shows that $h$ has type $\mathsf L$, while $l$ has type $\mathsf R$ by hypothesis. Thus $hl=\widehat q_vg$ is a proper shiftable product of generating rays of types $(\mathsf L,\mathsf R)$ whose endpoint layer is~$1$, contradicting Proposition~\ref{prop:proper-ray-products}(3) (which requires any such product to have endpoint layer~$2$).

Consequently, the initial arrow of every ordinary path for ${f_0}$ has type $\mathsf L$, and by Proposition~\ref{prop:controlled-contours} (or Lemma~\ref{lem:one-sided-path-coefficients}) this initial arrow $a$ is independent of the path. The statement for $l$ follows by passing to the opposite algebra.
\end{proof}

For a nondeep external return $({f_0},l)$ at $x$ with initial arrow $a$ of
${f_0}$ and terminal arrow $b$ of $l$, Lemma~\ref{lem:nondeep-boundary-arrows}
implies that the two-sided prefix of ${f_0}$ and suffix of $l$ are empty, so
the path formulas~\eqref{eq:one-sided-path-coefficients} reduce to
$c_{f_0}=X_a$ and $c_l=Y_b$. Because $\widehat q_x^3\ne0$, both $\widehat q_x$
and $\widehat q_x^2$ are two-sided and satisfy $[\widehat q_x^2]=2[\widehat q_x]$
in $W_\chi$, so the Leibniz equation $c_{f_0}+c_l=c_{\widehat q_x^2}$ for
${f_0}l=\widehat q_x^2$ takes the form
\begin{equation}
  X_a+Y_b=2[\widehat q_x].
  \label{eq:nondeep-coefficient-row}
\end{equation}
Moreover, neither $X_a$ nor $Y_b$ can appear in any generating-output equation~\eqref{eq:generating-crown-row}. Indeed, if a generating two-sided ray $f$ had an ordinary path starting with $a$, Lemma~\ref{lem:crown-output-comparison} would make $f$ and $\widehat q_x^2$ comparable under right factorization; however, $\widehat q_x^2h=f$ would contradict the fact that $f$ is generating (Lemma~\ref{lem:generating-paths}), while $fh=\widehat q_x^2$ would give $f$ (and hence its initial arrow $a$) a nonzero return to $x$, making $a$ two-sided by Lemma~\ref{lem:primitive-action-generation} and Lemma~\ref{lem:primitive-cyclic-corners}(1), a contradiction. The dual argument excludes $Y_b$ from~\eqref{eq:generating-crown-row}.

Finally, if two nondeep-return equations~\eqref{eq:nondeep-coefficient-row} share $X_a$, their base vertex $x$ is the source of $a$, and if they share $Y_b$, their base vertex $x$ is the target of $b$; in either case their right-hand sides $2[\widehat q_x]$ coincide.

We now form the bipartite graph whose vertices are the formal variables $X_a$ and $Y_b$ and whose edges correspond to the equations~\eqref{eq:generating-crown-row} and~\eqref{eq:nondeep-coefficient-row}, labeled by their right-hand sides in $W_\chi$. By Lemma~\ref{lem:crown-output-comparison} and the preceding paragraph, any two edges incident to a common vertex carry the same label $\omega\in W_\chi$, so the edge labels are constant on each connected component of the bipartite graph. On a connected component with constant edge label $\omega$, the system of equations $X_a+Y_b=\omega$ has the general solution
\[
  X_a=\omega+z,\qquad Y_b=-z,
\]
parametrized by a single free variable $z$ per connected component (with an isolated vertex likewise contributing one free variable). Letting $\mathsf{Coeff}_\chi$ denote the quotient of the direct sum of $W_\chi$ and the free abelian group on all symbols $X_a,Y_b$ by the relations~\eqref{eq:generating-crown-row} and~\eqref{eq:nondeep-coefficient-row}, and writing $b_\chi$ for the number of connected components of the bipartite graph, we obtain an isomorphism
\begin{equation}
  \mathsf{Coeff}_\chi\cong W_\chi\oplus\Z^{b_\chi}.
  \label{eq:crown-coefficient-group}
\end{equation}
In particular, even when $\omega=2[\widehat q_x]$ in~\eqref{eq:nondeep-coefficient-row}, the equation $X_a+Y_b=2[\widehat q_x]$ imposes no modulo-two divisibility obstruction on lifting $X_a$ and $Y_b$, because each variable appears with coefficient~$1$ and the right-hand side is constant across each connected component.

\subsection{Verification of all nonzero-product equations}
\label{subsec:verify-nonzero-equations}

We now complete the proof of Theorem~\ref{thm:integral-partial-lifting} by assigning coefficients in the group $\mathsf{Coeff}_\chi\cong W_\chi\oplus\Z^{b_\chi}$ of~\eqref{eq:crown-coefficient-group} to all rays of $A_0$ and verifying that they satisfy every nonzero-product Leibniz equation~\eqref{eq:partial-leibniz-group}.

\begin{proof}[Proof of Theorem~\ref{thm:integral-partial-lifting}]
We first define a universal solution with values in the group $\mathsf{Coeff}_\chi$ of~\eqref{eq:crown-coefficient-group}:
\begin{itemize}
\item For every two-sided ray $b$, set $c_b=[b]\in W_\chi\subseteq \mathsf{Coeff}_\chi$.
\item For every generating one-sided ray $r$ (of type $\mathsf L$) or $s$ (of type $\mathsf R$), define $c_r$ and $c_s$ in $\mathsf{Coeff}_\chi$ by the path formulas~\eqref{eq:one-sided-path-coefficients}.
\item For every proper shiftable one-sided ray, write it as $\widehat q_x^jr$ or $s\widehat q_z^j$ with $r,s$ generating and $j\geq1$, and set
\begin{equation}
  c_{\widehat q_x^jr}=j[\widehat q_x]+c_r,\qquad
  c_{s\widehat q_z^j}=c_s+j[\widehat q_z]
  \label{eq:proper-successor-coefficients}
\end{equation}
(note that $\widehat q_x^{j+1}r\ne0$ implies $\widehat q_x^2\ne0$, so $\widehat q_x$ is two-sided and $[\widehat q_x]\in W_\chi$ is defined, and dually for $[\widehat q_z]$).
\item For all vertex idempotents and unshiftable rays, set $c_r=0$.
\end{itemize}
Work in the integral ray algebra $\Z[\mathcal P]$ (which is free over $\Z$ on the nonzero rays of $\mathcal P$, with basis products having coefficients $0$ or $1$), let $\delta\colon\Z[\mathcal P]\to(\Z[\mathcal P])\otimes_\Z \mathsf{Coeff}_\chi$ be the resulting normalized $\Z$-linear one-cochain $\delta(r)=r^+\otimes c_r$, and let $\mu=d\delta$ be its Hochschild coboundary with values in $(\Z[\mathcal P])\otimes_\Z \mathsf{Coeff}_\chi\cong\bigoplus_{r\in \mathcal P\setminus\{0\}}\mathsf{Coeff}_\chi$. We verify that $\mu(r,s)=0$ in $(\Z[\mathcal P])\otimes_\Z \mathsf{Coeff}_\chi$ for every pair of composable rays $(r,s)$ with $rs\ne0$ by the following case division. We first discard unshiftable outputs,
for which Lemma~\ref{lem:successor-substitutions} gives $\mu(r,s)=0$.
We prove the cases in the order listed below. Cases~1--4 establish the
equations for generating inputs and the other indicated products;
Case~5 reduces every remaining product to them using
\eqref{eq:local-ring-relativity}, proved after Case~1.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Condition on $rs\ne0$ with shiftable output & Treatment \\\midrule
An endomorphism factor & Case 1 \\
Generating output, or two two-sided factors & Case 2 \\
Generating factors, proper output, types $(\mathsf B,\mathsf L)$ or $(\mathsf R,\mathsf B)$ & Case 3 \\
Generating factors, proper output, types $(\mathsf L,\mathsf R)$ & Case 4 \\
A proper factor & Case 5 \\
\bottomrule
\end{tabular}
\end{center}
By \eqref{eq:product-type-table}, the only other type patterns have both
$r$ and $rs$ of type $\mathsf L$, or both $s$ and $rs$ of type $\mathsf R$.
For generating inputs, Proposition~\ref{prop:proper-ray-products}(1)
then says that the output is generating, so Case~2 applies.

\smallskip
\noindent\textbf{Case 1: One of the factors is an endomorphism ray.}
When $r$ or $s$ is an identity, $\mu(r,s)=0$ by normalization. Suppose that the left factor is a nonidentity endomorphism ray $\rho=q_x^j$ ($j\geq1$) with $\rho s\ne0$. If the output $\rho s$ is unshiftable, then $\mu(\rho,s)=0$ by Lemma~\ref{lem:successor-substitutions}. Assume therefore that $\rho s$ is shiftable.

If $x$ is a supporting vertex ($q_x=\widehat q_x$), then $s$ cannot have type $\mathsf R$ (since $q_xs\ne0$), so by~\eqref{eq:product-type-table} the endomorphism ray $\rho=\widehat q_x^j$ has type $\mathsf B$ and $s$ has type $\mathsf B$ or $\mathsf L$. When $s$ has type $\mathsf B$, the relation $c_{\rho s}=c_\rho+c_s$ holds in $W_\chi$. When $s$ has type $\mathsf L$, write $s=\widehat q_x^if$ with $f$ generating ($A_0(x,y)$ is cyclic at $x$ by Lemma~\ref{lem:primitive-action-generation}). Note that $f$ also has type $\mathsf L$, since if $f\widehat q_y=\widehat q_xf$ were nonzero, then $s\widehat q_y=\widehat q_x^{i+1}f=\widehat q_xs\ne0$ would make $s$ two-sided. Because $\rho=\widehat q_x^j$ is a product of $j$ copies of $\widehat q_x$ in $W_\chi$, we have $c_\rho=j[\widehat q_x]$, and~\eqref{eq:proper-successor-coefficients} gives
\[
  c_{\rho s}=(j+i)[\widehat q_x]+c_f=j[\widehat q_x]+\bigl(i[\widehat q_x]+c_f\bigr)=c_\rho+c_s,
\]
matching~\eqref{eq:product-type-table}.

If $x$ is not a supporting vertex ($\ell(q_x)\ne\chi$), we claim that no nonzero product $\rho s=q_x^js$ can be shiftable. Indeed, if the corner bimodule $A_0(x,y)$ containing $s$ is cyclic at $x$, then adjacent rays in $A_0(x,y)$ differ in weight by $\ell(q_x)\ne\chi$, and since $\chi$ is primitive no multiple of $\ell(q_x)$ can equal $\chi$; hence $A_0(x,y)$ contains no shiftable rays at all. If instead $A_0(x,y)$ is cyclic only at $y$ with generating ray $f$, then $A_0(x,y)$ can contain shiftable rays only when $\ell(q_y)=\chi$, in which case $\ell(q_x)\ne\ell(q_y)$ implies that any nonzero left action $q_xf=fq_y^n$ has $n\geq2$. By Lemma~\ref{lem:unequal-endpoint-action} (applied in the opposite algebra), $q_xf$ then lies in the endpoint socle of $A_0(x,y)$, so $\rho s=q_x^js$ is again unshiftable (and $\rho s^+=0$). Thus $\mu(\rho,s)=0$ in all cases, and the dual argument gives $\mu(r,\rho)=0$ for any endomorphism ray $\rho$ on the right.

\smallskip
\noindent\textbf{Claim:} For every endomorphism ray $\rho$, we have
\begin{equation}
  \mu(\rho r,s)=\rho\mu(r,s),\qquad
  \mu(r,s\rho)=\mu(r,s)\rho,\qquad
  \mu(r\rho,s)=\mu(r,\rho s).
  \label{eq:local-ring-relativity}
\end{equation}
Because the endomorphism corner containing $\rho$ is cyclic at both
endpoints, Corollary~\ref{cor:active-zero-pairs} implies that
$\rho\circledast r=0$ whenever $\rho r=0$, and $r\circledast \rho=0$ whenever
$r\rho=0$. When $\rho r=0$, we have $\delta(\rho r)=0$, while both
$\rho\delta(r)$ and $\delta(\rho)r$ lie in $U_\rho U_r=0$, so
\[
 \mu(\rho,r)=\rho\delta(r)-\delta(\rho r)+\delta(\rho)r=0,
\]
and the same argument gives $\mu(r,\rho)=0$ when $r\rho=0$. Combining this
with Case~1 shows that $\mu(\rho,r)=\mu(r,\rho)=0$ for all endomorphism rays
$\rho$, and expanding the coboundary identity $d\mu=0$ on the triples
$(\rho,r,s)$, $(r,s,\rho)$, and $(r,\rho,s)$ yields~\eqref{eq:local-ring-relativity}.

\smallskip
\noindent\textbf{Case 2: Generating outputs or two-sided inputs.}
Every nonzero product whose output is generating and one-sided satisfies $\mu(r,s)=0$ by Lemma~\ref{lem:one-sided-path-coefficients}, and every nonzero product of types $(\mathsf L,\mathsf R)$ with a generating two-sided output is one of the defining relations~\eqref{eq:generating-crown-row} of $\mathsf{Coeff}_\chi$. Likewise, every product of two-sided rays (whether generating or proper) with a shiftable output has a two-sided output and holds by the defining relations of $W_\chi$.

\smallskip
\noindent\textbf{Case 3: Generating inputs of types $(\mathsf B,\mathsf L)$ or $(\mathsf R,\mathsf B)$ with a proper output.}
Suppose that $r\colon x\to y$ of type $\mathsf B$ and $s\colon y\to z$ of type $\mathsf L$ are generating rays whose product $rs$ is proper and shiftable. By Proposition~\ref{prop:proper-ray-products}(2), $rs=\widehat q_xf$ has endpoint layer~$1$ (where $f\colon x\to z$ is generating of type $\mathsf L$) and $r$ admits a primitive reverse $u\colon y\to x$ with $ru=\widehat q_x$ and $ur=\widehat q_y$. Since $r(uf)=(ru)f=\widehat q_xf=rs\ne0$, the product $uf$ is a nonzero ray in $A_0(y,z)$ with the same endpoints and weight as $s$, so $uf=s$ by Lemma~\ref{lem:ray-degree}. Moreover, $\widehat q_ys=\widehat q_yuf=u\widehat q_xf=urs\ne0$, so $u$ has type $\mathsf B$. Because $s=uf$ is a generating left-sided output with $u$ of type $\mathsf B$ and $f$ of type $\mathsf L$, Case~2 gives $c_s=[u]+c_f$. Since $[\widehat q_x]=[r]+[u]$ in $W_\chi$, formula~\eqref{eq:proper-successor-coefficients} yields
\[
  c_{rs}=[\widehat q_x]+c_f=[r]+[u]+c_f=c_r+c_s,
\]
so $\mu(r,s)=0$. The case of types $(\mathsf R,\mathsf B)$ follows dually.

\smallskip
\noindent\textbf{Case 4: Generating inputs of types $(\mathsf L,\mathsf R)$ with a proper output.}
Let $r\colon x\to y$ of type $\mathsf L$ and $s\colon y\to z$ of type $\mathsf R$ be generating rays whose product $rs$ is proper and shiftable. By Proposition~\ref{prop:proper-ray-products}(3), if $x=z$, then $(r,s)$ is a nondeep external return at $x$, so $\mu(r,s)=0$ is one of the defining relations~\eqref{eq:nondeep-coefficient-row} of $\mathsf{Coeff}_\chi$. If $x\ne z$, then Proposition~\ref{prop:proper-ray-products}(3)(b) gives either $r=fa$ and $as=\widehat q_z^2$ (with $f,a$ generating and $(a,s)$ a nondeep external return at $z$) or the dual factorization. In the first case, expanding $d\mu(f,a,s)=0$ gives
\[
  f\mu(a,s)-\mu(fa,s)+\mu(f,as)-\mu(f,a)s=0.
\]
Here $\mu(a,s)=0$ by the case $x=z$ above, $\mu(f,as)=\mu(f,\widehat q_z^2)=0$ by Case~1, and $\mu(f,a)=0$ by Case~2 because $fa=r$ is a generating left-sided ray. Hence $\mu(r,s)=\mu(fa,s)=0$, and the dual factorization is handled symmetrically.

\smallskip
\noindent\textbf{Case 5: Proper inputs.}
Suppose finally that at least one of $r$ or $s$ is a proper ray and $rs$ is shiftable.
\begin{itemize}
\item If the output $rs$ has type $\mathsf B$, then $(r,s)$ has types $(\mathsf B,\mathsf B)$ (already covered in Case~2) or $(\mathsf L,\mathsf R)$. For $(\mathsf L,\mathsf R)$, write $r=\widehat q_x^ir_0$ and $s=s_0\widehat q_z^j$ with $r_0,s_0$ generating; equations~\eqref{eq:local-ring-relativity} give $\mu(r,s)=\widehat q_x^i\mu(r_0,s_0)\widehat q_z^j=0$ by Case~2 or Case~4 applied to $(r_0,s_0)$.
\item If the output $rs$ has type $\mathsf L$ and $r$ has type $\mathsf B$, write $r=\widehat q_x^ir_0$ and $s=\widehat q_y^js_0$ with $r_0,s_0$ generating; then~\eqref{eq:local-ring-relativity} and the two-sidedness of $r_0$ give $\mu(r,s)=\widehat q_x^i\mu(r_0\widehat q_y^j,s_0)=\widehat q_x^{i+j}\mu(r_0,s_0)=0$ by Case~2 or Case~3 applied to $(r_0,s_0)$.
\item If both $r$ and $rs$ have type $\mathsf L$, write $r=\widehat q_x^ir_0$ with $r_0$ generating. By Proposition~\ref{prop:proper-ray-products}(1), $rs$ also has endpoint layer $i$, which means $rs=\widehat q_x^i(r_0s)$ with $r_0s$ generating (and $s$ is generating by Lemma~\ref{lem:generating-paths}). Then~\eqref{eq:local-ring-relativity} gives $\mu(r,s)=\widehat q_x^i\mu(r_0,s)=0$ by Case~2.
\end{itemize}
The remaining cases with output of type $\mathsf R$ follow by duality.
Together with Lemma~\ref{lem:successor-substitutions}, this exhausts all nonzero products with shiftable output, so our universal coefficients in $\mathsf{Coeff}_\chi$ satisfy every equation in~\eqref{eq:partial-leibniz-group}.

\smallskip
\noindent\textbf{Lifting a prescribed modulo-two solution.}
Now let $(\bar c_r)$ be any solution of~\eqref{eq:partial-leibniz-group} over $\Z/2$. Its restriction to two-sided rays defines a homomorphism $\bar w\colon W_\chi\to\Z/2$, which lifts by Lemma~\ref{lem:centralizer-ray-algebra} and our inductive hypothesis to a homomorphism $w\colon W_\chi\to\Z$.

Evaluating the modulo-two equations~\eqref{eq:partial-leibniz-group} along the chosen ordinary paths for generating one-sided rays $r$ and $s$ gives
\[
  \bar c_r=\bar c_p+\bar c_a,\qquad \bar c_s=\bar c_b+\bar c_{p'},
\]
in the notation of~\eqref{eq:one-sided-path-coefficients}, and evaluating them on local products gives $\bar c_{\widehat q_x^jr}=j\bar c_{\widehat q_x}+\bar c_r$ and $\bar c_{s\widehat q_z^j}=\bar c_s+j\bar c_{\widehat q_z}$ as in~\eqref{eq:proper-successor-coefficients}. Moreover, splitting a generating two-sided ray $f$ of~\eqref{eq:generating-crown-row} after its first $\mathsf L$-arrow shows that $\bar c_a+\bar c_b=\bar c_f=\bar w([f])$, while for any nondeep external return ${f_0}l=\widehat q_x^2$ Lemma~\ref{lem:nondeep-boundary-arrows} gives $\bar c_a+\bar c_b=\bar c_{f_0}+\bar c_l=\bar c_{\widehat q_x^2}=2\bar c_{\widehat q_x}=0=\bar w(2[\widehat q_x])$. Thus the modulo-two arrow coefficients $(\bar c_a,\bar c_b)$ satisfy every edge relation of the bipartite graph.

On each connected component of the bipartite graph with constant edge label $\omega\in W_\chi$, the modulo-two values therefore take the form $\bar c_a=\bar w(\omega)+\bar z$ and $\bar c_b=-\bar z$ for a unique element $\bar z\in\Z/2$. Choosing an integer lift $z\in\Z$ of $\bar z$, we specialize the component's formal variables to $X_a=w(\omega)+z$ and $Y_b=-z$ (and for each isolated vertex we lift its modulo-two value directly to $\Z$). Together with $w\colon W_\chi\to\Z$, these choices define a group homomorphism $\mathsf{Coeff}_\chi\to\Z$ whose composition with the universal coefficients in $\mathsf{Coeff}_\chi$ yields an integer solution $(c_r)$ of~\eqref{eq:partial-leibniz-group} reducing modulo two to $(\bar c_r)$.
\end{proof}

\section{Hochschild representatives from the integers modulo four}
\label{sec:integral-deformations}

We now prove Proposition~\ref{prop:integral-bockstein} and combine it
with Theorem~\ref{thm:integral-partial-lifting} to obtain cocycles supported
on zero products. Retain $A^{(2)}=\F_2[\mathcal P]$ and
$A^{(4)}=\mathcal O[\mathcal P]$, where $\mathcal O=\Z/4$.
All cochains are normalized with respect to the vertex idempotents and
homogeneous for the categorical degree and the weight lattice $L$.
For the Hochschild Bockstein construction, see
\cite[Sections~4--5]{GerstenhaberSchack} and
\cite[Section~2]{Linckelmann}.

\subsection{The model over the two-element field and its module lifts}

The all-ones mesh relations of Section~\ref{sec:weights-and-parameters} define a graded $\F_2$-linear category $\mathcal C^{(2)}$ satisfying $k\otimes_{\F_2}\mathcal C^{(2)}=\C$. Its full subcategory on the projective objects $P_x$ has opposite endomorphism algebra $\End(\bigoplus_x P_x)^{\op}=A^{(2)}$, since each nonzero homogeneous component of $A^{(2)}(x,y)$ is one-dimensional over $\F_2$ and every nonzero product of basis rays has coefficient~$1$. For each object $X_i$ of $\mathcal C^{(2)}$, define the graded right $A^{(2)}$-module $M_i^{(2)}$ by
\[
  M_i^{(2)}e_x=\mathcal C^{(2)}(P_x,X_i).
\]
Evaluation on the projective objects identifies $\mathcal C^{(2)}$ with the full graded homomorphism category of the modules $M_i^{(2)}$, because it does so after the faithfully flat base change $-\otimes_{\F_2}k$. Since tensoring a finitely generated projective resolution with $k$ commutes with graded $\Ext$, Lemma~\ref{lem:positive-ext-vanishing} implies that
\begin{equation}
  \Ext^n_{A^{(2)}}(M_i^{(2)},M_j^{(2)})_d=0\qquad(n\geq1,\ d\geq0).
  \label{eq:prime-field-ext-vanishing}
\end{equation}
When $X_i=P_x$ is a projective object, $M_i^{(2)}=e_xA^{(2)}$ is the corresponding indecomposable projective $A^{(2)}$-module.

\begin{proposition}
\label{prop:fixed-integral-companion}
The graded $A^{(2)}$-modules $M_i^{(2)}$ lift to graded $A^{(4)}$-modules $M_i^{(4)}$ that are free over $\mathcal O=\Z/4$, and their full graded homomorphism category $E_4$ has the following properties:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item Each morphism space of $E_4$ is a free $\mathcal O$-module, and $E_4/2E_4=\mathcal C^{(2)}$.
\item At the projective objects $X_i=P_x$, we have $M_i^{(4)}=e_xA^{(4)}$, so the projective corner of $E_4$ has opposite endomorphism algebra $\End(\bigoplus_x e_xA^{(4)})^{\op}=A^{(4)}$.
\item The category $E_4$ admits a quadratic scalar mesh presentation over $\mathcal O$ whose coefficients are units reducing modulo~$2$ to the all-ones mesh presentation of $\mathcal C^{(2)}$.
\end{enumerate}
Moreover, the lifts may be chosen to preserve compatible $L$-gradings
on the modules and morphisms.
\end{proposition}
\begin{proof}
Choose arbitrary degree-preserving lifts of the action matrices of $A^{(2)}$ on $M_i^{(2)}$ to free graded $\mathcal O$-modules. Their associativity defect is divisible by~$2$; dividing it by~$2$ and reducing modulo~$2$ produces a degree-zero cocycle representing a class in $\Ext^2_{A^{(2)}}(M_i^{(2)},M_i^{(2)})_0$, which vanishes by~\eqref{eq:prime-field-ext-vanishing}. Subtracting $2$ times a bounding one-cochain cancels the defect modulo~$4$ (since $(2\mathcal O)^2=0$), yielding an associative graded $A^{(4)}$-module structure $M_i^{(4)}$. The same bar-resolution calculation using the vanishing of $\Ext^1$ in nonnegative degrees shows that $M_i^{(4)}$ is unique up to isomorphism and that every homogeneous morphism of nonnegative degree between the modules $M_i^{(2)}$ lifts to $E_4$. At the projective objects $X_i=P_x$, we take $M_i^{(4)}=e_xA^{(4)}$ to be the regular projective $A^{(4)}$-modules, which gives~(2).

To verify~(1), fix any pair of objects $X_i,X_j$ and lift an $\F_2$-basis $\bar f_1,\ldots,\bar f_r$ of $\mathcal C^{(2)}(X_i,X_j)_d$ ($d\geq0$) to homogeneous $A^{(4)}$-module homomorphisms $f_1,\ldots,f_r\in E_4(X_i,X_j)_d$. Any $g\in E_4(X_i,X_j)_d$ that reduces to zero modulo~$2$ has matrix entries in $2\mathcal O$; dividing by~$2$ gives an $A^{(2)}$-module homomorphism of degree~$d$, which is an $\F_2$-linear combination of $\bar f_1,\ldots,\bar f_r$, so $f_1,\ldots,f_r$ span $E_4(X_i,X_j)_d$ over $\mathcal O$. Likewise, if $\sum_{m=1}^r a_mf_m=0$ with $a_m\in\mathcal O$, reducing modulo~$2$ shows that $a_m=2b_m$ for all $m$, and dividing by~$2$ and reducing modulo~$2$ again shows that every $b_m$ is even, so $a_m=0$ in $\mathcal O$. The same two-step reduction shows that $E_4(X_i,X_j)_d=0$ for $d<0$.

For~(3), Nakayama's lemma implies that the degree-one morphisms generate $E_4$ as an $\mathcal O$-linear category. Because $(E_4)_2$ is a free $\mathcal O$-module, the composition map from length-two paths onto $(E_4)_2$ splits, so its kernel is a free $\mathcal O$-module direct summand. Lifting the mesh relations of $\mathcal C^{(2)}$ to a basis of this kernel defines a quadratic $\mathcal O$-linear category $\widetilde E_4$ equipped with a graded surjection $\widetilde E_4\to E_4$ that reduces modulo~$2$ to the identity on $\mathcal C^{(2)}$. Each graded piece $N=(\widetilde E_4)_d$ is finitely generated over $\mathcal O$.
For $d$ above the top degree of $\mathcal C^{(2)}$, its reduction modulo~$2$
is zero, so $N=2N=4N=0$. Thus $\widetilde E_4$ is finite over $\mathcal O$. Since $E_4$ is free over $\mathcal O$, the surjection $\widetilde E_4\to E_4$ splits as a map of $\mathcal O$-modules, and its kernel vanishes by Nakayama's lemma because it reduces to zero modulo~$2$. Finally, because each arrow $\tau X\to Y$ in a mesh of $\mathcal C^{(2)}$ has a unique mate $Y\to X$ and the irreducible morphism spaces are one-dimensional, every length-two path between $\tau X$ and $X$ is a mesh path, so the lifted relations are quadratic scalar mesh relations with unit coefficients in $\mathcal O^\times$.

Finally, lifting a $\Z$-basis of $H_\Z$ to mesh weights via
Lemma~\ref{lem:integer-weight-lifting} equips the modules $M_i^{(2)}$ with
compatible $L$-gradings. Because the relative bar differentials preserve
$L$-weights, each bounding cochain above may be projected onto its component
of the required $L$-weight as in Lemma~\ref{lem:square-zero-selected-lifts}(3),
so that all lifted actions, morphisms, and mesh relations preserve the
$L$-grading.
\end{proof}

\subsection{Comparison with the mesh derivative}

The comparison with mesh errors uses the following integral version of
Proposition~\ref{prop:residual-correction-spaces}. Its proof is in
Appendix~\ref{app:integral-corrections}.

\begin{lemma}
\label{lem:integral-mesh-cokernels}
Let $\mathcal O=\Z/4$, and let $E_4$ be the finite free mesh category over $\mathcal O$ of Proposition~\ref{prop:fixed-integral-companion}, with mod-$2$ reduction $\mathcal C^{(2)}$ over $\F_2$. Write $D_m(E_4)$ for its mesh derivative with respect to the unit coefficients of that presentation. With $I$ and $\chi_i$ as in Proposition~\ref{prop:residual-correction-spaces} and~\eqref{eq:parameter-character}, there is a degree- and weight-preserving isomorphism
\[
  \bigoplus_{m\geq2}\operatorname{coker}D_m(E_4)
  \cong\bigoplus_{i\in I}(\mathcal O/2\mathcal O)_{\chi_i},
\]
where the summand indexed by $i\in I$ lies in $\operatorname{coker}D_{d_i-1}(E_4)$ ($d_i=2s_i+2$) and has internal degree $d_i-2$.
\end{lemma}

By Lemma~\ref{lem:integral-mesh-cokernels}, the groups
$\mathcal Q_m=\operatorname{coker}D_m(E_4)$ satisfy
\begin{equation}
  2\mathcal Q_{q+1}=0\qquad(q>0).
  \label{eq:mod-four-mesh-annihilator}
\end{equation}
Here $q$ is the Hochschild internal degree and $q+1$ is the corresponding
arrow-correction degree, as in Section~\ref{sec:weights-and-parameters}.
For any cochain $\bar\mu$ over $\F_2$, we write $2\widetilde\mu$ for twice an arbitrary coefficient lift $\widetilde\mu$ of $\bar\mu$ to $\mathcal O=\Z/4$; since $2\mathcal O\cong\F_2$, the cochain $2\widetilde\mu$ depends only on $\bar\mu$.

\begin{lemma}
\label{lem:mod-four-comparison}
Let $\bar\mu$ be a normalized Hochschild two-cocycle of $A^{(2)}$ of internal degree $q>0$. Then $2\widetilde\mu$ is a coboundary in the normalized Hochschild complex of $A^{(4)}$. The same statement holds within each weight component $\chi\in L$ with $\chi(\deg_\JJ)=q>0$.
\end{lemma}
\begin{proof}
Write $m$ for the multiplication of $A^{(4)}$. Set $R=\mathcal O[\varepsilon]/(\varepsilon^2)$ with $\deg(\varepsilon)=-q$, and equip $B=A^{(4)}\otimes_{\mathcal O}R$ with the deformed multiplication $m+2\varepsilon\widetilde\mu$. Its associator is $2\varepsilon\,d\widetilde\mu=0$ because $d\bar\mu=0$ over $\F_2$, so $B$ is an associative graded $R$-algebra.

Over the reduced ring $\F_2[\varepsilon]/(\varepsilon^2)$, we may apply Lemma~\ref{lem:square-zero-selected-lifts} to the first-order deformation $m+\varepsilon\bar\mu$ of $A^{(2)}$ and the modules $M_i^{(2)}$, since the required $\Ext^2$ and $\Ext^1$ groups vanish by~\eqref{eq:prime-field-ext-vanishing}. Let $\bar\nu_i$ be the resulting first-order corrections to the module actions and let $\bar g_a$ be the corrections to the generating arrow morphisms. On the free $R$-modules $M_i^{(4)}\otimes_{\mathcal O}R$, write $\alpha_i^{(4)}$ for the original action on $M_i^{(4)}$. We define deformed actions $\alpha_i^{(4)}+2\varepsilon\widetilde\nu_i$ and deformed arrow maps $a^{(4)}+2\varepsilon\widetilde g_a$. Because every correction term carries a factor of $2\varepsilon$ and $(2\varepsilon)^2=0$, the module-action and module-homomorphism conditions depend only on the reductions $\bar\nu_i$ and $\bar g_a$ modulo~$2$ and are therefore satisfied over $R$. At the projective objects $P_x$, we take the lifted modules to be the regular projective $B$-modules $e_xB$, whose action corrections match the deformed multiplication $m+2\varepsilon\widetilde\mu$ of $B$.

Now evaluate the quadratic scalar mesh relations of $E_4$ on the deformed arrow maps $a^{(4)}+2\varepsilon\widetilde g_a$. The constant terms vanish in $E_4$, and because the unit coefficients of the mesh relations in $E_4$ reduce to~$1$ modulo~$2$, the remaining error at each mesh ending at $X$ is $2\varepsilon\widetilde z_X$, where $\bar z_X$ is the mesh error of the modulo-two lift. Choose a homogeneous morphism $z_X\in E_4(\tau X,X)_{q+2}$ lifting $\bar z_X$; since the underlying representation spaces are free over $\mathcal O$, evaluating $2\varepsilon z_X$ produces precisely the error $2\varepsilon\widetilde z_X$. By~\eqref{eq:mod-four-mesh-annihilator}, the class of $2z=(2z_X)$ vanishes in $\mathcal Q_{q+1}=\operatorname{coker}D_{q+1}(E_4)$, so there exist homogeneous $A^{(4)}$-module morphisms $f_a\in E_4(\operatorname{source}a,\operatorname{target}a)_{q+1}$ satisfying
\[
  D_{q+1}(f)=2z.
\]
Replacing the deformed arrow maps by $a^{(4)}+2\varepsilon\widetilde g_a-\varepsilon f_a$ preserves the $B$-module homomorphism property (since $f_a$ is $A^{(4)}$-linear and $\varepsilon^2=0$) and subtracts $\varepsilon D_{q+1}(f)=2\varepsilon z$ from the mesh errors, so all mesh errors vanish. The corrected arrow maps therefore satisfy all relations of $E_4$ and define an $R$-linear functor from $E_4\otimes_{\mathcal O}R$ to the category of lifted $B$-modules.

Restricting this functor to the projective objects $P_x$ and passing to opposite endomorphism algebras via Proposition~\ref{prop:fixed-integral-companion}(2) yields an $R$-algebra homomorphism
\[
  A^{(4)}\otimes_{\mathcal O}R\longrightarrow B
\]
that reduces to the identity modulo $\varepsilon$ and fixes the vertex idempotents. On the underlying free $R$-module it has the form $\id+\varepsilon h$ for a normalized one-cochain $h$ of $A^{(4)}$, and multiplicativity $(\id+\varepsilon h)(ab)=(\id+\varepsilon h)(a)\cdot_B(\id+\varepsilon h)(b)$ expands to
\[
  h(ab)=h(a)b+ah(b)+2\widetilde\mu(a,b),
\]
so $2\widetilde\mu=-dh$ is a coboundary. Giving $\varepsilon$ weight $-\chi$ keeps the entire construction homogeneous of weight zero, so $h$ may be taken in weight $\chi$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:integral-bockstein}]
Put $S_2=\prod_x\F_2e_x$ and $S_4=\prod_x\mathcal Oe_x$.
The short exact sequence of normalized relative Hochschild cochain complexes
\[
  0\longrightarrow C^*_{S_2}(A^{(2)},A^{(2)})\xrightarrow{\,2\,}C^*_{S_4}(A^{(4)},A^{(4)})\longrightarrow C^*_{S_2}(A^{(2)},A^{(2)})\longrightarrow0
\]
induces a long exact sequence in cohomology. By Lemma~\ref{lem:mod-four-comparison}, multiplication by~$2$ from $\HH^2(A^{(2)})_q$ to $\HH^2(A^{(4)})_q$ is zero for every $q>0$, so the connecting homomorphism $\beta\colon\HH^1(A^{(2)})_q\to\HH^2(A^{(2)})_q$ is surjective. By the standard definition of the connecting homomorphism, $\beta([\bar\delta])$ is represented by $(d\delta)/2$ for any cochain lift $\delta\in C^1_{S_4}(A^{(4)},A^{(4)})$, and all maps respect the weight grading by $L$.
\end{proof}

\subsection{A coefficient criterion for supported representatives}

Before combining Proposition~\ref{prop:integral-bockstein} with Theorem~\ref{thm:integral-partial-lifting}, we use the following lemma to produce cocycle representatives supported on a prescribed subset of basis elements.

\begin{lemma}
\label{lem:supported-bockstein}
Let $p$ be a prime, let $C^*$ be a cochain complex of free $\Z/p^2$-modules, and set $\overline C^*=C^*/pC^*$. Let $\mathcal Z\subseteq C^2$ be a submodule spanned by a subset of a fixed $\Z/p^2$-basis of $C^2$, and assume that:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item the map $H^2(\overline C^*)\xrightarrow{p}H^2(C^*)$ induced by the inclusion $\Z/p\hookrightarrow\Z/p^2$ is zero;
\item every one-cocycle $\bar\delta\in Z^1(\overline C^*)$ lifts to a one-cochain $\delta\in C^1$ satisfying $d\delta\in \mathcal Z$.
\end{enumerate}
Then every cohomology class in $H^2(\overline C^*)$ is represented by a two-cocycle lying in the subspace $\mathcal Z/p\mathcal Z\subseteq\overline C^2$.
\end{lemma}
\begin{proof}
By hypothesis~(1) and the long exact cohomology sequence for $0\to\overline C^*\xrightarrow{p}C^*\to\overline C^*\to0$, the Bockstein connecting map $H^1(\overline C^*)\to H^2(\overline C^*)$ is surjective. Given any class in $H^2(\overline C^*)$, choose a preimage represented by $\bar\delta\in Z^1(\overline C^*)$ and lift $\bar\delta$ to $\delta\in C^1$ with $d\delta\in \mathcal Z$ via~(2). Since $d\bar\delta=0$ in $\overline C^2$, the coboundary $d\delta$ lies in $\mathcal Z\cap pC^2=p\mathcal Z$ (as $\mathcal Z$ is spanned by a subset of a basis of $C^2$). Dividing $d\delta$ by $p$ therefore yields a representative of the given cohomology class in $\mathcal Z/p\mathcal Z$.
\end{proof}

\subsection{Moving the representative onto zero products}

We apply Lemma~\ref{lem:supported-bockstein} to the Hochschild complex
and the coefficient lifts just constructed.

\begin{corollary}
\label{cor:zero-supported-coverage}
Assume that Proposition~\ref{prop:table-weight-lifting} holds for all weighted multiplication tables with fewer than $\dim A_0$ nonzero elements, as in Theorem~\ref{thm:integral-partial-lifting}. Then for each $i\in I_0$, the one-dimensional weight space $\HH^2(A_0)_{\chi_i}$ has a nonzero cocycle representative supported exclusively on composable pairs of rays $(r,s)$ satisfying $rs=0$ and $r\circledast s\ne0$, where $\circledast$ is the stem product of Definition~\ref{def:stem-product}, and its value on each such pair $(r,s)$ lies in the one-dimensional endpoint socle $U_{r\circledast s}$. Moreover, this cocycle may be chosen over $\F_2$ and extended by scalars to $k$.
\end{corollary}
\begin{proof}
Fix $i\in I_0$ and work first over $\F_2$ with $A^{(2)}=\F_2[\mathcal P]$ and $A^{(4)}=\mathcal O[\mathcal P]$. By Proposition~\ref{prop:primitive-parameter-characters}, the residual character $\chi_i\in L$ is part of a $\Z$-basis of $L$ and satisfies $\chi_i(\deg_\JJ)=2s_i>0$, so $\chi_i$ is positive and primitive as required by Setting~\ref{set:fixed-character}. Let $C^*$ be the weight-$\chi_i$ subcomplex of the normalized Hochschild complex of $A^{(4)}$, so that $\overline C^*$ is the weight-$\chi_i$ subcomplex for $A^{(2)}$, and let $\mathcal Z\subseteq C^2$ be the free $\mathcal O$-submodule of cochains that vanish on all pairs $(r,s)$ with $rs\ne0$ or $r\circledast s=0$ and take values in the free line $\mathcal O(r\circledast s)$ when $rs=0$ and $r\circledast s\ne0$.

Condition~(1) of Lemma~\ref{lem:supported-bockstein} is equivalent,
by the long exact coefficient sequence, to the Bockstein surjectivity
proved in Proposition~\ref{prop:integral-bockstein}. For condition~(2), any derivation $\bar\delta\in Z^1(\overline C^*)$ of weight $\chi_i$ acts on shiftable rays by $\bar\delta(r)=\bar c_r r^+$ and vanishes on identities and unshiftable rays, where the coefficients $(\bar c_r)$ satisfy the nonzero-product Leibniz equations~\eqref{eq:partial-leibniz-group} modulo~$2$. By Theorem~\ref{thm:integral-partial-lifting}, $(\bar c_r)$ lifts to a solution $(c_r)$ over $\mathcal O=\Z/4$, so the lifted one-cochain $\delta(r)=c_r r^+\in C^1$ satisfies $(d\delta)(r,s)=0$ whenever $rs\ne0$. On any pair $(r,s)$ with $rs=0$, we have $\delta(rs)=0$, and any outer successor substitution $r^+=\widehat q_xr$ or $s^+=s\widehat q_z$ contributes $\widehat q_x(rs)=0$ or $(rs)\widehat q_z=0$ to $(d\delta)(r,s)$. Thus the only possible nonzero contributions to $(d\delta)(r,s)=c_r r^+s+c_s rs^+$ come from middle actions $r^+=r\widehat q_y$ or $s^+=\widehat q_ys$, both of which evaluate to $r\widehat q_ys$. By Corollary~\ref{cor:active-zero-pairs} and Proposition~\ref{prop:intrinsic-stem-product}, $r\widehat q_ys$ vanishes if $r\circledast s=0$ and, if $r\circledast s\ne0$, equals $r\circledast s$ when $y$ is supporting and zero otherwise. Hence $d\delta\in\mathcal Z$, verifying condition~(2) of Lemma~\ref{lem:supported-bockstein}.

By Lemma~\ref{lem:supported-bockstein}, the space
$\HH^2(A^{(2)})_{\chi_i}$ has a nonzero cocycle representative in $\mathcal Z/2\mathcal Z$.
Tensoring this representative with $k$ over $\F_2$ gives the required
generator of $\HH^2(A_0)_{\chi_i}$.
\end{proof}

\section{Associative families and completion of the proof}
\label{sec:binary-families}

Under the inductive hypothesis of Corollary~\ref{cor:zero-supported-coverage}, the cocycles supported on zero ray products span the positive-degree Hochschild cohomology $\HH^2(A_0)_{>0}$. In this section we organize all such cocycles into a single polynomial family of associative multiplications, verify that every specialization with parameters in $\{0,1\}$ has a normed multiplicative basis, and apply Proposition~\ref{prop:family-criterion} to recover the original algebra $A$ and close the induction of Proposition~\ref{prop:table-weight-lifting}.

\subsection{Indicator cocycles on zero products}
\label{subsec:binary-families}

The stem product $r\circledast s$ specifies the only possible nonzero value for a deformation term on a pair of rays $(r,s)$ with $rs=0$. Imposing the Hochschild cocycle condition on all such pairs simultaneously turns out to require only pairwise equalities between their scalar coefficients. These equalities partition the pairs with $rs=0$ and $r\circledast s\ne0$ into equivalence classes whose indicator sums form a basis of the supported cocycle space. Their cohomology classes need not be independent or nonzero; we select the subfamily used in the proof after constructing the full family.

We first record this phenomenon as a general observation about two compatible associative multiplication tables on the same basis.

\begin{lemma}
\label{lem:two-associative-tables}
Let $\mathsf T$ be a finite set with an absorbing element $0$, and let $m$ and $m_{\circledast}$ be two associative multiplications on $\mathsf T$ that share a common finite set of orthogonal idempotents summing to the identity of both linearizations. Suppose that $m_{\circledast}(a,b)=m(a,b)$ whenever $m(a,b)\ne0$. Set
\[
  Z=\{(a,b)\in(\mathsf T\setminus\{0\})^2:m(a,b)=0\text{ and }m_{\circledast}(a,b)\ne0\},
\]
and for each $z=(a,b)\in Z$ let $\varphi_z$ be the bilinear cochain on the free abelian group $\Z[\mathsf T\setminus\{0\}]$ that sends $(a,b)$ to $m_{\circledast}(a,b)$ and vanishes on all other basis pairs. Assume that all nested insertions vanish:
\[
  \varphi_z(\varphi_w(a,b),c)=0=\varphi_z(a,\varphi_w(b,c))
  \qquad\text{for all }z,w\in Z\text{ and }a,b,c\in \mathsf T\setminus\{0\}.
\]
Then there is an equivalence relation $\sim$ on $Z$ such that, over any commutative ring $R$, the Hochschild two-cocycles of $(R[\mathsf T\setminus\{0\}],m)$ of the form $\sum_{z\in Z}\lambda_z\varphi_z$ ($\lambda_z\in R$) are precisely the $R$-linear combinations of the class sums
\[
  \mu_E=\sum_{z\in E}\varphi_z\qquad(E\in Z/{\sim}).
\]
Moreover, the deformed multiplication $m+\sum_{E\in Z/{\sim}}T_E\mu_E$ is associative over the polynomial ring $R[T_E:E\in Z/{\sim}]$, and at every specialization with $T_E\in\{0,1\}$ the set $\mathsf T\setminus\{0\}$ is a multiplicative basis.
\end{lemma}
\begin{proof}
Set $\varphi=\sum_{z\in Z}\varphi_z$, so that $m_{\circledast}=m+\varphi$. Because both $m$ and $m_{\circledast}$ are associative and all quadratic terms $\varphi(\varphi(a,b),c)$ and $\varphi(a,\varphi(b,c))$ vanish by hypothesis, the Hochschild coboundary $d\varphi$ with respect to $m$ vanishes identically over $\Z$.

Now consider a general $R$-linear combination $\mu=\sum_{z\in Z}\lambda_z\varphi_z$ and evaluate its coboundary on a triple of nonzero basis elements $a,b,c\in \mathsf T\setminus\{0\}$ (writing $xy$ for $m(x,y)$):
\[
  (d\mu)(a,b,c)=a\mu(b,c)-\mu(ab,c)+\mu(a,bc)-\mu(a,b)c.
\]
If $abc\ne0$, then $ab\ne0$, $bc\ne0$, $(ab)c\ne0$, and $a(bc)\ne0$, so all four terms vanish because $\mu$ is supported on $Z$. When $abc=0$, the surviving terms depend on whether $ab$ and $bc$ are zero:
\[
  \begin{array}{c|c|c}
  ab & bc & (d\mu)(a,b,c) \\\hline
  0 & 0 & a\mu(b,c)-\mu(a,b)c \\
  0 & \ne0 & \mu(a,bc)-\mu(a,b)c \\
  \ne0 & 0 & a\mu(b,c)-\mu(ab,c) \\
  \ne0 & \ne0 & \mu(a,bc)-\mu(ab,c).
  \end{array}
\]
In every row, $(d\mu)(a,b,c)$ is the difference of at most one positive term and at most one negative term, each of which is a single coefficient $\lambda_z$ times a nonzero element of $\mathsf T$ (since $a\varphi_{(b,c)}(b,c)$ lies in $\mathsf T$). Specializing to $\lambda_z=1$ for all $z\in Z$, the identity $d\varphi=0$ over $\Z$ shows that on each triple $(a,b,c)$ either both terms vanish or both terms are $\lambda_z$ and $\lambda_{z'}$ times the exact same basis element of $\mathsf T\setminus\{0\}$. Consequently, $(d\mu)(a,b,c)=0$ imposes either no condition or a simple equality $\lambda_z=\lambda_{z'}$. Generating an equivalence relation $\sim$ on $Z$ by these equalities proves that the cocycles of the form $\sum_{z\in Z}\lambda_z\varphi_z$ have $R$-basis $\{\mu_E:E\in Z/{\sim}\}$.

Finally, the associator of $m+\sum_E T_E\mu_E$ has zero linear part in the variables $T_E$ because each $\mu_E$ is a cocycle, and zero quadratic part because all nested insertions vanish. When every $T_E$ is specialized to $0$ or $1$, the deformed product of $a,b\in \mathsf T\setminus\{0\}$ equals $m(a,b)$ if $(a,b)\notin Z$, and equals either $0$ or $m_{\circledast}(a,b)$ if $(a,b)\in Z$; in every case it belongs to $\mathsf T$.
\end{proof}

We now specialize Lemma~\ref{lem:two-associative-tables} to the ray category $\mathcal P$ of $A_0=k[\mathcal P]$. Let $Z$ be the set of composable pairs $z=(r,s)$ of nonidentity rays of $\mathcal P$ satisfying $rs=0$ and $r\circledast s\ne0$, and for each $z=(r,s)\in Z$ let $\varphi_z$ denote the bilinear cochain that sends $(r,s)$ to $r\circledast s$ and vanishes on all other pairs of rays (including identities).

\begin{proposition}
\label{prop:indicator-cocycles}
Let $Z$ and $\varphi_z$ be as above for $A_0=k[\mathcal P]$ in Setting~\ref{set:projective-companion}. Over any commutative coefficient ring $R$:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item Every nontrivial cocycle condition on a linear combination $\sum_{z\in Z}\lambda_z\varphi_z$ ($\lambda_z\in R$) takes the form $\lambda_z=\lambda_{z'}$.
\item If $\sim$ denotes the equivalence relation on $Z$ generated by these equalities, then the Hochschild two-cocycles of the form $\sum_{z\in Z}\lambda_z\varphi_z$ have $R$-basis
\begin{equation}
  \mu_E=\sum_{z\in E}\varphi_z\qquad(E\in Z/{\sim}).
  \label{eq:indicator-cocycles}
\end{equation}
\item For any two cochains $\mu,\nu$ in the span of $\{\varphi_z:z\in Z\}$ and any rays $a,b,c$,
\begin{equation}
  \mu(\nu(a,b),c)=0,\qquad \mu(a,\nu(b,c))=0.
  \label{eq:mixed-insertions-zero}
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
We first verify~(3). By Corollary~\ref{cor:active-zero-pairs}, any nonzero value $u=r\circledast s$ of $\nu(a,b)$ spans the endpoint socle of its corner bimodule and is therefore annihilated by both endpoint radicals. For any composable ray $c$, if $uc\ne0$, then $(u,c)\notin Z$ and hence $\mu(u,c)=0$; if instead $uc=0$, then $uq_y^nc=0$ for all $n\geq1$ because $uq_y=0$, so $u\circledast c=0$ by Proposition~\ref{prop:intrinsic-stem-product} and again $\mu(u,c)=0$. The identity $\mu(a,\nu(b,c))=0$ follows dually.

Now view the ordinary ray product $m(r,s)=rs$ and the stem product $m_{\circledast}(r,s)=r\circledast s$ as binary operations on the finite set $\mathsf T$ of rays of $\mathcal P$ (including $0$). By Proposition~\ref{prop:intrinsic-stem-product}, $m_{\circledast}$ is associative and agrees with $m$ whenever $m(r,s)\ne0$, so $m_{\circledast}=m+\sum_{z\in Z}\varphi_z$. Since all nested insertions vanish by~(3), Lemma~\ref{lem:two-associative-tables} immediately yields~(1) and~(2).
\end{proof}

We call the cocycles $\mu_E$ of~\eqref{eq:indicator-cocycles} the \emph{indicator cocycles} on $A_0$. Mixtures of ordinary and stem ray products, together with interpolating families between the standard algebra and its modified forms, appear in \cite[Sections~9.2 and~9.5--9.7]{BGRS}; here the indicator cocycles provide polynomial coordinates prior to passing to Hochschild cohomology, and Lemma~\ref{lem:two-associative-tables} guarantees associativity over any commutative coefficient ring. The next proposition establishes the associativity and basis properties of this full polynomial family, from which Corollary~\ref{cor:zero-supported-coverage} will select a subfamily spanning $\HH^2(A_0)_{>0}$.

\begin{proposition}
\label{prop:zero-product-family}
Let $A_0=k[\mathcal P]$ satisfy Setting~\ref{set:projective-companion}, let $E$ range over the equivalence classes in $Z/{\sim}$ defining the indicator cocycles $\mu_E$ in~\eqref{eq:indicator-cocycles}, and let $(T_E)_{E\in Z/{\sim}}$ be independent polynomial variables. On the free $k[T_E]$-module having the nonzero rays of $\mathcal P$ as basis, define the multiplication
\begin{equation}
  r\cdot s=
  \begin{cases}
  rs, & \text{if }rs\ne0\text{ in }\mathcal P,\\
  T_E(r\circledast s), & \text{if }(r,s)\in E\in Z/{\sim},\\
  0, & \text{otherwise},
  \end{cases}
  \label{eq:affine-ray-family}
\end{equation}
where $r\circledast s$ is the stem product of Definition~\ref{def:stem-product}. Then:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item The multiplication~\eqref{eq:affine-ray-family} is associative over $k[T_E]$.
\item Every scalar fibre (obtained by specializing the variables $T_E$ to elements of $k$) is a positive filtered deformation of $A_0$.
\item Every scalar fibre has ray category $\mathcal P$, with the nonzero rays of $\mathcal P$ as representatives, and every binary fibre (with $T_E\in\{0,1\}$ for all $E$) has a normed multiplicative basis consisting of the nonzero rays of $\mathcal P$.
\end{enumerate}
\end{proposition}
\begin{proof}
Assertion~(1) follows directly from Lemma~\ref{lem:two-associative-tables} and Proposition~\ref{prop:indicator-cocycles}. For~(2), the vertex idempotents are unchanged, and for every pair $(r,s)\in E$ with middle vertex $y$, Corollary~\ref{cor:active-zero-pairs} shows that $r\circledast s=rq_ys$, so the indicator term $\varphi_{(r,s)}$ has weight
\[
  \chi_E=\ell(r\circledast s)-\ell(r)-\ell(s)=\ell(q_y),
\]
which has positive categorical degree $\deg_\JJ(q_y)>0$ (and is constant across each equivalence class $E$ because the defining equations $\lambda_z=\lambda_{z'}$ arise from homogeneous triples). Thus every scalar fibre is a positive filtered deformation of $A_0$.

For~(3), Corollary~\ref{cor:active-zero-pairs} shows that $(r,s)\in Z$ requires both $r$ and $s$ to be generating rays between distinct vertices. Consequently, all products involving an endomorphism ray $q_x^j$ or a proper ray remain unchanged in every scalar fibre. In particular, the local rings $R_x$ and their left and right actions on every corner bimodule coincide with those of $A_0$, so the basis elements represent the exact same $(R_x^\times\times R_y^\times)$-orbits and generate the same endpoint subbimodules $U_r$. Furthermore, for any composable rays $r\colon x\to y$ and $s\colon y\to z$ and any $n\in\rad R_y$, the product $rn$ is a linear combination of proper rays, so $(rn)\cdot s=(rn)s$; hence the middle-radical insertion subspace $M(r,s)=R_xr(\rad R_y)sR_z$ of Definition~\ref{def:ray-product} is identical in $A_0$ and in the fibre algebra. Because each deformation term $T_E(r\circledast s)=T_E(rq_ys)$ lies inside $M(r,s)$, the deformed product $r\cdot s$ belongs to $M(r,s)$ if and only if $rs=0$ in $A_0$ (and when $rs\ne0$, $r\cdot s=rs$). Thus every scalar fibre has ray category $\mathcal P$.

Finally, at any binary specialization $T_E\in\{0,1\}$, all products of basis elements are either basis elements or zero. Because the endpoint subbimodule chains are unchanged, every corner of a two-sided ideal is an endpoint subbimodule and is therefore spanned by a subset of the basis rays. Intersecting with powers of the radical shows that the basis is normed.
\end{proof}

The weight calculation in part~(2) also describes the deformation
geometrically: on each pair $r:x\to y$, $s:y\to z$ in $E$, the new
product is obtained by inserting the local generator $q_y$ between
$r$ and $s$. Thus the weight $\chi_E$ of an indicator cocycle is a
local generator weight $\ell(q_y)$, constant over all pairs in $E$.

\begin{example}
\label{ex:zero-product-fibre}
In the nine-dimensional algebra $B$ of Example~\ref{ex:zero-ray-span}, replacing the single zero product $\alpha\beta=0$ by $\alpha\mathbin{\cdot_t}\beta=tu$ (where $u=\alpha q\beta=[\alpha]\circledast [\beta]$) while keeping all other basis products fixed yields the one-parameter family
\[
  B(t)=kQ/(q^2,\ \alpha\beta-t\alpha q\beta).
\]
The same nine paths form a basis of $B(t)$, and at $t=0$ and $t=1$ they form a normed multiplicative basis; assigning degree~$1$ to $q,\alpha,\beta$ makes $B(t)$ a positive filtered deformation of $B$. Here the linear change of basis $\alpha'=\alpha-t\alpha q$ satisfies $\alpha'\beta=0$ and $\alpha'q=\alpha q$, giving an isomorphism $B(t)\cong B$ for every $t\in k$; equivalently, the indicator cocycle $\varphi_{(\alpha,\beta)}=d\delta$ is the coboundary of the one-cochain $\delta(\alpha)=\alpha q$. Thus, in contrast to Example~\ref{ex:nonstandard-pair}, an individual indicator cocycle $\mu_E$ may be a coboundary, and we use Corollary~\ref{cor:zero-supported-coverage} to select indicator cocycles whose cohomology classes span $\HH^2(A_0)_{>0}$.
\end{example}

\subsection{Existence of multiplicative bases in every characteristic}
\label{subsec:main-theorems}

We now assemble the preceding results to prove the inductive step for Proposition~\ref{prop:table-weight-lifting} and deduce our main theorems. We first show that if Proposition~\ref{prop:table-weight-lifting} holds for all representation-finite weighted multiplication tables with fewer than $\dim A$ nonzero elements, then every basic connected representation-finite algebra $A$ of dimension $\dim A$ in characteristic two satisfies all three conclusions of Proposition~\ref{prop:dimension-induction}.

\begin{lemma}
\label{lem:recovery-with-lifting}
Assume that $\charac k=2$ and let $A$ be a basic connected representation-finite algebra over $k$. If Proposition~\ref{prop:table-weight-lifting} holds for all weighted multiplication tables with fewer than $\dim A$ nonzero elements, then all three conclusions of Proposition~\ref{prop:dimension-induction} hold for $A$.
\end{lemma}
\begin{proof}
Since $\dim A_0=\dim A$, the hypothesis of Theorem~\ref{thm:integral-partial-lifting} holds for the weighted multiplication tables $T_\chi$. For each $i\in I_0$, Corollary~\ref{cor:zero-supported-coverage} therefore provides a cocycle generator of the one-dimensional weight space $\HH^2(A_0)_{\chi_i}$ supported on the pairs in $Z$. By Proposition~\ref{prop:indicator-cocycles}(2), this cocycle is a $k$-linear combination of indicator cocycles $\mu_E$ of weight $\chi_i$. Consequently, for each $i\in I_0$ we can choose a single equivalence class $E_i\in Z/{\sim}$ of weight $\chi_i$ whose indicator cocycle $\mu_i:=\mu_{E_i}$ represents a nonzero cohomology class in $\HH^2(A_0)_{\chi_i}$.

Because the characters $\chi_i$
($i\in I_0$) are pairwise distinct by Proposition~\ref{prop:primitive-parameter-characters}, the classes $E_i$ are distinct. Specializing the family of Proposition~\ref{prop:zero-product-family} by setting $T_{E_i}=t_i$ for $i\in I_0$ and $T_E=0$ for all other classes $E\notin\{E_i:i\in I_0\}$ produces the polynomial family of multiplications
\begin{equation}
  m_t=m+\sum_{i\in I_0}t_i\mu_i
  \label{eq:selected-binary-family}
\end{equation}
over $k[t_i:i\in I_0]$. By Proposition~\ref{prop:zero-product-family}, $m_t$ is associative, every scalar fibre has ray category $\mathcal P$, and every binary fibre ($t_i\in\{0,1\}$) has the nonzero rays of $\mathcal P$ as a normed multiplicative basis. Together with our choice of $\mu_i$ as a basis of $\HH^2(A_0)_{>0}=\bigoplus_{i\in I_0}\HH^2(A_0)_{\chi_i}$, all hypotheses of Proposition~\ref{prop:family-criterion} are satisfied. Hence there exists a binary specialization $A_t$ ($t_i\in\{0,1\}$) and a filtered algebra isomorphism $A_t\xrightarrow{\sim}A$ whose associated graded isomorphism $\gr A_t\xrightarrow{\sim}\gr A$ rescales each homogeneous line of $A_0$. Transporting the normed multiplicative ray basis of $A_t$ across this isomorphism gives a normed multiplicative ray basis of $A$, proving conclusion~(1) of Proposition~\ref{prop:dimension-induction}.

Furthermore, because $\ray A_t=\mathcal P=\ray A_0$ by Proposition~\ref{prop:zero-product-family}(3) and the filtered isomorphism $A_t\xrightarrow{\sim}A$ induces a diagonal rescaling on $\gr A_t=A_0=\gr A$, the initial-form bijection of Lemma~\ref{lem:ray-degree} identifies the ray multiplication in $\ray A$ with that in $\ray A_0$, proving conclusion~(2). Finally, $W(\ray A)\cong W(\mathcal P)$ is free abelian by Proposition~\ref{prop:integral-ray-weights}, proving conclusion~(3).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:table-weight-lifting}]
We proceed by strong induction on the number $n=\dim k[T]$ of nonzero elements of $T$. The base case $n=0$ is vacuous, and if $T$ is disconnected, it decomposes as a disjoint union of smaller weighted multiplication tables whose linearizations are representation-finite direct factors of $k[T]$, so the claim follows componentwise.

Assume now that $T$ is connected with $n$ nonzero elements, and set $B=k[T]$. Because nonidentity elements of $T$ have strictly positive degree $\partial(\ell(r))>0$, they span a nilpotent ideal of $B$ whose quotient is $\prod_x k\cdot 1_x$; thus $B$ is a basic connected representation-finite algebra of dimension $n$.

By Lemma~\ref{lem:table-rays}, $T\cong\ray B$.

If $\charac k\ne2$, Corollary~\ref{cor:away-from-two-basis} identifies $\ray B$ with $\ray B_0$, and if $\charac k=2$, the strong induction hypothesis and Lemma~\ref{lem:recovery-with-lifting} applied to $B$ likewise identify $\ray B$ with $\ray B_0$. By Proposition~\ref{prop:integral-ray-weights}, the weight group $W(\ray B_0)$ is free abelian. Since $W(T)\cong W(\ray B)\cong W(\ray B_0)$ is free abelian, every homomorphism $W(T)\to\Z/2$ lifts to a homomorphism $W(T)\to\Z$, completing the induction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:dimension-induction}]
Decomposing $A$ into connected components, we may assume that $A$ is connected. When $\charac k=2$, Proposition~\ref{prop:table-weight-lifting} implies the hypothesis of Lemma~\ref{lem:recovery-with-lifting} for every dimension smaller than $\dim A$, which gives~(1), (2), and~(3). When $\charac k\ne2$, Corollary~\ref{cor:away-from-two-basis} gives~(1) and~(2), and Proposition~\ref{prop:integral-ray-weights} gives~(3).
\end{proof}

We can now state the basis conclusion, including the nonbasic case.

\begin{theorem}[{\cite[Sections~1.2 and~1.12]{BGRS}}]
\label{thm:final-basis}
Let $A$ be a finite-dimensional representation-finite algebra over an algebraically closed field $k$.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item The algebra $A$ admits a normed multiplicative basis (Definition~\ref{def:normed-multiplicative-basis}).
\item If $A$ is basic, this basis can be chosen to consist of one representative from each nonzero ray of $A$, with the primitive idempotents representing the identity rays.
\item If $A$ is basic and $\charac k\ne2$, these representatives may be chosen so that they induce an algebra isomorphism $k[\ray A]\xrightarrow{\sim}A$.
\end{enumerate}
\end{theorem}
\begin{proof}
When $A$ is basic, Proposition~\ref{prop:dimension-induction}(1) gives~(1) and~(2), and Corollary~\ref{cor:away-from-two-basis} gives~(3). When $A$ is nonbasic, Lemma~\ref{lem:nonbasic-basis} extends the normed multiplicative basis from its basic corner to $A$.
\end{proof}

Theorem~B was proved in Corollary~\ref{cor:away-from-two-basis}.
The next theorem identifies the standard form of Bretscher and
Gabriel~\cite[Section~3]{BretscherGabriel} with the linearization
$k[\ray A]$ in every characteristic, as in~\cite[Section~9]{BGRS}, and
records the freeness of its ray weight group. To state the result for an
abstract finite category $\mathcal R$ with zero morphisms, we say that
$\mathcal R$ is a \emph{finite ray category} when it can be recovered from
its own linearization $k[\mathcal R]$ via Definition~\ref{def:ray-linearization}(1).

\begin{definition}
\label{def:finite-ray-category}
A finite skeletal category with zero morphisms $\mathcal R$ is called a \emph{finite ray
category} if the identity morphisms of $\mathcal R$ form a complete set of primitive
orthogonal idempotents in $k[\mathcal R]$, the ray product \eqref{eq:ray-product} on
$k[\mathcal R]$ is independent of the choice of representatives, and the map
$r\mapsto[r]$ identifies $\mathcal R$ with $\ray(k[\mathcal R])$.
\end{definition}

For the standard form $A_0$, the primitive idempotents, the representative
independence of Lemma~\ref{lem:ray-product-independent}, the product
description of Proposition~\ref{prop:projective-ray-product}, and the
isomorphism $A_0\cong k[\mathcal P]$ of
Proposition~\ref{prop:scalar-normalization} show that $\mathcal P=\ray A_0$
is a finite ray category; by Proposition~\ref{prop:dimension-induction}(2),
the same holds for $\ray A$ for every basic representation-finite algebra $A$.

\begin{theorem}
\label{thm:final-standardness}
Let $A$ be a basic representation-finite algebra over an algebraically closed field $k$, and form $k(\Gamma_A)$ using the mesh coefficients from the almost split sequences of $\modu A$. In every characteristic:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item Taking initial forms identifies $\ray A$ with $\ray A_0$. In particular, $\ray A$ is an associative ray category, $A_0\cong k[\ray A]$ is representation-finite, and
\[
  \add k(\Gamma_A)\simeq\modu k[\ray A].
\]
\item The algebra $A$ is standard if and only if $A\cong k[\ray A]$.
\item For every finite ray category $\mathcal R$ whose linearization $k[\mathcal R]$ is representation-finite, the weight group $W(\mathcal R)$ is free abelian and
\[
  k(\Gamma_{k[\mathcal R]})\simeq\ind(\modu k[\mathcal R]),
\]
with each vertex sent to the corresponding indecomposable module.
\end{enumerate}
\end{theorem}
\begin{proof}
Parts~(1) and~(2) follow immediately from Proposition~\ref{prop:dimension-induction}(2), Proposition~\ref{prop:scalar-normalization}, and Corollary~\ref{cor:graded-standard-form}.

For~(3), we first check that $B=k[\mathcal R]$ is basic. By Definition~\ref{def:finite-ray-category}, the identity elements $e_x=1_x$ form a complete set of orthogonal primitive idempotents in $B$. If two distinct vertices $x\ne y$ gave isomorphic projective modules $e_xB\cong e_yB$, there would exist elements $f\in e_xBe_y$ and $g\in e_yBe_x$ satisfying $fg=e_x$ and $gf=e_y$. Conjugation by $f$ and $g$ would identify the local rings $R_x$ and $R_y$ and their radicals, ensuring that $M(f,g)\subseteq\rad R_x$ and $M(g,f)\subseteq\rad R_y$. The ray products in $\ray B\cong \mathcal R$ would then satisfy $[f][g]=[e_x]$ and $[g][f]=[e_y]$, making $x$ and $y$ isomorphic in $\mathcal R$ and contradicting the skeletality of $\mathcal R$ (Definition~\ref{def:finite-ray-category}). Thus $k[\mathcal R]$ is basic. Applying~(1) and~(2) together with Proposition~\ref{prop:dimension-induction}(3) to each connected component of $k[\mathcal R]$ (and noting that $\ray(k[\mathcal R])\cong \mathcal R$ by Definition~\ref{def:finite-ray-category}, so $(k[\mathcal R])_0\cong k[\mathcal R]$) shows that $W(\mathcal R)$ is free abelian and $k(\Gamma_{k[\mathcal R]})\simeq\ind(\modu k[\mathcal R])$.
\end{proof}

\addtocontents{toc}{\protect\medskip}
\clearpage
\appendix
\section{Periodic meshes and correction vanishing outside characteristic two}
\label{app:periodic-mesh}

In this appendix we prove the two results on periodic mesh categories used in Part~\ref{part:graded-form}: the Dynkin-tree covering description of periodic components (Proposition~\ref{prop:periodic-tree-model}, used in Section~\ref{sec:scalar-normalization}) and the vanishing of the mesh cokernels $\operatorname{coker}D_m(\C)$ outside characteristic two (Proposition~\ref{prop:mesh-correction-spaces}, which proves Theorems~A and~B when $\charac k\ne2$). The characteristic-two and modulo-four calculations in Appendix~\ref{app:residual-mesh} reuse the tree models and path identities established here.

\subsection{Finite trees and periodic mesh categories}
\label{app:periodic-trees}

We first prove Proposition~\ref{prop:periodic-tree-model}, stated in Subsection~\ref{subsec:mesh-walk-cover}, by lifting sectional paths to construct a repetition quiver cover. This proof also fixes the explicit Dynkin tree models used in our subsequent cokernel calculations. Both the repetition-quiver covering and its construction via sectional paths are due to Riedtmann~\cite[Sections~1.5--1.6 and~2.1]{Riedtmann1980}.

\begin{proof}[Proof of Proposition~\ref{prop:periodic-tree-model}]
We divide the proof into four steps.

\medskip
\noindent\textbf{Step 1: Sectional paths and a finite rooted tree.}
A path in a stable translation quiver $Q$ is called \emph{sectional} if it contains no consecutive pair of arrows of the form $(\sigma a)a$. Because every term in a mesh relation is of the form $(\sigma a)a$, a sectional path can never appear as a monomial in any contextual mesh relation $u r_v w$. Consequently, the indicator functional of a sectional path annihilates the mesh ideal, so every sectional path represents a nonzero morphism in the mesh category $C(Q,c)$. Since $C(Q,c)$ is finite-dimensional, there is an integer $N$ such that all paths of length at least $N$ vanish in $C(Q,c)$; hence every sectional path in $Q$ has length strictly less than $N$.

Fix a base vertex $x_0$ in the connected periodic quiver $Q$, and let $\Delta$ be the directed graph whose vertices are all sectional paths in $Q$ starting at $x_0$ (including the trivial path at $x_0$), with a directed edge $p\to q$ whenever $q$ is obtained by appending a single arrow to $p$. By definition, $\Delta$ is a finite tree rooted at the trivial path, oriented away from the root. Its repetition quiver $\Z\Delta$ has vertices $(p,j)$ for $p\in\Delta_0$ and $j\in\Z$, translation $\tau(p,j)=(p,j-1)$, and for each directed edge $p\to q$ in $\Delta$ (where $q=pa$ for an arrow $a$ of $Q$) a pair of arrows
\[
  (p,j)\longrightarrow(q,j),\qquad
  (q,j)\longrightarrow(p,j+1).
\]
We define a translation-quiver morphism $\pi\colon\Z\Delta\to Q$ on vertices by
\[
  \pi(p,j)=\tau^{-j}(\operatorname{target}p),
\]
and on the two repetition arrows associated to $q=pa$ by sending $(p,j)\to(q,j)$ to $\tau^{-j}a$ and $(q,j)\to(p,j+1)$ to $\tau^{-j}(\sigma^{-1}a)$.

At the root $p=x_0$, the children $q$ correspond to all outgoing arrows from $x_0$. At a nonroot path $p$ ending with an arrow $a$, the children $q$ correspond to all outgoing arrows from $\operatorname{target}p$ except $\sigma^{-1}a$, while the returning arrow $(p,j)\to(p',j+1)$ to the parent $p'$ of $p$ maps to $\tau^{-j}(\sigma^{-1}a)$. Thus $\pi$ restricts to a bijection on the outgoing arrows at every vertex of $\Z\Delta$, and $\sigma$ gives a bijection from the incoming arrows at $z$ to the
outgoing arrows at $\tau z$. Since $\pi$ commutes with $\tau$ and
$\sigma$, its bijectivity on outgoing arrows at $\tau z$ implies its
bijectivity on incoming arrows at $z$. In particular, the image of $\pi$ is a union of connected components, hence equals all of $Q$.

Because $\pi$ is a local isomorphism on incoming and outgoing stars, paths in $Q$ lift uniquely to $\Z\Delta$ once a starting vertex in $\Z\Delta$ is fixed. Pulling back the mesh coefficients of $Q$ along $\pi$ equips $\Z\Delta$ with a mesh category whose contextual mesh relations from a fixed starting vertex $(p,j)$ project bijectively onto those of $Q$ starting at $\pi(p,j)$. Taking the direct sum over all endpoints in $\Z\Delta$ therefore identifies the space of paths in $\Z\Delta$ starting at $(p,j)$, modulo lifted mesh relations, with the space of paths in $C(Q,c)$ starting at $\pi(p,j)$. In particular, all paths of length at least $N$ vanish in the lifted mesh category on $\Z\Delta$.

\medskip
\noindent\textbf{Step 2: The tree $\Delta$ is a Dynkin diagram.}
We next rescale the arrows of $\Z\Delta$ so that the lifted mesh relations take the standard $\pm1$ signs of the signed preprojective algebra $\Pi(\Delta)$. Along each tree edge $u\to v$ of $\Delta$, denote the repetition arrows by $a_j\colon(u,j)\to(v,j)$ and $b_j\colon(v,j)\to(u,j+1)$. The mesh at $(v,j)$ contains $b_{j-1}a_j$, and that at $(u,j)$
contains $a_{j-1}b_{j-1}$. Prescribing coefficients $+1$ and $-1$ for
these terms, respectively, imposes equations of the form $\xi_{a,j}\xi_{b,j-1}=\alpha_{v,j}$ and $\xi_{a,j-1}\xi_{b,j-1}=\beta_{u,j}$ on the arrow scales $\xi$. Here $\alpha_{v,j}$ and $\beta_{u,j}$ are the ratios of the prescribed signed coefficients to the corresponding original nonzero mesh coefficients. Taking their ratio determines $\xi_{a,j}$ recursively for all $j\in\Z$ from $\xi_{a,0}=1$, and then determines every $\xi_{b,j}$ (since the index $j$ runs over $\Z$, there is no periodicity obstruction, and distinct edges of $\Delta$ involve disjoint sets of arrows).

Recall that the \emph{signed preprojective algebra} $\Pi(\Delta)$ is the quotient of the path algebra of the doubled quiver $\overline\Delta$ (obtained by adding a reverse arrow $a^*\colon v\to u$ for each tree edge $a\colon u\to v$) by the quadratic relations
\[
  \sum_{a:x\to y}aa^*-\sum_{a:y\to x}a^*a=0\qquad(x\in\Delta_0).
\]
Forgetting the integer coordinate $j$ in $\Z\Delta$ identifies the rescaled mesh relations on $\Z\Delta$ with the defining relations of $\Pi(\Delta)$, and every path in $\overline\Delta$ starting at $u$ lifts uniquely to a path in $\Z\Delta$ starting at $(u,0)$. The same lifting applies to contextual relations, so for each $u,v$
the path quotient $\Pi(\Delta)(u,v)$ is the direct sum of the lifted
mesh spaces from $(u,0)$ to $(v,j)$ over all $j$. Consequently, all paths of length at least $N$ vanish in $\Pi(\Delta)$, so $\Pi(\Delta)$ is finite-dimensional.

A connected finite acyclic quiver with at least two vertices has a finite-dimensional preprojective algebra if and only if its underlying graph is Dynkin~\cite[Section~4.1, p.~345]{BBK}; since a one-vertex tree is already of type $A_1$, it follows that $\Delta$ is a Dynkin diagram.

\medskip
\noindent\textbf{Step 3: The fibres of $\pi$ are deck-group orbits.}
Write $R=\Z\Delta$ and let $o=(x_0,0)$ be the root at coordinate~$0$. Given any vertex $z\in R$ with $\pi(z)=\pi(o)$, we construct a translation-quiver endomorphism $H_z\colon R\to R$ over $\pi$ as follows. On the initial slice $\Delta\times\{0\}$, we set $H_z(o)=z$ and proceed outward along the tree: once $H_z(p,0)$ is defined and $p\to q$ is a tree edge, we lift the arrow $\pi(p,0)\to\pi(q,0)$ starting at $H_z(p,0)$ and define $H_z(q,0)$ to be its target (since every nonroot vertex of $\Delta$ has a unique parent, no conflicting choices arise). We then extend $H_z$ to all of $R$ by $\tau$-equivariance, setting $H_z(p,j)=\tau^{-j}H_z(p,0)$ on vertices and sending the repetition arrows at level~$j$ of a tree edge whose lift at level~$0$ is $b$ to $\tau^{-j}b$ and $\tau^{-j}(\sigma^{-1}b)$. These image arrows have the endpoints prescribed by $H_z$ and satisfy $\pi H_z=\pi$. Because both incoming and outgoing stars at every vertex project bijectively onto the corresponding stars in $Q$, the map $H_z$ is locally bijective, so its image is open and closed in the connected quiver $R$ and hence equals $R$. Moreover, any translation-quiver morphism $R\to R$ over $\pi$ is uniquely determined by the image of a single vertex via unique lifting of undirected walks. Choosing $z'\in R$ with $H_z(z')=o$, we have $\pi(z')=\pi(o)$, and the compositions $H_z\circ H_{z'}$ and $H_{z'}\circ H_z$ fix $o$ and $z'$ respectively, so $H_z$ is an automorphism of $R$ over $\pi$.

Consequently, the deck group $\Theta$ of translation-quiver automorphisms of $R$ over $\pi$ acts freely on $R$ and transitively on the fibre $\pi^{-1}(\pi(o))$. For any two vertices $u,v\in R$ with $\pi(u)=\pi(v)$, projecting an undirected walk from $o$ to $u$ down to $Q$ and lifting its reverse from $v$ produces a vertex $z\in\pi^{-1}(\pi(o))$ such that $H_z(u)=v$. Thus $\Theta$ acts transitively on every fibre of $\pi$, giving $R/\Theta\cong Q$.

\medskip
\noindent\textbf{Step 4: The deck group $\Theta$ is cyclic.}
Every translation-commuting automorphism of $\Z\Delta$ has the form
\[
  (v,j)\longmapsto(\rho(v),j+n_v),
\]
where $\rho$ is an undirected graph automorphism of $\Delta$ and the integer shifts $n_v\in\Z$ satisfy $n_v=n_u$ along a directed edge $u\to v$ if $\rho$ preserves its orientation, and $n_v=n_u+1$ if $\rho$ reverses its orientation. Thus the automorphism is completely determined by $\rho$ and its shift at a single vertex, and changing the orientation of $\Delta$ simply shifts the repetition coordinates of the vertices of $\Z\Delta$.

When $\Delta$ is of type $D_n$, $E_6$, $E_7$, $E_8$, or $A_{2n+1}$, every graph automorphism of $\Delta$ fixes a canonical root vertex (the trivalent vertex or the central vertex of $A_{2n+1}$). Orienting $\Delta$ away from this root makes every $\rho\in\Aut(\Delta)$ orientation-preserving, so $n_v$ is constant across $v\in\Delta_0$ and the full group of translation-commuting automorphisms of $\Z\Delta$ is $\Z\times\Aut(\Delta)$ (with $\Z$ generated by $\tau$). Since $\Theta$ acts freely on vertices and any element in the kernel of the projection $\Theta\to\Z$ fixes the chosen graph root at coordinate zero, the projection $\Theta\to\Z$ is injective; since $Q=\Z\Delta/\Theta$ is finite, its image is a nontrivial subgroup $s\Z$ ($s\geq1$). Hence $\Theta=\langle\tau^s\rho\rangle$ for some $s\geq1$ and $\rho\in\Aut(\Delta)$, proving the first case of Proposition~\ref{prop:periodic-tree-model}(2).

When $\Delta=A_{2n}$, label the two halves of the tree by $L_i$ and $R_i$ ($1\leq i\leq n$) from the center outward, orient the central edge as $L_1\to R_1$, and orient both halves outward ($L_i\to L_{i+1}$ and $R_i\to R_{i+1}$). The translation-quiver automorphism
\[
  \eta(L_i,j)=(R_i,j),\qquad \eta(R_i,j)=(L_i,j+1)
\]
satisfies $\eta^2=\tau^{-1}$. A graph automorphism of $A_{2n}$ is either
the identity or the reflection exchanging its halves. In the first case,
the edge-shift equations give the same shift at every vertex, so the
translation-quiver automorphism is a power of $\tau$. In the second case,
composing with $\eta^{-1}$ fixes every graph vertex and reduces to the
first case. Hence every translation-commuting automorphism is a power
of $\eta$. Thus $\Theta=\langle\eta^r\rangle$ for some $r\geq1$ (where even $r$ gives a pure translation quotient and odd $r$ twists translation by the reflection of $A_{2n}$), completing the proof of Proposition~\ref{prop:periodic-tree-model}.
\end{proof}

For our later calculations on the odd quotient $\Z A_{2n}/\langle\eta^r\rangle$ ($r$ odd), it is convenient to identify $L_{i,j}$ with $(i,2j)$ and $R_{i,j}$ with $(i,2j+1)$. The quotient quiver then has vertices $(i,j)$ with $1\leq i\leq n$ and $j\in\Z/r\Z$, translation $\tau(i,j)=(i,j-2)$, and arrows
\[
  \gamma_j\colon(1,j)\to(1,j+1),\qquad
  a_{i,j}\colon(i,j)\to(i+1,j),\qquad
  b_{i,j}\colon(i+1,j)\to(i,j+2).
\]

\subsection{Mesh corrections outside characteristic two}
\label{app:mesh-calculations}

We prove Proposition~\ref{prop:mesh-correction-spaces} for a
finite-dimensional scalar mesh category $C=C(Q,c)$ satisfying the brick
hypothesis, with $\charac k\ne2$. By
Proposition~\ref{prop:periodic-localization}, $\operatorname{coker}D_m(C)$
is the direct sum of the cokernels on the periodic components of $Q$.
A periodic component without arrows contributes zero, since its
positive-degree morphism spaces vanish. By Proposition~\ref{prop:periodic-tree-model}, each nontrivial periodic component is modeled on a Dynkin repetition quotient $\Z\Delta/\Theta$. We first normalize the mesh coefficients on these periodic models (diagonal rescalings of arrows and mesh relations conjugate $D_m$ by invertible diagonal matrices, preserving both $\operatorname{coker}D_m$ and the brick hypothesis). We then show that $\operatorname{coker}D_{d-1}$ is a quotient of a \emph{twisted trace space} of the signed preprojective algebra $\Pi(\Delta)$, and compute these twisted trace spaces for each Dynkin type. Note that our normalization, the twisted-trace surjection, and the nonvanishing results in Lemmas~\ref{lem:d4-four-return} and~\ref{lem:e7-sixteen-return} hold in arbitrary characteristic; we will point out explicitly where the invertibility of~$2$ is used.

\subsubsection{Scalar coefficients in the periodic models}

Consider first a rooted periodic model $Q(\Delta,s,\rho)=\Z\Delta/\langle\tau^s\rho\rangle$, where $\Delta$ is oriented away from a root fixed by $\rho$. The orbit graph $\Delta/\langle\rho\rangle$ is again a finite rooted tree. For each $\rho$-orbit $v$ of vertices in $\Delta$, let $m_v=s|v|$ denote the period of the corresponding $\tau$-cycle in $Q(\Delta,s,\rho)$. Along any parent-child edge orbit $u\to v$, the $\rho$-stabilizer of a child vertex fixes its unique parent in the tree, so $|u|$ divides $|v|$ and hence $m_u\mid m_v$.

To compare the rooted models with the signed preprojective algebra, we
rescale their arrows and mesh relations using the following lemma.

\begin{lemma}
\label{lem:periodic-scalar-gauges}
Any system of nonzero mesh coefficients $c$ in $C(Q,c)$ can be normalized as follows:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item On $Q=\Z\Delta/\langle\tau^s\rho\rangle$, where $\Delta$ is a finite tree oriented away from a root fixed by $\rho$, the coefficients $c$ can be rescaled to the standard $\pm1$ coefficients of the signed preprojective algebra $\Pi(\Delta)$.
\item On the odd quotient $\Z A_{2n}/\langle\eta^r\rangle$ ($r$ odd), written in the coordinates at the end of Appendix~\ref{app:periodic-trees}, the coefficients $c$ can be rescaled so that every length-two mesh path has coefficient $+1$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), label the arrows in $Q$ lying over a parent-child edge orbit $u\to v$ by $j\in\Z/m_v\Z$ as
\[
  a_j\colon(u,j\bmod m_u)\to(v,j),\qquad
  b_j\colon(v,j)\to(u,j+1\bmod m_u).
\]
Let $\xi_{a,j},\xi_{b,j}\in k^*$ be arrow scales and let $\zeta_{v,j}\in k^*$ scale the mesh relation at $(v,j)$. Transforming the given mesh coefficients into the target $\pm1$ coefficients requires solving equations of the form
\[
  \xi_{a,j}\xi_{b,j-1}=t_{v,j}\zeta_{v,j},\qquad
  \xi_{a,j-1}\xi_{b,j-1}=t_{u,j}\zeta_{u,j\bmod m_u},
\]
for prescribed nonzero scalars $t_{v,j},t_{u,j}\in k^*$ (when $|\text{orbit }v|>|\text{orbit }u|$, several child indices $j$ share the same parent mesh $\zeta_{u,j\bmod m_u}$). Dividing the two equations gives a first-order recurrence for $\xi_{a,j}$ around the cycle $j\in\Z/m_v\Z$, which has a solution if and only if the product of the ratios around the cycle equals~$1$:
\[
  \prod_{j\in\Z/m_v\Z}\zeta_{v,j}=c_{uv}\left(\prod_{j\in\Z/m_u\Z}\zeta_{u,j}\right)^{m_v/m_u},
\]
where $c_{uv}=\prod_{j}(t_{u,j}/t_{v,j})\in k^*$. Because the orbit graph $\Delta/\langle\rho\rangle$ is a rooted tree, we may set $\zeta_{\text{root},j}=1$ at the root and inductively choose $\zeta_{v,j}\in k^*$ down the tree so that the cycle-product condition holds on every edge orbit, after which the recurrences determine all arrow scales $\xi_{a,j},\xi_{b,j}\in k^*$.

For~(2), on $\Z A_{2n}/\langle\eta^r\rangle$ ($r$ odd), we set the scales of the central arrows $\gamma_j$ equal to~$1$ and choose the level-$1$ mesh scales $\zeta_{1,j}$ so that each $\gamma_{j-2}\gamma_{j-1}$ has coefficient $+1$. Along each arm edge between level $i$ and level $i+1$, the ratio recurrence shifts the index $j\in\Z/r\Z$ by~$2$; because $r$ is odd, shifting by~$2$ generates the entire cycle $\Z/r\Z$, so the compatibility condition simply prescribes the product $\prod_{j\in\Z/r\Z}\zeta_{i+1,j}$ in terms of $\prod_{j\in\Z/r\Z}\zeta_{i,j}$ and can be solved inductively for $i=1,\ldots,n-1$.
\end{proof}

\subsubsection{Rotation and twisted traces}

Let $\Pi=\Pi(\Delta)$ be the signed preprojective algebra of a rooted tree $\Delta$. Given an orientation-preserving automorphism $\theta\in\Aut(\Delta)$, we define the \emph{$\theta$-twisted trace space} of $\Pi$ to be the graded vector space quotient
\begin{equation}
  \operatorname{Tr}_\theta(\Pi)=\left(\bigoplus_{x\in\Delta_0}\Pi(x,\theta x)\right)
  \Big/\Span\bigl\{uv-v\theta(u):u\in\Pi(x,y),\ v\in\Pi(y,\theta x)\bigr\}.
  \label{eq:twisted-trace-space}
\end{equation}
In $\operatorname{Tr}_\theta(\Pi)$, the relation $[uv]=[v\theta(u)]$ allows one to cut a path $uv$ from $x$ to $\theta x$ and move its prefix $u$ to the end after applying $\theta$; in particular, $[w]=[\theta(w)]$ for every $w\in\Pi(x,\theta x)$. When $\theta=\id$, $\operatorname{Tr}_{\id}(\Pi)=\Pi/[\Pi,\Pi]$ is the ordinary cyclic trace space of $\Pi$.

\begin{lemma}
\label{lem:twisted-trace-surjection}
Let $Q=Q(\Delta,s,\rho)=\Z\Delta/\langle\tau^s\rho\rangle$ be a rooted periodic mesh model equipped with the signed preprojective mesh coefficients of $\Pi=\Pi(\Delta)$, and let $D_{d-1}$ be the mesh derivative~\eqref{eq:mesh-derivative} in path degree $d\geq3$.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item The cokernel $\operatorname{coker}D_{d-1}$ vanishes unless $d$ is even and $s$ divides $d/2-1$.
\item When $d$ is even and $s\mid(d/2-1)$, set $l=(1-d/2)/s$ and $\theta=\rho^l$. Then there is a canonical surjection
\[
  \operatorname{Tr}_\theta(\Pi)_d\twoheadrightarrow\operatorname{coker}D_{d-1}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
A path of length $d$ in $Q$ from $\tau(x,j)=(x,j-1)$ to $(x,j)$ lifts to a path in $\Z\Delta$ from $(x,j-1)$ to $(\rho^l x,j-sl)$ for some integer $l\in\Z$. Because $x$ and $\rho^l x$ lie at the same distance from the root of $\Delta$, the lifted path takes equal numbers of steps away from the root (which preserve the second coordinate) and toward the root (which increment the second coordinate by~$1$). Hence $d$ must be even and $(j-1)+d/2=j-sl$, which gives $d/2-1=-sl$; this proves~(1) and shows that the lifted path projects in $\Pi(\Delta)$ to a path of length $d$ from $x$ to $\theta x=\rho^l x$.

In the signed mesh presentation on $Q$, let $a\colon u\to v$ be an arrow. By the column description in the proof of Proposition~\ref{prop:periodic-localization}, modifying its mate $\sigma a\colon\tau v\to u$ by a parallel path $w$ of length $d-1$ adds $c[wa]+c'[(\tau a)w]$ to $\im D_{d-1}$ in the rows at $v$ and $u$, respectively, where $c$ and $c'$ are the two mesh coefficients on the tree edge underlying $a$ (here $wa\colon\tau v\to v$ and $(\tau a)w\colon\tau u\to u$ both have the required row endpoints). Because $c$ and $c'$ have opposite signs $\{+1,-1\}$, this identifies $[wa]=[(\tau a)w]$ in $\operatorname{coker}D_{d-1}$. Iterating this single-arrow rotation $d$ times along a row path $p$ of length $d$ gives $[p]=[\tau p]$, so shifting the repetition coordinate of a lift in $\Z\Delta$ does not change its class in $\operatorname{coker}D_{d-1}$ (and the deck relation $\tau^s\rho=\id$ in $Q$ likewise identifies lifts differing by $\tau^s\rho$).

When we rotate a prefix of a lifted path to the back, transporting that prefix across the full lift from $(x,j-1)$ to $(\rho^l x,j-sl)$ acts on its tree vertices and arrows by $\theta=\rho^l$. After forgetting repetition coordinates, cutting a path at an intermediate vertex $y$ and rotating the prefix $u\colon x\to y$ past the suffix $v\colon y\to\theta x$ therefore replaces $uv$ with $v\theta(u)$, where $\theta(u)\colon\theta x\to\theta y$. Thus the single-arrow rotations induce the relation $[uv]=[v\theta(u)]$ in $\operatorname{coker}D_{d-1}$. Since contextual mesh relations in $\Pi(\Delta)$ lift to contextual mesh relations in $Q$, the resulting projection $\operatorname{Tr}_\theta(\Pi)_d\to\operatorname{coker}D_{d-1}$ is well defined and surjective.
\end{proof}

To compute $\operatorname{Tr}_\theta(\Pi)$ for star-shaped trees $\Delta$, we first express closed paths at the central vertex $o$ in terms of the length-two loops along its arms, following~\cite[Sections~11.3 and~13.1]{Schedler} and incorporating the arm-permuting twist $\theta$.

\begin{lemma}
\label{lem:star-return-reduction}
Let $\Delta$ be a star tree rooted at its central vertex $o$, with arms of lengths $L_1,\ldots,L_t$, and for each $i=1,\ldots,t$ let $x_i\in\Pi(o,o)_2$ denote the length-two closed path that steps out along the $i$-th arm and immediately returns to $o$. Then the corner algebra $\Pi(o,o)$ is generated by $x_1,\ldots,x_t$ and is a quotient of
\begin{equation}
  k\langle x_1,\ldots,x_t\rangle\big/\Bigl(\sum_{i=1}^t x_i,\ x_1^{L_1+1},\ldots,x_t^{L_t+1}\Bigr).
  \label{eq:star-corner-presentation}
\end{equation}
\end{lemma}
\begin{proof}
Label the vertices along the $i$-th arm as $v_0=o,v_1,\ldots,v_{L_i}$. At any internal vertex $v_{j-1}$ ($j\geq2$), the mesh relation replaces the outward backtrack $v_{j-1}\to v_j\to v_{j-1}$ (up to sign) by the inward backtrack $v_{j-1}\to v_{j-2}\to v_{j-1}$, strictly decreasing the sum of the distances from $o$ along the path. Iterating this replacement reduces every closed path at $o$ to a polynomial in $x_1,\ldots,x_t$. The mesh relation at $o$ gives $\sum_{i=1}^t x_i=0$, and, writing $a_j\colon v_{j-1}\to v_j$ and $b_j\colon v_j\to v_{j-1}$, successive mesh replacements give
\[
 x_i^q=\pm a_1\cdots a_qb_q\cdots b_1\qquad(1\leq q\leq L_i).
\]
For $q=L_i+1$, the same replacement reaches the factor $b_{L_i}a_{L_i}=0$ at the leaf, so $x_i^{L_i+1}=0$.
\end{proof}

The branching-vertex return algebras in types $D$ and $E$ also occur
in the deformed preprojective algebras of Bia\l kowski, Erdmann and
Skowro\'nski \cite[Lemma~3.1]{BES}. Their construction perturbs the
relation at that vertex, subject to admissibility conditions; for the
corrected condition in type $E$, see Bia\l kowski \cite{BialkowskiAlgorithm}.
Our calculation instead concerns periodic mesh errors and allows diagram
twists, so we do not identify these errors with admissible preprojective
deformations. We next reduce twisted traces to the same return paths.

\begin{lemma}
\label{lem:arm-trace-reduction}
Let $\Delta$ be a star tree with center $o$, and let $\theta\in\Aut(\Delta)$ be an automorphism fixing $o$ and permuting the arms. In every positive degree, $\operatorname{Tr}_\theta(\Pi)_+$ is spanned by the classes of positive-degree words in the arm loops $x_1,\ldots,x_t$ at $o$. Moreover, if the $i$-th arm is fixed pointwise by $\theta$, then
\begin{equation}
  [x_i^q]=0\quad\text{in }\operatorname{Tr}_\theta(\Pi)\qquad\text{for all }q\geq1.
  \label{eq:arm-power-trace-zero}
\end{equation}
\end{lemma}
\begin{proof}
If a path $w$ from $v$ to $\theta v$ passes through the center $o$, writing $w=fg$ with $f\colon v\to o$ and $g\colon o\to\theta v$ gives $[fg]=[g\theta(f)]$ in $\operatorname{Tr}_\theta(\Pi)$, which is a closed path at $\theta o=o$ and hence a linear combination of words in $x_1,\ldots,x_t$ by Lemma~\ref{lem:star-return-reduction}.

If instead $w$ never visits $o$, then $w$ is supported entirely on a single arm of $\Delta$. Because $w$ goes from $v$ to $\theta v$, that arm must be fixed pointwise by $\theta$, so $w$ is a closed path and twisted rotation on that arm is ordinary cyclic rotation. Rotating $w$ so that it begins at a vertex $v_j$ of minimum depth along $w$, we see that its two incident steps at $v_j$ form an inward-pointing turn $v_{j+1}\to v_j\to v_{j+1}$; applying the mesh relation at $v_{j+1}$ replaces this turn by $v_{j+1}\to v_{j+2}\to v_{j+1}$ (or by~$0$ at the leaf), strictly increasing the sum of the vertex depths along the cyclic word. Since the depth sum of a word of fixed length is bounded above, repeating this step eventually pushes the word off the leaf and shows that $[w]=0$. Applying the exact same outward-pushing argument to the loop power $x_i^q$ on any $\theta$-fixed arm yields~\eqref{eq:arm-power-trace-zero}.
\end{proof}

\subsubsection{Types A and D}

Assume now that $\charac k\ne2$. We apply Lemma~\ref{lem:twisted-trace-surjection} and Lemma~\ref{lem:arm-trace-reduction} to rule out all nonzero classes in $\operatorname{coker}D_{d-1}$ ($d\geq3$) for the rooted models of types $A$ and $D$:
\begin{itemize}
\item \emph{Type $A$ with trivial twist ($\theta=\id$).} This covers all pure translation quotients of type $A$, including $\Z A_{2n}/\langle\eta^r\rangle$ for even $r$ (since $\eta^r=\tau^{-r/2}$). Rooting the path $A_n$ at one of its endpoints makes it a star with a single arm, so $\Pi(o,o)$ is generated by $x_1$ subject to $x_1=0$ by Lemma~\ref{lem:star-return-reduction}; hence $\operatorname{Tr}_{\id}(\Pi)_+=0$.
\item \emph{Type $A_{2n+1}$ with reflection ($\theta=\rho\ne\id$).} Rooting $A_{2n+1}$ at its central vertex gives two arms of length $n$ with loops $x_1=x$ and $x_2=-x$ exchanged by $\theta(x)=-x$. For every $q\geq1$, twisted rotation of one factor $x$ gives $[x^q]=[x^{q-1}\theta(x)]=-[x^q]$, so $2[x^q]=0$ and hence $[x^q]=0$ because $\charac k\ne2$.
\item \emph{Type $D_n$ with $\theta=\id$ or the short-arm transposition.} For $D_4$, any transposition exchanges two arms and fixes the third;
choose the exchanged arms as those defining $x$ and $y$ below. Let $x$ and $y$ be the loops along the two short arms of length~$1$, and let $z=-x-y$ be the loop along the long arm of length $n-3$. Since $x^2=y^2=0$, the corner $\Pi(o,o)$ is spanned by alternating words in $x$ and $y$.
  \begin{itemize}
  \item When $\theta=\id$, any alternating word of odd length $2q+1\geq3$ has the same letters at its two ends and therefore rotates to a word containing $x^2=0$ or $y^2=0$, while $[x]=[y]=0$ by~\eqref{eq:arm-power-trace-zero}. In even word length $2q$, cyclic rotation identifies $[(xy)^q]=[(yx)^q]$, while~\eqref{eq:arm-power-trace-zero} applied to the fixed long arm gives $0=[z^{2q}]=[(x+y)^{2q}]=[(xy)^q]+[(yx)^q]=2[(xy)^q]$. Since $\charac k\ne2$, we obtain $[(xy)^q]=0$.
  \item When $\theta$ interchanges $x$ and $y$, any alternating word of even length $2q$ twisted-rotates to a word containing $x^2=0$ or $y^2=0$ (for instance, $[(xy)^q]=[(yx)^{q-1}y\theta(x)]=[(yx)^{q-1}y^2]=0$). In odd word length $2q+1$, the two alternating words $w=x(yx)^q$ and $w'=y(xy)^q$ satisfy $[w]=[\theta(w)]=[w']$, while the fixed long arm gives $0=[(-z)^{2q+1}]=[(x+y)^{2q+1}]=[w]+[w']=2[w]$, so again $[w]=0$.
  \end{itemize}
\item \emph{Type $D_4$ with a three-cycle $\theta$.} When $\Delta=D_4$, all three arms have length~$1$, so $x^2=y^2=(x+y)^2=0$. Hence $yx=-xy$, and every word of word degree~$3$ (path degree~$6$) vanishes. In word degree~$2$ (path degree~$4$), label the arms so that $\theta(x)=y$. Then
$[xy]=[y\theta(x)]=[y^2]=0$, and the algebra relation $yx=-xy$ gives
$[yx]=0$ in the same $\theta$-twisted trace space. Thus $\operatorname{Tr}_\theta(\Pi)_d=0$ for all $d\geq3$.
\end{itemize}

\subsubsection{The odd quotients of even A}

Consider next the odd quotient $Q=\Z A_{2n}/\langle\eta^r\rangle$ ($r$ odd), normalized by Lemma~\ref{lem:periodic-scalar-gauges}(2) so that every mesh path of length~$2$ has coefficient $+1$ in the coordinates $(i,j)$ ($1\leq i\leq n$, $j\in\Z/r\Z$) of Appendix~\ref{app:periodic-trees}. Any path from $\tau(i,j)=(i,j-2)$ to $(i,j)$ takes equal numbers of outward steps $a$ (which change $j$ by~$0$) and inward steps $b$ (which change $j$ by $+2$); since each $\gamma$ step changes $j$ by $+1$, the total change in the second coordinate $j\in\Z/r\Z$ equals the path length $d$. Thus a path of length $d$ from $\tau(i,j)$ to $(i,j)$ can exist only when $d\equiv2\pmod r$.

Because all mesh coefficients equal $+1$, the column of $D_{d-1}$ corresponding to any arrow $u$ imposes the relation $[wu]+[(\tau u)w]=0$ in $\operatorname{coker}D_{d-1}$, so rotating a path by one arrow negates its class in $\operatorname{coker}D_{d-1}$ while preserving its cyclic sequence of levels $i\in\{1,\ldots,n\}$. Given any path of length $d$ from $\tau v$ to $v$ that reaches a maximum level $i+1>1$, the step into level $i+1$ and the step out of it must be $a_i b_i$ (as there are no level-preserving arrows above level~$1$). Rotating the path if necessary so that $a_i b_i$ does not straddle the cut, we may apply the mesh relation at level $i$ to replace $a_i b_i$ by $-b_{i-1}a_{i-1}$ when $i>1$ (or by $-\gamma\gamma$ when $i=1$), strictly decreasing the sum of the levels along the path. Repeating this reduction expresses every class in $\operatorname{coker}D_{d-1}$ as a linear combination of the classes $w_j=[\gamma_{j-2}\gamma_{j-1}\cdots\gamma_{j+d-3}]$ of pure level-$1$ paths of length $d$ ending at $(1,j)$ ($j\in\Z/r\Z$).

Since $d\equiv2\pmod r$, the path of length $d-1$ formed by $d-1$ consecutive $\gamma$-arrows starting at $(1,j-1)$ has the same source and target as $\gamma_{j-1}\colon(1,j-1)\to(1,j)$. Evaluating $D_{d-1}$ on this arrow correction in the two root meshes containing $\gamma_{j-2}\gamma_{j-1}$ and $\gamma_{j-1}\gamma_j$ yields
\[
  w_{j-1}+w_j=0\qquad(j\in\Z/r\Z).
\]
Because $r$ is odd, going all the way around the $r$-cycle gives $w_j=(-1)^r w_j=-w_j$, so $2w_j=0$ and hence $w_j=0$ whenever $\charac k\ne2$ (and for $n=1$ all paths of length~$d\geq2$ vanish by the root mesh relation $\gamma_{j-2}\gamma_{j-1}=0$).

\subsubsection{Type $E_6$ and the small-period exclusion}

For $\Delta=E_6$, the three arms have lengths $1,2,2$. Let $x$ be the loop along the short arm and $y,z$ the loops along the two arms of length~$2$, so that $x+y+z=0$ and $x^2=y^3=z^3=0$. Assuming $\charac k\ne2$, set $v=y-z=x+2y$, so that $2y=v-x$ and $2z=-v-x$. Using $x^2=0$, the two cubic relations expand as
\[
 0=(v-x)^3=v^3-(v^2x+vxv+xv^2)+xvx,
\]
\[
 0=(-v-x)^3=-v^3-(v^2x+vxv+xv^2)-xvx.
\]
Adding and subtracting these equations and dividing by $2$ gives
\begin{equation}
  x^2=0,\qquad v^3=-xvx,\qquad v^2x+vxv+xv^2=0.
  \label{eq:e6-corner-relations}
\end{equation}
The relations~\eqref{eq:e6-corner-relations} give the following spanning
words in word degree $q=d/2\geq1$:
\[
\begin{array}{c|l}
\text{Word degree }q & \text{Spanning words} \\\hline
1 & x,\ v \\
2 & xv,\ vx,\ v^2 \\
3 & xvx,\ xv^2,\ vxv \\
4 & \psi_4=xvxv,\ \psi_4'=vxv^2 \\
5 & \psi_5=xvxv^2 \\
\geq6 & 0.
\end{array}
\]
To verify that these words span, we start from $1$ and multiply on the right by $x$ and $v$ degree by degree. In word degrees at most~$3$, every product outside the listed words reduces immediately via $x^2=0$, $v^2x=-vxv-xv^2$, and $v^3=-xvx$. Passing to word degree~$4$, multiplying~\eqref{eq:e6-corner-relations} on the left or right by $x$ gives $xv^2x=-\psi_4$, $vxvx=\psi_4$, and $xv^3=v^3x=0$. Finally, in word degrees~$5$ and~$6$, right multiplication on $\psi_4$, $\psi_4'$, and $\psi_5$ yields $\psi_4x=x(vxvx)=0$, $\psi_4v=\psi_5$, $\psi_4'x=-v\psi_4=-\psi_5$, $\psi_4'v=vxv^3=0$, $\psi_5v=xvxv^3=0$, and $\psi_5x=xvx(v^2x)=-xvx(vxv+xv^2)=-\psi_4xv=0$.

When $\theta=\rho$ is the nontrivial reflection of $E_6$, $\theta$ fixes $x$ and negates $v$. In $\operatorname{Tr}_\rho(\Pi)$, every word containing an odd number of $v$'s satisfies $[w]=[\theta(w)]=-[w]$ and therefore vanishes since $\charac k\ne2$. Among words with an even number of $v$'s, $[x]=0$ by~\eqref{eq:arm-power-trace-zero}, $[v^2]=[v\theta(v)]=-[v^2]=0$, the last relation of~\eqref{eq:e6-corner-relations} gives $0=[v^2x]+[vxv]+[xv^2]=[xv^2]-[xv^2]+[xv^2]=[xv^2]$ in word degree~$3$, and $[\psi_4]=[(xv)\theta(xv)]=-[\psi_4]=0$ in word degree~$4$. Thus $\operatorname{Tr}_\rho(\Pi)_+=0$.

When $\theta=\id$ (ordinary trace), all pure arm powers vanish by~\eqref{eq:arm-power-trace-zero}. Expanding $0=4[y^2]=[(v-x)^2]$ and $0=4[z^2]=[(v+x)^2]$ gives $[xv]=[vx]=[v^2]=0$ in word degree~$2$, since $2$ is invertible. In word degree~$3$, $[xvx]=[x^2v]=0$ and $[vxv]=[xv^2]$, while the last relation of~\eqref{eq:e6-corner-relations} gives $3[xv^2]=0$. In word degree~$4$, $[\psi_4]=-[xv^2x]=-[x^2v^2]=0$ and $[\psi_4']=[xv^3]=0$, and in word degree~$5$, $[\psi_5]=-[\psi_4'x]=-[x\psi_4']=-[\psi_5]=0$. Consequently, the only possible nonzero class in $\operatorname{Tr}_{\id}(\Pi)_+$ occurs in word degree~$3$ (path degree $d=6$) when $\charac k=3$, where it is spanned by $[xv^2]$.

To show that even this degree-$6$ class in characteristic~$3$ cannot occur in a periodic component satisfying the brick hypothesis, we use the following characteristic-free lemma, which will also be needed for $E_7$ and $E_8$.

\begin{lemma}
\label{lem:d4-four-return}
Over every field $k$, every vertex of $\Pi(D_4)$ admits a nonzero closed path of path degree~$4$. Consequently, the pure translation mesh quotients $\Z D_4/\langle\tau^s\rangle$ of periods $s=1$ and $s=2$ contain no bricks.
\end{lemma}
\begin{proof}
Orient the three arms of $D_4$ outward from the center $0$ to the leaves $1,2,3$ with arrows $a_i\colon0\to i$ and $b_i\colon i\to0$, and set $x_i=a_ib_i$. The defining relations of $\Pi(D_4)$ are $b_ia_i=0$ ($i=1,2,3$) and $x_1+x_2+x_3=0$. At the center~$0$, the paths of length~$4$ are the six products $x_ix_j$ ($i\ne j$), subject only to the relations $x_i(x_1+x_2+x_3)=0$ and $(x_1+x_2+x_3)x_j=0$; in the order $(12,13,21,23,31,32)$, their classes in $\Pi(D_4)_4$ are $(z,-z,-z,z,z,-z)$ with $z=x_1x_2\ne0$. Likewise, at each leaf $i$, the two length-$4$ closed paths $b_ia_jb_ja_i$ ($j\ne i$) are subject only to the single relation $\sum_{j\ne i}b_ia_jb_ja_i=0$, so each is nonzero in $\Pi(D_4)_4$.

By the path-space direct-sum identification in Step~2 of the proof of
Proposition~\ref{prop:periodic-tree-model}, these nonzero paths have
nonzero lifts to $\Z D_4$. Passing to a translation quotient again
identifies its path space with a direct sum over lifted endpoints, so
their images remain nonzero. In $\Z D_4$, each of these length-$4$ closed paths increases the repetition coordinate by~$2$, and therefore projects in $\Z D_4/\langle\tau^s\rangle$ for $s\in\{1,2\}$ to a nonzero radical endomorphism at every vertex, ruling out the existence of any brick.
\end{proof}

Returning to $E_6$ in path degree $d=6$, Lemma~\ref{lem:twisted-trace-surjection}(1) requires $s\mid(6/2-1)=2$, so $s\in\{1,2\}$. Deleting the outer vertices of the two long arms of $E_6$ at every repetition coordinate leaves a translation-invariant subquiver isomorphic to a $D_4$ quotient of period $s$, whose mesh category is the object quotient of the $E_6$ mesh category by~\eqref{eq:mesh-object-quotient}. The brick hypothesis requires every nonempty object quotient to contain a
brick, so a quotient with nonzero radical endomorphisms at every object
is impossible. For a pure translation quotient ($s=1$ or $2$), Lemma~\ref{lem:d4-four-return} shows that this $D_4$ quotient has no bricks; for the reflected quotient $\Z E_6/\langle\tau^s\rho\rangle$, $s=2$ gives an odd twist $l=-1$ where $\operatorname{Tr}_\rho(\Pi)_6=0$, while $s=1$ gives a $D_4$ quotient with $(\tau\rho)^2=\tau^2$, on which the degree-$4$ closed paths of Lemma~\ref{lem:d4-four-return} again close up to form nonzero radical endomorphisms at every vertex. Thus no periodic $E_6$ component satisfying the brick hypothesis has a nonzero mesh cokernel class.

\subsubsection{The remaining exceptional traces}

We treat $\Delta=E_7$ and $\Delta=E_8$ simultaneously. Let $x,y,z$ denote the length-two loops at the center $o$ along the long, medium, and short arms, respectively (note that $x$ now denotes the long-arm loop, whereas in $E_6$ it denoted the short-arm loop). By Lemma~\ref{lem:star-return-reduction}, their relations in $\Pi(o,o)$ are
\[
  x+y+z=0,\qquad x^m=y^3=z^2=0,\qquad
  \text{where }m=\begin{cases}4 & \text{for }E_7,\\ 5 & \text{for }E_8.\end{cases}
\]
Eliminating $z=-x-y$, we see from Lemmas~\ref{lem:star-return-reduction} and~\ref{lem:arm-trace-reduction} that the positive-degree part of the ordinary trace space $\operatorname{Tr}_{\id}(\Pi)_+$ is a quotient of the positive-degree part of $\mathsf{Q}^{E}_m$, where for any commutative coefficient ring $R$ we define the graded $R$-algebra $\Lambda^{E}_m$ and its $R$-module trace quotient $\mathsf{Q}^{E}_m$ by
\begin{equation}
  \begin{split}
  \Lambda^{E}_m &= R\langle x,y\rangle/\bigl(x^m,y^3,(x+y)^2\bigr),\\
  \mathsf{Q}^{E}_m &= \Lambda^{E}_m\big/\bigl([\Lambda^{E}_m,\Lambda^{E}_m]+\Span_R\{x^q,y^q,(x+y)^q:q\geq1\}\bigr),
  \end{split}
  \label{eq:exceptional-trace-spaces}
\end{equation}
with word degree in $x,y$ equal to half the path degree in $\Pi(\Delta)$. We first compute a spanning set and torsion relations for $(\mathsf{Q}^{E}_5)_+$ over $\Z$; these bounds follow the integral trace calculation in~\cite[Theorem~13.1.1]{Schedler} and will be used both here (for $\charac k\ne2$) and in Appendix~\ref{app:residual-mesh} (for $\charac k=2$ and $\mathcal O=\Z/4$).

\begin{lemma}
\label{lem:e78-traces}
Let $\Lambda^{E}_m$ and $\mathsf{Q}^{E}_m$ be defined as in~\eqref{eq:exceptional-trace-spaces} over an arbitrary commutative ring, and write $[w]$ for the class of a word $w$ in $\mathsf{Q}^{E}_m$.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item Over any commutative ring, set $a=yx^3$, $b=yx^4$, and $t_j=[yx^j]$. The positive-degree part $(\mathsf{Q}^{E}_5)_+$ is spanned by the elements
\[
  t_1,\ t_2,\ t_3,\ t_4,\qquad [a^2],\qquad [ab^r]\quad(r\geq1),
\]
which satisfy the torsion relations
\begin{equation}
  \begin{gathered}
  2t_1=2t_3=0,\qquad 3t_2=0,\qquad 5t_4=0,\\
  2[a^2]=0,\qquad 3[ab]=0,\qquad 2[ab^r]=0\quad(r\geq2).
  \end{gathered}
  \label{eq:integral-exceptional-trace-relations}
\end{equation}
Moreover, for every nonempty word $W$ in the blocks $a$ and $b$,
\begin{equation}
  [a^2W]=0,\qquad [abW]=-[baW],\qquad [b^q]=0\quad(q\geq2),
  \label{eq:integral-exceptional-block-relations}
\end{equation}
and $\mathsf{Q}^{E}_4$ is the quotient of $\mathsf{Q}^{E}_5$ obtained by setting $x^4=0$.
\item If $2$ is invertible in the coefficient ring, then $(\mathsf{Q}^{E}_5)_+$ is spanned by
\[
  [yx^2],\qquad [yx^4],\qquad [(yx^3)(yx^4)],
\]
which are annihilated by $3$, $5$, and $3$, respectively, and $(\mathsf{Q}^{E}_4)_+$ is spanned by $[yx^2]$, annihilated by $3$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textit{(1)} In $\Lambda^{E}_5$ over $\Z$, expanding $(x+y)^2=0$ and $y^3=0$ yields the four identities
\begin{equation}
\begin{aligned}
  y^2 &= -yx-xy-x^2,\\
  yxy &= xyx+x^3,\\
  yx^2y &= -yx^3-xyx^2-x^2yx-x^3y-2x^4,\\
  0 = F &:= yx^3yx+yx^4y+xyx^3y-x^2yx^3-x^3yx^2.
\end{aligned}
  \label{eq:e8-word-identities}
\end{equation}
(Indeed, substituting the first identity into $y^2\cdot y=0$ gives the second; expanding $y^2(xy)=(y^2x)y$ gives the third; and equating $(yxy)x^2y=xyx^3y+x^5y$ with $yx(yx^2y)=-yx^5+x^2yx^3+x^3yx^2+x^6-yx^3yx-yx^4y$ using $x^5=0$ gives the fourth.)

Any cyclic word in $x$ and $y$ can be described by the lengths of the $x$-gaps between consecutive occurrences of $y$. Whenever a gap has length $0$, $1$, or $2$, applying the first, second, or third identity in~\eqref{eq:e8-word-identities} rewrites the word in terms of words with strictly fewer occurrences of $y$. Because $x^5=0$, iterating this reduction expresses every class in $(\mathsf{Q}^{E}_5)_+$ as a linear combination of words with at most one $y$ (namely $t_j=[yx^j]$ for $1\leq j\leq4$, as $[x^q]=0$) and cyclic words in the two blocks $a=yx^3$ and $b=yx^4$.

Set $c=yx^2$. Note first that any word containing $c=yx^2$ flanked on both sides by $a$ or $b$ (so that the adjacent $x$-gaps have lengths $p,q\geq3$) has trace zero: rotating it to the form $yx^2yx^qUx^p$ and expanding $yx^2y$ via the third identity in~\eqref{eq:e8-word-identities} produces five terms, three of which contain $x^5=0$ and the other two of which begin with $x^2$ or $x^3$ and therefore contain $x^{p+2}=0$ or $x^{p+3}=0$ after cyclic rotation.

Using the relation $F=0$ from~\eqref{eq:e8-word-identities}, we now establish~\eqref{eq:integral-exceptional-block-relations}:
\begin{itemize}
\item For any nonempty word $W$ in $\{a,b\}$, taking the trace of $Fx^2W=0$ gives
\[
  [a^2W]+[bcW]+[xacW]-[x^3bW]=0.
\]
Here $[bcW]=0$ and $[xacW]=0$ by the preceding paragraph (or because rotating the initial $x$ to the end of $W$ produces $x^5=0$), and rotating $x^3$ to the end of $[x^3bW]$ likewise produces $x^6=0$ or $x^7=0$; hence $[a^2W]=0$. When $W$ is empty, $0=[Fx^2]=2[a^2]+[bc]$, and multiplying the third identity of~\eqref{eq:e8-word-identities} by $x^4$ gives $[bc]=[yx^2yx^4]=0$, so $2[a^2]=0$.
\item Taking the trace of $Fx^3W=0$ gives
\[
  [abW]+[baW]+[xaaW]=0.
\]
When $W$ is nonempty, rotating the initial $x$ of $[xaaW]$ to the end either creates $x^5=0$ (if $W$ ends in $b$) or gives $[a^2W'b]=0$ (if $W=W'a$); thus $[abW]=-[baW]$. When $W$ is empty, all three terms equal $[ab]$, giving $3[ab]=0$.
\item Taking the trace of $Fx^4b^r=0$ ($r\geq0$) gives $[b^{r+2}]+[xab^{r+1}]=0$; rotating the initial $x$ of the second term to the end creates $x^5=0$, so $[b^q]=0$ for all $q\geq2$.
\end{itemize}
From~\eqref{eq:integral-exceptional-block-relations}, in any word in $\{a,b\}$ of block length at least~$3$ containing at least two $a$'s, anticommuting $a$ and $b$ brings two $a$'s adjacent, so the trace vanishes by $[a^2W]=0$; in a word with a single $a$ and $r\geq2$ copies of $b$, anticommuting $a$ all the way through $b^r$ and cyclically rotating back gives $[ab^r]=(-1)^r[b^ra]=(-1)^r[ab^r]$ and also $[ab\cdot b^{r-1}]=-[bab^{r-1}]=-[ab^r]$, so $2[ab^r]=0$.

Finally, for $t_j=[yx^j]$ ($1\leq j\leq4$), taking the trace of the first identity in~\eqref{eq:e8-word-identities} gives $2t_1=0$; comparing the trace of the second identity with that of $y^2x$ gives $3t_2=0$; comparing the trace of the third identity with that of $y^2x^2$ gives $2t_3=0$; and taking the trace of the third identity multiplied by $x$ gives $t_4=-4t_4$, or $5t_4=0$. This proves~(1), and~(2) follows immediately on inverting~$2$.
\end{proof}

To exclude the remaining periods for $E_7$ and $E_8$ in
characteristics~$3$ and~$5$, we use the top degree of a Dynkin
preprojective algebra. Over any field, if $h$ is the Coxeter number and
$\nu$ the Nakayama permutation, then
$e_x\Pi(\Delta)_{h-2}e_{\nu x}$ is one-dimensional for every vertex
$x$; see Brenner, Butler and King
\cite[Sections~4.1--4.2 and~4.4]{BBK}. In particular, some path of
length $h-2$ from $x$ to $\nu x$ is nonzero.

\begin{lemma}
\label{lem:e7-sixteen-return}
Over every field $k$, every vertex of $\Pi(E_7)$ admits a nonzero closed path of path degree~$16$.
\end{lemma}
\begin{proof}
For $E_7$, the Coxeter number is $18$ and the Nakayama permutation is
the identity \cite[Section~4.4]{BBK}. The stated top-degree description
therefore gives a nonzero closed path of degree $18-2=16$ at every vertex.
\end{proof}

We can now complete the proof of Proposition~\ref{prop:mesh-correction-spaces} for $E_7$ and $E_8$ outside characteristic two. By Lemma~\ref{lem:e78-traces}(2), the only possible nonzero classes in $(\mathsf{Q}^{E}_4)_+$ and $(\mathsf{Q}^{E}_5)_+$ when $2$ is invertible are $[yx^2]$ (word degree~$3$, path degree $d=6$, in characteristic~$3$), $[yx^4]$ (word degree~$5$, path degree $d=10$, for $E_8$ in characteristic~$5$), and $[(yx^3)(yx^4)]$ (word degree~$9$, path degree $d=18$, for $E_8$ in characteristic~$3$). By Lemma~\ref{lem:twisted-trace-surjection}(1), path degrees $d=6,10,18$ require the period $s$ to divide $d/2-1=2,4,8$, respectively.

However, periods $s=1$ and $s=2$ are ruled out by deleting the outer vertices to pass to $\Z D_4/\langle\tau^s\rangle$ and applying Lemma~\ref{lem:d4-four-return}. For periods $s=4$ and $s=8$, the degree-$16$ closed paths at every vertex of $\Pi(E_7)$ from Lemma~\ref{lem:e7-sixteen-return} advance the repetition coordinate by~$8$, and therefore project to nonzero radical endomorphisms at every vertex of $\Z E_7/\langle\tau^s\rangle$ (which is also an object quotient of $\Z E_8/\langle\tau^s\rangle$ obtained by deleting the terminal vertex of the long arm). Thus no periodic component of type $E_7$ or $E_8$ satisfying the brick hypothesis can have period dividing~$8$. Since $E_7$ and $E_8$ have no nontrivial graph automorphisms, this completes the proof of Proposition~\ref{prop:mesh-correction-spaces}.

\clearpage
\section{Residual and integral mesh cokernels}
\label{app:residual-mesh}

In this appendix we complete the periodic trace calculations required for the characteristic-two and integral branches of the main argument. Appendix~\ref{app:characteristic-two-calculations} establishes Proposition~\ref{prop:residual-correction-spaces} by bounding the positive-degree cokernels $\operatorname{coker}D_m(\C)$ ($m\geq2$) over a field of characteristic two, and Appendix~\ref{app:integral-corrections} lifts these calculations to $\mathcal O=\Z/4$ to prove Lemma~\ref{lem:integral-mesh-cokernels} (used in Section~\ref{sec:integral-deformations}). Throughout, we retain the periodic tree models and trace reductions of Appendix~\ref{app:periodic-mesh}.

\subsection{Bounds for the characteristic-two mesh cokernels}
\label{app:characteristic-two-calculations}

Throughout this subsection we assume $\charac k=2$ and prove Proposition~\ref{prop:residual-correction-spaces}. Recall from the proof of Proposition~\ref{prop:periodic-localization} that a row path runs from $\tau v$ to $v$ and indexes a row of the mesh derivative $D_m$. We show that on each periodic component of $\Gamma_A$, the direct sum of the mesh cokernels $\operatorname{coker}D_m(\C)$ over all degrees $m\geq2$ has dimension at most one, and when nonzero is spanned by the class of a single row path in $C_d(\tau v,v)$ for some vertex $v$.

As in Appendix~\ref{app:periodic-mesh}, all vertex deletions below retain $\tau$-invariant subsets of vertices; by~\eqref{eq:mesh-object-quotient}, the resulting object quotients are the mesh categories of the retained subquivers, allowing us to restrict nonzero paths from smaller models to rule out small periods under the brick hypothesis.

\subsubsection{Trees of type A}
\label{app:char2-line-models}

We show that type $A$ contributes no mesh cokernel. In the preprojective category $\Pi(A_M)$, number the vertices $1,\ldots,M$ from left to right and denote the rightward and leftward steps by $a_+$ and $a_-$. The interior mesh relations commute $a_+a_-$ with $a_-a_+$, while the endpoint backtracks at~$1$ and~$M$ vanish. Sorting the steps of any path starting at vertex $i$ shows that the paths
\begin{equation}
  a_+^p a_-^q\qquad(0\leq p\leq M-i,\ 0\leq q\leq i-1)
  \label{eq:a-rectangle}
\end{equation}
span the paths from $i$, because any step pushing $p$ past $M-i$ or $q$ past $i-1$ can be commuted to an endpoint backtrack and vanishes. To see that the paths~\eqref{eq:a-rectangle} are linearly independent, consider the representation of $\Pi(A_M)$ with basis vectors $v_{p,q}$ ($0\leq p\leq M-i$, $0\leq q\leq i-1$) placed at vertex $i+p-q$, on which $a_+$ and $a_-$ increment $p$ and $q$ respectively (and act by zero at the boundary $p=M-i$ or $q=i-1$). Since these increments commute and satisfy the endpoint relations, the paths~\eqref{eq:a-rectangle} map $v_{0,0}$ to the distinct basis vectors $v_{p,q}$. In particular, all paths of degree at least $M$ in $\Pi(A_M)$ vanish, and for each vertex $i$ there is a unique nonzero path of top degree $M-1$, which terminates at the reflected vertex $M+1-i$.

We now examine the three periodic models of type~$A$:
\begin{itemize}
\item \emph{Pure translation quotients $\Z A_M/\langle\tau^s\rangle$.} The positive ordinary trace of $\Pi(A_M)$ vanishes even in characteristic two: any closed path at $i$ sorts to $(a_+a_-)^q$, and cyclic rotation combined with the interior commutation relation transports $(a_+a_-)^q$ step by step to an endpoint, where it vanishes (without dividing by $q$). Lemma~\ref{lem:twisted-trace-surjection}(2) therefore gives $\operatorname{coker}D_{d-1}=0$ for all $d\geq3$ and every period $s\geq1$.

\item \emph{Reflected odd trees $\Z A_{2m+1}/\langle\tau^s\rho\rangle$.} Here the brick hypothesis requires $s>m$: if $s\leq m$, retaining the central vertex and the first $s$ vertices of each arm yields the quotient $\Z A_{2s+1}/\langle\tau^s\rho\rangle$, in which the top-degree paths of length $2s$ in $\Pi(A_{2s+1})$ connect each vertex to its $\rho$-reflection while advancing the repetition coordinate by $s$, and hence project to nonzero radical endomorphisms at every vertex. With $s>m$ established, any row path from $\tau v$ to $v$ in $\Z A_{2m+1}/\langle\tau^s\rho\rangle$ has even path degree $d=2q\leq2m$ satisfying $s\mid(q-1)$ by Lemma~\ref{lem:twisted-trace-surjection}. Since $0\leq q-1<m<s$ for $q\geq1$, this divisibility gives $q=1$ ($d=2$), so no correction of path degree $d\geq3$ exists.

\item \emph{Odd quotients of even $A$ $\Z A_{2n}/\langle\eta^r\rangle$ ($r$ odd).} In the coordinates $(i,j)\in\{1,\ldots,n\}\times(\Z/r\Z)$ of Appendix~\ref{app:periodic-trees}, the arrows $\gamma_j\colon(1,j)\to(1,j+1)$, $a_{i,j}\colon(i,j)\to(i+1,j)$, and $b_{i,j}\colon(i+1,j)\to(i,j+2)$ have the property that any path starting and ending at the same level $i$ contains an equal number of $a$-steps and $b$-steps, so its total shift in the second coordinate $j$ equals its path degree $d$. If $r\leq2n-1$, retaining the first $(r+1)/2$ levels yields $\Z A_{r+1}/\langle\eta^r\rangle$; the top-degree paths of length $r$ in $\Pi(A_{r+1})$ connect each vertex to its reflection at the same level $i$ and shift $j$ by $r\equiv0\pmod r$, giving nonzero radical endomorphisms at every vertex and contradicting the brick hypothesis. Thus $r>2n-1$. Since any row path from $\tau(i,j)=(i,j-2)$ to $(i,j)$ starts and ends at level $i$, its path degree $d$ satisfies $d\equiv2\pmod r$; as $d\leq2n-1<r$, we must have $d=2$, ruling out any correction of degree $d\geq3$.
\end{itemize}

\subsubsection{The two short arms of type D}

For type $D$, we bound the possible degrees and periods of a nonzero mesh cokernel. Set $N=n-2$ for $\Delta=D_n$. By Lemma~\ref{lem:star-return-reduction}, the central corner $e_{x_0}\Pi(D_n)e_{x_0}$ is a quotient of
\[
  \Lambda^{D}_N=k\langle x,y\rangle/\bigl(x^2,y^2,(x+y)^N\bigr),
\]
where $x$ and $y$ represent the length-two closed paths along the two short arms. In word degree $j<N$, $\Lambda^{D}_N$ is spanned by the two alternating words $w_j$ and $w'_j$ of length $j$ starting with $x$ and $y$, respectively; in word degree $N$, the relation $(x+y)^N=0$ becomes $w_N+w'_N=0$. Multiplying $w_N+w'_N=0$ on the left or right by $x$ and $y$ shows that both alternating words of degree $N+1$ vanish, so $(\Lambda^{D}_N)_j=0$ for all $j>N$.

By Lemma~\ref{lem:arm-trace-reduction}, the positive twisted trace of $\Pi(D_n)$ is a quotient of the corresponding twisted trace of $\Lambda^{D}_N$:
\begin{itemize}
\item For the \emph{ordinary trace} ($\theta=\id$), the degree-one classes $[x]$ and $[y]$ vanish by~\eqref{eq:arm-power-trace-zero}. Any alternating word of odd length $j\geq3$ begins and ends with the same letter, so cyclic rotation produces $x^2$ or $y^2$ and the class vanishes. For even $j$, cyclic rotation identifies $[w_j]=[w'_j]$. Hence the positive ordinary trace is at most one-dimensional in each path degree $d=2j$ with $j$ even and $2\leq j\leq N$, and vanishes in all other positive degrees.
\item For the \emph{short-arm interchange} ($\theta=\iota$ swapping $x$ and $y$), twisted cyclic rotation $[uv]=[v\iota(u)]$ turns an alternating word of even length $j$ into a word containing $x^2$ or $y^2$, while for odd $j$ it identifies $[w_j]=[w'_j]$. Hence the positive $\iota$-twisted trace is at most one-dimensional in each path degree $d=2j$ with $j$ odd and $1\leq j\leq N$, and vanishes in all other positive degrees.
\end{itemize}
In either case, Lemma~\ref{lem:twisted-trace-surjection} shows that a nonzero cokernel in path degree $d=2j\geq3$ can occur only when
\begin{equation}
  2\leq j\leq N\qquad\text{and}\qquad s\mid(j-1).
  \label{eq:d-possible-correction}
\end{equation}
(These degree and parity restrictions match Riedtmann's characteristic-two analysis of type~$D$ in~\cite[Section~2, p.~487, and Sections~3.3, 3.9]{Riedtmann1984}.)

For $D_4$ ($N=2$), we also check a $3$-cycle $\rho$ permuting the three arms $x,y,x+y$. Here $\Lambda^{D}_2$ is spanned by $1,x,y,xy=yx$ with $(\Lambda^{D}_2)_j=0$ for $j\geq3$. In word degree~$1$, twisted cyclic rotation under $\rho$ identifies $[x]=[y]=[x+y]$, whence $[x]=0$; in word degree~$2$, $[xy]=[y\rho(x)]=[y^2]=0$ (and for $\rho^2$, $[yx]=[x\rho^2(y)]=[x^2]=0$). The only possible ordinary trace class has path degree $d=4$ ($j=2$), for which $s\mid(j-1)$ gives $s=1$; then $l=(1-j)/s=-1$, so the induced twist $\theta=\rho^{-1}$ is nontrivial and no mesh cokernel class arises from a $3$-cycle on $D_4$.

To show that~\eqref{eq:d-possible-correction} admits at most one value of $j$ when $\theta\in\{\id,\iota\}$, we bound $N$ in terms of the period $s$ using the top-degree socle paths of $\Pi(D_n)$ (cf.\ \cite[Section~6.2]{Kaplan}).

\begin{lemma}
\label{lem:d-top-paths}
Let $\Pi(D_n)$ be the preprojective algebra of type $D_n$ over an arbitrary field, set $N=n-2$, and let $\nu\in\Aut(D_n)$ be the identity if $N$ is even and the short-arm interchange if $N$ is odd. For every vertex $x$ of $D_n$, there is a nonzero path of degree $2N$ in $\Pi(D_n)$ from $x$ to $\nu x$.
\end{lemma}
\begin{proof}
For $D_n$, the Coxeter number is $2n-2$, and the Nakayama permutation
fixes the long arm and interchanges the short arms exactly when $n$ is odd
\cite[Sections~4.1--4.2 and~4.4]{BBK}. Thus
$e_x\Pi(D_n)_{2n-4}e_{\nu x}$ is one-dimensional over any field.
Since $2n-4=2N$ and $n\equiv N\pmod2$, a nonzero path in this space
has the required degree and endpoints.
\end{proof}

Returning to $\Z D_n/\langle\tau^s\rho\rangle$ with $\rho\in\{\id,\iota\}$, the brick hypothesis requires $N<2s$: otherwise, deleting the outer $N-2s$ vertices of the long arm leaves $\Z D_{2s+2}/\langle\tau^s\rho\rangle$, in which Lemma~\ref{lem:d-top-paths} (with $N'=2s$ even) provides nonzero paths of degree $4s$ fixing every vertex of $D_{2s+2}$ and advancing the repetition coordinate by $2s$, which project to nonzero radical endomorphisms at every vertex for either choice of $\rho$. Combining $N<2s$ with~\eqref{eq:d-possible-correction} yields $1\leq j-1\leq N-1<2s-1$ and $s\mid(j-1)$, which leaves only $j=s+1$ and $d=2s+2$ (occurring only when $s+1\leq N<2s$, with $s$ odd for the trivial twist $\theta=\id$ and $s$ even for $\theta=\iota$).

\subsubsection{Exceptional upper bounds}

For $\Delta=E_7,E_8$, we retain the presentation $\Lambda^{E}_m=k\langle x,y\rangle/(x^m,y^3,(x+y)^2)$ from Lemma~\ref{lem:e78-traces} for $m=4,5$, respectively, and use the analogous
presentation for $E_6$ with $m=3$ from Lemma~\ref{lem:star-return-reduction}.
For $E_6$, the variables $x,y$ represent the two long-arm loops, which
are interchanged by reflection; the short-arm loop is $-x-y$. By \cite[Section~4.1]{BBK}, $\Pi(\Delta)$ vanishes in path degrees
greater than $h-2$, where $h=12,18,30$ for $E_6,E_7,E_8$,
respectively. Consequently, in its central corner the images of words
in $x,y$ vanish above word degrees $5,8,14$, respectively. We apply
these bounds to the trace of $\Pi(\Delta)$, which is a quotient of the
trace spaces in~\eqref{eq:exceptional-trace-spaces}.

Applying Lemma~\ref{lem:e78-traces}(1) in characteristic two with $a=yx^3$ and $b=yx^4$, the relations $2=0$ and $3[ab]=0$ simplify the block identities to
\[
  [a^2W]=0\ (W\ne1),\qquad [abW]=[baW]\ (W\ne1),\qquad [ab]=0,\qquad [b^q]=0\ (q\geq2).
\]
In the trace of $\Pi(\Delta)$, any word in $a,b$ of length at least~$3$ containing at least two $a$'s vanishes by commuting the $a$'s to be adjacent, while a word with a single $a$ reduces to $[ab^r]$, which vanishes for $r=1$ (as $[ab]=0$) and for $r\geq3$ (as $\deg(ab^r)=4+5r\geq19>14$). Among the single-$y$ words, $3[yx^2]=0$ and $5[yx^4]=0$ still give $[yx^2]=[yx^4]=0$ in characteristic two, leaving only the following spanning representatives for the positive ordinary trace:
\[
  \begin{array}{c|c|c}
  \text{Dynkin type}&\text{spanning trace representatives}&\text{path degrees }d\\ \hline
  E_6&[yx]&4\\
  E_7&[yx],\ [yx^3],\ [(yx^3)^2]&4,\ 8,\ 16\\
  E_8&[yx],\ [yx^3],\ [(yx^3)^2],\ [(yx^3)(yx^4)^2]&4,\ 8,\ 16,\ 28
  \end{array}
\]
Each listed path degree is at most one-dimensional, and all other positive ordinary trace degrees vanish.

For the nontrivial graph automorphism $\theta$ of $E_6$, which swaps
$x$ and $y$, the relations
\[
 y^2=yx+xy+x^2,\qquad yxy=xyx,\qquad
 yx^2y=xyx^2+x^2yx
\]
follow from~\eqref{eq:e8-word-identities} after imposing $x^3=0$.
They reduce every word in $\Lambda^{E}_3$ to a combination of $x^i$
and $x^iyx^j$ with $0\leq i,j\leq2$. Its spanning words in positive
word degrees are therefore:
\[
  \begin{array}{c|l}
  \text{word degree}& \text{spanning words in }\Lambda^{E}_3\\ \hline
  1&x,\ y\\
  2&x^2,\ xy,\ yx\\
  3&\xi_1=x^2y,\ \xi_2=xyx,\ \xi_3=yx^2\\
  4&\xi_4=x^2yx,\ \xi_5=xyx^2\\
  5&\xi_6=x^2yx^2
  \end{array}
\]
The $\theta$-twisted trace relations $[xw]=[wy]$ and $[yw]=[wx]$ identify the words in degree~$1$ ($[x]=[y]$) and in degree~$2$ ($[x^2]=[xy]=[yx]$, using $y^2=xy+yx+x^2$). In degrees~$3$ and~$4$, using the algebra expansions $xy^2=x^2y+xyx=\xi_1+\xi_2$, $x^2y^2=x^2yx=\xi_4$, and $y^2x^2=xyx^2=\xi_5$ (since $x^3=0$), the following five twisted-trace relations show that all spanning classes vanish:
\begin{align*}
  w=x^2\text{ in }[xw]=[wy]&\implies [\xi_1]=[x^2y]=[x^3]=0,\\
  w=x^2\text{ in }[yw]=[wx]&\implies [\xi_3]=[yx^2]=[x^3]=0,\\
  w=xy\text{ in }[xw]=[wy]&\implies [\xi_1]=[xy^2]=[\xi_1]+[\xi_2]\implies [\xi_2]=0,\\
  w=x^2y\text{ in }[xw]=[wy]&\implies 0=[x^3y]=[x^2y^2]=[\xi_4],\\
  w=yx^2\text{ in }[yw]=[wx]&\implies [\xi_5]=[y^2x^2]=[yx^3]=0.
\end{align*}
Degree~$5$ is spanned by $\xi_6$ alone, and the fixed short arm contributes no new classes. Thus the positive $\theta$-twisted trace of $\Pi(E_6)$ is at most one-dimensional in path degrees $d=2,4,10$ and vanishes in all other positive degrees.

Applying Lemma~\ref{lem:twisted-trace-surjection} to these candidate degrees:
\begin{itemize}
\item For an ordinary trace class ($\theta=\id$) in path degree $d\in\{4,8,16,28\}$, the period $s$ must divide $d/2-1\in\{1,3,7,13\}$. (In the reflected $E_6$ model $\Z E_6/\langle\tau^s\rho\rangle$, Lemma~\ref{lem:twisted-trace-surjection}(2) requires $(d/2-1)/s$ to be even for the untwisted trace, since $\theta=\rho^{-(d/2-1)/s}$ and $\rho$ has order two; for the sole $E_6$ candidate $d=4$, $s\mid1$ gives $s=1$, for which $(d/2-1)/s=1$ is odd and hence twisted.)
\item For a $\theta$-twisted trace class on $E_6$ in path degree $d\in\{4,10\}$, Lemma~\ref{lem:twisted-trace-surjection}(2) requires $s\mid(d/2-1)$ with $(d/2-1)/s$ odd, which gives $s=1$ for $d=4$ and $s=4$ for $d=10$.
\end{itemize}
Finally, period $s=1$ is excluded in every case by deleting the vertices outside the central $D_4$ subquiver and applying Lemma~\ref{lem:d4-four-return} (noting that the degree-$4$ closed paths in $\Pi(D_4)$ advance the repetition coordinate by~$2$ and therefore also close in the reflected quotient $\Z D_4/\langle\tau\rho\rangle$ since $\rho^2=\id$). Consequently, the only remaining possibilities for a positive-degree mesh cokernel class of degree $d\geq3$ in types $E_6,E_7,E_8$ are:
\begin{equation}
  \label{eq:exceptional-correction-bounds}
  \begin{array}{c|c|c}
  \text{Dynkin type and action}&\text{period }s&\text{path degree }d\\ \hline
  E_6\text{ (with reflection }\rho\text{)}&4&10\\
  E_7&3,\ 7&8,\ 16\text{ respectively}\\
  E_8&3,\ 7,\ 13&8,\ 16,\ 28\text{ respectively}
  \end{array}
\end{equation}
In every case, each periodic component has at most one nonzero mesh cokernel $\operatorname{coker}D_{d-1}$, occurring in path degree $d=2s+2$ and spanned by the class of a single row path $p_i\colon\tau v_i\to v_i$ with $v_i$ lying over the central vertex of the tree. Taking $I$ to index those periodic components of $\Gamma_A$ whose mesh cokernel is nonzero and choosing a spanning row path $p_i$ on each completes the proof of Proposition~\ref{prop:residual-correction-spaces}.

\subsection{Correction spaces over the integers modulo four}
\label{app:integral-corrections}

We now lift the preceding calculations to $\mathcal O=\Z/4$ for the integral mesh category $E_4$ constructed in Proposition~\ref{prop:fixed-integral-companion}.

\begin{proof}[Proof of Lemma~\ref{lem:integral-mesh-cokernels}]
Set $\mathcal Q_m=\operatorname{coker}D_m(E_4)$. By Proposition~\ref{prop:fixed-integral-companion}, reducing the source, target, and matrix of $D_m(E_4)$ modulo~$2$ recovers $D_m(\mathcal C^{(2)})$, so right exactness of the tensor product gives degree- and weight-preserving identifications
\[
  \mathcal Q_m/2\mathcal Q_m\cong\operatorname{coker}D_m(\mathcal C^{(2)}),\qquad
  \operatorname{coker}D_m(\mathcal C^{(2)})\otimes_{\F_2}k\cong\operatorname{coker}D_m(\C).
\]
By Proposition~\ref{prop:residual-correction-spaces}, the paths $p_i$ of path degree $d_i=m+1$ span $\operatorname{coker}D_m(\C)$ over $k$ and hence already form an $\F_2$-basis of $\operatorname{coker}D_m(\mathcal C^{(2)})$. Lifting these paths to $E_4$ and letting $J_m\subseteq \mathcal Q_m$ denote the $\mathcal O$-submodule they generate, Nakayama's lemma (or directly $\mathcal Q_m=J_m+2\mathcal Q_m=J_m+2(J_m+2\mathcal Q_m)=J_m$ since $4\mathcal Q_m=0$) shows that $\mathcal Q_m=J_m$, and in particular $\mathcal Q_m=0$ in all degrees and weights with no such $p_i$. Since the mod-$2$ reductions of these paths are linearly independent over $\F_2$, it suffices to show that twice each $p_i$ lies in $\operatorname{im}D_m(E_4)$, i.e., vanishes in $\mathcal Q_m$.

First, any row path that leaves its periodic component passes through a nonperiodic vertex and therefore lies in a finite triangular incidence chain as in the proof of Proposition~\ref{prop:periodic-localization}; because the mesh coefficients of $E_4$ are units in $\mathcal O$, eliminating from an exposed end expresses any such row path as a derivative over $\mathcal O$. Consequently, all terms in a contextual mesh relation that leave the periodic component vanish in $\mathcal Q_m$. Likewise, the scalar normalizations of Lemma~\ref{lem:periodic-scalar-gauges}(1) hold over $\mathcal O$, since they divide only by unit mesh coefficients and rescale arrows and rows by units in $\mathcal O$. After this normalization to the signed preprojective coefficients $\pm1$, each arrow-correction column on a retained periodic component has opposite unit coefficients $\pm\alpha$ in its two row incidences, giving $\alpha[wa]-\alpha[(\tau a)w]=0$ and hence $[wa]=[(\tau a)w]$ in $\mathcal Q_m$. Thus the class of a path $p_i$ in $\mathcal Q_m$ factors through the positive $\theta$-twisted trace of the integral signed preprojective category $\Pi_{\mathcal O}(\Delta)$.

Moreover, the star and arm reductions of Lemmas~\ref{lem:star-return-reduction} and~\ref{lem:arm-trace-reduction} hold verbatim over $\mathcal O$, because every replacement step uses only coefficients $\pm1$:
\begin{itemize}
\item Replacing an outward backtrack $a_j b_j$ along an arm by $\pm b_{j-1}a_{j-1}$ decreases the total arm depth until any closed path at the center is a word in the length-two arm loops, whose signed sum at the center vanishes.
\item Along an arm of length $L$, replacing $b_j a_j$ at internal vertices by $\pm a_{j+1}b_{j+1}$ rewrites $(a_1 b_1)^q$ as $\pm a_1\cdots a_q b_q\cdots b_1$ for $q\leq L$ and gives $(a_1 b_1)^{L+1}=0$ by the leaf relation $b_L a_L=0$.
\item In the twisted trace along a $\theta$-fixed arm, rotating a closed word to a vertex of minimal depth and replacing the inward backtrack by the outward backtrack strictly increases the depth sum until the word reaches the leaf and vanishes, showing that positive powers of a fixed-arm loop have zero trace over $\mathcal O$.
\end{itemize}

We now check that $2$ annihilates the trace classes of the paths $p_i$ in each Dynkin type that can contribute to $I$:
\begin{itemize}
\item \emph{Type $D_n$.} In the central corner quotient over $\mathcal O$, the short-arm relations $x^2=y^2=0$ leave the alternating words $w_j$ and $w'_j$ of word degree $j=s+1$. For the trivial twist $\theta=\id$ ($s$ odd, $j$ even), cyclic rotation gives $[w_j]=[w'_j]$; for the short-arm interchange $\theta=\iota$ ($s$ even, $j$ odd), twisted cyclic rotation $[uv]=[v\iota(u)]$ likewise gives $[w_j]=[w'_j]$. Since the long-arm loop equals $-(x+y)$ in the central mesh relation and its $j$-th power has zero trace along the fixed long arm, we obtain in both cases
\[
  0=[(-x-y)^j]=(-1)^j([w_j]+[w'_j])=\pm2[w_j],
\]
so $2[w_j]=0$ over $\mathcal O$.

\item \emph{Reflected type $E_6$ ($s=4$, $d=10$, word degree~$5$).} In the central corner $\Lambda^{E}_3$ over $\mathcal O$, the relations $x^3=y^3=(x+y)^2=0$ give
\[
  y^2=-yx-xy-x^2,\qquad yxy=xyx,\qquad yx^2y=-xyx^2-x^2yx,
\]
where the second identity follows from $0=y^3=(-yx-xy-x^2)y=-yxy-xy^2-x^2y=-yxy-x(-yx-xy-x^2)-x^2y=-yxy+xyx+x^3=-yxy+xyx$ and the third follows by comparing $(yxy)y=(xyx)y$ with $yx(y^2)=yx(-yx-xy-x^2)$. These three identities eliminate any pair of $y$'s separated by $0$, $1$, or $2$ factors of $x$, so $\Lambda^{E}_3$ is spanned over $\mathcal O$ by $x^i$ and $x^iyx^j$ ($0\leq i,j\leq2$), and word degree~$5$ is spanned by $\xi_6=x^2yx^2$. Applying the $\theta$-twisted trace relation $[xw]=[wy]$ ($\theta(x)=y$) together with the third identity and $x^3=0$ yields
\[
  [\xi_6]=[x(xyx^2)]=[(xyx^2)y]=[x(yx^2y)]=[-x^2yx^2-x^3yx]=-[\xi_6],
\]
so $2[\xi_6]=0$ over $\mathcal O$.

\item \emph{Types $E_7$ and $E_8$.} Lemma~\ref{lem:e78-traces}(1) holds over any commutative ring, and in particular over $\mathcal O=\Z/4$. Every spanning class in the positive ordinary trace is annihilated by $2$, $3$, or $5$; since $3$ and $5$ are units in $\Z/4$, the entire positive trace is annihilated by~$2$.
\end{itemize}
Thus $2\mathcal Q_m=0$ for all $m\geq2$, completing the proof.
\end{proof}

\clearpage
\section{Local restrictions on ray products}
\label{app:local-rays}

In this appendix we prove the two local structural results stated in Section~\ref{sec:local-ray-geometry}: the uniqueness of initial and terminal ordinary arrows for one-sided generating rays (Proposition~\ref{prop:controlled-contours}), and the classification of proper shiftable products and nondeep external returns (Proposition~\ref{prop:proper-ray-products}). Throughout, we work in the ray algebra $A_0=k[\mathcal P]$ of Setting~\ref{set:projective-companion} over a field of arbitrary characteristic, fix a positive primitive character $\chi\in L$ as in Setting~\ref{set:fixed-character}, and use the endpoint types of Definition~\ref{def:successor-types} and the primitive return corners $\mathcal K_x$ of Definition~\ref{def:primitive-return-corner}. Both proofs rely on the finite faithful supports of Definition~\ref{def:faithful-support}, the finite homogeneous categories of Definition~\ref{def:homogeneous-category}, and Lemma~\ref{lem:dimension-infinity}.

\subsection{One-sided generating rays}
\label{app:controlled-contours}

We begin by proving Proposition~\ref{prop:controlled-contours}. Recall from Subsection~\ref{subsec:homogeneous-local-categories} that for any finite collection of graded objects $(x_i,w_i)$ with weights $w_i\in L$, we can construct a representation-finite homogeneous category $H$ whose morphism spaces are spanned by rays $r\colon x_i\to x_j$ of weight $\ell(r)=w_j-w_i$. By Lemma~\ref{lem:endpoint-chains}(3), the corner bimodule $A_0(x,z)$ of a generating ray $f\colon x\to z$ is cyclic over at least one endpoint ring, so every ray in $A_0(x,z)$ has weight $\ell(f)$ plus a nonnegative multiple of a positive local weight. Since $\chi$ is positive, $A_0(x,z)$ contains no ray of weight $\ell(f)-n\chi$ for $n>0$, and a ray of weight $\ell(f)+\chi$, when it exists, is the proper successor $f^+$. Moreover, by Lemma~\ref{lem:generating-paths}, every factor of a generating shiftable ray $g$ is itself a generating ray (as the corner bimodule of $g$ has dimension at least~$2$).

\subsubsection{Bimodule retractions from homogeneous categories}

In what follows, we apply Lemma~\ref{lem:configuration-retraction} to the reachability posets of oriented trees inside a finite homogeneous category $H$. Because the poset order is generated by the tree arrows, the two cover implications of Lemma~\ref{lem:configuration-retraction} need only be checked when $a\prec b$ is a single tree arrow, and any candidate factorization that would require a factor of negative categorical degree is automatically absent from $H$.

The first tree we will use is the six-vertex tree with two adjacent trivalent vertices:
\begin{equation}
  \sixlifttree
  \label{eq:six-lift-tree}
\end{equation}
In our application below, the two arrows labeled $\alpha$ will be lifts of the same ray $\alpha$, with $(v_4,v_5)$ obtained from $(v_2,v_3)$ by shifting both object weights by $-\chi$ so that the six graded objects are pairwise distinct. Assigning dimension~$2$ to the trivalent vertices $v_2,v_5$ and dimension~$1$ to the four leaves gives $N=D=12$, so Lemma~\ref{lem:dimension-infinity} rules out every orientation of~\eqref{eq:six-lift-tree}. The second tree we will use is the eight-vertex tree of type $\widetilde E_7$ with arm lengths $(3,3,1)$, which is likewise representation-infinite in every orientation by the dimension vector recorded after Lemma~\ref{lem:dimension-infinity}.

\subsubsection{Two distinct first arrows are impossible}

Suppose for a contradiction that a generating left-sided ray $f\colon x\to z$ can be represented by ordinary paths starting with two distinct ordinary arrows $a_1\colon x\to y_1$ and $a_2\colon x\to y_2$. Write $f=a_1w_1=a_2w_2$; since $a_1\ne a_2$ are ordinary arrows, they are incomparable under right factorization ($a_1h=a_2$ with $\deg_\JJ(h)>0$ would contradict the ordinariness of $a_2$, while $\deg_\JJ(h)=0$ would give $a_1=a_2$), and both suffixes $w_1,w_2$ are nonidentity generating rays. Because $\widehat q_xf=\widehat q_xa_iw_i\ne0$, both $\widehat q_xa_1$ and $\widehat q_xa_2$ are nonzero.

We first show that one of $a_1,a_2$ is left-sided and the other is two-sided:
\begin{itemize}
\item \emph{Both $a_1$ and $a_2$ cannot be two-sided.} If both were two-sided, then $\widehat q_xa_i=a_i\widehat q_{y_i}$, so $\widehat q_xf=a_i(\widehat q_{y_i}w_i)$ would be right-divisible by both $a_1$ and $a_2$, as is $f=a_iw_i$. In the faithful projective support at $x$, the four rays $\{a_1,a_2,f,\widehat q_xf\}$ would then form a four-point crown: $a_1$ and $a_2$ are incomparable; $f$ and $\widehat q_xf$ are incomparable because $f$ is generating and left-sided ($f\widehat q_z=0$); and neither $f$ nor $\widehat q_xf$ can precede $a_1$ or $a_2$ for degree reasons. This contradicts Lemma~\ref{lem:dimension-infinity}.

\item \emph{Both $a_1$ and $a_2$ cannot be left-sided.} If both were left-sided, consider the six rays
\[
  1_x,\quad \widehat q_x,\quad a_1,\quad a_2,\quad \widehat q_xa_1,\quad \widehat q_xa_2
\]
in the faithful projective support at $x$. We claim that their induced poset has only the comparisons generated by
\[
  1_x\longrightarrow\widehat q_x\longrightarrow\widehat q_xa_1,\widehat q_xa_2,\qquad
  1_x\longrightarrow a_1,a_2.
\]
Indeed, $\widehat q_x$ cannot precede $a_i$ (as $a_i$ is ordinary) and $a_i$ cannot precede $\widehat q_x$: if $a_ih=\widehat q_x$, then $a_i(ha_i)=\widehat q_xa_i\ne0$, so $ha_i$ is a nonzero endomorphism ray at $y_i$ of weight $\chi$; primitivity of $\chi$ gives $ha_i=q_{y_i}=\widehat q_{y_i}$ and hence $a_i\widehat q_{y_i}=\widehat q_xa_i\ne0$, contradicting the left-sided type of $a_i$. Similarly, a same-index comparison $a_ih=\widehat q_xa_i$ would make $h$ a nonzero endomorphism ray of weight $\chi$ at $y_i$, giving $h=\widehat q_{y_i}$ and again contradicting the left-sided type of $a_i$. Moreover, $a_1$ and $a_2$ (and hence $\widehat q_xa_1$ and $\widehat q_xa_2$) are incomparable, while any cross comparison $a_ih=\widehat q_xa_j$ ($i\ne j$) would multiply on the right by $w_j$ to give $a_i(hw_j)=\widehat q_xa_jw_j=\widehat q_xf\ne0$; the ray $hw_j\in A_0(y_i,z)$ has weight $\ell(w_i)+\chi$ and therefore equals $w_i^+$, contradicting $a_iw_i^+=0$ from the $(\mathsf L,\text{any})$ row of~\eqref{eq:product-type-table}. All reverse comparisons are ruled out because $a_1,a_2$ are generating or by degree. The resulting six-element poset is the orientation of~\eqref{eq:six-lift-tree} with two outgoing leaves at each trivalent vertex, which is excluded by Lemma~\ref{lem:dimension-infinity}.
\end{itemize}

Thus one of the two initial arrows of a generating left-sided ray must have type~$\mathsf B$ and the other type~$\mathsf L$; dually, if a generating right-sided ray had two distinct terminal arrows, one would have type~$\mathsf B$ and the other type~$\mathsf R$. Passing to the opposite category $A_0^{\op}$, it therefore suffices to rule out a generating right-sided ray $f\colon x\to z$ admitting two factorizations
\[
  f=\gamma\alpha=\eta\beta,\qquad
  \alpha\colon y\to z\text{ ordinary of type }\mathsf B,\quad
  \beta\colon t\to z\text{ ordinary of type }\mathsf R.
\]
Here the prefixes $\gamma\colon x\to y$ and $\eta\colon x\to t$ are nonidentity generating rays by Lemma~\ref{lem:generating-paths}, and are incomparable (for instance, $\gamma h=\eta$ would imply $\gamma(h\beta)=\gamma\alpha=f\ne0$, so $h\beta=\alpha$ because both lie in $A_0(y,z)$ with the same weight, contradicting the fact that $\alpha$ and $\beta$ are distinct ordinary arrows). Using the local generators $\widehat q_y$ and $\widehat q_z$, we have $\gamma\widehat q_y\alpha=\gamma\alpha\widehat q_z=f\widehat q_z\ne0$, so $\gamma$ has type~$\mathsf R$ (since $f$ has type~$\mathsf R$, $\widehat q_x\gamma=0$). Moreover, if an endomorphism ray $u\in R_x$ has weight $\chi$, then primitivity of $\chi$ gives $u=\widehat q_x$, and hence $uf=\widehat q_xf=0\ne f\widehat q_z$ because $f$ is right-sided; thus
\begin{equation}
  uf\ne f\widehat q_z\qquad\text{for every endomorphism ray }u\in R_x.
  \label{eq:absent-source-action}
\end{equation}

We now distinguish two cases according to whether $\alpha$ admits a primitive reverse.

\medskip
\noindent\textbf{Case 1: $\alpha$ has a primitive reverse $\lambda\colon z\to y$.}
Here $\alpha\lambda=\widehat q_y$ and $\lambda\alpha=\widehat q_z$. Set $\zeta=\beta\lambda\colon t\to y$, which is nonzero because $\zeta\alpha=\beta\widehat q_z\ne0$. In a finite homogeneous category $H$, choose the six graded objects
\begin{equation}
  \begin{array}{c|rrrrrr}
  \text{vertex}&v_1&v_2&v_3&v_4&v_5&v_6\\ \hline
  \text{object}&x&y&z&y&z&t\\
  \text{weight}&-\ell(\gamma)&0&\ell(\alpha)&-\chi&\ell(\alpha)-\chi&\ell(\alpha)-\chi-\ell(\beta)
  \end{array}
  \label{eq:six-lift-coordinates}
\end{equation}
and select the tree~\eqref{eq:six-lift-tree}, whose composite oriented paths evaluate to the nonzero rays $\widehat q_y,\zeta,\widehat q_z,\alpha\widehat q_z,\beta\widehat q_z,f$. To verify the cover conditions of Lemma~\ref{lem:configuration-retraction}, note that every left-multiplication check $r_{ab}h=r_{ac}$ with $b\nleq c$ requires $\deg_\JJ(h)<0$, while the right-multiplication checks $hr_{ab}=r_{cb}$ with $c\nleq a$ and $\deg_\JJ(h)\geq0$ reduce to the following excluded factorizations:
\[
  \begin{array}{c|l}
  \text{excluded factorization}&\text{reason for exclusion}\\ \hline
  h\gamma=\widehat q_y&(\gamma h)f=\gamma\widehat q_y\alpha=f\widehat q_z\text{, contradicting~\eqref{eq:absent-source-action}}\\
  h\gamma=\lambda&hf=h\gamma\alpha=\widehat q_z\implies(fh)f=f\widehat q_z\text{, contradicting~\eqref{eq:absent-source-action}}\\
  h\gamma=\zeta&(\eta h)f=\eta\beta\lambda\alpha=f\widehat q_z\text{, contradicting~\eqref{eq:absent-source-action}}\\
  h\alpha=\beta\text{ or }h\beta=\alpha&\alpha,\beta\text{ are distinct ordinary arrows}\\
  h\lambda=\gamma&\ell(h)=\ell(\gamma)-\ell(\lambda)=\ell(f)-\chi\text{ lies below the generator }f
  \end{array}
\]
In the first three rows, the endomorphisms $\gamma h$, $fh$, and $\eta h$ of $x$ would each multiply $f$ to $f\widehat q_z$, contradicting~\eqref{eq:absent-source-action}; in the fourth row, $h$ cannot be an identity arrow since $\alpha\ne\beta$, so either equality would factor an ordinary arrow into two nonidentity rays; and in the last row, $h\in A_0(x,z)$ would have weight $\ell(f)-\chi$, below the generating ray $f$. Thus Lemma~\ref{lem:configuration-retraction} provides a bimodule retraction onto the incidence algebra of~\eqref{eq:six-lift-tree}, contradicting Lemma~\ref{lem:dimension-infinity}. Consequently, $\alpha$ cannot admit a primitive reverse.

\medskip
\noindent\textbf{Case 2: $\alpha$ has no primitive reverse.}
We first note that no ray $h\colon t\to y$ can satisfy $\beta\widehat q_z=h\alpha$. Otherwise, in the faithful injective support at $z$, the four rays $\{\widehat q_z,\alpha,\alpha\widehat q_z,\beta\widehat q_z\}$ would form a four-point crown: $\widehat q_z$ and $\alpha$ are incomparable because $\alpha$ is ordinary and has no primitive reverse; $\alpha\widehat q_z$ and $\beta\widehat q_z$ are incomparable because $u\alpha\widehat q_z=\beta\widehat q_z$ or $u\beta\widehat q_z=\alpha\widehat q_z$ cancels $\widehat q_z$ to $u\alpha=\beta$ or $u\beta=\alpha$; and no upper ray $\alpha\widehat q_z,\beta\widehat q_z$ can precede $\widehat q_z$ or $\alpha$ (the only nonnegative-degree possibility $u\beta\widehat q_z=\alpha$ would factor the ordinary arrow $\alpha$ through $\widehat q_z$).

Now choose the eight graded objects in $H$:
\begin{equation}
  \begin{gathered}
  \begin{array}{c|rrrr}
  \text{vertex}&v_1&v_2&v_3&v_4\\ \hline
  \text{object}&x&x&y&y\\
  \text{weight}&-\ell(\gamma)&\chi-\ell(\gamma)&0&\chi
  \end{array}
  \\[1ex]
  \begin{array}{c|rrrr}
  \text{vertex}&v_5&v_6&v_7&v_8\\ \hline
  \text{object}&z&z&t&t\\
  \text{weight}&\ell(\alpha)&\ell(\alpha)-\chi&\ell(\alpha)+\chi-\ell(\beta)&\ell(\alpha)-\chi-\ell(\beta)
  \end{array}
  \end{gathered}
  \label{eq:eight-lift-coordinates}
\end{equation}
and select the oriented tree of type $\widetilde E_7$:
\begin{equation}
\begin{tikzpicture}[>=Latex,x=1.2cm,y=1.1cm,every node/.style={font=\small}]
\node (G) at (0,0) {$v_7$}; \node (B) at (1,0) {$v_2$};
\node (D) at (2,0) {$v_4$}; \node (C) at (3,0) {$v_3$};
\node (E) at (4,0) {$v_5$}; \node (F) at (5,0) {$v_6$};
\node (H) at (6,0) {$v_8$}; \node (A) at (3,1) {$v_1$};
\draw[->] (B)--node[above] {$\eta$}(G);
\draw[->] (B)--node[above] {$\gamma$}(D);
\draw[->] (C)--node[above] {$\widehat q_y$}(D);
\draw[->] (C)--node[above] {$\alpha$}(E);
\draw[->] (F)--node[above] {$\widehat q_z$}(E);
\draw[->] (H)--node[above] {$\beta$}(F);
\draw[->] (A)--node[right] {$\gamma$}(C);
\end{tikzpicture}
\label{eq:eight-lift-tree}
\end{equation}
Its composite oriented paths evaluate to the nonzero rays $\gamma\widehat q_y$, $f=\gamma\alpha$, and $\beta\widehat q_z$. After discarding negative-degree factors, the cover conditions of Lemma~\ref{lem:configuration-retraction} across the seven arrows of~\eqref{eq:eight-lift-tree} reduce to the following excluded factorizations:
\[
  \begin{array}{c|l}
  \text{excluded factorization}&\text{reason for exclusion}\\ \hline
  \widehat q_yh=\alpha\text{ or }h\widehat q_z=\alpha&\alpha\text{ is an ordinary arrow}\\
  \alpha h=\widehat q_y\text{ or }h\alpha=\widehat q_z&\alpha\text{ has no primitive reverse}\\
  \gamma h=\eta\text{ or }\eta h=\gamma&\gamma\text{ and }\eta\text{ are incomparable}\\
  h\widehat q_y=\gamma&\ell(h)=\ell(\gamma)-\chi\text{ lies below the generator }\gamma\\
  h\alpha=\beta\widehat q_z&\text{excluded by the injective-support crown above}\\
  h\gamma=\gamma\widehat q_y&hf=h\gamma\alpha=\gamma\widehat q_y\alpha=f\widehat q_z\text{, contradicting~\eqref{eq:absent-source-action}}\\
  h\gamma=\widehat q_y&(\gamma h)f=\gamma\widehat q_y\alpha=f\widehat q_z\text{, contradicting~\eqref{eq:absent-source-action}}\\
  h\widehat q_z=f&\ell(h)=\ell(f)-\chi\text{ lies below the generator }f
  \end{array}
\]
Here the first and third rows contradict the ordinariness of $\alpha$ and the incomparability of $\gamma$ and $\eta$, while the fourth and last rows would place $h$ below the generating weight in its corner. In the second row, $\alpha h=\widehat q_y$ implies $\alpha(h\alpha)=\widehat q_y\alpha=\alpha\widehat q_z\ne0$, which cancels to $h\alpha=\widehat q_z$ and makes $h$ a primitive reverse of $\alpha$ (and the other equality is dual). Finally, the fifth row was excluded by the four-point crown in the injective support at $z$, and in the sixth and seventh rows the endomorphisms $h$ and $\gamma h$ of $x$ would multiply $f$ to $f\widehat q_z$, contradicting~\eqref{eq:absent-source-action}. Lemma~\ref{lem:configuration-retraction} therefore yields a bimodule retraction onto the incidence algebra of~\eqref{eq:eight-lift-tree}. Assigning dimension~$4$ to $v_3$, dimensions $3,2,1$ along the two arms of length~$3$, and dimension~$2$ to $v_1$ gives $N=D=48$, contradicting Lemma~\ref{lem:dimension-infinity}. This completes the proof of Proposition~\ref{prop:controlled-contours}.

\subsection{Proper products and external returns}
\label{app:proper-products}

We prove Proposition~\ref{prop:proper-ray-products} in the order
(1), (4), (2), (3), because the last part uses (4). Recall that the finite homogeneous categories of Definition~\ref{def:homogeneous-category} are representation-finite by Lemma~\ref{lem:homogeneous-projection}, as are their corner subcategories and object quotients, and in particular the incidence algebras of the faithful projective and injective supports of Definition~\ref{def:faithful-support}.

\subsubsection{One-sided lengths and the two-object return}

We now prove the dimension bound $\dim A_0(b,y)\leq3$ (with equality only when $N_b=3$) for a generating left-sided ray $f\colon b\to y$ in Proposition~\ref{prop:proper-ray-products}(1). Since $f$ is left-sided, $\widehat q_bf\ne0$, and Lemma~\ref{lem:primitive-action-generation} gives $A_0(b,y)=R_bf$. Thus $\dim A_0(b,y)\leq N_b$, which already gives the bound when $N_b\leq3$. Suppose for a contradiction that $N_b\geq4$ and $\widehat q_b^2f\ne0$ (so $\dim A_0(b,y)\geq3$). We reach a contradiction in three steps:

\medskip
\noindent\textbf{Step 1: Support points and forward comparisons.}
In the faithful projective support at $b$, retain the six rays
\[
  Q_i=\widehat q_b^i\quad(0\leq i\leq3),\qquad
  Y_j=\widehat q_b^jf\quad(j=1,2).
\]
Clearly $Q_0<Q_1<Q_2<Q_3$, and $Q_i<Y_j$ whenever $i\leq j$. Conversely, if $i>j$, an inequality $Q_i\leq Y_j$ would require a ray $h\in A_0(b,y)$ of weight $\ell(f)-(i-j)\chi$, which is impossible because $A_0(b,y)=R_bf$ has only weights $\ell(f)+a\chi$ with $a\geq0$. Moreover, $Y_1$ and $Y_2$ are incomparable: any comparison between them would produce an endomorphism ray at $y$ of weight $\chi$, which by primitivity of $\chi$ would give $f\widehat q_y\ne0$ and make $f$ two-sided.

\medskip
\noindent\textbf{Step 2: Excluding reverse comparisons.}
Suppose that $Y_j<Q_i$ for some $j\in\{1,2\}$ and $i\in\{0,1,2,3\}$. Left cancellation of $\widehat q_b^j$ gives $fh=\widehat q_b^a$ for a ray $h\colon y\to b$ and $a=i-j\in\{1,2\}$. Since $a\leq2$ and $N_b\geq4$, we have $fh\widehat q_b=\widehat q_b^{a+1}\ne0$, so $h\widehat q_b\ne0$. By the dual of Lemma~\ref{lem:primitive-action-generation}, the corner bimodule $A_0(y,b)$ is generated at $b$: writing $h=l\widehat q_b^u$ for the generating ray $l\colon y\to b$ gives $fl=\widehat q_b^m$ with $1\leq m\leq a\leq2$. Note that $y\notin \mathcal V_b$ because $f$ is one-sided, and both $lf$ and $l\widehat q_b$ are nonzero because $f(lf)=\widehat q_b^mf\ne0$ and $f(l\widehat q_b)=\widehat q_b^{m+1}\ne0$. If $A_0(y,b)$ were also cyclic at $y$, Lemma~\ref{lem:primitive-action-generation} would give $q_yl=l\widehat q_b\ne0$ with $\ell(q_y)=\chi$, and Lemma~\ref{lem:primitive-cyclic-corners}(1) applied to $l$ and $f$ would yield $lf=q_y$ and $fl=\widehat q_b$, placing $y\in \mathcal V_b$, a contradiction. Thus both $l\colon y\to b$ and $f\colon b\to y$ are generated only at $b$. Since $l\widehat q_b\ne0$, $\widehat q_bf\ne0$, and $\widehat q_b^2\ne0$, equation~\eqref{eq:strong-star-vanishing} gives $lf=0$, contradicting $f(lf)=\widehat q_b^mf\ne0$.

\medskip
\noindent\textbf{Step 3: The dimension contradiction.}
By Steps~1 and~2, the induced poset on $\{Q_0,Q_1,Q_2,Q_3,Y_1,Y_2\}$ has cover diagram
\[
  Q_0\longrightarrow Q_1\longrightarrow Q_2\longrightarrow Q_3,\qquad
  Q_1\longrightarrow Y_1,\qquad Q_2\longrightarrow Y_2,
\]
which is an orientation of the representation-infinite tree~\eqref{eq:six-lift-tree} (with $N=D=12$ for dimensions~$2$ on $Q_1,Q_2$ and~$1$ on the four leaves), contradicting Lemma~\ref{lem:dimension-infinity}. Thus $\widehat q_b^2f=0$ and $\dim A_0(b,y)\leq2$ whenever $N_b\geq4$; the dual argument gives the same bound for a generating right-sided ray.

\medskip
Before proving the second part of Proposition~\ref{prop:proper-ray-products}(1), we isolate the two-object return calculation needed for the proper-product classification.

\begin{lemma}
\label{lem:nondeep-two-object-return}
Work in Settings~\ref{set:projective-companion} and~\ref{set:fixed-character}. Let $b$ be a supporting vertex, let $y\notin \mathcal V_b$, and let ${f_0}\colon b\to y$ and $l\colon y\to b$ be generating rays satisfying
\begin{equation}
  {f_0}l=\widehat q_b^a\qquad\text{with}\qquad a\geq1,\quad\widehat q_b^{a+1}\ne0.
  \label{eq:external-return-assumption}
\end{equation}
Then ${f_0}$ has type~$\mathsf L$, $l$ has type~$\mathsf R$, and
\begin{equation}
  N_b=4,\qquad {f_0}l=\widehat q_b^2,\qquad l{f_0}=0.
  \label{eq:nondeep-two-object-table}
\end{equation}
\end{lemma}
\begin{proof}
Since ${f_0}l\widehat q_b=\widehat q_b^{a+1}\ne0$, we have $\widehat q_b{f_0}\ne0$ and $l\widehat q_b\ne0$, so both $A_0(b,y)$ and $A_0(y,b)$ are generated at $b$ by Lemma~\ref{lem:primitive-action-generation}. Neither $A_0(b,y)$ nor $A_0(y,b)$ can be cyclic at $y$: if $A_0(b,y)$ were cyclic at $y$, Lemma~\ref{lem:primitive-action-generation} and Lemma~\ref{lem:primitive-cyclic-corners}(1) would give ${f_0}l=\widehat q_b$ and $l{f_0}=q_y$, placing $y\in \mathcal V_b$; if $A_0(y,b)$ were cyclic at $y$, then $q_yl=l\widehat q_b\ne0$ would imply $({f_0}q_y)l={f_0}l\widehat q_b=\widehat q_b^{a+1}\ne0$, so ${f_0}q_y=\widehat q_b{f_0}\ne0$ and $A_0(b,y)$ would be cyclic at $y$ as well. Thus ${f_0}$ has type~$\mathsf L$, $l$ has type~$\mathsf R$, and both corner bimodules are generated only at $b$. By~\eqref{eq:strong-star-vanishing} applied to $l\colon y\to b$ and ${f_0}\colon b\to y$, we obtain $l{f_0}=0$. Moreover, $a\geq2$ because $a=1$ would place $y\in \mathcal V_b$ by Lemma~\ref{lem:primitive-cyclic-corners}(3). Note also that $\widehat q_b^a{f_0}={f_0}(l{f_0})=0$ and $l\widehat q_b^a=(l{f_0})l=0$.

To rule out $a\geq3$, set $E=\ell({f_0})$ and consider in a finite homogeneous category $H$ the six graded objects
\[
  B_i=(b,i\chi)\quad(0\leq i\leq3),\qquad
  Y_+=(y,E+\chi),\qquad Y_-=(y,E+(2-a)\chi),
\]
together with the selected morphisms along the oriented tree
\begin{equation}
  B_0\xrightarrow{\widehat q_b}B_1\xrightarrow{\widehat q_b}B_2\xrightarrow{\widehat q_b}B_3,\qquad
  B_1\xrightarrow{{f_0}}Y_+,\qquad Y_-\xrightarrow{l}B_2.
  \label{eq:proper-six-tree}
\end{equation}
Every oriented path in~\eqref{eq:proper-six-tree} evaluates to a nonzero ray in $H$ because $\widehat q_b^3$ (as $a\geq2$ and $\widehat q_b^{a+1}\ne0$), $\widehat q_b{f_0}$, and $l\widehat q_b$ are all nonzero. Writing $\ell(l)=a\chi-E$, any ray in $A_0(b,y)=R_b{f_0}$ has weight $E+m\chi$ with $0\leq m<a$, and any ray in $A_0(y,b)=lR_b$ has weight $\ell(l)+m\chi$ with $0\leq m<a$. Relative to the generating weights $E=\ell({f_0})$ (for $B_i\to Y_\pm$) and $\ell(l)$ (for $Y_\pm\to B_i$), the required exponent $m$ of $\chi$ in each cross morphism space is:
\[
  \begin{array}{c|cccc}
  \text{morphism space}&B_i\to Y_+&Y_-\to B_i&B_i\to Y_-&Y_+\to B_i\\ \hline
  \text{exponent }m\text{ of }\chi&1-i&i-2&2-a-i&i-a-1
  \end{array}
\]
When $a\geq3$, the exponents in the last two columns are negative for all $0\leq i\leq3$, while the exponents in the first two columns lie in $\{0,\ldots,a-1\}$ only for the selected paths $B_0,B_1\to Y_+$ and $Y_-\to B_2,B_3$. The only remaining unselected morphism space between distinct objects of~\eqref{eq:proper-six-tree} is $H(Y_-,Y_+)$ (of weight $(a-1)\chi$), which cannot compose on either side with any nonidentity selected morphism because $Y_-$ is a source and $Y_+$ is a sink in~\eqref{eq:proper-six-tree}. Thus Lemma~\ref{lem:configuration-retraction} gives a bimodule retraction onto the incidence algebra of~\eqref{eq:proper-six-tree}, contradicting Lemma~\ref{lem:dimension-infinity} (with $N=D=12$). Hence $a=2$, and therefore $\widehat q_b^4=({f_0}l)^2={f_0}(l{f_0})l=0$ while $\widehat q_b^3\ne0$, so $N_b=4$.
\end{proof}

We now complete the proof of Proposition~\ref{prop:proper-ray-products}(1) by showing that if $rs\ne0$ and $r$ both have type~$\mathsf L$, then $rs$ and $r$ have the same endpoint layer (and dually for type~$\mathsf R$).
\begin{itemize}
\item \emph{Generating first factor.} Suppose that $f\colon b\to y$ is a generating ray of type~$\mathsf L$ and that $fv$ is a proper shiftable ray of type~$\mathsf L$, so that $fv=\widehat q_b^ih$ for a generating ray $h\colon b\to z$ of type~$\mathsf L$ and $i\geq1$. By the dimension bound just proved, $A_0(b,z)$ has dimension at most~$3$ and $fv$ is shiftable, so $i=1$ and $fv=\widehat q_bh$. Since $f$ and $h$ are one-sided, $y,z\notin \mathcal V_b$, so Lemma~\ref{lem:external-hom-chain} implies that $f$ and $h$ are comparable under factorization:
  \begin{itemize}
  \item If $fc=h$ for a nonidentity ray $c\colon y\to z$, then $fv=\widehat q_bfc=f^+\!c$ shows that $\ell(v)=\ell(c)+\chi$, so $v=c^+$. Applying the $(\mathsf L,\text{any})$ row of~\eqref{eq:product-type-table} to the nonzero product $fc=h$ of type~$\mathsf L$ shows that the second substitution $fc^+=fv$ vanishes, contradicting $fv=\widehat q_bh\ne0$.
  \item If $y=z$ and $f=h$, then $\ell(v)=\chi$, so $v=\widehat q_y$ by primitivity, making $f\widehat q_y=fv\ne0$ and contradicting the hypothesis that $f$ has type~$\mathsf L$.
  \item If $hc=f$ for a ray $c\colon z\to y$, then $\widehat q_bh=fv=h(cv)$, so $cv\in R_z$ has weight $\chi$ and therefore equals $\widehat q_z$, making $h\widehat q_z=\widehat q_bh\ne0$ and contradicting the hypothesis that $h$ has type~$\mathsf L$.
  \end{itemize}
  Thus a generating ray $f$ of type~$\mathsf L$ cannot have a proper shiftable product $fv$ of type~$\mathsf L$.

\item \emph{Proper first factor.} Now let $r=\widehat q_b^ir_0$ ($i\geq1$, $r_0$ generating of type~$\mathsf L$) be a proper ray of type~$\mathsf L$ such that $rs=\widehat q_b^i(r_0s)$ has type~$\mathsf L$. Then $\widehat q_b(r_0s)$ is a factor of $\widehat q_b^{i+1}(r_0s)=\widehat q_b(rs)\ne0$, so $r_0s$ is shiftable of type~$\mathsf L$ or~$\mathsf B$. If $r_0s$ had type~$\mathsf B$, then $(rs)\widehat q_z=\widehat q_b^i(r_0s\widehat q_z)=\widehat q_b^{i+1}(r_0s)=\widehat q_b(rs)\ne0$, contradicting the hypothesis that $rs$ has type~$\mathsf L$. Thus $r_0s$ has type~$\mathsf L$, so by the generating case just proved $r_0s$ has endpoint layer~$0$, and hence $rs=\widehat q_b^i(r_0s)$ has endpoint layer $i$, matching the endpoint layer of $r$. The statement for type~$\mathsf R$ follows by duality.
\end{itemize}

\subsubsection{Absence of external two-sided action at the return base}
\label{app:external-two-sided-action}

We next prove Proposition~\ref{prop:proper-ray-products}(4). Let $({f_0},l)$ be a nondeep external return at $b$ through $y\notin \mathcal V_b$ (so ${f_0}l=\widehat q_b^2$, $\widehat q_b^3\ne0$, $N_b=4$, and $l{f_0}=0$ by Lemma~\ref{lem:nondeep-two-object-return}), and suppose for a contradiction that there exists a generating two-sided ray $f\colon b\to c$ with $c\notin \mathcal V_b$ and $\widehat q_bf\ne0$.

First observe that no ray $v\colon c\to b$ can satisfy $fv=\widehat q_b^2$. Indeed, since $f$ is generating and two-sided, $A_0(b,c)$ is cyclic at both endpoints by Lemma~\ref{lem:primitive-action-generation}; if $fv=\widehat q_b^2\ne0$, then Lemma~\ref{lem:primitive-cyclic-corners}(1) supplies a generating ray $h'\colon c\to b$ with $fh'=\widehat q_b$ and $h'f=q_c$, which places $c\in \mathcal V_b$ and contradicts $c\notin \mathcal V_b$.

Now apply Lemma~\ref{lem:external-hom-chain} at $b$ to compare the outgoing generating rays ${f_0}\colon b\to y$ and $f\colon b\to c$. We cannot have $fa={f_0}$ for a ray $a\colon c\to y$, as this would give $f(al)={f_0}l=\widehat q_b^2$, which was just ruled out. Hence ${f_0}h=f$ for some ray $h\colon y\to c$. In the faithful projective support at $b$, consider the four rays
\[
  {f_0},\quad \widehat q_b{f_0};\qquad \widehat q_b^3,\quad \widehat q_bf.
\]
All four upward comparisons from $\{{f_0},\widehat q_b{f_0}\}$ to $\{\widehat q_b^3,\widehat q_bf\}$ hold via right multiplication by $l\widehat q_b$, $l$, $h\widehat q_c$ (using $\widehat q_bf=f\widehat q_c={f_0}h\widehat q_c$), and $h$ (using $\widehat q_b{f_0}\cdot h=\widehat q_bf$). On the other hand:
\begin{itemize}
\item ${f_0}$ and $\widehat q_b{f_0}$ are incomparable because ${f_0}$ is left-sided;
\item $\widehat q_b^3$ and $\widehat q_bf$ are incomparable: $\widehat q_b^3u=\widehat q_bf$ cancels to $\widehat q_b^2u=f$, contradicting the fact that $f$ is generating, while $(\widehat q_bf)v=\widehat q_b^3$ cancels to $fv=\widehat q_b^2$, which was ruled out above;
\item no upper ray can precede a lower ray: $\widehat q_b^3u=\widehat q_b^t{f_0}$ ($t\in\{0,1\}$) would require a ray in $A_0(b,y)=R_b{f_0}$ of weight $\ell({f_0})-(3-t)\chi<\ell({f_0})$; $(\widehat q_bf)u={f_0}$ would contradict the fact that ${f_0}$ is generating; and $(\widehat q_bf)u=\widehat q_b{f_0}\ne0$ cancels to $fu={f_0}$, which was already ruled out.
\end{itemize}
Thus $\{{f_0},\widehat q_b{f_0},\widehat q_b^3,\widehat q_bf\}$ forms a forbidden four-point crown in the faithful projective support at $b$, contradicting Lemma~\ref{lem:dimension-infinity}. The incoming assertion for $g\colon z\to b$ follows by passing to $A_0^{\op}$.

\subsubsection{Products with one-sided factors}

We now prove Proposition~\ref{prop:proper-ray-products}(2) and begin the proof of Proposition~\ref{prop:proper-ray-products}(3). By Lemma~\ref{lem:successor-substitutions} and the layer-preservation property of Proposition~\ref{prop:proper-ray-products}(1), if $r\colon x\to y$ and $s\colon y\to z$ are generating rays whose product $rs$ is proper and shiftable, the pair of endpoint types of $(r,s)$ must be one of
\[
  (\mathsf B,\mathsf B),\qquad (\mathsf B,\mathsf L),\qquad (\mathsf R,\mathsf B),\qquad (\mathsf L,\mathsf R),
\]
and when $rs$ has type~$\mathsf L$ or~$\mathsf R$, Proposition~\ref{prop:proper-ray-products}(1) requires $rs$ to have endpoint layer~$1$ inside a three-dimensional corner bimodule $A_0(x,z)$ with $N_x=3$ (respectively, $N_z=3$).

For Proposition~\ref{prop:proper-ray-products}(2), let $r\colon x\to y$ of type~$\mathsf B$ and $s\colon y\to z$ of type~$\mathsf L$ be generating rays such that $rs$ is proper and shiftable. By~\eqref{eq:product-type-table}, $rs$ has type~$\mathsf L$, so by the preceding paragraph $rs=\widehat q_xf$ where $f\colon x\to z$ is the generating ray of $A_0(x,z)$ (of type~$\mathsf L$) and $N_x=3$. Suppose for a contradiction that $y\notin \mathcal V_x$. Since $z\notin \mathcal V_x$ (as $f$ is one-sided), Lemma~\ref{lem:external-hom-chain} compares $r$ and $f$:
\begin{itemize}
\item If $ra=f$ for a ray $a\colon y\to z$, then $rs=\widehat q_xra=r\widehat q_ya$ cancels to $s=\widehat q_ya$, contradicting the fact that $s$ is generating.
\item If $fa=r$ for a ray $a\colon z\to y$, then $f(as)=rs=\widehat q_xf$, so $as\in R_z$ has weight $\chi$ and equals $\widehat q_z$, making $f\widehat q_z=\widehat q_xf\ne0$ and contradicting the fact that $f$ has type~$\mathsf L$.
\end{itemize}
Thus $y\in \mathcal V_x$, so $r$ admits a primitive reverse. The case $(\mathsf R,\mathsf B)$ follows by duality, proving Proposition~\ref{prop:proper-ray-products}(2).

Now consider Proposition~\ref{prop:proper-ray-products}(3): let $r\colon x\to y$ of type~$\mathsf L$ and $s\colon y\to z$ of type~$\mathsf R$ be generating rays whose product $rs$ is proper and shiftable. By~\eqref{eq:product-type-table}, $rs$ has type~$\mathsf B$, so $rs=\widehat q_x^jf=f\widehat q_z^j$ for the generating ray $f\colon x\to z$ and some layer $j\geq1$ with $\widehat q_x^{j+1}f=f\widehat q_z^{j+1}\ne0$. If $x=z$, then $f=1_x$ and Lemma~\ref{lem:nondeep-two-object-return} immediately gives $j=2$, $N_x=4$, and that $(r,s)$ is a nondeep external return at $x$, proving~(3)(a).

Assume henceforth that $x\ne z$. Then $f\colon x\to z$ is a generating ray of type~$\mathsf B$, while $y\notin \mathcal V_x$ and $y\notin \mathcal V_z$ because $r$ and $s$ are one-sided. Since $rs=\widehat q_x^jf=f\widehat q_z^j$ is shiftable and $j\geq1$,
we have $\widehat q_x^{j+1}f=f\widehat q_z^{j+1}\ne0$.
Thus $N_x,N_z\geq3$. We claim that $z\in \mathcal V_x$; once this is proved,
Lemma~\ref{lem:primitive-cyclic-corners}(3) gives $\mathcal K_x=\mathcal K_z$. Suppose to the contrary that $z\notin \mathcal V_x$. Then Lemma~\ref{lem:external-hom-chain} at $x$ compares $r\colon x\to y$ and $f\colon x\to z$. We cannot have $ra=f$ (as $rs=f\widehat q_z^j=ra\widehat q_z^j$ would cancel to $s=a\widehat q_z^j$, contradicting the fact that $s$ is generating), so $fa=r$ for a generating ray $a\colon z\to y$. Canceling $f$ from $f(as)=rs=f\widehat q_z^j$ gives $as=\widehat q_z^j$ with $\widehat q_z^{j+1}\ne0$, so Lemma~\ref{lem:nondeep-two-object-return} implies that $(a,s)$ is a nondeep external return at $z$ (with $j=2$). However, $f\colon x\to z$ is an incoming generating two-sided ray at $z$ with $x\notin \mathcal V_z$ and $f\widehat q_z\ne0$, which contradicts Proposition~\ref{prop:proper-ray-products}(4). Therefore $z\in \mathcal V_x$.

\subsubsection{Complementary paths and endpoint returns}

We now complete the proof of part~(3)(b) of Proposition~\ref{prop:proper-ray-products}, continuing with $x\ne z$ and $z\in \mathcal V_x$. Since $\mathcal K_x$ is a primitive return corner, the generating ray $f\colon x\to z$ admits a primitive reverse $g\colon z\to x$ satisfying $fg=\widehat q_x$ and $gf=\widehat q_z$. Note that
\begin{equation}
  r(sg)=rsg=\widehat q_x^jfg=\widehat q_x^{j+1}\ne0,\qquad
  (gr)s=grs=gf\widehat q_z^j=\widehat q_z^{j+1}\ne0,
  \label{eq:complementary-closing-products}
\end{equation}
so both $sg\colon y\to x$ and $gr\colon z\to y$ are nonzero rays, as is $gfg=\widehat q_zg$ (since $\widehat q_z^2=gfgf\ne0$ from $j\geq1$ and $\widehat q_z^{j+1}\ne0$).

Set $F=\ell(f)$ and $E=\ell(r)$. In a finite homogeneous category $H$, retain the six graded objects
\[
  \begin{gathered}
  B_0=(z,F),\quad B_1=(x,\chi),\quad B_2=(z,F+\chi),\quad B_3=(x,2\chi),\\
  Y_-=(y,E+(1-j)\chi),\qquad Y_+=(y,E+\chi),
  \end{gathered}
\]
and select the oriented tree with spine $B_0\xrightarrow{g}B_1\xrightarrow{f}B_2\xrightarrow{g}B_3$ and branches $B_1\xrightarrow{r}Y_+$ and $Y_-\xrightarrow{s}B_2$. By~\eqref{eq:complementary-closing-products}, every oriented path in this six-vertex tree evaluates to a nonzero ray in $H$. After discarding negative-degree factors, checking the cover conditions of Lemma~\ref{lem:configuration-retraction} at the five arrows of this tree reduces to the following six possibilities for an unselected factor $h$:
\[
  \begin{array}{c|l}
  \text{candidate factor or weight}&\text{consequence}\\ \hline
  fh=r&hs=\widehat q_z^j\text{ (canceling }f\text{ from }fhs=f\widehat q_z^j\text{)}\\
  \ell(r)+\ell(h)=\ell(f)&\ell(h)=\ell(s)-j\chi<\ell(s)\text{ (impossible as }s\text{ is generating)}\\
  rh=\widehat q_x&y\in \mathcal V_x\text{ by Lemma~\ref{lem:primitive-cyclic-corners}(3) (impossible)}\\
  hf=s&rh=\widehat q_x^j\text{ (canceling }f\text{ from }rhf=\widehat q_x^jf\text{)}\\
  \ell(h)+\ell(s)=\ell(f)&\ell(h)=\ell(r)-j\chi<\ell(r)\text{ (impossible as }r\text{ is generating)}\\
  hs=\widehat q_z&y\in \mathcal V_z\text{ by Lemma~\ref{lem:primitive-cyclic-corners}(3) (impossible)}
  \end{array}
\]
Here the second and fifth rows are excluded because $h$ would lie in $A_0(y,z)$ or $A_0(x,y)$ with weight strictly below the generating ray $s$ or $r$; the third and sixth rows are excluded because $rh=\widehat q_x$ (with $\widehat q_xr\ne0$ and $\widehat q_x^2\ne0$) or $hs=\widehat q_z$ (with $s\widehat q_z\ne0$ and $\widehat q_z^2\ne0$) would place $y$ in $\mathcal V_x=\mathcal V_z$ by Lemma~\ref{lem:primitive-cyclic-corners}(3), contradicting $y\notin\mathcal V_x$. In the first row, any ray $h\colon z\to y$ satisfying $fh=r$ is a factor of the generating shiftable ray $r$ and is therefore generating by Lemma~\ref{lem:generating-paths}, yielding a return $hs=\widehat q_z^j$ at $z$ with $\widehat q_z^{j+1}\ne0$. Similarly, in the fourth row, any ray $h\colon y\to x$ satisfying $hf=s$ is generating and yields a return $rh=\widehat q_x^j$ at $x$ with $\widehat q_x^{j+1}\ne0$.

If neither the first nor the fourth row occurs, then all six rows are excluded, so Lemma~\ref{lem:configuration-retraction} gives a bimodule retraction onto the incidence algebra of the six-vertex tree, contradicting Lemma~\ref{lem:dimension-infinity} ($N=D=12$). Thus at least one of the two factorizations $fh=r$ (with $hs=\widehat q_z^j$) or $hf=s$ (with $rh=\widehat q_x^j$) must hold. Applying Lemma~\ref{lem:nondeep-two-object-return} to the resulting return $(h,s)$ at $z$ or $(r,h)$ at $x$ shows that $j=2$ and that $(h,s)$ (respectively, $(r,h)$) is a nondeep external return at $z$ (respectively, at $x$). With $a=h$ in the first case and $b=h$ in the second, these are exactly the alternatives in Proposition~\ref{prop:proper-ray-products}(3)(b). This proves part~(3)(b) and completes the proof of Proposition~\ref{prop:proper-ray-products}.

\end{document}